\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}

\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\space%
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\title{\Large Exponential decay implies order at the self-dual temperature of the five-state clock model on $\Z^2$}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{Version 3, 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the five-state cosine clock model on $\Z^2$ we prove that the free two-point function does not decay exponentially, in any direction,
at any temperature below the self-dual temperature $T_{\mathrm{sd}}=0.929093\ldots$. At $T_{\mathrm{sd}}$ itself there is an alternative: either exponential decay, and then the model is ordered and the
transition is of first order, with jumps of the energy density and of the magnetisation $m_0$ of the state with boundary spins fixed to $0$; or no exponential decay.
The reason is an inequality between $m_0$ and the decay rate $\mu$ along a lattice axis: at $T_{\mathrm{sd}}$ we have $\mu\le1.0763181\,m_0$, slightly improved to $\mu\le1.067739\,m_0$.
The absence of exponential decay below the self-dual temperature and the alternative at it extend to the whole segment of the self-dual line of $\Z_5$ models from Potts to cosine.

The main tool is an inequality on finite graphs, for $\Z_N$ models with $N\ge2$ and potentials monotone in the distance on the
cycle: the free energy of a twist between two sets of pinned spins is at most the sum, over the edges of a cut,
of the magnetisation at the edge times a constant depending on its potential. For five states, duality turns this into an upper bound on the decay rate.
For the cosine potential and even $N$ we also show, on every graph, a bound with the product of the magnetisations at both ends of each cut edge and the smallest possible constant, $1-\cos(2\pi/N)$.

Not claimed: that the five-state model has an intermediate phase, which side of the alternative holds for the cosine model, or the sharp constant for $N=5$ on a general cut.
The proof was produced with extensive use of AI systems; Appendix~\ref{sec:howchecked} describes how it was produced and checked.
\end{abstract}
\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The question}

The $q$-state clock model on $\Z^2$ has a spin at every site whose angle $\theta_x$ is one of the $q$ multiples of $2\pi/q$, and neighbouring
spins interact through $K\cos(\theta_x-\theta_y)$, where $K=1/T$ is the inverse temperature. For $q=2$ it is the Ising model, for $q=3$ the
three-state Potts model, and for $q=4$ a pair of independent Ising models; in these cases there is one transition, between an ordered and a
disordered phase. For $q\ge5$ the $q$-state clock model on the square lattice is expected to have two transitions, with a massless phase between
them, in which there is no magnetisation and correlations decay as a power of the distance. This picture comes from the
renormalisation-group analysis of Jos\'e, Kadanoff, Kirkpatrick and Nelson~\cite{JKKN77} and from the arguments of Elitzur, Pearson and
Shigemitsu~\cite{EPS79} and of Cardy~\cite{Car80}, described below.

For $q=5$, the smallest value of $q$ for which it is expected, the phase is narrow. Numerical estimates of the two transition temperatures are
$T_1=0.908$ and $T_2=0.944$ in~\cite{Kum13}, $0.914(12)$ and $0.945(17)$ in~\cite{Cha14}, $0.9029(1)$ and $0.9520(1)$ in~\cite{CXY18},
$0.911(5)$ and $0.940(5)$ in~\cite{SMKO19}, and $0.9059(2)$ and $0.9521(2)$ in~\cite{LYXTL20}; the inverse temperatures $1.1048(10)$ and $1.0510(10)$ of~\cite{Bor11} correspond to $0.905$ and
$0.951$. In each of these works the two temperatures lie within six per cent of each other.
The nature of the transitions has been debated for a long time: that they are of the Berezinskii--Kosterlitz--Thouless type has been disputed
for $q=5$ in~\cite{BM10,BHMK13} and for $q\le6$ in~\cite{LPW06}, and defended in~\cite{Kum13,Cha14,LYXTL20}.

On the rigorous side, Fr\"ohlich and Spencer~\cite{FS81} proved the intermediate phase for large unspecified $q$, and a proof at
explicit couplings for every $q\ge17$ is given in the preprint~\cite{Hos26}. In the searches described in the production record (see Appendix~\ref{sec:searches}) we found no proof of an intermediate massless
phase of the cosine or the Villain clock model at an explicit $q$ below $17$.

\subsection{Self-duality of the five-state models}

What is special to $q=5$ is duality. Kramers and Wannier~\cite{KW41} located the transition of the Ising model by a transformation that
exchanges high and low temperature, under the assumption that there is only one transition. For $\Z_N$ models the transformation replaces the
Boltzmann weight of a bond by its Fourier transform (Wu and Wang~\cite{WuWang76}). The dual of a clock model with $q\ge5$ is in general not a
clock model, but for $q=5$ little room is left: up to normalisation an even weight on $\Z_5$ is given by two numbers, the weight $x_1$ of a
difference of one unit and the weight $x_2$ of a difference of two units. Planar duality thus acts within the family of five-state models with two couplings, wherever the dual weight is again positive, and in 1979 Nishimori~\cite[Section~2.2.3]{Nis79b} and F.~Y.~Wu~\cite{Wu79} showed, with the transformation of Wu and Wang, that the self-dual models
form a line,
\[
x_1+x_2=\frac1\varphi,\qquad\varphi=\frac{1+\sqrt5}2 ,
\]
which contains the Potts model at its transition point. From the symmetries of the phase diagram Wu argued, without proof, that this line is
not a phase boundary and that the cosine model has two transitions. In precise terms, the dual weight is positive exactly for the pairs $(x_1,x_2)$ of the open quadrilateral with the corners $(0,0)$, $(1/\varphi,0)$, $(1,1)$ and $(0,1/\varphi)$; duality maps this quadrilateral to itself, is its own inverse there, and fixes every point of the self-dual line in it. If the model has two phase boundaries in the quadrilateral, one on each side of the line, duality exchanges the two boundaries; but the two points at which the cosine curve crosses them are not images of each other, because away from $T_{\mathrm{sd}}$ the dual of a cosine weight is not a cosine weight (Proposition~\ref{shp:prop-dualclass}). Domany, Mukamel and Schwimmer~\cite{DMS80} print
the line again. From general considerations and Monte Carlo simulations they expect a transition of first order on a part of the self-dual line near the Potts
point, and two transitions with an intermediate phase beyond it. The integrable weight of Fateev and Zamolodchikov~\cite{FZ82} lies on
the same line.

The cosine model meets the line at one temperature,
\[
T_{\mathrm{sd}}=0.929093\ldots,\qquad K_{\mathrm{sd}}=\frac1{T_{\mathrm{sd}}}=1.0763180\ldots,\qquad
e^{-K_{\mathrm{sd}}(1-\cos72^\circ)}+e^{-K_{\mathrm{sd}}(1-\cos144^\circ)}=\frac1\varphi ,
\]
which lies between the two numerical transition estimates in each of the works quoted above. The
equation for the self-dual coupling of the five-state cosine model is due to Nishimori~\cite[eq.~(2.2)]{Nis79}, \cite[Section~2.2.3]{Nis79b}, who gave its solution as about $1.0763$ and identified it with
the transition point under the assumption that there is only one (in \cite{Nis79} also that the transition point varies continuously with the interaction); the equation and its numerical solution are printed again by Chen et al.~\cite[eq.~(14)]{Che17}.

Self-duality of $\Z_N$ spin models and the phase diagrams to be expected were studied in \cite{EPS79,Car80,AK80,AK81,OCN12,Che17}.
Elitzur, Pearson and Shigemitsu combine self-duality with correlation inequalities to deduce a massless middle phase from the $XY$ model;
Cardy characterises the self-dual models and argues for a massless phase for five and more states; Alcaraz and K\"oberle obtain phase diagrams from duality; and
Ortiz, Cobanera and Nussinov argue from a correlation inequality that the intermediate phase for $q\ge5$ is critical, under stated
assumptions. These are arguments at the level of rigour of theoretical physics.

For the Potts and Ashkin--Teller models, self-duality has been turned into theorems on the transition: see Beffara and
Duminil-Copin~\cite[Theorem~1]{BDC12}, who show that the self-dual point of the planar random-cluster model is its critical point, and, for an alternative between dual points of two-dimensional random-cluster models, Borgs and Chayes~\cite{BC96}; further Duminil-Copin, Sidoravicius and Tassion~\cite{DST17}, Duminil-Copin et al.~\cite{DGHMT}, Glazman and
Peled~\cite{GP23}, and Aoun, Dober and Glazman~\cite{ADG24}. For the clock model with $q=5$ we found, in the searches described in
the production record (see Appendix~\ref{sec:searches}), no rigorous statement at the self-dual point beyond the self-duality itself.

\subsection{Results}\label{sec:results}

We write $G(n)$ for the two-point function $\langle\cos(\theta_0-\theta_{ne_1})\rangle$ of the state with free boundary condition, at distance $n$ along a
lattice axis; $\mu=\lim_{n\to\infty}-\frac1n\log G(n)$ for its decay rate (the limit exists, Proposition~\ref{prop:ginibre}(i)); and $m_0$ for the magnetisation $\langle\cos\theta_0\rangle$ of the state that
is obtained when all spins outside a large box are fixed to $0$. The model is \emph{ordered} if $m_0>0$. ``Exponential decay''
always refers to $G$; it is the same as $\mu>0$, and then $G(n)\le e^{-\mu n}$ (Proposition~\ref{prop:ginibre}(i)). The precise definitions are in Section~\ref{ten:sec-states}; every statement below is a paraphrase of the theorem that is named with it. Table~\ref{tab:results} lists the results.

\paragraph{An alternative at the self-dual temperature.} We prove for the five-state cosine clock model (Theorem~\ref{thm:dichotomy} and
Corollary~\ref{shp:cor-selfdual}) that at $T_{\mathrm{sd}}$
\[
\mu\ \le\ \frac{\sqrt5}2\,K_{\mathrm{sd}}\,m_0\ \le\ 1.2034\,m_0,\qquad\text{and also}\qquad \mu\ \le\ K_{\mathrm{sd}}\,m_0\ \le\ 1.0763181\,m_0 .
\]
The first inequality needs only standard tools; the second takes a longer argument. It comes from an inequality that holds on all finite graphs. In the application to the square lattice the ends of the cut edges are not pinned and have only four edges each, and this lowers the constant further, to $\mu\le1.067739\,m_0$ (Corollary~\ref{shp:cor-degfour}); the gain is less than one per cent and changes no conclusion. Each of these bounds gives the alternative: either the
two-point function decays exponentially at $T_{\mathrm{sd}}$, and then the model is ordered there; or it does not decay exponentially at $T_{\mathrm{sd}}$. In the first case it decays
exponentially at every higher temperature and the model is ordered at every lower one, as in the Potts model.
Moreover the transition at $T_{\mathrm{sd}}$ is then of first order (Corollary~\ref{cor:firstorder}, which holds for every self-dual model of the class $\mathcal C$ defined below): the energy per site and the magnetisation are discontinuous there as functions of the temperature. So if the pressure is differentiable at $T_{\mathrm{sd}}$ as a function of the temperature, then the two-point function does not decay exponentially there. At every self-dual point of $\mathcal C$ duality also expresses the jump of the derivative of the pressure through the law of the difference of two neighbouring spins in the free state alone (Proposition~\ref{prop:onebond}); this expresses differentiability as the vanishing of one expectation (Corollary~\ref{cor:onebond}), which we do not decide for the cosine model.

The idea of an alternative at this point is not new. Wu's argument of 1979~\cite{Wu79} leads to two transitions of the cosine model, one on each side of the self-dual line; what duality exchanges is the two phase boundaries on which they lie, not the two transition points of the cosine model. Ortiz, Cobanera and Nussinov~\cite[introduction, item~(3)]{OCN12} write for self-dual clock models that if the lower transition temperature ``is not the self-dual
temperature $T^*$, then there must necessarily be a second phase transition'' of an identical character. These are statements about transitions, at the level of rigour of theoretical physics. What we add is a
theorem, with an inequality between the decay rate and the magnetisation, which assumes nothing about the number or the nature of the transitions. Alternatives of this kind are known
rigorously for random-cluster models, between dual points~\cite{BC96} and at the self-dual point~\cite{DST17}.

\paragraph{No exponential decay below the self-dual temperature.} Whichever side of the alternative holds, at every $T<T_{\mathrm{sd}}$ the
free two-point function has no exponential decay, and in fact $\frac1n\log G(n)\to0$; the same holds in every direction of the lattice, uniformly (Theorem~\ref{thm:nodecay}).
As a consequence, if the magnetisation vanishes at one temperature $T_a<T_{\mathrm{sd}}$, then on the whole closed interval $[T_a,T_{\mathrm{sd}}]$ the
model is not ordered, and $G(n)$ tends to $0$ more slowly than any exponential (Corollary~\ref{cor:onezero}). We have no proof that such a $T_a$ exists.

\paragraph{All directions.} The function $G$ and the rate $\mu$ belong to the lattice axes. Proposition~\ref{prop:directions} compares the other directions with them, for all models of the class $\mathcal C$ defined below: the free two-point function at $z=(z_1,z_2)$ lies between
$G(|z_1|)\,G(|z_2|)$ and $G(\max(|z_1|,|z_2|))$. The lower bound comes from a product inequality that is known for the plane rotator~\cite{EL21,OAI26XY} and that for cosine clock models with an even number of states follows from a result of Kunz, Pfister and Vuillermot~\cite{KPV76}. For five states, and for potentials with a second harmonic, we have not found it in the works cited here (Section~\ref{ten:sec-directions}).

\paragraph{The self-dual segment.} An inequality of the same form, the alternative and the absence of exponential decay beyond the self-dual point hold on the whole segment of the self-dual line from the Potts point to the cosine point, which contains the
Fateev--Zamolodchikov weight, when the temperature is varied along the ray through the self-dual model (Theorem~\ref{thm:segment}). At the Potts end the
first case, exponential decay together with order, occurs: exponential decay along the diagonal is a theorem of Duminil-Copin et al.~\cite{DGHMT}, and decay along the axis follows from it (Section~\ref{dua:sec-cosine}).

\paragraph{The tension bound.} The tool is an inequality on finite graphs, valid for every $\Z_N$ model, $N\ge2$, whose potential is monotone in the
distance on the cycle (Theorem~\ref{thm:tension}). Divide the vertices of a finite graph into two parts, fix some spins in the first part
to $0$, and fix some spins in the second part either to $0$ or to $1$. The free energy of this twist, $\log Z_{00}-\log Z_{01}$, is at most the
sum, over the edges of the cut between the two parts, of the magnetisation at the edge times a constant that depends on the potential of the edge. For the Ising model
upper bounds of this type are due to Bricmont, Lebowitz and Pfister~\cite{BLP80}: a bound quadratic in the magnetisation and, in a remark, a linear one (see also Lebowitz and
Pfister~\cite{LP81} and, for Potts models with $2^n$ states, Bricmont, Lebowitz and Messager~\cite{BLM83} for bounds in the opposite direction). Ours is linear and holds for all $N$; for the cosine potential and even $N$ we also show a quadratic one, see below. In the works citing \cite{BLP80,Pfi82,DMMR88} and the other sources named in
the production record (see Appendix~\ref{sec:searches}) we found no upper bound of a tension by a magnetisation for $\Z_N$ models with $N\ge3$ or for the Potts model, except that for $N=4$ and the cosine potential such a bound follows from the one for the Ising model, because this model is a pair of independent Ising models (Remark~\ref{shp:rem-even}). Relations between surface tension and the coexistence of phases
are also studied in \cite{BFL82} for the Ising model, in \cite{FG79,BKL83} for general lattice systems, in \cite{BL87} for the wetting of
Blume--Capel models at low temperature and of Potts models with many states, and in \cite[Section~3]{FP83} for the $XY$ model.

For $N=5$ the bound has a refined form in which both ends of a cut edge enter (Theorem~\ref{thm:sharp}). With
$q_x=\langle\cos\theta_x\rangle_{00}-\cos72^\circ\langle\cos2\theta_x\rangle_{00}\le\langle\cos\theta_x\rangle_{00}$ and the cosine potential it reads
\[
\log Z_{00}-\log Z_{01}\ \le\sum_{e=(u,v)\ \mathrm{cut}}K_e\sqrt{q_uq_v} .
\]
The number $q_x$ has a geometric meaning. The reflection that exchanges the values $0$ and $1$ gives every spin a sign, according to the side of the axis on which it lies, and $q_x$ is twice the mean of this sign times the squared distance
from the axis (Lemma~\ref{shp:lem-q5}). There is equality for a single edge between two pinned spins, so that the constant $1$ in front of $K_e\sqrt{q_uq_v}$ cannot be lowered; for the geometric mean of the magnetisations in its place
we do not claim this. There is
a version for the cosine potential and every $N$, with a constant $2c_1(N)$ in front of the geometric mean of the magnetisations at the two ends; this constant cannot be lowered for $N=2,3,4$.

\paragraph{The sharp constant for the cosine potential.} For the potentials $K_e\cos\theta$ a single edge between two pins shows that no constant smaller than $1-\cos(2\pi/N)$ is possible. For even $N$ this constant is reached on every finite graph, and with
the product of the two magnetisations (Theorem~\ref{shp:thm-even}):
\[
\log Z_{00}-\log Z_{01}\ \le\ \Bigl(1-\cos\frac{2\pi}N\Bigr)\sum_{e=(u,v)\ \mathrm{cut}}K_e\,\langle\cos\theta_u\rangle_{00}\,\langle\cos\theta_v\rangle_{00}\qquad(N\text{ even}).
\]
For $N=2$ this is the finite-graph form of the quadratic bound of~\cite{BLP80}, and for $N=4$ it follows from that bound; for even $N\ge6$ we have not found it in the works cited here or in the search described in the production record (see Appendix~\ref{sec:searches}). For $N=3$ and $N=4$ we show the bound with the smaller of the two magnetisations in place of the product (Proposition~\ref{shp:prop-min}). For every $N\ge3$ the cut edges
with a pinned end may be given the constant $1-\cos(2\pi/N)$, with the product (Theorem~\ref{shp:thm-ends}). For $N=5$ the constant $1-\cos72^\circ$ holds with the magnetisation of $v$, if all cut edges have the unpinned end $v$ in common
(Theorem~\ref{shp:thm-common}). For $N=5$ and a general cut we do not show it, and the theorems on decay rates do not profit from these bounds.

\paragraph{Decay forces order at the dual point.} By duality the twist free energy of the dual model bounds the decay rate from above. For a
five-state weight $w$ whose dual $w^*$ is, like $w$ itself, a ferromagnetic combination of $\cos\theta$ and $\cos2\theta$ in which the first dominates (the class $\mathcal C$ of Definition~\ref{def:class}), the
decay rate for $w$ is at most a constant times the magnetisation for $w^*$ (Theorem~\ref{thm:decayorder}, with an explicit bound at each finite
distance; Theorem~\ref{thm:sharpdecay} with a smaller constant). At a self-dual point $w^*=w$, and this is the inequality at $T_{\mathrm{sd}}$.
For the cosine model $w^*$ is in $\mathcal C$ exactly at $T\ge T_{\mathrm{sd}}$, and for $T>T_{\mathrm{sd}}$ it is not a cosine weight (Proposition~\ref{shp:prop-dualclass}).

\paragraph{No coexistence on an interval.} Proposition~\ref{prop:nocoex} says that exponential decay at one temperature excludes order at any
higher one. It is in substance known, as a consequence of a theorem of Pfister~\cite{Pfi82}; we include a self-contained proof.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}L{0.23\textwidth}L{0.72\textwidth}@{}}
\toprule
statement & in brief\\
\midrule
Proposition~\ref{prop:directions} & class $\mathcal C$: product inequality for the free two-point function, comparison of all directions with the axes (parts known for the plane rotator)\\
Theorem~\ref{thm:tension} & twist free energy at most (a constant of the edge potential $\times$ magnetisation), summed over a cut; every $N\ge2$, monotone potentials\\
Theorem~\ref{thm:decayorder} & $N=5$, $w$ and $w^*$ in $\mathcal C$: decay rate of $w$ at most a constant times the magnetisation of the dual weight $w^*$\\
Proposition~\ref{prop:nocoex} & exponential decay at one temperature excludes order at a higher one (in substance known)\\
Theorem~\ref{thm:dichotomy} & five-state cosine model at $T_{\mathrm{sd}}$: $\mu\le1.2034\,m_0$, and the alternative\\
Theorem~\ref{thm:nodecay} & five-state cosine model, every $T<T_{\mathrm{sd}}$: no exponential decay, in any direction\\
Corollary~\ref{cor:firstorder} & self-dual points in $\mathcal C$: exponential decay there forces a jump of the derivative of the pressure along the ray\\
Proposition~\ref{prop:onebond}, Corollary~\ref{cor:onebond} & self-dual points in $\mathcal C$: the one-bond laws of the free state and of the $0$-state differ by a multiple of one fixed function; the jump of the derivative of the pressure is a positive multiple of $-\mathcal E$, where $\mathcal E\le0$ is an expectation in the free state\\
Corollary~\ref{cor:onezero} & what one zero of the magnetisation below $T_{\mathrm{sd}}$ would give\\
Theorem~\ref{thm:segment} & the same alternative on the self-dual segment from Potts to cosine\\
Theorem~\ref{thm:sharp} & refined tension bound with both ends of a cut edge ($N=5$, class $\mathcal C$; cosine potential, every $N$); equality for one edge between two pins for $N=5$ (in terms of $q_x$) and, with the cosine potential, for $N=2,3,4$\\
Theorems~\ref{shp:thm-even}, \ref{shp:thm-ends}, \ref{shp:thm-common}, Proposition~\ref{shp:prop-min} & cosine potential, constant $1-\cos(2\pi/N)$: $N$ even, every graph, product of the two magnetisations; every $N\ge3$, cut edges with a pinned end; $N=5$, cut edges with a common end; $N=3,4$, every graph, smaller magnetisation\\
Theorem~\ref{thm:sharpdecay}, Corollary~\ref{shp:cor-selfdual} & the constant of Theorem~\ref{thm:decayorder} multiplied by $2/\sqrt5=0.8944\ldots$; $\mu\le1.0763181\,m_0$ at $T_{\mathrm{sd}}$\\
Proposition~\ref{shp:prop-degfour}, Corollary~\ref{shp:cor-degfour} & refinement when the ends of the cut edges are unpinned and have at most four edges; on the square lattice $\mu\le1.067739\,m_0$ at $T_{\mathrm{sd}}$ (a gain of less than one per cent, which changes no conclusion)\\
Proposition~\ref{shp:prop-dualclass}, Corollary~\ref{shp:cor-above}, \ref{shp:cor-twosided} & the dual of the cosine weight is in $\mathcal C$ exactly at $T\ge T_{\mathrm{sd}}$; bounds for the cosine model above $T_{\mathrm{sd}}$ by the magnetisation of the dual weight\\
\bottomrule
\end{tabular}
\caption{The results of this paper.}\label{tab:results}
\end{table}

\subsection{Where the methods come from}

The proof of the tension bound embeds an Ising model in the $\Z_N$ model by a reflection. This device underlies Wolff's cluster
algorithm~\cite{Wolff89}. Brower and Tamayo~\cite{BT89} took the sign of the real field of the $\phi^4$ theory as an Ising variable, and Patrascioiu~\cite{Pat90} the signs of the components of
an $O(n)$ spin, with an extension to $\Z_{2n}$ models, both for Monte Carlo algorithms. Patrascioiu and Seiler~\cite{PS92,PS93}, who attribute the embedding of Ising variables to these two works, used it to study the phase structure of discrete and continuous spin models in two dimensions; it was developed by
Aizenman~\cite{Aiz94} and by Chayes and Machta~\cite{CM98}. The embedded model is treated in the random-cluster representation of Fortuin and
Kasteleyn~\cite{FK72}. The refined form uses Lebowitz's duplicate variables~\cite{Leb74} with unequal fields, as Messager and
Miracle-Sole~\cite{MMS77} and Bricmont, Lebowitz and Pfister~\cite{BLP80} did for the Ising model and De Coninck, Messager, Miracle-Sole and
Ruiz~\cite{DMMR88} for the Potts model. The step from a tension to a decay rate by planar duality is that of~\cite{BLP80} for the Ising model; for
the Potts model, Laanait, Messager and Ruiz~\cite{LMR86} bound the mass gap by tensions of the dual model. The equality of the tension with the inverse correlation length of the dual model was
derived by Watson~\cite{Wat68} and by Zia~\cite{Zia78} for the Ising model and by Wu~\cite{Wu97} for the Potts model, and Laanait~\cite{Laa87} proves it for the Potts model on $\Z^2$. The correlation inequalities are
Ginibre's~\cite{Gin70}. The bound for even $N$ and the cosine potential rests on inequalities for the two components of the spins that Messager, Miracle-Sole and Pfister~\cite{MMSP78}, Monroe~\cite{Mon75} and Kunz, Pfister and Vuillermot~\cite{KPV76}
showed for the plane rotator and for other distributions of the spin, among them the discrete rotators with an even number of states, and on the integration over the cut couplings of~\cite{BLP80}. Section~\ref{sec:literature} compares the nearest printed statements with ours.

\subsection{What is not claimed}\label{sec:notclaimed}

\begin{enumerate}
\item We do not show an intermediate phase for $q=5$, let alone one of Berezinskii--Kosterlitz--Thouless type.
\item What is missing for an interval below $T_{\mathrm{sd}}$ without order and without exponential decay is a proof that $m_0(T_a)=0$ at one $T_a<T_{\mathrm{sd}}$.
This condition (Corollary~\ref{cor:onezero}) is sufficient. It is not known to be necessary for an interval without order and without exponential decay somewhere on the temperature axis: one that lies above $T_{\mathrm{sd}}$ is not excluded.
\item We do not decide which side of the alternative holds for the cosine model, with any of the constants. The Potts model realises exponential decay together with
order; for the cosine model the absence of exponential decay at $T_{\mathrm{sd}}$ is expected. Hence we do not show a first-order transition of the cosine model, nor that its pressure is differentiable at $T_{\mathrm{sd}}$; and we do not show the converse of Corollary~\ref{cor:firstorder}, that a jump of the derivative of the pressure implies exponential decay.
\item Apart from the bounds on finite graphs, the case $N=4$ is not treated.
\item The inequalities between a decay rate and a magnetisation are for the rate $\mu$ along a lattice axis. For the rate $\nu(z)$ in the direction of $z\in\Z^2$ we show only that $\mu\|z\|_\infty\le\nu(z)\le\mu\|z\|_1$
(Proposition~\ref{prop:directions}(c)). Below $T_{\mathrm{sd}}$ we prove in this paper no unconditional lower bound on the two-point function beyond the statement that its decay is slower than any exponential, in every direction (a lower bound $1/(8n)$ at $T\le0.4858$, from earlier work, is recalled in Section~\ref{sec:conclusion}); and where
we show, under a hypothesis, that it tends to $0$ (Corollaries~\ref{cor:onezero} and~\ref{shp:cor-twosided}), we give no rate.
\item Nothing is shown on the self-dual line beyond the cosine point, where $K_2<0$. The statements on two-point functions in infinite volume, among them Proposition~\ref{prop:directions} and Corollary~\ref{cor:firstorder}, are for the class $\mathcal C$ and, through the relabelling $k\mapsto2k$ of Section~\ref{dua:sec-segmentthm}, for its mirror image only. For the cosine model with $q\ge6$ we have only the bounds on finite graphs (Theorems~\ref{thm:tension}, \ref{thm:sharp}(iii), \ref{shp:thm-even} and~\ref{shp:thm-ends}), and no
statement about decay rates or about a self-dual point; the same is true of the $\Z_N$ Villain model with $N\ge4$, where only Theorem~\ref{thm:tension} is available, if the potential is monotone. Theorems~\ref{thm:decayorder} and~\ref{thm:sharpdecay} apply to the
five-state cosine model exactly at $T\ge T_{\mathrm{sd}}$ (Proposition~\ref{shp:prop-dualclass}). For $T>T_{\mathrm{sd}}$ they bound its decay rate by the magnetisation of the model with the dual weight, which is not a cosine model, and we do not determine that magnetisation.
\item The embedding, the random-cluster representation, the Ising case of the tension bound, planar duality and Proposition~\ref{prop:nocoex} are not
ours, and the method behind the refined form is Lebowitz's. The inequalities for two components behind Theorem~\ref{shp:thm-even} are known, also for spins with an even number of states: the one for two fields, Lemma~\ref{shp:lem-cone}(a), from \cite[Proposition~2 and Section~4]{MMSP78}, and the one for a single field, Lemma~\ref{shp:lem-cone}(b), from~\cite{Mon75,KPV76}. Massless phases of $\Z_N$ models were found long ago:
in~\cite{EPS79,Car80} by the arguments of theoretical physics, and in~\cite{FS81} by proof, for large $N$.
\item In Theorem~\ref{thm:sharp} the words ``cannot be lowered'' refer to the finite-graph inequality and to the constants named there: for $N=5$ the one in front of
$\sqrt{q_uq_v}$, not the one in front of the geometric mean of the magnetisations; for $N=2,3,4$, with the cosine potential, the one in front of the geometric mean of the magnetisations. We do not claim that the constants of
Theorem~\ref{thm:dichotomy} and Corollary~\ref{shp:cor-degfour} are optimal (that of Theorem~\ref{thm:sharpdecay} is not, by this corollary), nor $2c_1(N)$ for $N\ge5$; for even $N\ge6$ it is not (Theorem~\ref{shp:thm-even}).
\item For $N=5$, and for every odd $N\ge7$, we do not show a bound with the constant $1-\cos(2\pi/N)$ on a general cut, in any of the forms considered here (Remark~\ref{shp:rem-notshown}); Theorems~\ref{shp:thm-ends} and~\ref{shp:thm-common} have conditions on the cut, which the cuts used
for the decay rate do not satisfy. For $N=3$ we show the bound on every graph with the smaller of the two magnetisations (Proposition~\ref{shp:prop-min}); the form with the product we show only
for cut edges with a pinned end.
\item Theorem~\ref{thm:sharp} does not replace Theorem~\ref{thm:tension}: on some graphs the bound of Theorem~\ref{thm:tension} is the smaller one
(Remark~\ref{shp:rem-compare}), and it covers all monotone potentials.
\item The inequality for two Ising models in unequal fields, on which Theorem~\ref{thm:sharp} rests, is Lebowitz's argument~\cite{Leb74} and has been used in print
in~\cite{MMS77,BLP80,DMMR88}.
\end{enumerate}

\subsection{Organisation of the paper}

Section~\ref{sec:overview} is an overview of the proof with a diagram and a worked case. Section~\ref{ten:sec-setting} fixes the models, collects the correlation
inequalities and compares the directions of the lattice. Section~\ref{ten:sec-tension} contains the tension bound, Section~\ref{dua:sec-duality} duality and the self-dual weights,
Section~\ref{dua:sec-decayorder} the theorem that decay forces order at the dual point and Proposition~\ref{prop:nocoex}, and Section~\ref{dua:sec-selfdual} the consequences at
and below the self-dual temperature, among them the first-order transition under exponential decay and the one-bond laws. Sections~\ref{shp:sec-sharp} and~\ref{shp:sec-dual} contain the refined tension bound and its consequences, with the refinement for cut edges that end at vertices with four edges in Section~\ref{shp:sec-degfour} and the dual of the cosine weight in Section~\ref{shp:sec-dualcosine}; Section~\ref{shp:sec-cos}, on the sharp constant for the cosine potential, is not used elsewhere.
Section~\ref{sec:literature} compares the results with the literature and lists the printed inputs of the proof; Section~\ref{sec:conclusion} summarises and names open
problems. Appendix~\ref{sec:howchecked} says how the work was produced and checked, including the use of AI systems. The other appendices contain proofs:
the correlation inequalities (Appendix~\ref{ten:app-ginibre}), the Ising part of the tension bound (Appendix~\ref{ten:app-tension}), the lemmas on flows and on the
pressure (Appendix~\ref{dua:app}), and the duplicate-variable inequality (Appendix~\ref{shp:app-dup}).
\space%
\section{Overview of the proof}\label{sec:overview}

This section describes the whole proof without proving anything. A reader who stops at its end should be able to say what was done and why.

\paragraph{How to read this paper.} The paper can be read at three depths. \emph{First}, the introduction and this section give the results,
the architecture of the proof (Figure~\ref{fig:proof}) and the reasons for its shape. \emph{Second},
Sections~\ref{ten:sec-setting}--\ref{shp:sec-dual} give each argument with its idea. A reader interested only in the alternative at the
self-dual temperature can skip Sections~\ref{shp:sec-sharp} and~\ref{shp:sec-dual}. A reader interested only in five states can skip Section~\ref{shp:sec-genN}, except for Lemma~\ref{shp:lem-fourier}, which the proof of Theorem~\ref{shp:thm-ends} quotes, and, in Section~\ref{shp:sec-cos}, everything on even $N$ and on three and four states. \emph{Third}, the appendices prove what the
sections use: the correlation inequalities, the bound for the embedded Ising model, the lemmas on flows and on the pressure, and the
duplicate-variable inequality. Table~\ref{tab:notation} at the end of this section collects the notation that recurs.

\begin{figure}[p]\centering
\includegraphics[width=0.98\textwidth]{fig_proof.pdf}
\caption{The proof. Each box is a statement and each arrow means ``is used for''. The grey box is the one printed theorem that the proof takes from
the literature; textbook facts are not shown. Blue: the alternative at the self-dual points, what lies below them, and the first-order transition that exponential decay would force there. Red: the refined
bounds. A plus sign names further statements that a box uses and that are not joined to it by an arrow; auxiliary lemmas that serve one proof only are not all named, and the references to Corollary~\ref{cor:firstorder} in Theorems~\ref{thm:segment}(ii) and~\ref{thm:dichotomy} are not shown; nor are Proposition~\ref{prop:onebond} and Corollary~\ref{cor:onebond}, which rest on Lemmas~\ref{dua:lem-flows}, \ref{dua:lem-gradients} and~\ref{dua:lem-onesided}. The box at the lower left, on the sharp constant for the cosine potential, is a side result that no other box uses.}\label{fig:proof}
\end{figure}

\subsection{The idea in one paragraph}

Suppose that the two-point function decays exponentially at the self-dual temperature. By duality its decay rate is at most a cost per unit length:
the free energy that the dual model pays when the boundary value is changed from $0$ to $1$ along a segment. A model without
order would hardly notice such a change, because its spins far from the boundary do not feel the boundary value. So a positive cost needs a positive
magnetisation, and the tension bound says this as an inequality. At the self-dual temperature the dual model is the model itself. Hence
exponential decay implies order at the same temperature.

\subsection{The stages}

\paragraph{1. Two states and their correlation inequalities (Section~\ref{ten:sec-setting}).} The five-state models considered have the potential
$K_1\cos\theta+K_2\cos2\theta$ with $0\le K_2\le K_1$ and $K_1>0$, the class $\mathcal C$. It contains the cosine model ($K_2=0$) and the Potts model ($K_1=K_2$). Two states
are compared, the free state and the state with all outside spins at $0$. Because the couplings are non-negative, Ginibre's inequalities~\cite{Gin70} hold. They
say that correlations increase with the couplings, that they increase with the volume in the free state and decrease with it in the $0$-state, and that the free
state lies below the $0$-state. We prove them again for $\Z_5$ (Proposition~\ref{prop:ginibre}). A transfer matrix with positive eigenvalues shows in addition that the decay rate exists as a limit, and that
$G(n)\le e^{-\mu n}$. The two-point function in the other directions is compared with that on the axes in Proposition~\ref{prop:directions}.

\paragraph{2. The tension bound (Section~\ref{ten:sec-tension}).} The reflection $k\mapsto1-k$ of the cycle exchanges the two boundary values $0$ and $1$. Every spin
is split into its orbit under the reflection and a sign. When the orbits are given, the signs form an Ising model; its couplings are non-negative
because the potential is monotone. Changing the boundary value from $0$ to $1$ flips the boundary signs on one side. In the random-cluster representation the
ratio of the two Ising partition functions is the probability that no open path joins the two sets of pins. The FKG inequality~\cite{FKG71} bounds it from below by a product over the cut edges.
It remains to average over the orbits. Jensen's inequality does this for the tension, and an exact identity, the sum rule of
Lemma~\ref{lem:embedded}(c), returns the magnetisation of the original model. The result is Theorem~\ref{thm:tension}; for five states and the cosine potential the constant is $\sqrt5/2$ (Proposition~\ref{prop:const5}).

\paragraph{3. Duality with two boundary sectors (Section~\ref{dua:sec-duality}).} The two points of the correlation are placed on the bottom side of a box. They cut the
outer face into two sectors. Expanding the weights in Fourier series, one finds that the correlation is exactly $Z_{01}/Z_{00}$ for the dual weight on
the squares of the box, with the two sectors as pins (Proposition~\ref{prop:duality}). The second half of the section determines the self-dual weights: they
satisfy the one equation $x_1+x_2=1/\varphi$, and in the class $\mathcal C$ they form the segment of Figure~\ref{fig:dua-segment}.

\paragraph{4. Decay forces order at the dual point (Section~\ref{dua:sec-decayorder}).} The tension bound is applied to the dual box, with a cut that encloses the
segment between the two points (Figure~\ref{fig:dua-box}). A cut close to the boundary would see large magnetisations, so the cut runs at height $R+1$. It then has $n+2R+2$ edges, and
at $n+2$ of them the magnetisation is at most that at the centre of a box of half-width $R$. Dividing by $n$, letting $n\to\infty$ and then
$R\to\infty$, we get, if $w$ and $w^*$ are both in $\mathcal C$, $\mu(w)\le\frac{\sqrt5}2(K_1^*+\varphi^2K_2^*)\,m_0(w^*)$, which is Theorem~\ref{thm:decayorder}.

\paragraph{5. No coexistence on an interval (Section~\ref{dua:sec-nocoex}).} The free state and the $0$-state have the same pressure. At every temperature where the
pressure is differentiable their bond energies agree, and then all their two-point functions agree. At such a temperature the free two-point function is at least $m_0^2$ at every distance. So
exponential decay at one temperature excludes order at a higher one (Proposition~\ref{prop:nocoex}).

\paragraph{6. The self-dual points (Section~\ref{dua:sec-selfdual}).} With $w^*=w$ stage 4 gives the alternative, and monotonicity in the temperature extends its first case to the higher and the lower temperatures
(Theorems~\ref{thm:dichotomy} and~\ref{thm:segment}). Below $T_{\mathrm{sd}}$ there are two cases. If $m_0=0$ at $T_{\mathrm{sd}}$, the inequality gives $\mu=0$ there, hence at every lower temperature. If $m_0>0$ at
$T_{\mathrm{sd}}$, stage 5 bounds the two-point function from below at every lower temperature. In both cases there is no exponential decay below
$T_{\mathrm{sd}}$, in any direction (Theorem~\ref{thm:nodecay}), and Corollary~\ref{cor:onezero} follows. Stage 5 also shows that the first case of the alternative needs a pressure that is not differentiable at the self-dual point: the derivative jumps there, from the bond energy of the free state to that of the $0$-state (Corollary~\ref{cor:firstorder}). At a self-dual point duality also turns this jump into one expectation on a single bond of the free state (Proposition~\ref{prop:onebond} and Corollary~\ref{cor:onebond}).

\paragraph{7. The refined bounds (Sections~\ref{shp:sec-sharp} and~\ref{shp:sec-dual}).} In stage 2 the embedded Ising tension was bounded with the magnetisation at one end of each cut
edge. Lebowitz's duplicate variables~\cite{Leb74}, for two Ising models in different fields, give a bound with the product of the magnetisations at both ends
(Proposition~\ref{prop:isingtension}). The average over the orbits by the Cauchy--Schwarz inequality turns the product into a geometric mean, and the bound is again
linear (Theorem~\ref{thm:sharp}). Used in stage 4 it gives a constant smaller by the factor $2/\sqrt5$ (Theorem~\ref{thm:sharpdecay} and Corollary~\ref{shp:cor-selfdual}).
Now both ends of the cut edges have to lie deep in the box (Figure~\ref{fig:shp-deepcut}). Since these ends are not pinned and have only four edges each, their signs are not fixed, and this lowers the constant a little further, at $T_{\mathrm{sd}}$ by less than one per cent (Proposition~\ref{shp:prop-degfour} and Corollary~\ref{shp:cor-degfour}). No conclusion changes.

\paragraph{8. A side result: the sharp constant for the cosine potential (Section~\ref{shp:sec-cos}).} For the cosine potential one asks for the constant $1-\cos(2\pi/N)$, which a single edge requires. For even $N$ it is obtained by another argument, without the embedded Ising model.
As in the Ising case one integrates over the cut couplings, and the change of the correlation of one pair of spins is bounded by comparing two copies of the system in different fields, component by component (Lemma~\ref{shp:lem-edge}); the two correlation inequalities used for this are known~\cite{MMSP78,Mon75,KPV76}. This needs the reflection $\theta\mapsto\pi-\theta$ of the
$N$ points on the circle, which exists for even $N$ only, and gives the product of the magnetisations (Theorem~\ref{shp:thm-even}). For odd $N$ the embedded Ising model gives the constant if $N=3$, for cut edges with a pinned end, and for $N=5$ if the cut edges have a common end; in the last
case a second reflection, $k\mapsto3-k$, is used. Nothing else in the paper depends on this section.

\subsection{Why this route}

For the Ising model duality determines the critical point once it is known that there is only one transition. For the five-state cosine model two transitions are
expected, and duality alone says nothing about the self-dual temperature, except that a transition on one side of the self-dual line is mirrored, among the
five-state models with a positive dual weight, on the other side. Some inequality between the free state at one temperature and the ordered state of the dual model is needed. For the Ising model such an
inequality is known: the decay rate is the dual surface tension, and the surface tension is bounded by the magnetisation~\cite{BLP80}. That proof uses
inequalities for spins $\pm1$. The embedded Ising model makes them available for five states; the price is that the bound is linear and no longer quadratic in the magnetisation. (The quadratic bound of Theorem~\ref{shp:thm-even} is for even $N$.)

The method treats the self-dual segment up to the cosine point and no further, because the correlation inequalities need $K_2\ge0$. It also cannot by
itself show an interval without order and without exponential decay; for an interval below $T_{\mathrm{sd}}$ one needs in addition a temperature below $T_{\mathrm{sd}}$ at which the magnetisation vanishes (Corollary~\ref{cor:onezero}).

\subsection{A worked case: one square}

The smallest instance can be followed with numbers. Take the five-state cosine model at $K_{\mathrm{sd}}$ on a single square, and let $x$ and $y$ be the two
corners of its bottom side ($n=1$, $R=0$). The weights are $x_1=0.475344$ and $x_2=0.142690$ (rounded). The dual model has one spin, on the square; it is
joined by one edge to the inner sector and by three edges to the outer sector. As the weight is self-dual, duality reads
\[
\langle\cos(\theta_x-\theta_y)\rangle=\frac{\sum_{k\in\Z_5}w(k)\,w(k-1)^3}{\sum_{k\in\Z_5}w(k)^4}=0.543883\ldots,
\]
and direct summation over the spins at the four corners gives the same number. It is larger than the value $x_1$ for a single bond, as
it must be. The cost is $-\log0.543883\ldots=0.60902\ldots$. The cut separates the inner sector and the square from the outer sector and has three edges. The dual spin has the magnetisation
$\langle\cos\theta\rangle_{00}=0.93467\ldots$, since it is held by its four edges to pins, and the tension bound gives
$\frac{\sqrt5}2K_{\mathrm{sd}}\cdot3\cdot0.93467\ldots<3.3743$. In the refined bound the outer end of each edge has $q=1-\cos72^\circ=0.69098\ldots$ and the inner end
$q=0.67756\ldots$; this gives $3K_{\mathrm{sd}}\sqrt{0.69098\ldots\cdot0.67756\ldots}<2.2094$. Both bounds hold with much room.
They become useful when $n$ is large: the cut then has $n$ plus a bounded number of edges, and at almost all of them the magnetisation is close to
its value deep in the plane, which may be small or zero.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}L{0.20\textwidth}L{0.75\textwidth}@{}}
\toprule
Symbol & Meaning\\ \midrule
$K$, $T=1/K$ & coupling and temperature of the cosine model; $K_{\mathrm{sd}}$, $T_{\mathrm{sd}}$ at the self-dual point\\
$\varphi$ & golden ratio $(1+\sqrt5)/2$; $\cos72^\circ=1/(2\varphi)$\\
$w$, $x_1$, $x_2$ & normalised weight, $w(0)=1$; its values at a difference of one and of two units\\
$K_1$, $K_2$; $\mathcal C$ & coefficients of $\cos\theta$ and $\cos2\theta$ in the potential; the class $0\le K_2\le K_1$, $K_1>0$\\
$w^*$, $K_1^*$, $K_2^*$ & dual weight (normalised Fourier transform) and its coefficients\\
$\langle\cdot\rangle^{\mathrm f}$, $\langle\cdot\rangle^0$ & state with free boundary condition; state with all outside spins at $0$\\
$G(n)$, $\mu$ & free two-point function along an axis; its exponential decay rate\\
$G(z)$, $\nu(z)$ & free two-point function at $z\in\Z^2$; its decay rate in the direction of $z$\\
$\bar m_R$, $m_0$, $M_2$ & magnetisation at the centre of the box of half-width $R$; its limit $R\to\infty$; $\langle\cos2\theta_0\rangle^0$\\
$U$, $D$, pins, cut & the two parts of the vertex set; the vertices with fixed spin; the edges between $U$ and $D$\\
$Z_{00}$, $Z_{01}$ & partition functions with all pins at $0$; with the pins in $D$ at $1$. Tension: $\log Z_{00}-\log Z_{01}$\\
$\mathbf a$, $\mathbf b$ & the inner and the outer sector of the outer face of the box\\
$\kappa_e$, $q_x$ & $K_{1,e}+\varphi^2K_{2,e}$; $\langle\cos\theta_x\rangle_{00}-\cos72^\circ\langle\cos2\theta_x\rangle_{00}$\\
\bottomrule
\end{tabular}
\caption{Notation that recurs.}\label{tab:notation}
\end{table}
\space%
\section{The model, its two states, and the correlation inequalities}\label{ten:sec-setting}

This section fixes the class of five-state models to which the paper applies, the two infinite-volume states that are compared
throughout, and the numbers attached to them: the free two-point function $G(n)$, its decay rate $\mu$, and the magnetisation $m_0$. The
one idea is that all interactions used here are non-negative combinations of cosines, so that the correlation inequalities of
Ginibre~\cite{Gin70} apply; these give the existence of the limits, the monotonicity in the temperature and in the volume, and the
positivity statements on which the later sections rest. There is no difficulty of principle in this section. The point that needs
attention is that the inequalities are required for spins with five values, not for continuous angles, and in one place in a form with
an additional exponential weight; Appendix~\ref{ten:app-ginibre} therefore contains complete proofs.

\subsection{Potentials on the five-point circle}\label{ten:sec-potentials}

For an integer $N\ge2$ let $|k|_N:=\min_{l\in\Z}|k+lN|$ be the distance of $k$ from $0$ on the cycle $\Z_N$. A spin is an element
$k_x\in\Z_N$, with the angle $\theta_x:=2\pi k_x/N$. A \emph{potential} is a finite real function $V$ on $\Z_N$ with $V(-k)=V(k)$. The
weight of a pair of neighbouring spins is $e^{V(k_x-k_y)}$, so large values of $V$ are favoured. A potential is \emph{monotone} if
$|k|_N\le|l|_N$ implies $V(k)\ge V(l)$: the further apart two spins are, the smaller is $V$, and so is their weight $e^{V}$. The normalised weight is
$w:=e^{V-V(0)}$; it satisfies $w(0)=1$ and $w>0$.

From here to the end of this section $N=5$. Two numbers then occur everywhere, the costs
\begin{equation}\label{ten:eq-pr}
p:=1-\cos72^\circ=\frac{5-\sqrt5}{4},\qquad r:=1-\cos144^\circ=\frac{5+\sqrt5}{4}
\end{equation}
of a step by one and by two units for the potential $\cos\theta$. With the golden ratio $\varphi:=(1+\sqrt5)/2$ one has
$\cos72^\circ=1/(2\varphi)$, $\cos144^\circ=-\varphi/2$, and
\begin{equation}\label{ten:eq-golden}
r-p=\frac{\sqrt5}{2},\qquad \frac rp=\varphi^2=\varphi+1 .
\end{equation}
So the constants $\sqrt5/2$ and $\varphi^2$, which appear in many statements below, are the difference and the ratio of these two costs. An even function on $\Z_5$ has three independent
values, so up to a constant it is a combination of $\cos\theta$ and $\cos2\theta$. The next lemma records this and says when the
combination is monotone.

\begin{lemma}[Even potentials on $\Z_5$]\label{ten:lem-potentials}
Every potential on $\Z_5$ is, up to an additive constant, of the form
\begin{equation}\label{ten:eq-V}
V=K_1\cos\theta+K_2\cos2\theta ,\qquad \theta=2\pi k/5,
\end{equation}
with unique real $K_1,K_2$. With $x_i:=e^{V(i)-V(0)}$ and $a_i:=-\log x_i$, $i=1,2$,
\begin{equation}\label{ten:eq-K1K2}
K_1=\frac{r\,a_2-p\,a_1}{r^2-p^2},\qquad K_2=\frac{r\,a_1-p\,a_2}{r^2-p^2},\qquad K_1-K_2=\frac{a_2-a_1}{r-p}.
\end{equation}
If $K_1,K_2\ge0$, then $V$ is monotone if and only if $K_2\le K_1$.
\steps{S1}
\end{lemma}

\begin{proof}
The potential is determined by $V(0),V(1),V(2)$. At $k=1$ and $k=2$ the function $\cos2\theta$ takes the values $\cos144^\circ$ and
$\cos288^\circ=\cos72^\circ$. So \eqref{ten:eq-V} holds up to a constant if and only if
\[
a_1=pK_1+rK_2,\qquad a_2=rK_1+pK_2 .
\]
The determinant $p^2-r^2$ of this system is not $0$, and solving it gives \eqref{ten:eq-K1K2}. The potential is monotone if and only if
$V(0)\ge V(1)\ge V(2)$, that is, $a_1\ge0$ and $a_2\ge a_1$. For $K_1,K_2\ge0$ the first condition holds because $p,r>0$, and the second
is $K_1\ge K_2$ because $r>p$.
\steps{S1}
\end{proof}

Correlation inequalities ask for $K_1,K_2\ge0$, and the tension bound of Section~\ref{ten:sec-tension} asks for a monotone potential. We
work where both hold.

\begin{definition}[The cone of couplings]\label{def:class}
$\mathcal C:=\{(K_1,K_2):0\le K_2\le K_1,\ K_1>0\}$. We say that a weight $w$ is in $\mathcal C$, and write $w\in\mathcal C$, if
$w=e^{V-V(0)}$ with $V=K_1\cos\theta+K_2\cos2\theta$ and $(K_1,K_2)\in\mathcal C$.
\steps{S1}
\end{definition}

By Lemma~\ref{ten:lem-potentials} every $(K_1,K_2)\in\mathcal C$ gives a monotone potential. If $(K_1,K_2)\in\mathcal C$ and $\beta>0$,
then $(\beta K_1,\beta K_2)\in\mathcal C$, so changing the temperature does not leave the cone. The five-state cosine model at
temperature $T=1/K$ is the edge $(K_1,K_2)=(K,0)$; the five-state Potts model, for which $x_1=x_2$, is the edge $K_1=K_2$, by the last
formula in \eqref{ten:eq-K1K2}.

\subsection{Free and fixed boundary conditions}\label{ten:sec-states}

Fix $(K_1,K_2)\in\mathcal C$ and consider the square lattice $\Z^2$ with its nearest-neighbour bonds; $e_1,e_2$ are the unit vectors and
$L_R:=\{-R,\dots,R\}^2$. For a bond $b=\{x,y\}$ we write $\cos(b)$ for $\cos(\theta_x-\theta_y)$ and $\cos_2(b)$ for
$\cos(2(\theta_x-\theta_y))$. Let $S$ be a finite non-empty set of sites.
\begin{itemize}
\item The \emph{free state} $\langle\cdot\rangle^{\mathrm f}_S$ is the probability on $\Z_5^S$ proportional to the exponential of the sum of
$K_1\cos(b)+K_2\cos_2(b)$ over the bonds $b$ inside $S$.
\item The \emph{$0$-state} $\langle\cdot\rangle^{0}_S$ is defined in the same way, with the additional terms
$K_1\cos\theta_x+K_2\cos2\theta_x$ for every bond $\{x,y\}$ with $x\in S$, $y\notin S$. In other words, all spins outside $S$ are fixed to $0$.
\end{itemize}

Both are examples of the following general notion, which is what the inequalities refer to. For a finite set $S$ and a function
$m:S\to\Z$, called a \emph{charge} (only its values modulo $5$ matter), put
\[
m\cdot\theta:=\sum_{x\in S}m(x)\theta_x,\qquad C_m:=\cos(m\cdot\theta),\qquad S_m:=\sin(m\cdot\theta).
\]
A \emph{ferromagnetic system} on $S$ is a probability $\langle\cdot\rangle_J$ on $\Z_5^S$ proportional to $\exp\bigl(\sum_iJ_iC_{m_i}\bigr)$, a
finite sum with all $J_i\ge0$. The free state and the $0$-state are ferromagnetic systems, and the $0$-state has all the terms of the free
state and more. In every ferromagnetic system $\langle S_m\rangle_J=0$ for every charge $m$, because the weight is invariant under
$\theta\mapsto-\theta$ and $S_m$ changes sign.
\steps{S2}

The infinite-volume quantities of the paper are limits along the boxes $L_R$. We define them first; that the limits exist is part of
Proposition~\ref{prop:ginibre} below, whose proof does not use the definition.

\begin{definition}[Two-point function, decay rate, magnetisations]\label{def:quantities}
Let $(K_1,K_2)\in\mathcal C$, and let $\langle\cdot\rangle^{\mathrm f}$ and $\langle\cdot\rangle^{0}$ be the limits of
$\langle\cdot\rangle^{\mathrm f}_{L_R}$ and $\langle\cdot\rangle^{0}_{L_R}$ as $R\to\infty$.
\begin{itemize}
\item The \emph{free two-point function} is $G(n):=\langle\cos(\theta_0-\theta_{ne_1})\rangle^{\mathrm f}$, $n\ge0$.
\item Its \emph{decay rate} is $\mu:=\lim_{n\to\infty}-\frac1n\log G(n)\in[0,\infty)$. We say that $G$ \emph{decays exponentially} if
$G(n)\le Ae^{-cn}$ for all $n\ge1$, with some $A<\infty$ and $c>0$.
\item The \emph{finite-box magnetisation} is $\bar m_R:=\langle\cos\theta_0\rangle^{0}_{L_R}$, $R\ge0$.
\item The \emph{magnetisation} is $m_0:=\langle\cos\theta_0\rangle^{0}=\lim_R\bar m_R=\inf_R\bar m_R$, and the \emph{second magnetisation} is
$M_2:=\langle\cos2\theta_0\rangle^{0}$.
\end{itemize}
When a multiple $\beta(K_1,K_2)$ of the couplings is considered we write $G_\beta(n)$, $\mu(\beta)$, $m_0(\beta)$, and so on. The
finite-box magnetisation carries a bar: $\bar m_0$, the value in the box $L_0$, and the magnetisation $m_0$ are different numbers.
\steps{S6, S7, S64, S65}
\end{definition}

If $G$ decays exponentially with the constant $c$, then $\mu\ge c>0$. Conversely $G(n)\le e^{-\mu n}$ for every $n$, by
Proposition~\ref{prop:ginibre}(i). So $G$ decays exponentially if and only if $\mu>0$, and otherwise $\frac1n\log G(n)\to0$.
\steps{S65}

\subsection{Ginibre's inequalities and their consequences}\label{ten:sec-inequalities}

The next proposition collects everything that is used later about the two states. Parts (a)--(d) are the four inequalities.
Parts (a) and (c) are the first and the second inequality of Griffiths in the general form of Ginibre: Propositions~2 and~3
of~\cite{Gin70}, applied to products of cyclic groups (Example~4 there). Part (d) is in substance Lemma~3.4 of Pfister \cite{Pfi82};
an inequality with such a weight for the $XY$ model is Lemma~3.2 of Fr\"ohlich and Pfister \cite{FP83}, and Proposition~1 of Messager,
Miracle-Sole and Pfister \cite{MMSP78} is a two-copy inequality without the weight for the plane rotator. Monotonicity as in (i) was
obtained by reflection arguments for the Ising model in \cite{MMS77,Sch77,Heg77}, and for the plane rotator in
\cite[Corollary~2]{MMS77}; we prove (i) with a transfer matrix. We include a proof in the form we use, because (d), an
inequality with an exponential weight of either sign, comes out of the same computation; (d) serves only one purpose, the comparison of the two-point functions of the two
states in Proposition~\ref{prop:nocoex}. Parts (e) and (f) carry the inequalities to
infinite volume, and (g)--(j) are the four facts about $G$, $\bar m_R$ and $m_0$ that the main theorems need.

\begin{proposition}[Correlation inequalities on $\Z_5$, after Ginibre]\label{prop:ginibre}
\emph{Finite systems.} Let $\langle\cdot\rangle_J$ and $\langle\cdot\rangle_{J'}$ be ferromagnetic systems on the same finite set $S$, written with
the same list of charges $m_i$, and with $J_i\ge J'_i\ge0$ for all $i$. For all charges $m,n$ on $S$:
\begin{itemize}
\item[(a)] (positivity) $\langle C_m\rangle_J\ge0$;
\item[(b)] (monotonicity) $\langle C_m\rangle_J\ge\langle C_m\rangle_{J'}$;
\item[(c)] (positive correlation) $\langle C_mC_n\rangle_J\ge\langle C_m\rangle_J\langle C_n\rangle_J$;
\item[(d)] (two copies with an exponential weight) if $\theta$ has the law $\langle\cdot\rangle_J$ and $\theta'$, independent of $\theta$, has the
law $\langle\cdot\rangle_{J'}$, then for every real $\lambda$, of either sign,
\[
\E\bigl[(C_m(\theta)-C_m(\theta'))\,e^{\lambda C_n(\theta)C_n(\theta')}\bigr]\ \ge\ 0 .
\]
\end{itemize}
\emph{Volume.} Let $(K_1,K_2)\in\mathcal C$.
\begin{itemize}
\item[(e)] For finite sets $S\subset S'$ of sites and every charge $m$ supported in $S$,
\[
\langle C_m\rangle^{\mathrm f}_S\le\langle C_m\rangle^{\mathrm f}_{S'},\qquad
\langle C_m\rangle^{0}_{S'}\le\langle C_m\rangle^{0}_{S},\qquad
\langle C_m\rangle^{\mathrm f}_S\le\langle C_m\rangle^{0}_S ,
\]
and each of these numbers is non-decreasing when $K_1$ or $K_2$ is increased.
\item[(f)] The limits $\langle\cdot\rangle^{\mathrm f}$ and $\langle\cdot\rangle^{0}$ of Definition~\ref{def:quantities} exist for every function of finitely
many spins and are linear functionals on these functions. For a charge $m$ of finite support, $\langle C_m\rangle^{\mathrm f}$ is the supremum
of $\langle C_m\rangle^{\mathrm f}_S$ and $\langle C_m\rangle^{0}$ the infimum of $\langle C_m\rangle^{0}_S$ over the finite sets $S$ that contain the support
of $m$. Both limits are invariant under translations and, on the functions $C_m$, under the reflections and the quarter turn of $\Z^2$. Moreover
$0\le\langle C_m\rangle^{\mathrm f}\le\langle C_m\rangle^{0}\le1$ and $\langle S_m\rangle^{\mathrm f}=\langle S_m\rangle^{0}=0$; the numbers $\langle C_m\rangle^{\mathrm f}$ and
$\langle C_m\rangle^{0}$ are non-decreasing in $K_1$ and in $K_2$; and \textup{(a)} and \textup{(c)} hold for both limits.
\end{itemize}
\emph{Two-point function and magnetisation.} Let $(K_1,K_2)\in\mathcal C$, with normalised weight $w$, and let
$\widehat w(j):=\sum_{k\in\Z_5}w(k)\cos(2\pi jk/5)$.
\begin{itemize}
\item[(g)] $G_\beta(n)$ and $m_0(\beta)$ are non-decreasing in $\beta>0$. For every finite $S$ and every $x$ with $x+L_R\subset S$,
$\langle\cos\theta_x\rangle^{0}_S\le \bar m_R$.
\item[(h)] $0<\widehat w(j)<\widehat w(0)$ for $j=1,2$; $\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}>0$ for all sites $x,y$; and
\[
G(n)\ \ge\ \Bigl(\frac{\widehat w(1)}{\widehat w(0)}\Bigr)^{n}>0\qquad(n\ge0).
\]
Hence the numbers $-\frac1n\log G(n)$, $n\ge1$, are finite, and they lie between $0$ and $\log(\widehat w(0)/\widehat w(1))$.
\item[(i)] $G(n+1)\le G(n)$ for all $n\ge0$, and $G(n)^2\le G(n-1)\,G(n+1)$ for all $n\ge1$. As $G(0)=1$, it follows that
$-\frac1n\log G(n)$ is non-increasing in $n\ge1$. So it converges, its limit is the decay rate $\mu\in[0,\infty)$, and
\[
G(n)\ \le\ e^{-\mu n}\qquad(n\ge0).
\]
The decay rate $\mu(\beta)$ is non-increasing in $\beta>0$.
\item[(j)] $\lim_{n\to\infty}\langle\cos(\theta_0-\theta_{ne_1})\rangle^{0}=m_0^2$.
\end{itemize}
\steps{S3, S4, S5, S6, S7, S8, S9, S10, S65}
\end{proposition}

The proof is given in Appendix~\ref{ten:app-ginibre}. Its core is a change of variables. Take two copies $\theta,\theta'$ of the system and
write $\theta=a+b$, $\theta'=a-b$. In $\Z_5$ this is a bijection, since $2$ is invertible there, and it turns the sum and the difference of
$C_m(\theta)$ and $C_m(\theta')$ into products of a function of $a$ and the same function of $b$. After expansion of the exponentials every
term is, up to a non-negative factor, a square or zero.
\steps{S3, S4}

The bound in (g) on $\langle\cos\theta_x\rangle^0_S$ will be used in this way: a site $x$ with $x+L_R\subset S$
has a magnetisation of at most $\bar m_R$, whatever the shape of $S$, and $\bar m_R$ is close to $m_0$ for large $R$. The worked case behind (h) is the
single bond: for two sites $x,y$ joined by one bond, and no others, $\langle\cos(\theta_x-\theta_y)\rangle=\widehat w(1)/\widehat w(0)$ exactly, and along a path of $n$ bonds the ratios multiply. The inequality in (h) says
that the lattice can only increase this value.
\steps{S7, S8}

\subsection{All directions}\label{ten:sec-directions}

The numbers $G(n)$ belong to the lattice axes. They also control the two-point function in every other direction. For $z=(z_1,z_2)\in\Z^2$ put
\[
G(z):=\langle\cos(\theta_0-\theta_z)\rangle^{\mathrm f},\qquad \|z\|_\infty:=\max(|z_1|,|z_2|),\qquad \|z\|_1:=|z_1|+|z_2|,
\]
so that $G(ne_1)=G(n)$, and $\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}=G(y-x)$ by translation invariance.

\begin{proposition}[The two-point functions in all directions]\label{prop:directions}
Let $(K_1,K_2)\in\mathcal C$.
\begin{itemize}
\item[(a)] (product inequality) In the free state on every finite set $S$ of sites and for all $x,y,z\in S$,
\[
\langle\cos(\theta_x-\theta_z)\rangle^{\mathrm f}_S\ \ge\ \langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}_S\,\langle\cos(\theta_y-\theta_z)\rangle^{\mathrm f}_S .
\]
Hence $G(z+z')\ge G(z)\,G(z')$ for all $z,z'\in\Z^2$.
\item[(b)] (comparison with the axes) $G(|z_1|)\,G(|z_2|)\le G(z)\le G(\|z\|_\infty)$ for every $z=(z_1,z_2)\in\Z^2$.
\item[(c)] (decay rates) For every $z\in\Z^2$ the limit $\nu(z):=\lim_{n\to\infty}-\frac1n\log G(nz)$ exists, and
\[
G(z)\le e^{-\nu(z)},\qquad \mu\,\|z\|_\infty\ \le\ \nu(z)\ \le\ \mu\,\|z\|_1 .
\]
Moreover $\nu(z+z')\le\nu(z)+\nu(z')$ for all $z,z'\in\Z^2$.
\item[(d)] (uniformity in the direction) If $\mu>0$, then $G(z)\le e^{-\mu\|z\|_\infty}$ for all $z$. If $\mu=0$, then
$\frac1{\|z\|_\infty}\log G(z)\to0$ as $\|z\|_\infty\to\infty$, uniformly in the direction of $z$.
\item[(e)] ($0$-state) $\langle\cos(\theta_0-\theta_z)\rangle^{0}\ge m_0^2$ for every $z\in\Z^2$, and
$\langle\cos(\theta_0-\theta_z)\rangle^{0}\to m_0^2$ as $\|z\|_\infty\to\infty$.
\end{itemize}
\end{proposition}

The proof is in Appendix~\ref{ten:app-directions}, that of (e) in Appendix~\ref{ten:sec-distance}. For the plane rotator the product inequality (a) is Lemma~19 of the preprint version of van Engelenburg and Lis~\cite{EL21}, who prove it with a
representation by loops; Lammers~\cite[Section~1.4]{Lam23} derives from it the existence of the decay rate. It is also a limit of an older inequality, $\langle S_x\cdot S_z\rangle\ge\langle S_x\rangle\cdot\langle S_z\rangle$ for plane rotators $S_x$ in an external field, which is in Kunz, Pfister and
Vuillermot \cite[Proposition~5]{KPV76} and in Dunlop \cite[eq.~(1.1) and Section~4]{Dun76}: let the field at the site $y$ tend to infinity and the others to zero. In~\cite{KPV76} the inequality in a field is not restricted to the rotator: by the remarks after Proposition~4 there, a spin $(u\cos\theta,v\sin\theta)$ may have any distribution of the form $du\,dv\,d\varrho(\theta)$, where $u,v=\pm1$ are independent and uniform and $\varrho$ is a probability measure on $[0,\pi/2]$.
The uniform distribution on the $N$ points of the clock model has this form if and only if $N$ is even. So for the cosine clock models with even $N$ the product inequality follows from~\cite{KPV76} by the same limit. For odd $N$, in particular for $N=5$, the remark does not apply, and the coupling there is that of the cosine, without a second harmonic \cite[eq.~(3.1)]{KPV76}. We prove the inequality by fixing the spin at $y$ and conditioning on the cosines of the other spins, so that only signs remain. This
is the argument in the proof of Lemma~6.1 of~\cite{OAI26XY}, which also contains the bound $G(z)\le e^{-\mu\|z\|_\infty}$ for the plane rotator. The upper bound in (b) follows for the plane rotator from \cite[Corollary~2]{MMS77}; for the Ising
model it is used by Simon in the proof of \cite[Theorem~5.2]{Sim80}, as a consequence of reflection positivity, and for one-component spins it is in \cite[Proposition~5.1]{ADC21}; for kernels that satisfy a list of conditions verified for the cosine clock models it is in~\cite[Lemma~4.1(ii) and Theorem~1.7]{HosRot}. We
have it from the transfer matrix and the Cauchy--Schwarz inequality.
\space%
\section{The tension is bounded by the magnetisation}\label{ten:sec-tension}

Fix the spins on one part of a graph to $0$ and those on another part either to $0$ or to $1$. The logarithm of the ratio of the two
partition functions is the free-energy cost of forcing the system to change its value somewhere in between; we call it the \emph{tension}.
Definitions of the surface tension by the logarithm of a ratio of partition functions with two boundary conditions are classical for the
Ising model:
\cite{GML72,AGML73}.
This section shows that the tension is at most a constant times the sum of the magnetisations at the sites along any cut that separates
the two parts. The magnetisation is the one of the system \emph{without} the forced change, so the bound says: where the spins
hardly feel the boundary value $0$, replacing it by $1$ on one side costs little.
The one idea is to condition on so much of the configuration that only one sign per
site remains free. These signs form a ferromagnetic Ising model, for which the change of boundary value is a disconnection event in the
random-cluster representation, and the probability of that event is estimated edge by edge along the cut. The difficulty is to return from the
conditional Ising models to the original system without loss of the first power of the magnetisation; an exact identity for the
conditional signs, the sum rule of Lemma~\ref{lem:embedded}(c), does this.

For the Ising model itself, in infinite volume, a bound of this kind with the square of the magnetisation is Theorem~2(ii) of Bricmont, Lebowitz and
Pfister~\cite{BLP80}; that bound is quadratic in the magnetisation. In the opposite direction, Lebowitz and Pfister \cite{LP81} show that
the derivative of the Ising surface tension with respect to the coupling is at least twice the square of the spontaneous magnetisation.
Further relations between surface tension and the coexistence of phases, in \cite{BFL82,FG79,BKL83,BL87} and \cite[Section~3]{FP83}, are listed in Section~\ref{sec:results}. The bound of the present section is linear in the magnetisation, and so is its refinement, Theorem~\ref{thm:sharp}, whose first inequality is an equality for a single edge between two pins; for the Ising model the linear bound is the remark that follows that theorem in~\cite{BLP80}. For the cosine potential and even $N$ a quadratic bound is Theorem~\ref{shp:thm-even}. The bound of the present section holds for every $N\ge2$, every finite graph and every monotone potential, it needs only standard tools, and it is
all that the alternative at the self-dual point (Theorem~\ref{thm:dichotomy}) requires.

\subsection{Setting and statement}\label{ten:sec-tension-statement}

Let $N\ge2$ and consider a finite multigraph without loops whose vertex set is a disjoint union $U\cup D$. Let $P_U\subset U$ and $P_D\subset D$ be
non-empty sets of \emph{pinned} vertices, or \emph{pins}. Every edge $e$ carries a monotone potential $V_e$ on $\Z_N$ (finite and even, as in
Section~\ref{ten:sec-potentials}). For $\xi\in\{0,1\}$ let $Z_{0\xi}$ be the sum, over the spins of the vertices that are not pinned, of
\[
\prod_{e=(x,y)}e^{V_e(k_x-k_y)},\qquad k=0\ \text{on }P_U,\quad k=\xi\ \text{on }P_D ,
\]
and let $\langle\cdot\rangle_{00}$ be the corresponding probability for $\xi=0$. Both sums are finite and positive. The \emph{cut} consists of the edges with one
end in $U$ and the other in $D$; we write such an edge as $e=(u,v)$ with $u\in U$, $v\in D$. The tension is $\log Z_{00}-\log Z_{01}$.
Figure~\ref{fig:ten-cut} shows an example.
\begin{figure}[ht]
\centering
\includegraphics{fig_ten-cut.pdf}
\caption{An example of the setting of Theorem~\ref{thm:tension}. The vertex set of a finite planar graph, here a patch of the square
lattice, is divided into a lower part $U$ and an upper part $D$; the dashed curve separates them. The large filled discs are the pins:
those in $U$ (the set $P_U$) are fixed at $0$, those in $D$ (the set $P_D$) at $\xi$, which is $0$ or $1$. The thick edges, crossed by
the dashed curve, form the cut; one of them is marked $e=(u,v)$, with $u\in U$ and $v\in D$.}
\label{fig:ten-cut}
\end{figure}

The constant in the bound compares, for each edge, the gain in energy when two spins are on the same side of a reflection with the distance of a spin from
the axis of that reflection. The reflection is $k\mapsto1-k$, which exchanges the two boundary values $0$ and $1$. We first list what is needed for $N=5$, where
Figure~\ref{fig:ten-reflection} shows it. The reflection exchanges $0$ with $1$ and $-1$ with $2$, and it fixes $3$. From each of the two pairs we take the element on the side of $0$; this gives the
set $\mathcal R=\{0,-1\}$. The distance of the points $0$ and $1$ of the unit circle from the axis is $a(0)=\sin36^\circ$, that of $-1$ and $2$ is $a(-1)=\sin72^\circ$. For two elements $x,y$ of $\mathcal R$ the coupling
$J_e(x,y)$ is half of the difference between the potential of the pair $x,y$, which lies on one side of the axis, and that of the pair $x,1-y$, which lies on two sides. For
general $N$ the definitions are the same. The set $\mathcal R$, the distance $a$ and the couplings $J_e$ defined now are those of the embedded Ising model of Section~\ref{ten:sec-embedding}, where their role is explained; only the numbers $c_e$ enter the statement of the theorem. Let
\begin{equation}\label{ten:eq-reps}
\mathcal R:=\{-j:\ j\in\Z,\ 0\le2j+1<N\},\qquad a(x):=\Bigl|\sin\Bigl(\frac{2\pi x}N-\frac\pi N\Bigr)\Bigr| ,
\end{equation}
and, for an edge $e$,
\begin{equation}\label{ten:eq-J}
J_e(x,y):=\tfrac12\bigl[V_e(x-y)-V_e(x+y-1)\bigr],\qquad c_e:=\max_{x,y\in\mathcal R}\frac{J_e(x,y)}{a(x)} .
\end{equation}
The set $\mathcal R$ contains one element of each pair $\{k,1-k\}$ of distinct elements of $\Z_N$, and $a>0$ on $\mathcal R$; this is explained in
Section~\ref{ten:sec-embedding}.

\begin{theorem}[Tension bound]\label{thm:tension}
Let $N\ge2$, let a finite multigraph without loops with the vertex set $U\cup D$, the non-empty sets of pins $P_U\subset U$, $P_D\subset D$ and the monotone potentials $V_e$ be given as
above. Then
\begin{equation}\label{ten:eq-tension}
\log Z_{00}-\log Z_{01}\ \le\ 2\sin\frac\pi N\sum_{e=(u,v),\ u\in U,\,v\in D}c_e\,\langle\cos\theta_u\rangle_{00},
\end{equation}
and the same holds with $\langle\cos\theta_v\rangle_{00}$ in place of $\langle\cos\theta_u\rangle_{00}$. Moreover $c_e\ge0$, and $\langle\cos\theta_x\rangle_{00}\ge0$ for every
vertex $x$.
\steps{S11, S13, S20}
\end{theorem}

The sum runs over the edges of the cut only, but the choice of $U$ and $D$ is free as long as $P_U\subset U$ and $P_D\subset D$. In the application the cut is a contour of length
$n+O(1)$ that surrounds a segment of length $n$, and the right side is then $n$ times a magnetisation, up to a boundary term.

The proof has the following stages. The first four are parts of Lemma~\ref{lem:embedded}; they use the reflection symmetry, the monotonicity of the
potentials and Jensen's inequality. The fifth is a statement about the Ising model.

\begin{center}
\begin{tabular}{lll}
\toprule
stage & in & purpose\\
\midrule
embedded Ising model & (a) & one sign per vertex remains after conditioning\\
ferromagnetic couplings & (b) & monotone potentials give couplings $J_e\ge0$\\
sum rule & (c) & weighted mean sign $=\sin(\pi/N)\,\times$ magnetisation\\
convexity over the orbits & (d) & tension $\le$ mean of the Ising tensions\\
conditional tension bound & (e) & Ising tension $\le2\sum J_e\,\times$ mean sign\\
return to the clock model & the proof & insert $c_e$ and use the sum rule\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The embedded Ising model}\label{ten:sec-embedding}

The device of splitting a spin into a sign with respect to a reflection and a remaining variable is not new: it underlies Wolff's cluster
algorithm~\cite{Wolff89}, and Aizenman~\cite{Aiz94} used it in a study of two-component spins, along lines proposed by Patrascioiu and Seiler
\cite{PS92}. They attribute the embedding of Ising variables to Brower and Tamayo
\cite{BT89} and to Patrascioiu \cite{Pat90}. In the $\phi^4$ theory of \cite[eqs.~(1), (6)]{BT89} the Ising variable is the sign of the real field $\phi_x$; for given absolute values the signs form a
ferromagnetic Ising model with the couplings $|\phi_x\phi_y|$. In \cite[eqs.~(2), (3)]{Pat90} the signs of the $n$ components of an $O(n)$ spin form, for given absolute values, $n$ ferromagnetic Ising models, and the
method is extended to $\Z_{2n}$ models with one set of Ising variables and to $\Z_{4n}$ models with two. The orbits of the reflection below take the place of the absolute values; in our $\Z_N$ models $N$ may be odd, and then one
point is fixed. Patrascioiu and Seiler add in an erratum \cite{PS93} the condition that the interaction is a monotone function, which makes the embedded Ising model
ferromagnetic; our potentials are monotone for the same reason. The signs and their random clusters are used for continuous spins also by Chayes and Machta \cite[Section~4.2]{CM98},
Chayes \cite{Cha98}, Campbell and Chayes \cite{CC98}, and Dub\'edat and Falconet \cite[Section~4]{DF22}. Decompositions of spins with
several components into Ising signs and remaining variables are older: see Kunz, Pfister and Vuillermot \cite[Proposition~11]{KPV76}. Aizenman and Simon \cite{AS80} compare the plane rotator with an Ising model through the four-state clock model,
which is a pair of independent Ising models; correlation inequalities for two-component spins with a general distribution of the length are in Dunlop and
Newman \cite[Theorem~12]{DN75}. Here the reflection is
\[
\rho(k):=1-k\quad\text{on }\Z_N .
\]
In terms of the angle $f(k):=\frac{2\pi k}N-\frac\pi N$, measured from the axis of the reflection, $\rho$ is the change of sign: $f(\rho(k))=-f(k)$ modulo $2\pi$. The orbits of $\rho$ are the sets
$\{k,1-k\}$. If $N$ is odd there is one fixed point, $k_*:=(N+1)/2$; if $N$ is even there is none. For $x=-j\in\mathcal R$ the angle $f(x)=-(2j+1)\pi/N$ lies in $(-\pi,0)$, so
$\sin f(x)<0$ and $a(x)=|\sin f(x)|>0$. The numbers $-j$ and $1+j$ with $0\le2j+1<N$ are pairwise different modulo $N$, since they all lie in the interval from
$-(N-2)/2$ to $N/2$, and they exhaust $\Z_N$ except for $k_*$ when $N$ is odd. So every orbit other than $\{k_*\}$ contains exactly one $x\in\mathcal R$. Its two elements are $x$, to which we give the
\emph{sign} $s=+1$, and $1-x$, with the sign $s=-1$. The two boundary values form the orbit $\{0,1\}$, with $x=0$: the value $0$ has the sign $+1$ and the
value $1$ has the sign $-1$. Figure~\ref{fig:ten-reflection} shows the case $N=5$.
\begin{figure}[ht]
\centering
\includegraphics{fig_ten-reflection.pdf}
\caption{The reflection $\rho(k)=1-k$ for $N=5$. The points $k\in\Z_5$ sit at the angles $2\pi k/5$; the axis of $\rho$ is the line
through the centre at $36^\circ$, which passes through the fixed point $k_*=3$ (grey). The orbits $\{0,1\}$ and $\{-1,2\}$ are joined by
segments perpendicular to the axis. The representatives $0,-1\in\mathcal R$ have the sign $s=+1$ (filled), their images $1,2$ the sign
$s=-1$ (open). The half-lengths of the two segments are $a(0)=\sin36^\circ$ and $a(-1)=\sin72^\circ$.}
\label{fig:ten-reflection}
\end{figure}
The function $a(k)=|\sin f(k)|$ is constant on orbits, and $a(k_*)=\sin\pi=0$.
\steps{S11}

For $N=5$ we have $\mathcal R=\{0,-1\}$. The orbits are $\{0,1\}$, at the angles $\mp36^\circ$ from the axis, $\{-1,2\}$, at the angles $\mp108^\circ$, and the fixed point $k_*=3$;
the values of $a$ are $\sin36^\circ$, $\sin72^\circ$ and $0$.
\steps{S11, S21}

We now condition on the orbits. Let $o=(o_x)$ assign an orbit to every vertex, with $o_x=\{0,1\}$ at the pins. A vertex is called \emph{active} in $o$ if its orbit is not
$\{k_*\}$; pins are active. When the orbits are given, a configuration is the same thing as a choice of signs $s_x=\pm1$ at the active vertices. For an active vertex $x$ let
$x'\in\mathcal R$ be the representative of $o_x$, and put
\begin{equation}\label{ten:eq-Jo}
J_e(o):=J_e(x',y')\ \text{ for } e=(x,y)\text{ with both ends active},\qquad J_e(o):=0\ \text{ otherwise}.
\end{equation}
The \emph{conditional Ising model} for $o$ has the signs of the active vertices as spins, with fixed signs at the pins. Its weight is the product of $\exp(J_e(o)s_xs_y)$ over the edges
with both ends active. Let
$Z^{\mathrm I}_o(+,+)$ and $Z^{\mathrm I}_o(+,-)$ be its partition functions with the sign $+1$ on $P_U$ and the sign $+1$, respectively $-1$, on $P_D$. Let $m^{\mathrm I}_x(o)$ be the mean of
$s_x$ in this model with all pins $+1$ if $x$ is active, and $m^{\mathrm I}_x(o):=0$ otherwise. Finally let $\PP_{00}(o)$ be the probability of the orbit configuration $o$ in the state
$\langle\cdot\rangle_{00}$.

\begin{lemma}[The embedded Ising model]\label{lem:embedded}
In the setting of Theorem~\ref{thm:tension}:
\begin{itemize}
\item[(a)] (Decomposition) For every $o$ and every edge $e=(x,y)$ there is a number $A_e(o)$ such that, for all configurations with the orbits $o$,
\[
V_e(k_x-k_y)=A_e(o)+J_e(o)\,s_xs_y ,
\]
where the last term is read as $0$ if one of the ends is not active. For the boundary values $00$ all pins have the sign $+1$; for $01$ the pins in $P_U$ have the sign $+1$ and those in $P_D$ the sign $-1$.
In particular the signs, conditioned on $o$, have in the state $\langle\cdot\rangle_{00}$ the law of the conditional Ising model with all pins $+1$.
\item[(b)] (Ferromagnetic couplings) $J_e(x,y)=J_e(y,x)\ge0$ for all $x,y\in\mathcal R$.
\item[(c)] (Sum rule) With $s_x:=0$ at vertices that are not active, $\langle a(k_x)\,s_x\rangle_{00}=\sin\frac\pi N\,\langle\cos\theta_x\rangle_{00}$ for every vertex $x$.
\item[(d)] (Convexity over the orbits)
\[
\log Z_{00}-\log Z_{01}\ \le\ \sum_o\PP_{00}(o)\,\bigl[\log Z^{\mathrm I}_o(+,+)-\log Z^{\mathrm I}_o(+,-)\bigr].
\]
\item[(e)] (Conditional tension bound) $0\le m^{\mathrm I}_x(o)\le1$ for all $x$ and $o$, and for every $o$
\[
\log Z^{\mathrm I}_o(+,+)-\log Z^{\mathrm I}_o(+,-)\ \le\ 2\sum_{e=(u,v),\ u\in U,\,v\in D}J_e(o)\,m^{\mathrm I}_u(o) ;
\]
the same holds with $m^{\mathrm I}_v(o)$ in place of $m^{\mathrm I}_u(o)$.
\end{itemize}
\steps{S12, S13, S14, S15, S16, S19}
\end{lemma}

Parts (a) and (b) say that the signs form a ferromagnet, and (b) is the only place where the monotonicity of the potentials is used. Geometrically it is the statement that two points on the same
side of the axis are at most as far from each other as from each other's mirror images. Part (c) is the reason for the weight $a$: the sign alone has no simple relation to the
magnetisation, but the sign multiplied by the distance from the axis is a linear combination of $\cos\theta$ and $\sin\theta$, and the sine averages to zero.

\begin{proof}[Proof of Lemma~\ref{lem:embedded}, parts \textup{(a)}--\textup{(d)}]
(a) Let both ends be active, with representatives $x',y'$. If the two signs are equal, then $k_x-k_y$ is $x'-y'$ or $(1-x')-(1-y')=-(x'-y')$. If they are different, it is
$x'-(1-y')=x'+y'-1$ or $(1-x')-y'=-(x'+y'-1)$. Since $V_e$ is even, it takes the value $V_e(x'-y')$ if $s_xs_y=1$ and $V_e(x'+y'-1)$ if $s_xs_y=-1$. A function of $s_xs_y$ with
these two values is $A+Js_xs_y$ with $J$ as in \eqref{ten:eq-J}. If $o_x=\{k_*\}$, then $k_*=1-k_*$ in $\Z_N$, so $k_*-(1-y')=-(k_*-y')$, and $V_e(k_x-k_y)$ does not depend on the sign at the other end. The
statement on the pins was noted above, and the last statement follows because the factor $\exp\sum_eA_e(o)$ depends on $o$ only.

(b) Let $x=-i$, $y=-j$ with $i,j\ge0$ and $2i+1,2j+1<N$. Then $|i-j|<N/2$, so $|x-y|_N=|i-j|$. Next, $x+y-1=-(i+j+1)$ with $0<i+j+1<N$, so
\[
|x+y-1|_N=\min(i+j+1,\ N-1-i-j).
\]
The first entry is at least $|i-j|$. For the second, $N-1\ge2\max(i,j)+1>2\max(i,j)$, so $N-1-i-j\ge2\max(i,j)-i-j=|i-j|$. Hence $|x-y|_N\le|x+y-1|_N$, and
$V_e(x-y)\ge V_e(x+y-1)$ because $V_e$ is monotone. The symmetry holds because $V_e$ is even.

(c) For $k\in\mathcal R$ we have $\sin f(k)<0$ and $s=+1$; for $k=1-x'$ with $x'\in\mathcal R$ we have $\sin f(k)=-\sin f(x')>0$ and $s=-1$; at $k_*$ both $s$ and $\sin f$ vanish. So in all cases, with
$\theta=2\pi k/N$,
\[
a(k)\,s=-\sin f(k)=-\sin\Bigl(\theta-\frac\pi N\Bigr)=\sin\frac\pi N\cos\theta-\cos\frac\pi N\sin\theta .
\]
The state $\langle\cdot\rangle_{00}$ is invariant under $k\mapsto-k$ at all vertices, because the pins are at $0$ and the potentials are even. So $\langle\sin\theta_x\rangle_{00}=0$.

(d) By (a), $Z_{00}=\sum_oW(o)Z^{\mathrm I}_o(+,+)$ and $Z_{01}=\sum_oW(o)Z^{\mathrm I}_o(+,-)$ with the same factor $W(o)=\exp\sum_eA_e(o)>0$, and
$\PP_{00}(o)=W(o)Z^{\mathrm I}_o(+,+)/Z_{00}$. Therefore
\[
\frac{Z_{01}}{Z_{00}}=\sum_o\PP_{00}(o)\,\frac{Z^{\mathrm I}_o(+,-)}{Z^{\mathrm I}_o(+,+)} ,
\]
a mean of positive numbers. The function $-\log$ is convex, and Jensen's inequality gives (d).
\steps{S11, S12, S13, S14, S15}
\end{proof}

Part (e) concerns the Ising model with fixed orbits and is proved in Appendix~\ref{ten:app-tension}. The argument is short enough to describe here. In the random-cluster
representation (Fortuin and Kasteleyn
\cite{FK72}; see Edwards and Sokal~\cite{ES88} and Grimmett~\cite{Gri06}) an edge $e$ is open only if its two signs agree, and
$Z^{\mathrm I}_o(+,-)/Z^{\mathrm I}_o(+,+)$ is the probability that no open path joins $P_U$ to $P_D$. A path from $P_U$ to $P_D$ has a first edge $e=(u,v)$ in the cut. This edge is open, and $u$ is joined to
$P_U$ inside $U$. The first event has probability at most $p_e=1-e^{-2J_e(o)}$, whatever the other edges do, and the second has probability at most $m^{\mathrm I}_u(o)$. By the FKG inequality the
probability that none of these combined events happens is at least the product $\prod_e(1-p_em^{\mathrm I}_u(o))$, and the convexity of $m\mapsto-\log(1-p_em)$ turns $-\log$ of
each factor into at most $2J_e(o)m^{\mathrm I}_u(o)$. The estimate of $\log(1-p_em)$ by its chord, not by a multiple of $p_em$ with a worse constant, is what gives the coupling $2J_e$ itself.
\steps{S16, S17, S18, S19}

\begin{proof}[Proof of Theorem~\ref{thm:tension}]
Since $a>0$ on $\mathcal R$, $c_e$ is finite, and $c_e\ge0$ by Lemma~\ref{lem:embedded}(b). For every $o$ and every cut edge $e=(u,v)$ we have
\[
J_e(o)\,m^{\mathrm I}_u(o)\ \le\ c_e\,a(o_u)\,m^{\mathrm I}_u(o),
\]
where $a(o_u)$ is the common value of $a$ on the orbit: if $u$ or $v$ is not active, the left side is $0$ and the right side is non-negative; otherwise this is the definition of $c_e$ together with $m^{\mathrm I}_u(o)\ge0$.
Lemma~\ref{lem:embedded}(d) and~(e) give
\[
\log Z_{00}-\log Z_{01}\ \le\ 2\sum_{e=(u,v)}c_e\sum_o\PP_{00}(o)\,a(o_u)\,m^{\mathrm I}_u(o).
\]
By Lemma~\ref{lem:embedded}(a) the signs, conditioned on $o$, have the law of the Ising model with all pins $+1$. So the inner sum is $\langle a(k_u)s_u\rangle_{00}$, which equals
$\sin(\pi/N)\langle\cos\theta_u\rangle_{00}$ by the sum rule. This proves \eqref{ten:eq-tension}. The same identity, for any vertex $x$, and $a,m^{\mathrm I}\ge0$ show that $\langle\cos\theta_x\rangle_{00}\ge0$. For the version with $v$, use
the second statement of Lemma~\ref{lem:embedded}(e) and the symmetry $J_e(x,y)=J_e(y,x)$.
\steps{S20}
\end{proof}

\subsection{The constant for five states, and a case of equality}\label{ten:sec-constant}

It remains to evaluate $c_e$. For the potentials of the cone $\mathcal C$ the coupling $J_e$ factorises up to a bracket, and the maximum can be bounded by hand; this is where
$\sqrt5/2$ and $\varphi^2$ enter the main theorems. Part (b) of the next proposition shows that Theorem~\ref{thm:tension} is an equality in one case, so its constant is the right one for the class of all monotone potentials.

\begin{proposition}[The constant for $N=5$; a case of equality]\label{prop:const5}
\begin{itemize}
\item[(a)] Let $N=5$ and $V_e=K_1\cos\theta+K_2\cos2\theta+\mathrm{const}$ with $(K_1,K_2)\in\mathcal C$. Then
\[
c_e\le\sin72^\circ\,(K_1+\varphi^2K_2),\qquad 2\sin\frac\pi5\;c_e\le\frac{\sqrt5}2\,(K_1+\varphi^2K_2),
\]
and both are equalities if $K_2=0$. Hence, if every edge has a potential of this form, with $(K_{1,e},K_{2,e})\in\mathcal C$, then in the setting of Theorem~\ref{thm:tension}
\begin{equation}\label{ten:eq-tension5}
\log Z_{00}-\log Z_{01}\ \le\ \frac{\sqrt5}2\sum_{e=(u,v),\ u\in U,\,v\in D}(K_{1,e}+\varphi^2K_{2,e})\,\langle\cos\theta_u\rangle_{00} .
\end{equation}
\item[(b)] Let $N\ge2$ and $K>0$, let $V(k)=K$ for $k=0$ and $V(k)=0$ otherwise, and let the graph be a single edge between a pin in $U$ and a pin in $D$. Then both sides of
\eqref{ten:eq-tension} are equal to $K$. So the constant $2\sin(\pi/N)$ in front of the sum in \eqref{ten:eq-tension} cannot be lowered for the class of all monotone potentials.
\end{itemize}
\steps{S21, S22}
\end{proposition}

\begin{proof}
(a) The potential is monotone by Lemma~\ref{ten:lem-potentials}. Write $f(x)=\theta_x-36^\circ$ for the angle from the axis. Then $\theta_x-\theta_y=f(x)-f(y)$, and the angle of
$x+y-1$ is $f(x)+f(y)$. So, by the addition formulas,
\[
V_e(x-y)-V_e(x+y-1)=2K_1\sin f(x)\sin f(y)+2K_2\sin2f(x)\sin2f(y).
\]
On $\mathcal R$ both sines $\sin f(x),\sin f(y)$ are negative, so their product is $a(x)a(y)$, and
\begin{equation}\label{ten:eq-Jfactor}
J_e(x,y)=a(x)\,a(y)\,\bigl[K_1+4K_2\cos f(x)\cos f(y)\bigr].
\end{equation}
The two representatives are $0$, with $f(0)=-36^\circ$, $\cos f(0)=\cos36^\circ=\varphi/2$ and $a(0)=\sin36^\circ$, and $-1$, with $f(-1)=-108^\circ$, $\cos f(-1)=-\cos72^\circ=-1/(2\varphi)$ and
$a(-1)=\sin72^\circ$. So $|\cos f|\le\varphi/2$ on $\mathcal R$ and $4\cos f(x)\cos f(y)\le\varphi^2$, and because $K_2\ge0$ the bracket in \eqref{ten:eq-Jfactor} is at most $K_1+\varphi^2K_2$. The bracket is non-negative by
Lemma~\ref{lem:embedded}(b), and $a(y)\le\sin72^\circ$. Hence $J_e(x,y)/a(x)\le\sin72^\circ(K_1+\varphi^2K_2)$, which is the first bound. For $K_2=0$ the quotient is $a(y)K_1$, whose maximum
$\sin72^\circ K_1$ is attained at $y=-1$. The second bound follows from
\[
2\sin36^\circ\sin72^\circ=\cos36^\circ+\cos72^\circ=\frac\varphi2+\frac1{2\varphi}=\frac{\sqrt5}2 .
\]
Inserting it in Theorem~\ref{thm:tension}, where $\langle\cos\theta_u\rangle_{00}\ge0$, gives \eqref{ten:eq-tension5}.

(b) Here $Z_{00}=e^K$ and $Z_{01}=e^{V(-1)}=1$, so the left side is $K$. For $x=-i$, $y=-j$ in $\mathcal R$ we have $0<i+j+1<N$, so $V(x+y-1)=0$, while $V(x-y)=K$ if $x=y$ and $0$ otherwise. So
$J(x,y)=K/2$ if $x=y$ and $0$ otherwise, and $c$ is the maximum of $K/(2a(x))$ over $x\in\mathcal R$. Now $a(-j)=\sin((2j+1)\pi/N)$ with $\pi/N\le(2j+1)\pi/N\le\pi-\pi/N$, so $a(-j)\ge\sin(\pi/N)$, with
equality at $j=0$. Hence $c=K/(2\sin(\pi/N))$. The pinned spin has $\langle\cos\theta_u\rangle_{00}=1$, so the right side is $2\sin(\pi/N)\,c=K$.
\steps{S1, S21, S22}
\end{proof}

The two constants have a simple meaning. The factor $\sqrt5/2=2\sin36^\circ\sin72^\circ$ is twice the product of two distances from the axis: $\sin36^\circ$, that of the boundary values $0$ and $1$, comes from
the sum rule, and $\sin72^\circ$, the largest distance that occurs, from the maximum in $c_e$. The factor $\varphi^2=4\cos^236^\circ$ is the largest value of the factor $4\cos f(x)\cos f(y)$ that multiplies $K_2$ in the bracket, attained at $x=y=0$.
The condition $K_2\ge0$ is needed for this estimate; it is the same condition under which the correlation inequalities of Section~\ref{ten:sec-inequalities} are available. Part (b) concerns the class of all monotone
potentials and the constants $c_e$ of \eqref{ten:eq-J}. It does not say that the factor $\sqrt5/2$ in \eqref{ten:eq-tension5} is the best one for the cosine potential, and Theorem~\ref{thm:sharp}
gives, for potentials in $\mathcal C$, a bound of a different form, in which the factor is $1$ and the magnetisations at both ends of the edge enter.
\steps{S14, S21, S22, S56}

For a picture of the conditional couplings take the cosine potential $V=K\cos\theta$. By \eqref{ten:eq-Jfactor}, $J(x,y)=K\,a(x)\,a(y)$: a vertex couples through its distance from the axis, and a vertex in the orbit of
the fixed point $k_*$ does not take part in the Ising model at all. The coupling of two spins in the orbit $\{0,1\}$ is $K\sin^236^\circ$, that of two spins in the orbit $\{-1,2\}$ is the larger number $K\sin^272^\circ$.
\steps{S21}
\space%
\section{Boundary duality and the self-dual weights}\label{dua:sec-duality}

This section relates the free two-point function of a five-state model to a ratio of partition functions of the \emph{dual}
five-state model, and determines which weights of our class are their own duals. The idea is planar duality with the two points placed
on the boundary of a box: the outer face of the box is then cut by the two points into two sectors, the correlation becomes the cost
of giving these two sectors different dual spins, and no defect line has to be drawn through the box. The difficulty is one of
bookkeeping rather than of principle: the identity is needed in a finite box and exactly, with every boundary edge assigned to the
right sector, because in Section~\ref{dua:sec-decayorder} we insert it into an inequality for finite graphs. The second half of the
section is elementary algebra. Self-duality turns out to be one linear equation for the two numbers that describe a weight, and
inside our class it cuts out a segment which runs from the Potts model to the cosine model.

Throughout this section $N=5$, and $\varphi:=(1+\sqrt5)/2$ is the golden ratio. It enters because
\begin{equation}\label{dua:eq-golden}
\cos72^\circ=\frac1{2\varphi},\qquad \cos144^\circ=-\frac{\varphi}{2},\qquad \cos72^\circ+\cos144^\circ=-\frac12,\qquad
\cos72^\circ-\cos144^\circ=\frac{\sqrt5}2 .
\end{equation}
For a weight $w$ in the class $\mathcal C$ of Definition~\ref{def:class}, which is normalised by $w(0)=1$, the pair $(K_1,K_2)$ is called the pair of \emph{parameters} of $w$. The same name is
used for every normalised even weight on $\Z_5$ (Lemma~\ref{ten:lem-potentials}).

\subsection{The dual weight}\label{dua:sec-dualweight}

The dual weight is the normalised Fourier transform of the weight. We shall read it as the Boltzmann factor of a new model, and for
this its values must be positive.

\begin{definition}[Dual weight]\label{dua:def-dual}
For an even function $w>0$ on $\Z_5$ put
\begin{equation}\label{dua:eq-dual}
\widehat w(j):=\sum_{k\in\Z_5}w(k)\cos\frac{2\pi jk}5,\qquad w^*(j):=\frac{\widehat w(j)}{\widehat w(0)} .
\end{equation}
The function $w^*$ is even and $w^*(0)=1$. We say that $w$ \emph{has a positive dual} if $\widehat w(1),\widehat w(2)>0$; then
$V^*:=\log w^*$ is a finite even potential. The weight $w$ is \emph{self-dual} if $w^*=w$.
\steps{S23}
\end{definition}

Since $w$ is even, $\widehat w(j)=\sum_kw(k)e^{-2\pi ijk/5}$, and Fourier inversion gives
\begin{equation}\label{dua:eq-inversion}
w(d)=\frac15\sum_{j\in\Z_5}\widehat w(j)\,e^{2\pi ijd/5},\qquad d\in\Z_5 .
\end{equation}
Every weight in $\mathcal C$ has a positive dual: this is the strict positivity $0<\widehat w(j)<\widehat w(0)$, $j=1,2$, which belongs
to the consequences of the correlation inequalities, Proposition~\ref{prop:ginibre}(h).
Not every positive weight has a positive dual: for $x_1=w(1)=0.9$ and $x_2=w(2)=0.1$ one has $\widehat w(2)=\frac{9-8\varphi}{10}<0$.
The weights with a positive dual are those with
\[
\varphi x_1<1+\frac{x_2}\varphi,\qquad \varphi x_2<1+\frac{x_1}\varphi ,
\]
and on this set the map $w\mapsto w^*$ is its own inverse, by~\eqref{dua:eq-inversion}. The theorems on decay rates ask for more, namely that both
$w$ and $w^*$ are in $\mathcal C$. This holds on a smaller set; a cosine weight, for instance, is in it only at $T\ge T_{\mathrm{sd}}$
(Proposition~\ref{shp:prop-dualclass}).
\steps{S8, S23}

\subsection{Duality with two boundary sectors}\label{dua:sec-boundary}

Planar duality of this kind is classical: it goes back to Kramers and Wannier \cite{KW41}; Wegner \cite{Weg71} treats generalised Ising
models, and for general abelian systems see Gruber, Hintermann and Merlini
\cite[Part~III]{GHM77}. For the Ising model the ratio of partition functions below is the disorder correlation of
Kadanoff and Ceva \cite{KC71}. The transformation~\eqref{dua:eq-dual} of the weights of $\Z_N$ models, with the corresponding identity of
partition functions on finite planar lattices, is in Wu and Wang \cite[eq.~(13)]{WuWang76}, who note that it is implicit in Wegner
\cite{Weg73}. Wegner's transformation applies to Boltzmann factors that depend on quantum numbers subject to constraints, and the constraints generate the dual variables; his eq.~(3.25) is the
Fourier transformation of the weights for spins with $q$ values on a planar lattice whose interaction depends on the angle between neighbours, and his eq.~(3.28) expresses the ratio of the partition functions with and without
dislocations as an expectation in the dual model. See also \cite[eq.~(4)]{FZ82}. For the $XY$ model the correspondence with charges on the boundary is Lemma~3.2 of Durand and
Lammers \cite{DL26}, whose Theorem~1.4 relates the mass to a dual free energy. Correlation functions of spins on the boundary of a planar
Ising model satisfy exact algebraic identities among themselves \cite{GBK78}; duality relations for the correlation functions of boundary spins of
Potts models are given in \cite{Wu97,Jac97,LW97}. We include a proof in the form we use, in a finite box and with
both points on the boundary.

We now describe the box, its squares, and the two sectors. Let $n\ge1$, $R\ge0$, $H\ge1$, and let $B$ be the graph with vertex set
\begin{equation}\label{dua:eq-box}
\{-R,\dots,n+R\}\times\{0,\dots,H\}
\end{equation}
and all nearest-neighbour edges inside it, oriented to the right and upwards. The two points are $x:=(0,0)$ and $y:=(n,0)$; they lie on
the bottom side of $B$, at distance $n$ from each other and at distance $R$ from the lower corners. Let $Q$ be the set of unit squares
of $B$. We name a square by its lower left corner, so that
\begin{equation}\label{dua:eq-squares}
Q=\{-R,\dots,n+R-1\}\times\{0,\dots,H-1\}.
\end{equation}
The outer face is represented by two further symbols: the \emph{inner sector} $\mathbf a$, which lies below the bottom side between $x$
and $y$, and the \emph{outer sector} $\mathbf b$, which is the rest. Every edge $e$ of $B$ has a left and a right side, seen along its
orientation. A side is the square of $Q$ lying there; if there is none, it is $\mathbf a$ for the $n$ bottom edges from $(i,0)$ to
$(i+1,0)$ with $0\le i\le n-1$, and $\mathbf b$ for all other boundary edges.

The \emph{dual graph} $X$ is the multigraph with vertex set $Q\cup\{\mathbf a,\mathbf b\}$ which has, for every edge $e$ of $B$, one edge
joining the two sides of $e$. It has no loops, since at least one side of every edge is a square and the squares on the two sides of an
edge are different. See Figure~\ref{fig:dua-box}.
\begin{figure}[ht]
\centering
\includegraphics{fig_dua-box.pdf}
\caption{The box $B$ for $n=4$, $R=2$, $H=2R+1=5$, with the points $x=(0,0)$ and $y=(4,0)$ on its bottom side. The open circles are
the squares of $Q$, which carry the dual spins. The inner sector $\mathbf a$ lies below the bottom side between $x$ and $y$; the rest of
the outer face is the outer sector $\mathbf b$. Shaded: the block of squares, $n$ wide and $R+1$ high, on the segment from $x$ to $y$.
Thick line: the cut of Lemma~\ref{dua:lem-cut}, from $x$ up $R+1$ units, right $n$ units and down to $y$. Dashed: the box of
$(2R+1)\times(2R+1)$ squares centred at a square $f$ (filled circle) of the top row of the block, that is, $f+L_R$; it lies in $Q$.}
\label{fig:dua-box}
\end{figure}
\steps{S25, S26, S31}

\begin{proposition}[Boundary duality]\label{prop:duality}
Let $w$ be even and positive on $\Z_5$ with positive dual $w^*$, and let $n\ge1$, $R\ge0$, $H\ge1$. Put the potential $V^*=\log w^*$ on
every edge of the dual graph $X$. Let $Z_{00}$ be the partition function of $X$ with $\mathbf a$ and $\mathbf b$ both pinned at $0$, and
$Z_{01}$ the one with $\mathbf a$ pinned at $0$ and $\mathbf b$ at $1$. Then, in the free system on $B$ with the weight $w$ on every edge,
\begin{equation}\label{dua:eq-duality}
\langle\cos(\theta_x-\theta_y)\rangle_B=\frac{Z_{01}}{Z_{00}} .
\end{equation}
If moreover $w^*\in\mathcal C$, then with both sectors pinned at $0$ the spins of the squares have the law of the $0$-state of the set
$Q$, seen as the subset~\eqref{dua:eq-squares} of $\Z^2$, for the weight $w^*$.
\steps{S26}
\end{proposition}

The smallest case shows the mechanism. For $n=1$, $R=0$, $H=1$ the box is a single square with four edges, and $x,y$ are the ends of
its lower side. The dual graph has one free spin $k$, joined once to $\mathbf a$ and three times to $\mathbf b$, and
\eqref{dua:eq-duality} reads
\[
\langle\cos(\theta_x-\theta_y)\rangle_B=\frac{\sum_{k\in\Z_5}w^*(k)\,w^*(k-1)^3}{\sum_{k\in\Z_5}w^*(k)^4}.
\]

The proof has two parts, which we state as lemmas because the first is general and the second is geometric. The first lemma
expands each Boltzmann factor in its Fourier series; summing over the spins leaves flows on the edges. Its proof, and that of the
second lemma, are in Appendix~\ref{dua:app}.

\begin{lemma}[Expansion in flows]\label{dua:lem-flows}
Let $w$ be even and positive on $\Z_5$ with positive dual, and let $B$ be a finite graph with vertex set $V(B)$ and edge set $E(B)$, each
edge oriented from its \emph{tail} to its \emph{head}. For $k\in\Z_5^{E(B)}$ let $\operatorname{out}_k(z)$ be the sum of $k_e$ over the
edges with tail $z$ minus the sum over the edges with head $z$. For distinct $x,y\in V(B)$ let $F(x,y)$ be the set of $k$ with
$\operatorname{out}_k(x)=1$, $\operatorname{out}_k(y)=-1$ and $\operatorname{out}_k=0$ at all other vertices, and let $F(0)$ be the set
of $k$ with $\operatorname{out}_k=0$ everywhere. Then, in the free system on $B$ with the weight $w$ on each edge,
\begin{equation}\label{dua:eq-flows}
\bigl\langle e^{i(\theta_x-\theta_y)}\bigr\rangle_B=\frac{\sum_{k\in F(x,y)}\prod_ew^*(k_e)}{\sum_{k\in F(0)}\prod_ew^*(k_e)},
\end{equation}
and this is positive if $F(x,y)$ is not empty.
\steps{S24}
\end{lemma}

In a planar box a flow without sources is a gradient of a function on the faces. With a source at $x$ and a sink at $y$ the same is true,
provided that the function is allowed to take different values on the two sectors of the outer face.

\begin{lemma}[Flows on the box are gradients]\label{dua:lem-gradients}
Let $B$, $x$, $y$, $Q$, $\mathbf a$, $\mathbf b$ and the sides of the edges be as above. For
$\psi:Q\cup\{\mathbf a,\mathbf b\}\to\Z_5$ define
$(\nabla\psi)_e:=\psi(\text{left side of }e)-\psi(\text{right side of }e)$. Then $\psi\mapsto\nabla\psi$ is a bijection from
$\{\psi:\psi(\mathbf b)=0,\ \psi(\mathbf a)=-1\}$ onto $F(x,y)$, and from $\{\psi:\psi(\mathbf b)=\psi(\mathbf a)=0\}$ onto $F(0)$.
\steps{S25}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:duality}]
By Lemmas~\ref{dua:lem-flows} and~\ref{dua:lem-gradients}, $\langle e^{i(\theta_x-\theta_y)}\rangle_B$ is the ratio of
$\sum_\psi\prod_ew^*\bigl(\psi(\text{left})-\psi(\text{right})\bigr)$ over the $\psi$ with
$(\psi(\mathbf a),\psi(\mathbf b))=(-1,0)$ to the same sum over the $\psi$ with $(\psi(\mathbf a),\psi(\mathbf b))=(0,0)$. Adding $1$ to
all values of $\psi$ changes no difference and turns the first condition into $(\psi(\mathbf a),\psi(\mathbf b))=(0,1)$. As $w^*$ is even,
the orientation of the edges plays no role, and the ratio is $Z_{01}/Z_{00}$. It is real, so it equals the expectation of the
cosine.

For the last statement, two squares are joined by an edge of $X$ exactly when they share an edge of $B$, that is, when they are
neighbours in $\Z^2$, and then by one edge. A square is joined to $\mathbf a$ or $\mathbf b$ by as many edges as it has neighbours in
$\Z^2$ outside $Q$, one for each of its sides on the boundary of $B$. With $\psi(\mathbf a)=\psi(\mathbf b)=0$ these edges carry
the interaction of the squares with outside spins equal to $0$, which is the definition of the $0$-state of $Q$.
\steps{S26}
\end{proof}

\subsection{The self-dual weights}\label{dua:sec-selfdualweights}

For which weights are the two sides of the duality the same model? An even weight with $w(0)=1$ is given by the two numbers
$x_1:=w(1)$ and $x_2:=w(2)$, so self-duality is a priori a system of two equations. For $\Z_5$ they reduce to one. (The equations of
self-duality for general $\Z_N$ weights are written down in \cite{FZ82}, after eq.~(4).)

The self-dual line was found in 1979 by Nishimori \cite[Section~2.2.3]{Nis79b} and by F.~Y.~Wu \cite{Wu79}. Wu's equations~(13) and~(14) are the duality transformation of the five-state model
with two Boltzmann factors, derived from the result of Wu and Wang, and he states that it leaves the line $x_1+x_2=(\sqrt5-1)/2$
invariant and that the five-state Potts model at its transition point lies on that line. From the two symmetries of the model and the
expected orderings he argues, without proof, that the self-dual line is not a phase boundary and that the five-state cosine model has two
transitions; in his closing words, the duality relation ``merely relates the two critical points and does not locate the transition points''. To be precise, duality maps the set of the weights with a positive dual to itself and fixes the self-dual weights, so that if there are two phase boundaries in this set, one on each side of the line, it exchanges the two boundaries. It does not map the two transition points of the cosine model to each other, since away from $T_{\mathrm{sd}}$ the dual of a cosine weight is not a cosine weight (Proposition~\ref{shp:prop-dualclass}). The equation
for the self-dual coupling of the cosine model, \eqref{dua:eq-Ksd} below, is due to Nishimori \cite{Nis79,Nis79b}.
In \cite[eq.~(2.2)]{Nis79} he applies the duality transformation of Wu and Wang to the cosine weight, asks for which coupling the dual weight is the same, and finds the equation $(\sqrt5-1)e^{5K/4}=4\cosh(\sqrt5K/4)$ with
the solution $K\approx1.0763$. He then argues that this is the transition point, under two assumptions on the five-state models with two couplings: each of them has only one transition when the temperature is varied, and
the transition point varies continuously with the ratio of the couplings. The line $x_1+x_2=(\sqrt5-1)/2$ appears in that paper as a line that is mapped to itself by a renormalisation-group transformation of
Migdal and Kadanoff, and in \cite[Section~2.2.3]{Nis79b} as the set of fixed points of the duality transformation. The line is
printed again in Domany, Mukamel and Schwimmer \cite[eq.~(10)]{DMS80}, in the form $1+2x_1+2x_2=\sqrt5$. Self-duality of $\Z_N$ models was combined with correlation inequalities by Elitzur, Pearson and Shigemitsu
\cite{EPS79}. We include the derivation in the form we use.

\begin{lemma}[Self-duality is one equation]\label{dua:lem-selfdual}
Let $w$ be even and positive on $\Z_5$ with $w(0)=1$. Then $w^*=w$ if and only if
\begin{equation}\label{dua:eq-selfdual}
x_1+x_2=\frac1\varphi .
\end{equation}
\steps{S27}
\end{lemma}

\begin{proof}
Put $\gamma_1:=\cos72^\circ$, $\gamma_2:=\cos144^\circ$ and $\Sigma:=\widehat w(0)=1+2x_1+2x_2>0$. By \eqref{dua:eq-dual},
\[
\widehat w(1)=1+2\gamma_1x_1+2\gamma_2x_2,\qquad \widehat w(2)=1+2\gamma_2x_1+2\gamma_1x_2 .
\]
Self-duality means $x_1\Sigma=\widehat w(1)$ and $x_2\Sigma=\widehat w(2)$; equivalently, the sum and the difference of these two equations
hold. Let $t:=x_1+x_2>0$. By \eqref{dua:eq-golden} the sum is $t(1+2t)=2-t$, that is $t^2+t-1=0$, whose only positive solution is
$t=1/\varphi$. The difference is $(x_1-x_2)\Sigma=2(\gamma_1-\gamma_2)(x_1-x_2)=\sqrt5\,(x_1-x_2)$. It holds automatically when $t=1/\varphi$,
because then $\Sigma=1+2/\varphi=\sqrt5$.
\steps{S27}
\end{proof}

The cosine model at inverse temperature $K$ has $V=K\cos\theta$, hence $x_1=e^{-K(1-\cos72^\circ)}$ and
$x_2=e^{-K(1-\cos144^\circ)}$. Inserting this in \eqref{dua:eq-selfdual} gives the self-dual temperature as the root of an explicit
equation.

The self-dual equation of the five-state cosine model is printed in Chen et al.\ \cite[eq.~(14)]{Che17}, in the form
$e^{5K/4}/\cosh(\sqrt5K/4)=\sqrt5+1$, together with its solution $K=1.0763\ldots$; this is Nishimori's equation, since $(\sqrt5-1)(\sqrt5+1)=4$. We include the derivation in the form we use.

\begin{lemma}[The self-dual temperature of the cosine model]\label{dua:lem-Ksd}
There is exactly one $K>0$ with
\begin{equation}\label{dua:eq-Ksd}
e^{-K(1-\cos72^\circ)}+e^{-K(1-\cos144^\circ)}=\frac1\varphi .
\end{equation}
We call it $K_{\mathrm{sd}}$ and put $T_{\mathrm{sd}}:=1/K_{\mathrm{sd}}$. The cosine weight $e^{K(\cos\theta-1)}$, $K>0$, is self-dual if
and only if $K=K_{\mathrm{sd}}$.
\steps{S28}
\end{lemma}

\begin{proof}
The left side of \eqref{dua:eq-Ksd} is continuous and strictly decreasing in $K\ge0$, from $2$ at $K=0$ to $0$ at infinity, and
$0<1/\varphi<2$. The last statement is Lemma~\ref{dua:lem-selfdual}.
\steps{S28}
\end{proof}

Numerically $K_{\mathrm{sd}}=1.076318\ldots$ and $T_{\mathrm{sd}}=0.929093\ldots$, certified in interval (ball) arithmetic \cite{Joh17}.

The equation \eqref{dua:eq-selfdual} describes a line in the plane of the pairs $(x_1,x_2)$. The next proposition says which part of
the line lies in $\mathcal C$, the class in which the correlation inequalities and the tension bound are available. Its two ends are familiar
models. The lower one is the five-state Potts model at its self-dual point
\cite{Pot52}; see also Kihara, Midzuno and Shizume \cite{KMS54} and the review \cite{Wu82}.
A third familiar point lies between them, the integrable weight found by Fateev and Zamolodchikov
\cite[eq.~(11), $N=5$, $\alpha=\pi/2$]{FZ82}; we use only its formula.

\begin{proposition}[The self-dual segment]\label{dua:prop-segment}
\textup{(i)} An even weight $w>0$ on $\Z_5$ with $w(0)=1$ is self-dual and in $\mathcal C$ if and only if
\begin{equation}\label{dua:eq-segment}
x_1+x_2=\frac1\varphi\qquad\text{and}\qquad\frac1{2\varphi}\le x_1\le e^{-K_{\mathrm{sd}}(1-\cos72^\circ)} .
\end{equation}
\textup{(ii)} At the lower end $K_1=K_2>0$ and $x_1=x_2=1/(1+\sqrt5)$, a five-state Potts weight. At the upper end
$(K_1,K_2)=(K_{\mathrm{sd}},0)$, the cosine weight.

\noindent\textup{(iii)} The weight
\begin{equation}\label{dua:eq-FZ}
x_1=\frac{\sin(\pi/20)}{\sin(3\pi/20)},\qquad x_2=x_1\,\frac{\sin(5\pi/20)}{\sin(7\pi/20)}
\end{equation}
is self-dual, lies in $\mathcal C$, and is an interior point of the segment.
\steps{S29, S30}
\end{proposition}

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
weight & $x_1$ & $K_1$ & $K_2$\\
\midrule
Potts (lower end) & $1/(2\varphi)=0.309017$ & $0.469744$ & $0.469744$\\
Fateev--Zamolodchikov & $\sin9^\circ/\sin27^\circ=0.344577$ & $0.575792$ & $0.369027$\\
cosine (upper end) & $e^{-K_{\mathrm{sd}}(1-\cos72^\circ)}=0.475344$ & $1.076318$ & $0$\\
\bottomrule
\end{tabular}
\caption{Three points of the self-dual segment. The decimals are rounded from values certified in interval (ball) arithmetic; no proof
uses them.}\label{dua:tab-segment}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics{fig_dua-segment.pdf}
\caption{The $(x_1,x_2)$-plane, $x_1=w(1)$, $x_2=w(2)$. The class $\mathcal C$ (shaded) lies between the diagonal $x_2=x_1$, on which
$K_1=K_2$ (Potts weights), and the curve $x_2=x_1^{\varphi^2}$, on which $K_2=0$ (cosine weights); the point $x_1=x_2=1$, where
$K_1=K_2=0$, is excluded. The self-dual weights form the line $x_1+x_2=1/\varphi$. Its part in $\mathcal C$ (thick) is the self-dual
segment, with the three points of Table~\ref{dua:tab-segment}: Potts (square), Fateev--Zamolodchikov (diamond) and cosine (circle).}
\label{fig:dua-segment}
\end{figure}
In the $(x_1,x_2)$-plane the class $\mathcal C$ is the region between the diagonal, on which $K_1=K_2$, and a power curve, on which $K_2=0$
(Figure~\ref{fig:dua-segment}). The proof finds where the self-dual line crosses these two curves.

\begin{proof}
With $p$, $r$ as in \eqref{ten:eq-pr}, so that $0<p<r$ and $r/p=\varphi^2$, and $a_i:=-\log x_i$, the couplings are determined by
$a_1=K_1p+K_2r$ and $a_2=K_1r+K_2p$, and by Lemma~\ref{ten:lem-potentials}
\begin{equation}\label{dua:eq-couplings}
K_1-K_2=\frac{a_2-a_1}{r-p},\qquad K_2=\frac{ra_1-pa_2}{r^2-p^2} .
\end{equation}

\emph{Part (i).} By Lemma~\ref{dua:lem-selfdual} self-duality is $x_2=1/\varphi-x_1$, with $0<x_1<1/\varphi$ since both numbers are
positive. By \eqref{dua:eq-couplings}, $K_2\le K_1$ if and only if $x_2\le x_1$, that is $x_1\ge1/(2\varphi)$. Again by
\eqref{dua:eq-couplings}, $K_2\ge0$ if and only if $a_2\le\varphi^2a_1$, that is $x_2\ge x_1^{\varphi^2}$. On the self-dual line this
says
\begin{equation}\label{dua:eq-h}
h(x_1):=x_1+x_1^{\varphi^2}\le\frac1\varphi .
\end{equation}
The function $h$ is strictly increasing on $(0,1/\varphi)$, both of its terms being increasing powers of $x_1$. At $x_1=e^{-K_{\mathrm{sd}}p}$ we have $x_1^{\varphi^2}=e^{-K_{\mathrm{sd}}r}$, so $h=1/\varphi$
by the definition of $K_{\mathrm{sd}}$. Hence $K_2\ge0$ if and only if $x_1\le e^{-K_{\mathrm{sd}}p}$, with $K_2=0$ exactly at the end.
The remaining condition $K_1>0$ is automatic: if $0\le K_2\le K_1$ and $K_1=0$, then $w=1$ identically and $x_1+x_2=2$. The lower
end of the segment is strictly below the upper end, since at $K=K_{\mathrm{sd}}$ we have $x_2<x_1$, hence $x_1>1/(2\varphi)$.

\emph{Part (ii).} At the lower end $a_1=a_2>0$, so $K_1=K_2=a_1/(p+r)$; the potential is constant off $0$, which is the Potts form, and
$1/(2\varphi)=1/(1+\sqrt5)$. The upper end was treated above.

\emph{Part (iii)} is an exercise in trigonometry. In degrees,
\[
x_1+x_2=\frac{\sin9^\circ(\sin63^\circ+\sin45^\circ)}{\sin27^\circ\sin63^\circ}.
\]
Here
$\sin63^\circ+\sin45^\circ=2\sin54^\circ\cos9^\circ$ and $\sin27^\circ\sin63^\circ=\sin27^\circ\cos27^\circ=\frac12\sin54^\circ$, so
\[
x_1+x_2=4\sin9^\circ\cos9^\circ=2\sin18^\circ=2\cos72^\circ=\frac1\varphi ,
\]
and the weight is self-dual. Next, $1/x_1=\sin27^\circ/\sin9^\circ=3-4\sin^29^\circ=1+2\cos18^\circ$. As $\cos18^\circ<1$ this gives
$x_1>1/3>1/(2\varphi)$. As $\cos18^\circ>\cos30^\circ>0.86$ it gives $x_1<1/2.72<0.37$, and since $\varphi^2>2$,
$h(x_1)<0.37+0.37^2<0.6<1/\varphi$; so $x_1$ is strictly below the upper end, because $h$ is increasing and equals $1/\varphi$ there.
\steps{S1, S29, S30}
\end{proof}
\space%
\section{Decay at one point forces order at the dual point}\label{dua:sec-decayorder}

This section contains a theorem and a proposition which are combined in Section~\ref{dua:sec-selfdual}. The theorem says that if the free two-point
function of a weight $w$ decays exponentially, then the dual weight $w^*$ is magnetised, with a quantitative inequality between the decay
rate and the magnetisation. The idea is to read the correlation at distance $n$, through Proposition~\ref{prop:duality}, as the cost of
giving two sectors of the boundary different spins in the dual model, and to bound this cost by the tension bound, Theorem~\ref{thm:tension}: the cost is at
most a constant times the sum of the magnetisations along a contour that separates the two sectors. The difficulty is that the
tension bound sees the magnetisation in a finite box, which is larger near the boundary; the contour must therefore run deep inside the box
except for a number of edges that does not grow with $n$. For the Ising model this combination of duality with bounds on a surface
tension is that of Theorems~2 and~5 of Bricmont, Lebowitz and Pfister \cite{BLP80}; for the Potts model, Laanait, Messager and Ruiz bound
the mass gap by surface tensions of the dual model, by duality and correlation inequalities \cite[eq.~(2.18)]{LMR86}.

That an interfacial free energy of one planar model is the decay rate of the correlations of the dual model has been stated before in the form of an
equality. For the Ising model it is in Watson \cite[Section~4]{Wat68}. He changes the sign of the coupling on a ladder or a staircase of bonds of the square lattice, finds that the
extra free energy is $-kT$ times the logarithm of a pair correlation of the dual lattice at the dual temperature, and concludes, for a ladder whose length tends to infinity, that the
boundary tension divided by $kT$ is the inverse range of correlation of the dual lattice at the dual temperature. For the Ising model on a finite square lattice with free boundary, Zia \cite{Zia78} identifies the correlation of two spins at the two ends of a row, term by
term, with a ratio of partition functions of the dual model, with boundary spins of two signs and of one sign. He concludes that below the critical temperature the interfacial
free energy per unit length, divided by the temperature, is the inverse of the correlation length of the dual model, assuming that the thermodynamic limit has no pathologies, and he indicates that
the argument extends to other models with a duality transformation. Wu \cite{Wu97} calls the Ising case well known and refers for it to these two works; he derives the finite identity for two boundary spins of a Potts model on any planar graph, and from it, with the known
exponential decay above the transition temperature, the equality for the Potts model. Laanait \cite[Theorem~1(a)]{Laa87} proves for the Potts model on $\Z^d$ with $q\ge2$ states that the
surface tension between two ordered phases exists, and that for $d=2$ it is equal to the mass gap at the dual temperature; for the Ising model he refers to \cite{BLP80}. The statements of the present section
differ from these in the models, which are five-state models with two couplings and in general not Potts models, and in the conclusion: duality enters only through the identity in a finite box,
Proposition~\ref{prop:duality}, and in infinite volume we show one direction, an upper bound on the decay rate, with the magnetisation of the dual model in the place of its surface tension.

The proposition says that exponential decay of the free two-point function at one temperature and a positive magnetisation at
another, higher one exclude each other. It concerns one model at two temperatures and uses neither duality nor the tension bound.

We use the notation of Definition~\ref{def:quantities}: the free two-point function $G(n)$ along the axis and its decay rate $\mu$, the magnetisation $\bar m_R$ at
the centre of the box $L_R$, and its limit $m_0=\inf_R\bar m_R$. When the weight has to be shown we write $\mu(w)$, $m_0(w)$.

\subsection{The cut}\label{dua:sec-cut}

We take the box $B$ of Section~\ref{dua:sec-boundary} with height $H=2R+1$. The two sectors $\mathbf a$ and $\mathbf b$ have to be separated by a
cut in the dual graph $X$. The shortest cut hugs the segment from $x$ to $y$, but there the squares are at the boundary, where the spins
are strongly magnetised by the pinned sectors. We therefore move the cut $R+1$ units into the box. The cut then has $n+2R+2$ edges, and the excess over $n$ is a number that does
not depend on $n$.

\begin{lemma}[The cut]\label{dua:lem-cut}
Let $n\ge1$, $R\ge0$ and $H=2R+1$, so that $Q=\{-R,\dots,n+R-1\}\times\{0,\dots,2R\}$. Let $U$ consist of $\mathbf a$ and of the squares
$(i,j)$ with $0\le i\le n-1$, $0\le j\le R$, and let $D$ consist of all other squares and of $\mathbf b$. The edges of $X$ between $U$ and
$D$ are exactly
\begin{itemize}
\item the $n$ \emph{top} edges, from $(i,R)$ to the vertex above it, $0\le i\le n-1$;
\item the $R+1$ \emph{left} edges, from $(0,j)$ to the vertex on its left, $0\le j\le R$;
\item the $R+1$ \emph{right} edges, from $(n-1,j)$ to the vertex on its right, $0\le j\le R$.
\end{itemize}
So the cut has $n+2R+2$ edges, and the end of each of them in $U$ is a square. For the $n+2$ edges that are top edges, or left or right
edges with $j=R$, this square $f$ satisfies $f+L_R\subset Q$. The remaining edges are $2R$ in number.
\steps{S31}
\end{lemma}

In Figure~\ref{fig:dua-box} the set $U$ is the sector $\mathbf a$ together with the block of squares, $n$ wide and $R+1$ high, that stands on
the segment from $x$ to $y$. The cut is the contour that leaves the bottom at $x$, goes up $R+1$ units, to the right $n$ units, and down to
the bottom at $y$. We call the $n+2$ edges of the lemma \emph{deep} and the other $2R$ \emph{shallow}.

\begin{proof}
The sector $\mathbf a$ is joined in $X$ only to the squares $(i,0)$, $0\le i\le n-1$, which are in $U$; so no edge of the cut ends at
$\mathbf a$. A square of the block has its lower neighbour in the block, or $\mathbf a$ if $j=0$. Its left neighbour is outside the
block only for $i=0$, its right neighbour only for $i=n-1$, its upper neighbour only for $j=R$. The vertex on the other side is then
a square of $D$, or $\mathbf b$; the latter happens on the left, on the right and at the top if $R=0$. This gives the three
families, and their members are different edges of $X$, also for $n=1$.

For $f=(i,R)$ with $0\le i\le n-1$ we have $i-R\ge-R$, $i+R\le n-1+R$, $R-R=0$ and $R+R=2R$, so $f+L_R\subset Q$. The ends in $U$ of
the left and right edges with $j=R$ are $(0,R)$ and $(n-1,R)$, which are of this form.
\steps{S31}
\end{proof}

\subsection{The theorem}\label{dua:sec-thm2}

\begin{theorem}[Decay forces order at the dual point]\label{thm:decayorder}
Let $N=5$, let $w\in\mathcal C$ be such that $w^*\in\mathcal C$, and let $(K_1^*,K_2^*)$ be the parameters of $w^*$. Let $G(n)$ be the free
two-point function for $w$, and let $\bar m_R^*$ be the magnetisation $\bar m_R$ for $w^*$. Then for all $n\ge1$ and $R\ge0$
\begin{equation}\label{dua:eq-finite}
-\log G(n)\ \le\ \frac{\sqrt5}2\,\bigl(K_1^*+\varphi^2K_2^*\bigr)\,\bigl[(n+2)\,\bar m_R^*+2R\bigr].
\end{equation}
Consequently
\begin{equation}\label{dua:eq-limit}
\mu(w)\ \le\ \frac{\sqrt5}2\,\bigl(K_1^*+\varphi^2K_2^*\bigr)\,m_0(w^*).
\end{equation}
\steps{S32, S33}
\end{theorem}

In particular, if the free two-point function of $w$ decays exponentially, then $\mu(w)>0$ and the dual model has $m_0(w^*)>0$. The
constant is that of the tension bound for five states, Proposition~\ref{prop:const5}: $\sqrt5/2=2\sin36^\circ\sin72^\circ$ combines the
prefactor $2\sin(\pi/N)$ of Theorem~\ref{thm:tension} with the largest value $\sin72^\circ$ of the weight function there, and
$\varphi^2=4\cos^236^\circ$ bounds the relative weight of the second harmonic in the
embedded Ising couplings. The hypothesis $w^*\in\mathcal C$ is a restriction; for the cosine model it holds exactly at $T\ge T_{\mathrm{sd}}$ (Proposition~\ref{shp:prop-dualclass}). For a
self-dual weight in $\mathcal C$ it holds trivially, and this is the case used in Section~\ref{dua:sec-selfdual}. A bound with a smaller constant is
in Theorem~\ref{thm:sharpdecay}.
\steps{S21, S33, S39}

The proof is a chain of four comparisons, listed in Table~\ref{dua:tab-chain}. The inputs are results of earlier
sections; the cut is chosen so that the last comparison is available at all but $2R$ of its edges. In the table, ``larger volume'' stands for
the monotonicity of the two states in the set of sites, Proposition~\ref{prop:ginibre}(e)--(g).

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
stage & what is compared & input\\
\midrule
from the plane to a box & $G(n)$ and the correlation in the box $B$ & larger volume\\
from the box to its dual & correlation in $B$ and $Z_{01}/Z_{00}$ & boundary duality\\
from the ratio to the cut & $\log(Z_{00}/Z_{01})$ and magnetisations on the cut & tension bound\\
from the cut to the centre & magnetisation at a deep square and $\bar m_R^*$ & larger volume\\
\bottomrule
\end{tabular}
\caption{The chain behind Theorem~\ref{thm:decayorder}. The first two stages concern the weight $w$ and its box, the last two the dual
weight $w^*$ on the squares.}\label{dua:tab-chain}
\end{table}

\begin{proof}
Put $C^*:=\frac{\sqrt5}2(K_1^*+\varphi^2K_2^*)$, and take $B$, $X$, $U$, $D$ as in Lemma~\ref{dua:lem-cut}.

\emph{From the plane to a box.} The box $B$ is a finite subset of $\Z^2$ that contains $x=0$ and $y=ne_1$, and $w\in\mathcal C$. Since the free expectations of
cosines increase with the set (Proposition~\ref{prop:ginibre}(e), (f)), $G(n)\ge\langle\cos(\theta_x-\theta_y)\rangle_B$.

\emph{From the box to its dual.} The weight $w\in\mathcal C$ has a positive dual, so by Proposition~\ref{prop:duality}
$\langle\cos(\theta_x-\theta_y)\rangle_B=Z_{01}/Z_{00}$, the partition functions being those of $X$ with the potential $\log w^*$ on every
edge. Together, $-\log G(n)\le\log Z_{00}-\log Z_{01}$.

\emph{From the ratio to the cut.} We apply Theorem~\ref{thm:tension} to $X$, with the vertex set split into $U$ and $D$, with
$\mathbf a$ as the pinned vertex of $U$ and $\mathbf b$ as that of $D$. The potential $\log w^*$ has its parameters in $\mathcal C$, so it
is monotone, and by Proposition~\ref{prop:const5}(a)
\[
\log Z_{00}-\log Z_{01}\ \le\ C^*\sum_{\text{cut edges}}\langle\cos\theta_f\rangle_{00},
\]
where $f$ is the end of the edge in $U$, which is a square, and $\langle\cdot\rangle_{00}$ is the state in which both sectors are pinned at
$0$.

\emph{From the cut to the centre of a box.} By Proposition~\ref{prop:duality}, $\langle\cos\theta_f\rangle_{00}$ is the magnetisation at $f$ in
the $0$-state of the set $Q$ for the weight $w^*\in\mathcal C$. By Proposition~\ref{prop:ginibre}(g) it is at most $\bar m_R^*$ for each
of the $n+2$ deep edges, where $f+L_R\subset Q$. For the $2R$ shallow edges we use that it is at most $1$. This
proves \eqref{dua:eq-finite}.

\emph{The limit.} Fix $R$, divide \eqref{dua:eq-finite} by $n$ and let $n\to\infty$. The terms $2\bar m_R^*/n$ and $2R/n$ vanish, and
$\mu(w)\le C^*\bar m_R^*$. This holds for every $R\ge0$, and the left side does not depend on $R$. Now let $R\to\infty$ and use
$\bar m_R^*\to m_0(w^*)$.
\steps{S32, S33}
\end{proof}

\subsection{No coexistence on an interval}\label{dua:sec-nocoex}

We now consider one model on its temperature axis. Fix $(K_1,K_2)\in\mathcal C$; for $\beta>0$ the couplings $\beta(K_1,K_2)$ are
again in $\mathcal C$, and a subscript or argument $\beta$ refers to them, as in $G_\beta(n)$ and $m_0(\beta)$. Both $G_\beta(n)$ and $m_0(\beta)$ are
non-decreasing in $\beta$. The free state and the $0$-state can differ at a transition; the point of this subsection is that they
have the same two-point functions at all but countably many $\beta$, and that this is enough to separate the region of exponential decay
from the region of positive magnetisation.

The \emph{pressure} is the logarithm of the partition function per site,
\[
P(\beta):=\lim_{R\to\infty}\frac{\log Z^{\mathrm f}_R(\beta)}{|L_R|},
\]
where $Z^{\mathrm f}_R(\beta)$ is the partition function of the free state on $L_R$ at the couplings $\beta(K_1,K_2)$. The limit exists and is the same for the $0$-state
(Lemma~\ref{dua:lem-pressure}). The reason for the proposition is short. The pressure is the integral of the bond energy, in either state, so the bond energies of the two states have the same
integral over every interval of $\beta$; both are monotone in $\beta$ and one is never larger than the other, so they are equal except where they jump. The rest of
the proof carries the equality from bonds to all pairs of sites.
\steps{S34, S35, S36, S37}

\begin{proposition}[No coexistence on an interval]\label{prop:nocoex}
Let $(K_1,K_2)\in\mathcal C$. The pressure $P(\beta)$ of the model with couplings $\beta(K_1,K_2)$ is differentiable at all but countably many
$\beta>0$. At each such $\beta$
\begin{equation}\label{dua:eq-equal}
\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}=\langle\cos(\theta_x-\theta_y)\rangle^0\quad\text{for all sites }x,y,\qquad\text{and}\qquad
G_\beta(n)\ge m_0(\beta)^2\quad\text{for every }n\ge0 .
\end{equation}
Consequently, if $G_{\beta_1}$ decays exponentially and $m_0(\beta_2)>0$, then $\beta_1\le\beta_2$.
\steps{S35, S37, S38}
\end{proposition}

This proposition is in substance known. That the two states agree on all functions $\cos(\theta_x-\theta_y)$ where the pressure is differentiable is a consequence of a theorem
of Pfister on translation-invariant equilibrium states of ferromagnetic abelian lattice systems \cite[Corollary~4.3]{Pfi82}. (The states themselves can differ: the free state is invariant under a common rotation of all spins, and the $0$-state is not if $m_0>0$.) We include a
self-contained proof in the form we use. The method of comparing bond energies goes back to Lebowitz \cite{Leb77} for the Ising model,
and for the Potts model the argument that exponential decay at one temperature excludes order at a higher one is in
\cite[Section~V.5]{LMR86}. The argument has four stages, listed in Table~\ref{dua:tab-nocoex}. The last three have
counterparts in \cite{Pfi82}: the comparison of bond energies in the proof of Corollary~4.3, the passage from two charges to their sum in
Corollary~3.7, which rests on a two-copy inequality proved by the method of Ginibre \cite{Gin70} (Lemma~3.4 there), and the propagation to a
whole group of charges in Proposition~4.2.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
stage & purpose\\
\midrule
pressure and bond energies & both states have the same integrated bond energy\\
regular points & hence the same bond correlations, except at countably many $\beta$\\
from two charges to their sum & equality for two cosines passes to the cosine of the sum\\
along a path & hence equality for the difference of any two spins\\
\bottomrule
\end{tabular}
\caption{The four stages of the proof that the free state and the $0$-state have equal two-point
functions.}\label{dua:tab-nocoex}
\end{table}

\paragraph{The pressure and the bond energies.}
For a bond $b=\{x,y\}$ let $h_b:=K_1\cos(\theta_x-\theta_y)+K_2\cos2(\theta_x-\theta_y)$, and let $b_1:=\{0,e_1\}$, $b_2:=\{0,e_2\}$. For $\beta>0$ put
\[
e^{\mathrm f}(\beta):=\langle h_{b_1}+h_{b_2}\rangle^{\mathrm f},\qquad e^0(\beta):=\langle h_{b_1}+h_{b_2}\rangle^0
\]
at the couplings $\beta(K_1,K_2)$. The pressure can be computed with either boundary condition, and it is the integral of the bond energy of either state. At a point where it is differentiable its derivative is the bond energy of both states; the one-sided derivatives at the other points are in Lemma~\ref{dua:lem-onesided}.

\begin{lemma}[Pressure and bond energies]\label{dua:lem-pressure}
Let $(K_1,K_2)\in\mathcal C$, and for $\beta\ge0$ let $Z^{\mathrm f}_R(\beta)$ and $Z^0_R(\beta)$ be the partition functions of the free state and of the
$0$-state on $L_R$ at couplings $\beta(K_1,K_2)$. Then
\[
P(\beta):=\lim_{R\to\infty}\frac{\log Z^{\mathrm f}_R(\beta)}{|L_R|}=\lim_{R\to\infty}\frac{\log Z^0_R(\beta)}{|L_R|}
\]
exists, is finite and convex, and
\begin{equation}\label{dua:eq-pressure}
P(\beta)=\log5+\int_0^\beta e^{\mathrm f}(s)\,ds=\log5+\int_0^\beta e^0(s)\,ds .
\end{equation}
\steps{S34}
\end{lemma}

The proof is a standard comparison of bulk and boundary; it is in Appendix~\ref{dua:app-pressure}.

\paragraph{Regular points.}
We call $\beta>0$ \emph{regular} if $P$ is differentiable at $\beta$.

\begin{lemma}[Equal bond correlations at regular points]\label{dua:lem-regular}
Let $(K_1,K_2)\in\mathcal C$. All but countably many $\beta>0$ are regular. If $\beta$ is regular, then
$\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}=\langle\cos(\theta_x-\theta_y)\rangle^0$ for every bond $\{x,y\}$, at couplings $\beta(K_1,K_2)$.
\steps{S35}
\end{lemma}

The two bond energies are monotone functions of $\beta$ with the same integral, so they can differ only at a common jump. At a point without a
jump the sum of several non-negative differences is zero, and each of them vanishes.

\begin{proof}
By Proposition~\ref{prop:ginibre}(f), $e^{\mathrm f}$ and $e^0$ are non-decreasing in $\beta$, and $e^{\mathrm f}\le e^0$. By \eqref{dua:eq-pressure} their integrals over
every interval agree, so $e^{\mathrm f}=e^0$ for almost every $\beta$, in particular on a dense set. Hence the one-sided limits agree:
$e^{\mathrm f}(\beta-)=e^0(\beta-)=:e_-$ and $e^{\mathrm f}(\beta+)=e^0(\beta+)=:e_+$. By \eqref{dua:eq-pressure} the left derivative of $P$ at $\beta$ is $e_-$
and the right derivative is $e_+$. So $P$ is differentiable at $\beta$ if and only if the monotone function $e^{\mathrm f}$ does not jump there, and a
monotone function jumps at most countably often.

By monotonicity $e_-\le e^{\mathrm f}(\beta)\le e^0(\beta)\le e_+$. At a regular $\beta$ all four numbers are equal, and therefore
\begin{align*}
0=e^0(\beta)-e^{\mathrm f}(\beta)=\sum_{i=1,2}\Bigl\{&K_1\bigl[\langle\cos(\theta_0-\theta_{e_i})\rangle^0-\langle\cos(\theta_0-\theta_{e_i})\rangle^{\mathrm f}\bigr]\\
&+K_2\bigl[\langle\cos2(\theta_0-\theta_{e_i})\rangle^0-\langle\cos2(\theta_0-\theta_{e_i})\rangle^{\mathrm f}\bigr]\Bigr\}.
\end{align*}
Each square bracket is non-negative (Proposition~\ref{prop:ginibre}(f)), and $K_1>0$, $K_2\ge0$. So the first bracket vanishes for $i=1,2$. Every bond is a
translate of $b_1$ or $b_2$, and both states are translation invariant.
\steps{S35}
\end{proof}

The proof just given also identifies the two one-sided derivatives of the pressure at a point that need not be regular. We write $P'_-$ and $P'_+$ for the left and the right
derivative; both exist at every $\beta>0$, because $P$ is convex.

\begin{lemma}[One-sided derivatives of the pressure]\label{dua:lem-onesided}
Let $(K_1,K_2)\in\mathcal C$. As functions of $\beta>0$, $e^{\mathrm f}$ is left-continuous, and $e^0$ and $m_0$ are right-continuous. For every $\beta>0$
\[
P'_-(\beta)=e^{\mathrm f}(\beta),\qquad P'_+(\beta)=e^0(\beta),
\]
and, with the expectations at the couplings $\beta(K_1,K_2)$,
\begin{equation}\label{dua:eq-jump}
P'_+(\beta)-P'_-(\beta)=2\sum_{j=1,2}K_j\Bigl[\langle\cos j(\theta_0-\theta_{e_1})\rangle^0-\langle\cos j(\theta_0-\theta_{e_1})\rangle^{\mathrm f}\Bigr]\ \ge\ 0 .
\end{equation}
\end{lemma}

In part this is known. The models of the class $\mathcal C$ belong to the ferromagnetic abelian lattice systems of Pfister~\cite[Section~2]{Pfi82}, whose spins take values in the circle or in $p$ equally spaced points of it and whose interaction consists of finitely many terms $-J(m)\cos(m\cdot\theta)$ of finite range, $J(m)>0$, and their translates.
For these systems the expectations of the interaction terms are, at every $\beta$, continuous from the left in the free state and from the right in the $0$-state \cite[eqs.~(4.23) and~(4.24)]{Pfi82}; the continuity from the right in the $0$-state is shown there for every $\cos(m\cdot\theta)$, and so for $m_0$, in \cite[Proposition~4.1(c)]{Pfi82}.
Pfister also notes that $\beta$ is regular if and only if the expectations of the interaction terms in the $0$-state are continuous at $\beta$, and if and only if they agree with those in the free state. For the random-cluster model the formula for the jump of the derivative is eq.~(4.77) of Grimmett~\cite{Gri06}, in the proof of his Theorem~(4.63).

\begin{proof}
(1) For $R\ge1$ let $e^{\mathrm f}_R(\beta)$ and $e^0_R(\beta)$ be the expectations of $h_{b_1}+h_{b_2}$ in the free state and in the $0$-state on $L_R$ at the couplings $\beta(K_1,K_2)$. They are
quotients of finite sums of exponentials, hence continuous in $\beta$, and so is $\bar m_R$.
(2) By Proposition~\ref{prop:ginibre}(e) all three are non-decreasing in $\beta$; $e^{\mathrm f}_R$ is non-decreasing in $R$, and $e^0_R$ and $\bar m_R$ are non-increasing in $R$. By part (f) of that
proposition $e^{\mathrm f}=\sup_Re^{\mathrm f}_R$ and $e^0=\inf_Re^0_R$, and $m_0=\inf_R\bar m_R$.
(3) Let $\beta_0>0$ and $\varepsilon>0$, and choose $R$ with $e^{\mathrm f}_R(\beta_0)>e^{\mathrm f}(\beta_0)-\varepsilon$. For $\beta<\beta_0$ close to $\beta_0$ we have
$e^{\mathrm f}(\beta_0)\ge e^{\mathrm f}(\beta)\ge e^{\mathrm f}_R(\beta)>e^{\mathrm f}(\beta_0)-\varepsilon$, by monotonicity in $\beta$, by (2), and by continuity of $e^{\mathrm f}_R$. So $e^{\mathrm f}$ is left-continuous.
(4) In the same way, with the infimum in the place of the supremum and $\beta>\beta_0$, $e^0$ and $m_0$ are right-continuous.
(5) By the proof of Lemma~\ref{dua:lem-regular} the left derivative of $P$ at $\beta$ is the left limit $e^{\mathrm f}(\beta-)$ and the right derivative is the right limit $e^0(\beta+)$. By (3) and (4) these
are $e^{\mathrm f}(\beta)$ and $e^0(\beta)$.
(6) By the invariance of both states under the quarter turn and under translations, Proposition~\ref{prop:ginibre}(f), the bonds $b_1$ and $b_2$ contribute equally to $e^0(\beta)-e^{\mathrm f}(\beta)$. This gives \eqref{dua:eq-jump};
the square brackets are non-negative by the same part.
\end{proof}

\paragraph{From two charges to their sum.}
A \emph{charge} is a function $m:\Z^2\to\Z$ of finite support, and $C_m:=\cos\bigl(\sum_xm(x)\theta_x\bigr)$. The next lemma is
\cite[Corollary~3.7]{Pfi82}, for the free state in the place of a general equilibrium state; we include a proof in the form we use. It
propagates equality of the expectations in the two states from two observables to their ``product''.

\begin{lemma}[From two charges to their sum]\label{dua:lem-charges}
Fix couplings in $\mathcal C$. Let $m,n$ be charges of finite support with $\langle C_m\rangle^0=\langle C_m\rangle^{\mathrm f}$ and
$\langle C_n\rangle^0=\langle C_n\rangle^{\mathrm f}>0$. Then $\langle C_{m+n}\rangle^0=\langle C_{m+n}\rangle^{\mathrm f}$ and
$\langle C_{m-n}\rangle^0=\langle C_{m-n}\rangle^{\mathrm f}$.
\steps{S36}
\end{lemma}

The proof uses the two-copy inequality of Proposition~\ref{prop:ginibre}(d). It contains an exponential factor with a real
parameter $\lambda$ of \emph{either} sign. At $\lambda=0$ the inequality is an equality by hypothesis, so its derivative at $\lambda=0$ must vanish.

\begin{proof}
On $L_R$, with $R$ large, let $\theta$ have the law $\langle\cdot\rangle^0_{L_R}$ and let $\theta'$ have the law
$\langle\cdot\rangle^{\mathrm f}_{L_R}$, independently. The interaction of the $0$-state contains all the terms of the free state and more. So the
two-copy inequality of Proposition~\ref{prop:ginibre}(d) applies and says that
\[
\E_R\Bigl[\bigl(C_m(\theta)-C_m(\theta')\bigr)\exp\bigl(\lambda\,C_n(\theta)C_n(\theta')\bigr)\Bigr]\ge0\qquad\text{for all real }\lambda .
\]
For fixed $\lambda$ the function in the bracket is a finite sum of products of a function of finitely many $\theta_x$ and a function of finitely many
$\theta'_x$. Hence the inequality persists as $R\to\infty$, with $\E$ the expectation in the product of $\langle\cdot\rangle^0$ and
$\langle\cdot\rangle^{\mathrm f}$. By hypothesis $\E[C_m(\theta)-C_m(\theta')]=0$, so expanding the exponential gives
\[
0\le\lambda\,\E\bigl[(C_m(\theta)-C_m(\theta'))\,C_n(\theta)C_n(\theta')\bigr]+O(\lambda^2)\qquad(\lambda\to0).
\]
Dividing by $\lambda>0$ and by $\lambda<0$ and letting $\lambda\to0$ we see that the expectation is $0$, that is
\[
\langle C_mC_n\rangle^0\,\langle C_n\rangle^{\mathrm f}=\langle C_n\rangle^0\,\langle C_mC_n\rangle^{\mathrm f} .
\]
As $\langle C_n\rangle^0=\langle C_n\rangle^{\mathrm f}>0$, it follows that $\langle C_mC_n\rangle^0=\langle C_mC_n\rangle^{\mathrm f}$. Since
$C_mC_n=\frac12(C_{m+n}+C_{m-n})$, the differences $\langle C_{m+n}\rangle^0-\langle C_{m+n}\rangle^{\mathrm f}$ and
$\langle C_{m-n}\rangle^0-\langle C_{m-n}\rangle^{\mathrm f}$ have sum $0$. Both are non-negative by Proposition~\ref{prop:ginibre}(f), so both vanish.
\steps{S36}
\end{proof}

\paragraph{Along a path.}
The difference of two spins is a sum of differences along bonds, and we can add one bond at a time.

\begin{lemma}[Equal two-point functions at regular points]\label{dua:lem-twopoint}
Let $(K_1,K_2)\in\mathcal C$ and let $\beta$ be regular. At couplings $\beta(K_1,K_2)$,
$\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}=\langle\cos(\theta_x-\theta_y)\rangle^0$ for all sites $x,y$.
\steps{S37}
\end{lemma}

\begin{proof}
Let $x=z_0,z_1,\dots,z_l=y$ be a nearest-neighbour path, and let $\delta_z$ be the charge $1$ at $z$. Put
$\chi_j:=\delta_{z_0}-\delta_{z_j}$. For $j=0$ the function $C_{\chi_0}$ is $1$ and has the same expectation in both states. Suppose that
$\langle C_{\chi_j}\rangle^0=\langle C_{\chi_j}\rangle^{\mathrm f}$. The charge $n_j:=\delta_{z_j}-\delta_{z_{j+1}}$ is that of a bond, so
$\langle C_{n_j}\rangle^0=\langle C_{n_j}\rangle^{\mathrm f}$ by Lemma~\ref{dua:lem-regular}, and this number is positive by
Proposition~\ref{prop:ginibre}(h). As $\chi_{j+1}=\chi_j+n_j$, Lemma~\ref{dua:lem-charges} gives
$\langle C_{\chi_{j+1}}\rangle^0=\langle C_{\chi_{j+1}}\rangle^{\mathrm f}$. After $l$ steps we reach $\theta_x-\theta_y$.
\steps{S37}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nocoex}]
The statement on differentiability is in Lemma~\ref{dua:lem-regular}, and the first half of \eqref{dua:eq-equal} is
Lemma~\ref{dua:lem-twopoint}. For the second half let $\beta$ be regular. Then $G_\beta(n)=\langle\cos(\theta_0-\theta_{ne_1})\rangle^0$, and this tends to
$m_0(\beta)^2$ as $n\to\infty$, by Proposition~\ref{prop:ginibre}(j). Moreover $G_\beta(n)$ is non-increasing in $n$, by part (i) of that proposition. So each
$G_\beta(n)$ is at least the limit.

For the consequence suppose that $\beta_1>\beta_2$. There is a regular $\beta$ in $(\beta_2,\beta_1)$. By Proposition~\ref{prop:ginibre}(g) we have
$m_0(\beta)\ge m_0(\beta_2)>0$ and
\[
G_{\beta_1}(n)\ge G_\beta(n)\ge m_0(\beta)^2>0\qquad\text{for all }n.
\]
So $G_{\beta_1}$ does not tend to $0$, and in particular does not decay exponentially.
\steps{S38}
\end{proof}
\space%
\section{The self-dual points}\label{dua:sec-selfdual}

At a self-dual point the two weights $w$ and $w^*$ of Theorem~\ref{thm:decayorder} coincide, and the theorem becomes a statement about one model at one
temperature: exponential decay of the free two-point function implies a positive magnetisation. This section draws the consequences, first
for every weight on the self-dual segment and then for the five-state cosine model. The one idea is to combine this statement with
monotonicity in the temperature and with Proposition~\ref{prop:nocoex}. The result is that there is no exponential decay
anywhere below the self-dual temperature, and an alternative at the self-dual temperature itself, where exponential decay would force a first-order transition. What remains out of reach is to decide
which side of the alternative holds: the inequality bounds the decay rate by the magnetisation, and by itself it allows both to be
positive and allows the decay rate to vanish.

We move along rays. If $w$ has the parameters $(K_1,K_2)$, the ray through $w$ is the family of couplings $\beta(K_1,K_2)$, $\beta>0$; the
point $\beta=1$ is $w$ itself, and $\beta$ is an inverse temperature. We write $G_\beta$, $\mu(\beta)$ and $m_0(\beta)$ as in
Section~\ref{dua:sec-nocoex}. We recall from Proposition~\ref{prop:ginibre}(g)--(i) that $G_\beta(n)>0$ and $m_0(\beta)$ are
non-decreasing in $\beta$, that $\mu(\beta)$ is non-increasing, and that $G_\beta$ decays exponentially if and only if $\mu(\beta)>0$.
\steps{S7, S8, S65}

\subsection{The alternative, and what lies below the self-dual temperature}\label{dua:sec-ray}

\begin{lemma}[The alternative at a self-dual point]\label{dua:lem-alternative}
Let $w\in\mathcal C$ be self-dual, with parameters $(K_1,K_2)$. On the ray $\beta(K_1,K_2)$, $\beta>0$,
\begin{equation}\label{dua:eq-selfbound}
\mu(1)\le\frac{\sqrt5}2\,(K_1+\varphi^2K_2)\,m_0(1),
\end{equation}
and exactly one of the following holds:
\begin{itemize}
\item[(a)] $G_1$ decays exponentially and $m_0(1)>0$; then $G_\beta$ decays exponentially for every $\beta\le1$, and $m_0(\beta)>0$ for every
$\beta\ge1$;
\item[(b)] $G_1$ does not decay exponentially, that is, $\mu(1)=0$.
\end{itemize}
\steps{S39, S65}
\end{lemma}

\begin{proof}
The inequality is \eqref{dua:eq-limit} with $w^*=w$. Suppose that $G_1$ decays exponentially, $G_1(n)\le Ae^{-cn}$ with $c>0$. Then
$-\frac1n\log G_1(n)\ge c-\frac1n\log A$, so $\mu(1)\ge c>0$, and \eqref{dua:eq-selfbound} gives $m_0(1)>0$. By monotonicity in $\beta$,
$G_\beta(n)\le G_1(n)$ for $\beta\le1$ and $m_0(\beta)\ge m_0(1)$ for $\beta\ge1$. This is (a). The two cases exclude each other, and if
$G_1$ does not decay exponentially, then $\mu(1)=0$ by Proposition~\ref{prop:ginibre}(i).
\steps{S39, S65}
\end{proof}

For $\beta>1$ no alternative is left. If the magnetisation vanishes at the self-dual point, the inequality \eqref{dua:eq-selfbound} excludes a
positive decay rate there, hence also at larger $\beta$. If it does not vanish, the two-point function is bounded below at larger $\beta$ by
Proposition~\ref{prop:nocoex}. In both cases the decay is not exponential.

\begin{lemma}[No exponential decay beyond a self-dual point]\label{dua:lem-beyond}
Let $w\in\mathcal C$ be self-dual, with parameters $(K_1,K_2)$, and let $\beta>1$. Then $\frac1n\log G_\beta(n)\to0$, that is $\mu(\beta)=0$, and
$\frac1n\log\langle\cos(\theta_0-\theta_{ne_1})\rangle^0\to0$ at the couplings $\beta(K_1,K_2)$.
\steps{S40}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:ginibre}(h), (i) the numbers $-\frac1n\log G_\beta(n)$ are non-negative and converge to $\mu(\beta)$. So the first statement is $\mu(\beta)=0$.

If $m_0(1)=0$, then $\mu(1)\le0$ by \eqref{dua:eq-selfbound}, and $\mu(\beta)\le\mu(1)$ because $\mu$ is non-increasing. So $\mu(\beta)=0$.

If $m_0(1)>0$, take a $\beta'\in(1,\beta)$ at which the pressure is differentiable. By monotonicity in $\beta$ and Proposition~\ref{prop:nocoex}
\[
G_\beta(n)\ge G_{\beta'}(n)\ge m_0(\beta')^2\ge m_0(1)^2>0\qquad\text{for all }n,
\]
so $-\frac1n\log G_\beta(n)\le-\frac2n\log m_0(1)\to0$, and $\mu(\beta)=0$.

The two-point function of the $0$-state lies between $G_\beta(n)$ and $1$ (Proposition~\ref{prop:ginibre}(f)), which gives the last statement.
\steps{S40, S65}
\end{proof}

In case (a) of Lemma~\ref{dua:lem-alternative} the transition at the self-dual point is of first order, in the sense that the derivative of the pressure along the ray jumps there; and the ray then has no other
transition between exponential decay and order.

\begin{corollary}[First-order transition under exponential decay]\label{cor:firstorder}
Let $w\in\mathcal C$ be self-dual, with parameters $(K_1,K_2)$, and suppose that $G_1$ decays exponentially. Then on the ray $\beta(K_1,K_2)$, $\beta>0$:
\begin{itemize}
\item[(i)] the pressure is not differentiable at $\beta=1$, and
\[
P'_-(1)=e^{\mathrm f}(1)\ <\ e^0(1)=P'_+(1),
\]
where the difference is given by \eqref{dua:eq-jump};
\item[(ii)] for every $\beta<1$, $G_\beta$ decays exponentially and $m_0(\beta)=0$;
\item[(iii)] for every $\beta>1$, $m_0(\beta)\ge m_0(1)>0$ and $G_\beta(n)\ge m_0(1)^2$ for all $n\ge0$.
\end{itemize}
In particular $m_0$ jumps at $\beta=1$, from $0$ to $m_0(1)=\lim_{\beta\downarrow1}m_0(\beta)>0$. Equivalently to \textup{(i)}: if the pressure is differentiable at the self-dual point of a ray, then $G_1$ does not decay exponentially, that is, $\mu(1)=0$.
\end{corollary}

\begin{proof}
(1) By Lemma~\ref{dua:lem-alternative} we are in its case (a), so $m_0(1)>0$; and $\mu(1)>0$.
(2) By Proposition~\ref{prop:ginibre}(i) $G_1(n)\le e^{-\mu(1)n}$, so $G_1(n)\to0$.
(3) If the pressure were differentiable at $\beta=1$, then $G_1(n)\ge m_0(1)^2>0$ for every $n$ by \eqref{dua:eq-equal}, against (2). So it is not differentiable there.
(4) The pressure is convex (Lemma~\ref{dua:lem-pressure}). So both one-sided derivatives exist, $P'_-(1)\le P'_+(1)$, and by (3) they are different. Their values are those of Lemma~\ref{dua:lem-onesided}. This is (i).
(5) Let $\beta<1$. By Lemma~\ref{dua:lem-alternative}(a) $G_\beta$ decays exponentially. If $m_0(\beta)$ were positive, the last statement of Proposition~\ref{prop:nocoex}, with $\beta_1=1$ and $\beta_2=\beta$, would give $1\le\beta$. So
$m_0(\beta)=0$, which is (ii).
(6) Let $\beta>1$. Then $m_0(\beta)\ge m_0(1)>0$ by Proposition~\ref{prop:ginibre}(g). There is a $\beta'\in(1,\beta)$ at which the pressure is differentiable, and
$G_\beta(n)\ge G_{\beta'}(n)\ge m_0(\beta')^2\ge m_0(1)^2$ by Propositions~\ref{prop:ginibre}(g) and~\ref{prop:nocoex}. This is (iii).
(7) The value of the limit from the right is the right-continuity of $m_0$ in Lemma~\ref{dua:lem-onesided}. The last statement is the contraposition of the implication from exponential decay to non-differentiability in (i), with Lemma~\ref{dua:lem-alternative}.
\end{proof}

In (ii) the decay is exponential in every direction: $G_\beta(z)\le e^{-\mu(\beta)\|z\|_\infty}$ for all $z\in\Z^2$, with $\mu(\beta)>0$, by Proposition~\ref{prop:directions}(d). The lower bound in (iii) also holds in every direction, $G_\beta(z)\ge m_0(1)^2$ for all $z\in\Z^2$: with $\beta'$ as in step (6), $G_\beta(z)\ge G_{\beta'}(z)=\langle\cos(\theta_0-\theta_z)\rangle^0_{\beta'}\ge m_0(\beta')^2\ge m_0(1)^2$ by Proposition~\ref{prop:ginibre}(f), eq.~\eqref{dua:eq-equal}, Proposition~\ref{prop:directions}(e) and Proposition~\ref{prop:ginibre}(g).

For the cosine model, where $K_1=K_{\mathrm{sd}}$ and $K_2=0$, the jump in (i) is
\[
P'_+(1)-P'_-(1)=2K_{\mathrm{sd}}\bigl[\langle\cos(\theta_0-\theta_{e_1})\rangle^0-G_1(1)\bigr]>0 ,
\]
so the energy per site, $-2\langle\cos(\theta_0-\theta_{e_1})\rangle$ in either state, is discontinuous as a function of the temperature at $T_{\mathrm{sd}}$. We do not show the converse of the corollary, that a jump of the derivative implies exponential decay of $G_1$.
For the Potts model on $\Z^2$ both directions are known: at the self-dual point exponential decay in the free state, percolation in the wired random-cluster state and the difference of the free and the wired state are equivalent
\cite[Theorem~3]{DST17}, and the last of these is equivalent to a jump of the derivative of the pressure \cite[Theorem~(4.63)]{Gri06}. The argument by which exponential decay for all $\beta$ below some value excludes order there is, for the Potts model, in \cite[Section~V.5]{LMR86}. For the
other models of the self-dual segment we have not found the corollary in the works cited here.

\paragraph{The jump as one expectation in the free state.} At a self-dual point duality gives more than Corollary~\ref{cor:firstorder}. The one-bond laws of the free state and of the $0$-state differ by a multiple of one fixed function, and the
multiple, hence also the jump of the derivative of the pressure, is an expectation in the free state alone. Let $w\in\mathcal C$ be self-dual, with parameters $(K_1,K_2)$ and $x_i=w(i)$. For $j\in\Z_5$ let $\pi^{\mathrm f}_j$ and $\pi^0_j$ be the probabilities of
$k_{e_1}-k_0=j$ for the spins $k_0,k_{e_1}$ at the sites $0$ and $e_1$, in the free state and in the $0$-state at $\beta=1$. Both are even in $j$, because the expectations of sines vanish (Proposition~\ref{prop:ginibre}(f)). Put
\begin{equation}\label{dua:eq-eta}
\eta(0):=1,\qquad \eta(\pm1)=\eta(\pm2):=-\frac\varphi2,\qquad
\mathcal E:=\sum_{j\in\Z_5}\pi^{\mathrm f}_j\,\frac{\eta(j)}{w(j)}=\pi^{\mathrm f}_0-\varphi\Bigl(\frac{\pi^{\mathrm f}_1}{x_1}+\frac{\pi^{\mathrm f}_2}{x_2}\Bigr).
\end{equation}

\begin{proposition}[One-bond laws at a self-dual point]\label{prop:onebond}
Let $w\in\mathcal C$ be self-dual. With the notation just introduced:
\begin{itemize}
\item[(i)] for every even real function $g$ on $\Z_5$, with $\widehat g(j):=\sum_{k\in\Z_5}g(k)\cos(2\pi jk/5)$,
\[
\sum_{j\in\Z_5}\pi^{\mathrm f}_j\,\frac{g(j)}{w(j)}=\frac1{\sqrt5}\sum_{j\in\Z_5}\pi^0_j\,\frac{\widehat g(j)}{w(j)};
\]
\item[(ii)] $\pi^0_j-\pi^{\mathrm f}_j=c\,w(j)\,\eta(j)$ for all $j\in\Z_5$, where $\displaystyle c=\pi^0_0-\pi^{\mathrm f}_0=-\frac{2}{1+\varphi^2}\,\mathcal E$;
\item[(iii)] $c\ge0$, and on the ray $\beta(K_1,K_2)$
\[
P'_+(1)-P'_-(1)=2\varphi\,c\,\Bigl(x_1\log\frac1{x_1}+x_2\log\frac1{x_2}\Bigr).
\]
\end{itemize}
\end{proposition}

\begin{proof}
(1) \emph{A finite box.} Let $l\ge1$ and take the box $B$ of \eqref{dua:eq-box} with $n=1$, $R=l$, $H=2l+1$. Its squares are $Q=\{-l,\dots,l\}\times\{0,\dots,2l\}=(0,l)+L_l$. Let $e$ be the edge from $(1,l)$ to $(1,l+1)$. The square on its left is
$(0,l)$ and the one on its right is $(1,l)$. For an even function $g$ let $Z[g]$ be the sum over the spins on $B$ of the product of the weights $w$ of all edges other than $e$ and of the factor $g$ at the edge $e$. Fourier
inversion \eqref{dua:eq-inversion} holds for every even function, of any sign. So the computation in the proof of Lemma~\ref{dua:lem-flows} gives $Z[g]=5^{|V(B)|-|E(B)|}\sum_{k\in F(0)}\widehat g(k_e)\prod_{e'\ne e}\widehat w(k_{e'})$, and by
Lemma~\ref{dua:lem-gradients} the $k\in F(0)$ are the gradients of the functions $\psi$ on the squares, with the value $0$ on both sectors. By self-duality and \eqref{dua:eq-selfdual} we have $\widehat w=\widehat w(0)\,w$ with $\widehat w(0)=1+2/\varphi=\sqrt5$. We divide $Z[g]$ by $Z[w]$ and
use the last statement of Proposition~\ref{prop:duality}, with $w^*=w$. With $k$ for the spins on $B$ and $\psi$ for those on $Q$ this gives
\[
\Bigl\langle\frac gw\bigl(k_{(1,l+1)}-k_{(1,l)}\bigr)\Bigr\rangle_B=\frac1{\sqrt5}\Bigl\langle\frac{\widehat g}w\bigl(\psi_{(0,l)}-\psi_{(1,l)}\bigr)\Bigr\rangle^0_Q .
\]

(2) \emph{The limit $l\to\infty$.} An even function on $\Z_5$ is a linear combination of $1$, $\cos\theta$ and $\cos2\theta$. On the right side $Q$ is a translate of $L_l$, and the limit is the right side of (i) by the definition of the $0$-state. On the left side
$L_l\subset B-(1,l)\subset L_{l+1}$, and by Proposition~\ref{prop:ginibre}(e) the expectations of the two cosines in $B-(1,l)$ lie between those in $L_l$ and in $L_{l+1}$. So they converge to those of the free state, at the bond $\{0,e_2\}$, and by the quarter turn (Proposition~\ref{prop:ginibre}(f)) also at $\{0,e_1\}$. This is (i).

(3) \emph{The transform.} On the three-dimensional space of even real functions on $\Z_5$ put $(g,g'):=\sum_{j\in\Z_5}g(j)g'(j)$ and $Fg:=\widehat g/\sqrt5$. The map $F$ is symmetric, and $F^2=1$ by \eqref{dua:eq-inversion}. We have $Fw=w$ by (1). For the even function $v$ with the values $0,1,-1$ at $0,1,2$ we have
$Fv=v$, by the last equation of \eqref{dua:eq-golden}. Finally $\widehat\eta(0)=1-2\varphi=-\sqrt5$ and $\widehat\eta(1)=\widehat\eta(2)=1+\varphi/2=\sqrt5\,\varphi/2$, so $F\eta=-\eta$. As $w$ and $v$ are linearly independent, the eigenspace of $F$ for $-1$ is spanned by
$\eta$, and $(w,\eta)=0$ because $F$ is symmetric.

(4) \emph{The difference of the two laws.} Put $a^{\mathrm f}:=\pi^{\mathrm f}/w$ and $a^0:=\pi^0/w$. By (i), $(a^{\mathrm f},g)=(a^0,Fg)=(Fa^0,g)$ for every even $g$, so $a^{\mathrm f}=Fa^0$ and $a^0=Fa^{\mathrm f}$. Hence $F(a^0-a^{\mathrm f})=-(a^0-a^{\mathrm f})$, and $a^0-a^{\mathrm f}=c\,\eta$ by (3); at $j=0$ this
reads $c=\pi^0_0-\pi^{\mathrm f}_0$. Moreover $(a^{\mathrm f},\eta)=\mathcal E$ and $(a^0,\eta)=(a^{\mathrm f},F\eta)=-\mathcal E$. With $(\eta,\eta)=1+\varphi^2$ we get $c\,(1+\varphi^2)=-2\mathcal E$. This is (ii).

(5) \emph{The jump.} For $i=1,2$ put $\Delta_i:=\langle\cos i(\theta_0-\theta_{e_1})\rangle^0-\langle\cos i(\theta_0-\theta_{e_1})\rangle^{\mathrm f}$. As $(w,\eta)=0$, (ii) gives $\Delta_i=-c\sum_jw(j)\eta(j)\bigl(1-\cos(2\pi ij/5)\bigr)$, that is, with $p,r$ from \eqref{ten:eq-pr},
\[
\Delta_1=c\,\varphi\,(p\,x_1+r\,x_2),\qquad \Delta_2=c\,\varphi\,(r\,x_1+p\,x_2).
\]
Since $\Delta_1\ge0$ by Proposition~\ref{prop:ginibre}(f), and $p,r,x_1,x_2>0$, we have $c\ge0$. By \eqref{dua:eq-jump} the jump is $2(K_1\Delta_1+K_2\Delta_2)=2\varphi c\,[x_1(pK_1+rK_2)+x_2(rK_1+pK_2)]$, and $pK_1+rK_2=-\log x_1$, $rK_1+pK_2=-\log x_2$ (proof of Lemma~\ref{ten:lem-potentials}).
\end{proof}

\begin{corollary}[A one-bond criterion]\label{cor:onebond}
Let $w\in\mathcal C$ be self-dual. Then $\mathcal E\le0$, and $\mathcal E=0$ if and only if the pressure on the ray through $w$ is differentiable at $\beta=1$. If $\mathcal E=0$, then $\mu(1)=0$; equivalently, if $G_1$ decays exponentially, then $\mathcal E<0$.
\end{corollary}

\begin{proof}
By (ii) and (iii) of the proposition $\mathcal E=-\frac12(1+\varphi^2)\,c\le0$. Since $x_1+x_2=1/\varphi<1$, both $x_i$ lie in $(0,1)$, and the factor of $c$ in (iii) is positive. So $\mathcal E=0$ if and only if $P'_-(1)=P'_+(1)$. The last statement is that of Corollary~\ref{cor:firstorder}.
\end{proof}

At the Potts end of the segment, where $x_1=x_2$, (ii) reduces to $\pi^0_0+\pi^{\mathrm f}_0=1+1/\sqrt5$. This is known: it is the mean of the energies on the two sides of the transition in Potts~\cite[eq.~(6)]{Pot52}, and it corresponds to the duality of the edge densities of the random-cluster model~\cite[eq.~(6.57)]{Gri06}.
That the transformation $F$ has the eigenvalues $\pm1$, for five states with $+1$ twice, is in Cardy~\cite[Section~2]{Car80}. For the other weights of the segment we have not found the identities (i)--(iii) in the works cited here.

\begin{remark}\label{rem:onebond}
We do not show that $\mathcal E<0$, nor that $\mathcal E=0$, for the cosine model at $T_{\mathrm{sd}}$. The corollary also does not give the converse of Corollary~\ref{cor:firstorder}: we do not show that $\mathcal E<0$ implies exponential decay of $G_1$.
\end{remark}

\subsection{The self-dual segment from Potts to cosine}\label{dua:sec-segmentthm}

Together with the description of the self-dual weights in Section~\ref{dua:sec-selfdualweights}, the two lemmas give a statement for a
whole segment of models, of which the cosine model is one end.

\begin{theorem}[The self-dual segment]\label{thm:segment}
The self-dual weights in $\mathcal C$ are exactly those with
\[
x_1+x_2=\frac1\varphi,\qquad\frac1{2\varphi}\le x_1\le e^{-K_{\mathrm{sd}}(1-\cos72^\circ)},\qquad x_i=w(i).
\]
The lower end is the five-state Potts weight at its self-dual point, the upper end is the cosine weight at $T_{\mathrm{sd}}$, and the
Fateev--Zamolodchikov weight $x_1=\sin(\pi/20)/\sin(3\pi/20)$ is an interior point. For each of these weights, with parameters $(K_1,K_2)$:
\begin{itemize}
\item[(i)] $\displaystyle\mu\le\frac{\sqrt5}2\,(K_1+\varphi^2K_2)\,m_0$;
\item[(ii)] on the ray $\beta(K_1,K_2)$, $\beta>0$, whose only self-dual point is $\beta=1$, either \textup{(a)} $G_1$ decays exponentially and
$m_0(1)>0$, and then $G_\beta$ decays exponentially for every $\beta\le1$ and $m_0(\beta)>0$ for every $\beta\ge1$; or \textup{(b)} $G_1$ does not
decay exponentially, that is, $\mu(1)=0$. In case \textup{(a)} all conclusions of Corollary~\ref{cor:firstorder} hold;
\item[(iii)] $\mu(\beta)=0$ for every $\beta>1$; hence $\frac1{\|z\|_\infty}\log G_\beta(z)\to0$ as $\|z\|_\infty\to\infty$, uniformly in the direction of $z\in\Z^2$ (Proposition~\ref{prop:directions}(d)).
\end{itemize}
\steps{S44, S65}
\end{theorem}

\begin{proof}
The description of the self-dual weights is Proposition~\ref{dua:prop-segment}. Statements (i) and (ii) are Lemma~\ref{dua:lem-alternative}, with Corollary~\ref{cor:firstorder} in case (a),
and (iii) is Lemma~\ref{dua:lem-beyond} with Proposition~\ref{prop:directions}(d). It remains to see that $\beta=1$ is the only self-dual point of the ray. Both $x_1$ and $x_2$ are
positive and their sum is $1/\varphi<1$, so $0<x_1,x_2<1$. The weight at $\beta$ has the values $x_1^\beta,x_2^\beta$, whose sum is strictly
decreasing in $\beta$. By Lemma~\ref{dua:lem-selfdual} the weight is self-dual only if this sum is $1/\varphi$, that is only at $\beta=1$.
\steps{S29, S30, S44}
\end{proof}

A second inequality, with a smaller constant in place of that in (i), is proved in Theorem~\ref{thm:sharpdecay}.

The theorem has a mirror image. The map $k\mapsto2k$ of $\Z_5$ keeps $0$ fixed and exchanges $\cos\theta$ and $\cos2\theta$, because $\cos4\theta=\cos\theta$. Applied to all spins
it exchanges $K_1$ with $K_2$ and $x_1$ with $x_2$, so it preserves the line $x_1+x_2=1/\varphi$. Hence the statements (i)--(iii) of Theorem~\ref{thm:segment} hold also for the
self-dual weights with $e^{-K_{\mathrm{sd}}(1-\cos144^\circ)}\le x_1\le1/(2\varphi)$, if the couplings $K_1$ and $K_2$ are exchanged, $G(n)$ is replaced by
$\langle\cos2(\theta_0-\theta_{ne_1})\rangle^{\mathrm f}$, $G(z)$ in the same way, and $m_0$ by $M_2=\langle\cos2\theta_0\rangle^0$.
\steps{S67}

\subsection{The five-state cosine model}\label{dua:sec-cosine}

We specialise to the upper end, the cosine model $V=K\cos\theta$. Its temperature is $T=1/K$, and $T_{\mathrm{sd}}=1/K_{\mathrm{sd}}$ is given by
\eqref{dua:eq-Ksd}; the temperature $T$ corresponds to $\beta=T_{\mathrm{sd}}/T$ on the ray through the self-dual weight.

\begin{theorem}[The alternative at the self-dual temperature]\label{thm:dichotomy}
In the five-state cosine model on $\Z^2$ at $T_{\mathrm{sd}}$,
\begin{equation}\label{dua:eq-dichotomy}
\mu\ \le\ \frac{\sqrt5}2\,K_{\mathrm{sd}}\,m_0\ \le\ 1.2034\,m_0 .
\end{equation}
So either
\begin{itemize}
\item[(a)] the free two-point function decays exponentially and $m_0>0$ at $T_{\mathrm{sd}}$, and then it decays exponentially at every
$T>T_{\mathrm{sd}}$, and $m_0>0$ at every $T<T_{\mathrm{sd}}$; or
\item[(b)] the free two-point function does not decay exponentially at $T_{\mathrm{sd}}$, that is, $\mu=0$ there.
\end{itemize}
In case \textup{(a)} all conclusions of Corollary~\ref{cor:firstorder} hold, with $K_1=K_{\mathrm{sd}}$, $K_2=0$ and $\beta=T_{\mathrm{sd}}/T$.
\steps{S41, S64, S65}
\end{theorem}

\begin{proof}
By Lemma~\ref{dua:lem-Ksd} the weight at $K_{\mathrm{sd}}$ is self-dual, and its parameters $(K_{\mathrm{sd}},0)$ are in $\mathcal C$. Apply
Lemma~\ref{dua:lem-alternative} and, in case (a), Corollary~\ref{cor:firstorder} with $K_1=K_{\mathrm{sd}}$ and $K_2=0$. The decimal bound is certified in interval (ball) arithmetic.
\steps{S28, S41, S64}
\end{proof}

In case (a) a positive magnetisation and exponential decay of the free two-point function occur together at $T_{\mathrm{sd}}$ itself, and by Corollary~\ref{cor:firstorder} the transition there is of first order. Theorem~\ref{thm:dichotomy} does not say which case holds. The inequality with the smaller
constant in Theorem~\ref{thm:sharpdecay} does not change this.
Alternatives of this kind are known rigorously for random-cluster models. Between dual points, Borgs and Chayes \cite[eqs.~(1.11)--(1.13)]{BC96} prove one for all
two-dimensional random-cluster models with $q\ge1$: if there is no percolation in the free state at the dual point $\beta^*$, then the smaller of the two correlation lengths of the wired state at
$\beta$ is half the correlation length of the free state at $\beta^*$; if there is percolation, then the free correlation length and both wired ones at $\beta$ are equal. The percolation probability of the wired state at $\beta$ and
that of the free state at $\beta^*$ are never both positive. At self-dual points such alternatives have been studied, and decided, for related models: for planar random-cluster and Potts models see
\cite[Theorems~1--3]{DST17} and \cite[Theorems~1.1 and~1.2]{DGHMT}, and for the Ashkin--Teller and six-vertex models \cite[Theorems~1 and~3]{ADG24} and
\cite{GP23}.

\paragraph{The Potts end of the segment.} At the lower end of the segment of Theorem~\ref{thm:segment}, the five-state Potts model at its self-dual point, case (a) of
part (ii) of that theorem occurs. This rests on a theorem of Duminil-Copin, Gagnebin, Harel, Manolescu and Tassion on the Potts model with more than four states, which
concerns the decay along the diagonal \cite[Theorem~1.1(3)]{DGHMT}. The decay along the axis follows by the product inequality of Proposition~\ref{prop:directions}.

At this point $x_1=x_2=1/(1+\sqrt5)$. So, up to a constant, the potential is $\beta_c$ for equal spins and $0$ for different ones, with $e^{\beta_c}=1+\sqrt5$, which is the critical
Potts model of \cite{DGHMT}. The state is symmetric under all permutations of the five values, hence
$\langle\cos(\theta_x-\theta_y)\rangle=\frac54\bigl(\mathrm{Prob}(k_x=k_y)-\frac15\bigr)$, and the cited theorem gives a number $\xi>0$ with
\[
\lim_{n\to\infty}-\frac1{2n}\log D(n)=\xi,\qquad D(n):=\langle\cos(\theta_0-\theta_{ne_1+ne_2})\rangle^{\mathrm f}.
\]
The Potts model is in $\mathcal C$, with $K_1=K_2$, and $D(n)=G(ne_1+ne_2)$ in the notation of Section~\ref{ten:sec-directions}. So Proposition~\ref{prop:directions}(b) gives
\[
D(n)\ \ge\ G(n)^2,\qquad\text{hence}\qquad\mu\ \ge\ \xi\ >\ 0 .
\]
(For the Potts model the first inequality is also a case of the FKG inequality in the random-cluster representation \cite{FK72,ES88}, \cite[Theorems~(3.8) and~(2.19)]{Gri06}.)
So $G$ decays exponentially, and $m_0>0$ by Theorem~\ref{thm:segment}(ii).
\steps{S66}

Below the self-dual temperature the question does not arise.

\begin{theorem}[No exponential decay below the self-dual temperature]\label{thm:nodecay}
In the five-state cosine model on $\Z^2$, at every $T<T_{\mathrm{sd}}$,
\[
\frac1n\log G(n)\to0\qquad\text{and}\qquad\frac1n\log\langle\cos(\theta_0-\theta_{ne_1})\rangle^0\to0\qquad(n\to\infty).
\]
The same holds in all directions, uniformly:
\[
\frac1{\|z\|_\infty}\log\langle\cos(\theta_0-\theta_z)\rangle^{\mathrm f}\to0\quad\text{and}\quad
\frac1{\|z\|_\infty}\log\langle\cos(\theta_0-\theta_z)\rangle^0\to0\qquad(z\in\Z^2,\ \|z\|_\infty\to\infty).
\]
\steps{S42}
\end{theorem}

\begin{proof}
By Lemma~\ref{dua:lem-Ksd} the weight with the parameters $(K_{\mathrm{sd}},0)$ is self-dual. The first statement is Lemma~\ref{dua:lem-beyond} on the ray through this weight, with
$\beta=T_{\mathrm{sd}}/T>1$. So $\mu=0$ at $T$, and Proposition~\ref{prop:directions}(d) gives the statement on the free state in all directions. The two-point function of the $0$-state lies between that of the free state and $1$
(Proposition~\ref{prop:ginibre}(f)).
\steps{S42}
\end{proof}

In the same way Proposition~\ref{prop:directions} extends the other statements on the presence or absence of exponential decay from the axes to all directions; the inequalities between $\mu$ and $m_0$ remain statements on the axes. On the self-dual segment, Theorem~\ref{thm:segment}(iii) holds in the uniform form just given, and in case (a) of
Theorem~\ref{thm:segment}(ii) and of Theorem~\ref{thm:dichotomy} one has $\langle\cos(\theta_0-\theta_z)\rangle^{\mathrm f}\le e^{-\mu\|z\|_\infty}$ for every $z\in\Z^2$, with $\mu>0$.

The theorem does not distinguish between a two-point function that stays bounded below, as in an ordered phase, and one that decays more
slowly than any exponential. A positive magnetisation decides for the first at all but countably many temperatures
(Proposition~\ref{prop:nocoex}). In the other direction, one zero of the magnetisation below $T_{\mathrm{sd}}$ would be enough
for an interval without order and without exponential decay.

\begin{corollary}[What one zero of the magnetisation would give]\label{cor:onezero}
In the five-state cosine model on $\Z^2$ suppose that $m_0(T_a)=0$ for one $T_a<T_{\mathrm{sd}}$. Then at every $T\in[T_a,T_{\mathrm{sd}}]$ we have $m_0(T)=0$, and the free two-point function tends to $0$, but not exponentially:
\[
G_T(n)\to0\qquad\text{and}\qquad-\log G_T(n)=o(n)\qquad(n\to\infty).
\]
The same holds in all directions, uniformly: in the notation of Section~\ref{ten:sec-directions}, $G_T(z)\to0$ and $-\log G_T(z)=o(\|z\|_\infty)$ as $\|z\|_\infty\to\infty$.
\steps{S43}
\end{corollary}

\begin{proof}
(1) For $T\ge T_a$ monotonicity in the coupling, Proposition~\ref{prop:ginibre}(g), gives $0\le m_0(T)\le m_0(T_a)=0$. This includes $T=T_{\mathrm{sd}}$.
(2) By Proposition~\ref{prop:ginibre}(h), (f) and (j), for $T\ge T_a$,
\[
0<G_T(n)\le\langle\cos(\theta_0-\theta_{ne_1})\rangle^0\ \longrightarrow\ m_0(T)^2=0\qquad(n\to\infty).
\]
(3) For $T<T_{\mathrm{sd}}$ we have $\frac1n\log G_T(n)\to0$ by Theorem~\ref{thm:nodecay}.
(4) At $T=T_{\mathrm{sd}}$ the inequality \eqref{dua:eq-dichotomy} and $m_0(T_{\mathrm{sd}})=0$ give $\mu=0$, which is the same statement.
(5) So $G_T(n)\to0$ and $\mu=0$ at every $T\in[T_a,T_{\mathrm{sd}}]$. The statements on all directions follow from Proposition~\ref{prop:directions}, the first from $G_T(z)\le G_T(\|z\|_\infty)$ in part (b), the second from part (d).
\steps{S43}
\end{proof}

We have no proof that a temperature $T_a$ as in the corollary exists. Its hypothesis is sufficient, but not known to be necessary, for an interval
without order and without exponential decay: such an interval that lies above $T_{\mathrm{sd}}$ is not excluded by anything in this paper.
\space%
\section{A refined form of the tension bound}\label{shp:sec-sharp}

The tension bound of Theorem~\ref{thm:tension} controls the cost $\log Z_{00}-\log Z_{01}$ of turning the pins of $D$ by one unit by a sum over the cut
edges in which each edge is weighted with the magnetisation of \emph{one} of its ends. In this section we show a bound in which both ends
enter. For the five-state models of the class $\mathcal C$ it contains the geometric mean of two numbers $q_u,q_v$, one for each end, each of them at most the magnetisation there. The bound is still
linear in the size of the magnetisation, but its constant is smaller ($1$ in place of $\sqrt5/2$), and
the constant in front of $\sqrt{q_uq_v}$ cannot be lowered. The one idea is to replace, in the Ising model embedded in the clock model, the estimate that uses one end of each cut
edge by an inequality that uses both, which is known for the Ising model. The difficulty lies in two places. The Ising inequality compares two boundary conditions, so it needs a correlation inequality for two copies of an Ising model in
\emph{different} fields; and the products of magnetisations that it gives have to be averaged over the random couplings of the embedded model without losing the
constant. Table~\ref{shp:tab-stages} lists the stages. For the cosine potential Section~\ref{shp:sec-cos} contains bounds with the constant $1-\cos(2\pi/N)$, the smallest that can hold on all graphs, since a single edge between two pinned spins gives equality. They hold on every graph for even $N$ and for $N=3$, and for some cuts if $N\ge5$ is odd; for even $N$ they contain
the product of the magnetisations at the two ends.

\begin{table}[ht]
\centering
\begin{tabular}{@{}L{5.3cm}L{10.0cm}@{}}
\toprule
stage & purpose\\
\midrule
duplicate-variable inequality (Lemma~\ref{lem:duplicate}) & compares pair correlations of two Ising models with equal couplings and unequal fields\\
Ising tension (Proposition~\ref{prop:isingtension}) & integrates this over the cut couplings: tension at most $2\sum J_e$ times the product of the two magnetisations\\
conditional tension (Lemma~\ref{shp:lem-cond}) & applies it to the Ising model embedded in the clock model\\
factorised couplings (Lemma~\ref{shp:lem-coupl}) & the embedded coupling of an edge is at most $\kappa_e$ times one factor for each end\\
second-moment bound (Proposition~\ref{shp:prop-second}) & averages over the embedded model by the Cauchy--Schwarz inequality; here the product becomes a geometric mean\\
evaluation (Lemmas~\ref{shp:lem-q5} and~\ref{shp:lem-fourier}) & expresses or bounds the second moments by $\langle\cos\theta_x\rangle_{00}$ and $\langle\cos2\theta_x\rangle_{00}$\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{thm:sharp}.}\label{shp:tab-stages}
\end{table}

\subsection{Statement}

We use the setting of Theorem~\ref{thm:tension}: a finite multigraph without loops, whose vertex set is the disjoint union of $U$ and $D$; non-empty
sets $P_U\subset U$ and $P_D\subset D$ of pinned vertices; on each edge $e$ a monotone potential $V_e$ on $\Z_N$; $Z_{00}$ is the partition function
with all pins at $0$, $Z_{01}$ the one with the pins of $P_U$ at $0$ and those of $P_D$ at $1$, and $\langle\cdot\rangle_{00}$ is the expectation
that belongs to $Z_{00}$. A \emph{cut edge} is an edge $e=(u,v)$ with $u\in U$ and $v\in D$. The numbers $p=1-\cos72^\circ$ and $r=1-\cos144^\circ=\varphi^2p$ of
\eqref{ten:eq-pr} are the costs, for the potentials $\cos\theta$ and $\cos2\theta$, of a difference of one unit between two neighbouring spins. For
$V=K_1\cos\theta+K_2\cos2\theta$ this cost is
\begin{equation}\label{shp:eq-pr}
V(0)-V(1)=K_1p+K_2r=p\,(K_1+\varphi^2K_2),
\end{equation}
which shows the meaning of the combination $K_1+\varphi^2K_2$.

\begin{theorem}[Geometric-mean form of the tension bound]\label{thm:sharp}
In the setting just described the following holds.

\textup{(i)} Let $N=5$ and $V_e=K_{1,e}\cos\theta+K_{2,e}\cos2\theta+\mathrm{const}$ with $(K_{1,e},K_{2,e})$ in the class $\mathcal C$ of
Definition~\ref{def:class} for every edge $e$, and put
\[
\kappa_e:=K_{1,e}+\varphi^2K_{2,e},\qquad q_x:=\langle\cos\theta_x\rangle_{00}-\cos72^\circ\,\langle\cos2\theta_x\rangle_{00}.
\]
Then $0\le q_x\le1-\cos72^\circ$ and $q_x\le\langle\cos\theta_x\rangle_{00}$ for every vertex $x$, and
\begin{equation}\label{shp:eq-sharp}
\log Z_{00}-\log Z_{01}\ \le\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\sqrt{q_uq_v}\ \le\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e
\sqrt{\langle\cos\theta_u\rangle_{00}\,\langle\cos\theta_v\rangle_{00}} .
\end{equation}

\textup{(ii)} If the graph is one edge between a pin of $U$ and a pin of $D$, the first inequality in \eqref{shp:eq-sharp} is an equality, for every
$(K_1,K_2)\in\mathcal C$; both sides are $(1-\cos72^\circ)(K_1+\varphi^2K_2)$. Consequently the first inequality does not hold for all graphs with $\kappa_e$ replaced by
$C\kappa_e$, $C<1$, not even at one given $(K_1,K_2)$; and if a constant $C$ is such that
$\log Z_{00}-\log Z_{01}\le C\sum_{e\ \mathrm{cut}}\kappa_e\langle\cos\theta_u\rangle_{00}$ for all graphs as in \textup{(i)}, then $C\ge1-\cos72^\circ$.

\textup{(iii)} Let $N\ge2$ and $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for every edge $e$. Then
\begin{equation}\label{shp:eq-ZN}
\log Z_{00}-\log Z_{01}\ \le\ 2c_1(N)\sum_{e=(u,v)\ \mathrm{cut}}K_e\sqrt{\langle\cos\theta_u\rangle_{00}\,\langle\cos\theta_v\rangle_{00}},
\end{equation}
where $c_1(N)$ is the coefficient of $\cos\theta$ in the expansion of the function $\theta_k\mapsto-\sin(\theta_k-\pi/N)\,|\sin(\theta_k-\pi/N)|$ on $\Z_N$, $\theta_k=2\pi k/N$, in the functions $\cos n\theta_k$ and $\sin n\theta_k$, $0\le n\le N/2$. Explicitly, $2c_1(2)=2$ and, for $N\ge3$,
\[
2c_1(N)=\frac8N\sin\frac\pi N\sum_{t}\sin^3t ,\qquad t\ \text{running over the odd multiples of }\pi/N\text{ in }(0,\pi).
\]
The values are $2,\ \tfrac32,\ 1,\ 1,\ \tfrac56$ for $N=2,3,4,5,6$. For $N=2,3,4$ one has $2c_1(N)=1-\cos(2\pi/N)$, there is equality in
\eqref{shp:eq-ZN} for one edge between a pin of $U$ and a pin of $D$, and the constant cannot be lowered.
\steps{S55, S56, S57, S58, S59}
\end{theorem}

For the Ising model, bounds of the surface tension $\tau$ by the spontaneous magnetisation $\rho$ are due to Bricmont, Lebowitz and Pfister
\cite{BLP80}. Their Theorem~2(ii) is quadratic, $\tau\le2K\rho^2$, and they remark after it that the FKG inequality gives the linear bound $\tau\le2K\rho$.
Theorem~\ref{thm:sharp} is a bound of the second, linear type: when the magnetisations at the two ends of a cut edge have the common value $\rho$, their geometric mean is
$\rho$, not $\rho^2$. What is sharp in it is, for $N=5$, the constant in front of $\sqrt{q_uq_v}$ in the first inequality of \eqref{shp:eq-sharp}, and, for $N=2,3,4$, the constant $2c_1(N)$ in front of the geometric mean of the magnetisations, because in these cases there is equality for a single edge between two pins.
This concerns the constant only; it says nothing about bounds of another form. For $N=2$, the Ising model, part~(iii) is weaker than the finite-graph version of the
quadratic bound, which is Proposition~\ref{prop:isingtension} below and implies it, as $\rho\rho'\le\sqrt{\rho\rho'}$ for $0\le\rho,\rho'\le1$. We also do not
claim that any constant is optimal in the consequences drawn in Section~\ref{shp:sec-dual} (on graphs where the ends of the cut edges are unpinned and have at most four edges there is a slightly smaller constant, which depends on an upper bound for the couplings, Proposition~\ref{shp:prop-degfour}), nor that $2c_1(N)$ is optimal for $N\ge5$; for even $N\ge6$ it is not, by Theorem~\ref{shp:thm-even}. For $N=5$ we do not claim that a bound with the magnetisation of one end of each
cut edge holds with the constant $1-\cos72^\circ$ on every graph; for the cosine potential and two kinds of cuts it does, by Theorems~\ref{shp:thm-ends} and~\ref{shp:thm-common}.

\subsection{Two Ising models in different fields}

The first ingredient concerns the Ising model alone. Replacing the boundary condition ``all pins $+$'' by ``$+$ on one side, $-$ on
the other'' amounts to weakening, and possibly reversing, the magnetic field on some spins, while no field becomes larger in absolute
value. The next lemma bounds the effect of such a change on a pair correlation by the magnetisations. By an \emph{Ising system} on a finite set $M$ we mean spins
$\sigma_i\in\{-1,1\}$, $i\in M$, with probability proportional to $\exp(\sum_{i<j}J_{ij}\sigma_i\sigma_j+\sum_ih_i\sigma_i)$, where the first sum runs
over pairs in $M$, $J_{ij}=J_{ji}$, and the $J_{ij}$ and $h_i$ are real.

The inequality is due to Lebowitz: it is his argument of \cite[Section~2]{Leb74}, where it is stated for two copies with equal fields and
where the duplicate variables are credited to Percus (cited there as unpublished; a printed account is
\cite{Per75}, which refers for the use of two copies to Ginibre \cite{Gin69}). The argument applies unchanged to unequal fields, and in this form the inequality has been
used by Messager and Miracle-Sole \cite[eq.~(30)]{MMS77} and by Bricmont, Lebowitz and Pfister in the proof of \cite[Theorem~2(ii)]{BLP80}.
The inequality between half sums and half differences on which our proof rests (the upper bound in Lemma~\ref{shp:lem-product}) is also
contained, for nearest-neighbour couplings on a box, in Theorem~3 of De Coninck, Messager, Miracle-Sole and Ruiz \cite{DMMR88}, with the
same use of the FKG inequality for a random set. We
include a proof, in the form we use, in Appendix~\ref{shp:app-dup}.

\begin{lemma}[Duplicate-variable inequality with unequal fields; after Lebowitz]\label{lem:duplicate}
\textup{(a)} Let $M$ be finite, $J_{ij}\ge0$, and let $h,h'$ be two real fields on $M$ with
\begin{equation}\label{shp:eq-F}
h_i\ \ge\ |h_i'|\qquad\text{for every }i\in M .
\end{equation}
Let $\langle\cdot\rangle$, $\langle\cdot\rangle'$ be the expectations of the Ising systems $(J,h)$, $(J,h')$, and $m_i:=\langle\sigma_i\rangle$,
$m'_i:=\langle\sigma_i\rangle'$. Then $m_i\ge|m'_i|$ for every $i$, and for all $i\ne j$
\begin{equation}\label{shp:eq-dup}
\langle\sigma_i\sigma_j\rangle-\langle\sigma_i\sigma_j\rangle'\ \le\ m_im_j-m'_im'_j\ \le\ 2m_im_j .
\end{equation}

\textup{(b)} Let a finite multigraph without loops have the vertex set $M\cup\Pi_U\cup\Pi_D$ \textup{(}disjoint\textup{)} and couplings $J_e\ge0$ on its
edges. For $\varepsilon\in\{+,-\}$ let $\langle\cdot\rangle_{+\varepsilon}$ be the Ising model with weight $\exp(\sum_{e=(x,y)}J_e\sigma_x\sigma_y)$ and
the spins fixed to $+1$ on $\Pi_U$, to $\varepsilon1$ on $\Pi_D$, and free on $M$. Put $m_x:=\langle\sigma_x\rangle_{++}$ and
$m'_x:=\langle\sigma_x\rangle_{+-}$ for every vertex $x$ \textup{(}for a pin this is its fixed value\textup{)}. Then $|m'_x|\le m_x\le1$ for every
vertex, and for all vertices $x\ne y$
\[
\langle\sigma_x\sigma_y\rangle_{++}-\langle\sigma_x\sigma_y\rangle_{+-}\ \le\ m_xm_y-m'_xm'_y\ \le\ 2m_xm_y .
\]
Moreover every $m_x$ is non-decreasing in every $J_e$.
\steps{S46, S48, S49, S50}
\end{lemma}

The tension is a difference of two logarithms of partition functions. Its derivative in a cut coupling is exactly a difference of pair correlations as in
part (b), so an integration over the cut couplings turns the lemma into a bound on the tension. This integration is the device of
Bricmont, Lebowitz and Pfister, and the resulting product bound is, for the Ising model in infinite volume, their
Theorem~2(ii) \cite{BLP80}. We need it on an arbitrary finite graph.

\begin{proposition}[Ising tension and the product of the magnetisations; after Bricmont, Lebowitz and Pfister]\label{prop:isingtension}
In Lemma~\ref{lem:duplicate}\textup{(b)} let the vertex set be the disjoint union of $U$ and $D$, with $\Pi_U\subset U$ and $\Pi_D\subset D$, and let $Z(+,\varepsilon)$ be the
partition function of the model $\langle\cdot\rangle_{+\varepsilon}$. Then
\[
\log Z(+,+)-\log Z(+,-)\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}J_e\,m_u\,m_v .
\]
\steps{S51}
\end{proposition}

\begin{proof}
Multiply the couplings $J_e$ of the cut edges by $\lambda\in[0,1]$; let $\Delta(\lambda)$ be the resulting left side and $m_x(\lambda)$ the
magnetisations with all pins $+$. For $\lambda=0$ the weight is a product of a factor for $U$, which is the same for both signs $\varepsilon$, and a
factor for $D$. Changing the sign of all spins of $D$, free and pinned, does not change the couplings inside $D$; so the two partition
functions of $D$ are equal and $\Delta(0)=0$. By Lemma~\ref{lem:duplicate}(b),
\[
\frac{d\Delta}{d\lambda}=\sum_{e=(u,v)\ \mathrm{cut}}J_e\bigl[\langle\sigma_u\sigma_v\rangle_{++,\lambda}-\langle\sigma_u\sigma_v\rangle_{+-,\lambda}\bigr]
\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}J_e\,m_u(\lambda)\,m_v(\lambda),
\]
and $0\le m_x(\lambda)\le m_x(1)=m_x$, because the magnetisations are non-decreasing in the couplings. Integrate from $0$ to $1$.
\steps{S51}
\end{proof}

\subsection{From the Ising model to the clock model}\label{shp:sec-transfer}

We now return to the clock model and use the embedded Ising model of Lemma~\ref{lem:embedded}. We recall the notation. The reflection $k\mapsto1-k$ of
$\Z_N$ exchanges the two pin values $0$ and $1$. Its orbits are the pairs $\{k,1-k\}$, and for odd $N$ there is in addition one fixed point
$k_*=(N+1)/2$. The set $\mathcal R=\{-j:\ j\in\Z,\ 0\le2j+1<N\}$ contains exactly one element $x$ of every pair; this element has the sign
$s=+1$, its partner $1-x$ has $s=-1$, and we put $s=0$ at $k_*$. So the pin value $0$ has sign $+1$ and the pin value $1$ has sign $-1$. The function
\[
a(k):=\Bigl|\sin\Bigl(\frac{2\pi k}N-\frac\pi N\Bigr)\Bigr|
\]
is constant on the orbits, is positive on $\mathcal R$ and vanishes at $k_*$. Let $o=(o_x)$ be the configuration of the orbits of all spins, and let $\PP_{00}(o)$ be its
probability in the state $\langle\cdot\rangle_{00}$. Given $o$, the signs $s_x$ form an Ising model without field, with couplings $J_e(o)\ge0$. Here $J_e(o)=J_e(x',y')$ if
$x',y'\in\mathcal R$ represent the orbits at the two ends of $e$, where
\begin{equation}\label{shp:eq-Je}
J_e(x',y')=\tfrac12\bigl[V_e(x'-y')-V_e(x'+y'-1)\bigr],
\end{equation}
and $J_e(o)=0$ if one of the two orbits is $\{k_*\}$. We write $Z^{\mathrm I}_o(+,\pm)$ for the partition functions of this Ising model with the
signs $+$ on $P_U$ and $\pm$ on $P_D$, and $m^{\mathrm I}_x(o)\in[0,1]$ for the mean of $s_x$ with all pins $+$, with $m_x^{\mathrm I}(o):=0$ if $o_x=\{k_*\}$. In the state
$\langle\cdot\rangle_{00}$ the conditional law of the signs given $o$ is this Ising model with all pins $+$. Finally, Jensen's inequality gives
\begin{equation}\label{shp:eq-jensen}
\log Z_{00}-\log Z_{01}\ \le\ \sum_o\PP_{00}(o)\bigl[\log Z^{\mathrm I}_o(+,+)-\log Z^{\mathrm I}_o(+,-)\bigr].
\end{equation}

In the proof of Theorem~\ref{thm:tension} the bracket is bounded, through a random-cluster representation, by a sum that is linear in the magnetisation of one end of each cut edge.
Proposition~\ref{prop:isingtension} replaces this by a product. Its hypotheses hold for the embedded model because all potentials are monotone and because the
embedded model has no field on the unpinned vertices.

\begin{lemma}[Tension of the conditional Ising model]\label{shp:lem-cond}
In the setting of Theorem~\ref{thm:tension}, for every orbit configuration $o$,
\[
\log Z^{\mathrm I}_o(+,+)-\log Z^{\mathrm I}_o(+,-)\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}J_e(o)\,m^{\mathrm I}_u(o)\,m^{\mathrm I}_v(o).
\]
\steps{S52}
\end{lemma}

The check of the hypotheses, one by one, is at the end of Appendix~\ref{shp:app-dup}. The second ingredient is an
algebraic property of the couplings \eqref{shp:eq-Je}: up to the factor $\kappa_e$ they are bounded by a product of one factor for each end, and such a product is
what the Cauchy--Schwarz inequality can separate.

\begin{lemma}[Factorised couplings]\label{shp:lem-coupl}
In the setting of Theorem~\ref{thm:tension} consider the two cases

\textup{(cosine)} $N\ge2$, $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$, and $\kappa_e:=K_e$;

\textup{(five states)} $N=5$, $V_e=K_{1,e}\cos\theta+K_{2,e}\cos2\theta+\mathrm{const}$ with $(K_{1,e},K_{2,e})\in\mathcal C$, and
$\kappa_e:=K_{1,e}+\varphi^2K_{2,e}$.

In both cases $V_e$ is monotone and $0\le J_e(x,y)\le\kappa_e\,a(x)\,a(y)$ for all $x,y\in\mathcal R$. In the cosine case
$J_e(x,y)=\kappa_e\,a(x)\,a(y)$.
\steps{S53}
\end{lemma}

\begin{proof}
In the cosine case $V_e$ is monotone because $\cos(2\pi k/N)$ decreases with the distance of $k$ from $0$; for five states every potential with parameters
in $\mathcal C$ is monotone. Put $f(x):=2\pi x/N-\pi/N$, so that $a=|\sin f|$. The angles of $x-y$ and $x+y-1$ are $f(x)-f(y)$ and $f(x)+f(y)$. Hence in the cosine case
\[
J_e(x,y)=\tfrac12K_e\bigl[\cos(f(x)-f(y))-\cos(f(x)+f(y))\bigr]=K_e\sin f(x)\sin f(y)=K_e\,a(x)\,a(y),
\]
since both sines are negative on $\mathcal R$. For five states the same computation for both terms gives
\[
J_e(x,y)=a(x)a(y)\bigl[K_{1,e}+4K_{2,e}\cos f(x)\cos f(y)\bigr].
\]
On $\mathcal R=\{0,-1\}$ the values of $\cos f$ are $\cos36^\circ=\varphi/2$ and $-\cos72^\circ=-1/(2\varphi)$, so $4\cos f(x)\cos f(y)\le\varphi^2$; as
$K_{2,e}\ge0$ the bracket is at most $\kappa_e$. The couplings are non-negative because the potentials are monotone (Lemma~\ref{lem:embedded}).
\steps{S53}
\end{proof}

Now we average over the orbits. The mean of a product of two conditional magnetisations is not the product of two means. The Cauchy--Schwarz inequality separates the two ends at the price of
second moments, and these are bounded by expectations in the state $\langle\cdot\rangle_{00}$. This is where the product of the Ising bound turns into a geometric mean.

\begin{proposition}[The bound with second moments]\label{shp:prop-second}
In the setting of Theorem~\ref{thm:tension} put $Q_x:=\langle a(k_x)^2s_x\rangle_{00}$ for every vertex $x$. In both cases of
Lemma~\ref{shp:lem-coupl}, $Q_x\ge0$ and
\[
\log Z_{00}-\log Z_{01}\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\sqrt{Q_uQ_v}.
\]
\steps{S54}
\end{proposition}

\begin{proof}
For an orbit configuration $o$ let $X_x(o):=a(o_x)\,m_x^{\mathrm I}(o)\ge0$, where $a(o_x)$ is the value of $a$ on the orbit $o_x$. Edges with an end of orbit $\{k_*\}$
contribute $0$ below. By \eqref{shp:eq-jensen}, Lemma~\ref{shp:lem-cond}, Lemma~\ref{shp:lem-coupl} and the Cauchy--Schwarz inequality,
\begin{align*}
\log Z_{00}-\log Z_{01}&\le2\sum_o\PP_{00}(o)\sum_{e=(u,v)\ \mathrm{cut}}J_e(o)\,m_u^{\mathrm I}(o)\,m_v^{\mathrm I}(o)
\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\sum_o\PP_{00}(o)\,X_u(o)\,X_v(o)\\
&\le2\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\Bigl(\sum_o\PP_{00}(o)X_u(o)^2\Bigr)^{1/2}\Bigl(\sum_o\PP_{00}(o)X_v(o)^2\Bigr)^{1/2}.
\end{align*}
Since $0\le m_x^{\mathrm I}(o)\le1$, we have $X_x(o)^2\le a(o_x)^2m_x^{\mathrm I}(o)$. Given $o$, the signs in the state $\langle\cdot\rangle_{00}$ have the law of
the Ising model with all pins $+$, so
\[
\sum_o\PP_{00}(o)\,a(o_x)^2m_x^{\mathrm I}(o)=\langle a(k_x)^2s_x\rangle_{00}=Q_x .
\]
This also shows $Q_x\ge0$.
\steps{S54}
\end{proof}

\subsection{Five states: the bound, and equality for one edge}

For $N=5$ the second moment $Q_x$ is a combination of $\langle\cos\theta_x\rangle_{00}$ and $\langle\cos2\theta_x\rangle_{00}$ only, and one finds it by listing five values. The coefficient
$\cos72^\circ$ in the definition of $q_x$ comes out of this list.

\begin{lemma}[The second moment for five states]\label{shp:lem-q5}
Let $N=5$, in the setting of Theorem~\ref{thm:tension}. For every vertex $x$, with $q_x$ as in Theorem~\ref{thm:sharp},
\[
2Q_x=q_x\qquad\text{and}\qquad q_x\le p=1-\cos72^\circ<1 .
\]
At a pin $q_x=p$. If all potentials are as in the five-state case of Lemma~\ref{shp:lem-coupl}, then $0\le q_x\le p$,
$\langle\cos2\theta_x\rangle_{00}\ge0$ and $q_x\le\langle\cos\theta_x\rangle_{00}$.
\steps{S55}
\end{lemma}

\begin{proof}
Here $\mathcal R=\{0,-1\}$, so $k=0,-1$ have the sign $+1$, $k=1,2$ have the sign $-1$, and $k_*=3=-2$. Moreover
$a(0)^2=a(1)^2=\sin^236^\circ=p/2$ and $a(-1)^2=a(2)^2=\sin^2108^\circ=(1-\cos216^\circ)/2=r/2$. The state $\langle\cdot\rangle_{00}$ is invariant under
$k\mapsto-k$ at all vertices, so $2Q_x$ is the expectation of the even part $g$ of the function $k\mapsto2a(k)^2s(k)$. The function and its even part are

\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
$k$ & $0$ & $1$ & $-1$ & $2$ & $-2$\\
\midrule
$2a(k)^2s(k)$ & $p$ & $-p$ & $r$ & $-r$ & $0$\\
$g(k)$ & $p$ & $\sqrt5/4$ & $\sqrt5/4$ & $-r/2$ & $-r/2$\\
\bottomrule
\end{tabular}
\end{center}

\noindent because $(r-p)/2=\sqrt5/4$. On the other hand, $\cos\theta-\cos72^\circ\cos2\theta$ with $\theta=2\pi k/5$ has at $k=0$ the value $p$, at $k=\pm1$ the value
$\cos72^\circ(1-\cos144^\circ)=\frac{\sqrt5-1}4\cdot\frac{5+\sqrt5}4=\frac{\sqrt5}4$, and at $k=\pm2$ the value
$\cos144^\circ-\cos^272^\circ=-\frac{5+\sqrt5}8=-\frac r2$. So the two functions agree, and $2Q_x=\langle g(k_x)\rangle_{00}=q_x$.

The largest value of $g$ is $p$, since $\sqrt5/4<0.56<0.69<p$; so $q_x\le p$, and $q_x=g(0)=p$ at a pin. In the five-state case $q_x=2Q_x\ge0$ by
Proposition~\ref{shp:prop-second}. Further, in the state $\langle\cdot\rangle_{00}$ every edge contributes to the exponent terms
$K_{1,e}\cos(\theta_x-\theta_y)+K_{2,e}\cos2(\theta_x-\theta_y)$, or $K_{1,e}\cos\theta_x+K_{2,e}\cos2\theta_x$ if $y$ is a pin, with coefficients $\ge0$. So the
positivity in Proposition~\ref{prop:ginibre}(a) gives $\langle\cos2\theta_x\rangle_{00}\ge0$ (at a pin the value is $1$), and
$q_x\le\langle\cos\theta_x\rangle_{00}$ as $\cos72^\circ>0$.
\steps{S55}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(i)} and \textup{(ii)}]
Part (i) is Proposition~\ref{shp:prop-second} with $2\sqrt{Q_uQ_v}=\sqrt{q_uq_v}$, together with the bounds on $q_x$ of Lemma~\ref{shp:lem-q5}.

For part (ii) consider a single edge between a pin of $U$ and a pin of $D$. There is no spin to sum over, and
\[
\log\frac{Z_{00}}{Z_{01}}=V(0)-V(-1)=V(0)-V(1)=K_1p+K_2r=p\,(K_1+\varphi^2K_2)
\]
by \eqref{shp:eq-pr}. On the right side of the first inequality $q_u=q_v=p$ by Lemma~\ref{shp:lem-q5}, so the right side is $\kappa p$, the same number. As
$\kappa p>0$, no factor $C<1$ is possible in front of $\kappa_e$. In a bound with the magnetisation of the end in $U$ the right side is $C\kappa$, since
$\langle\cos\theta_u\rangle_{00}=1$ at a pin; so $C\ge p$.
\steps{S55, S56, S57}
\end{proof}

\begin{remark}[Comparison with the one-ended bound]\label{shp:rem-compare}
For the same potentials Proposition~\ref{prop:const5}(a) gives the bound
$\frac{\sqrt5}2\sum_{e\ \mathrm{cut}}\kappa_e\langle\cos\theta_u\rangle_{00}$, which uses only the ends in $U$. The number $\frac{\sqrt5}2=2\sin36^\circ\sin72^\circ$ is the price of bounding the factor $a$ at
the other end by its maximum. If the two ends of a cut edge have the same value of $q$, the
contribution of this edge to the first sum in \eqref{shp:eq-sharp} is $\kappa_eq_u\le\kappa_e\langle\cos\theta_u\rangle_{00}$, at most
$2/\sqrt5=0.8944\ldots$ times its contribution to the one-ended bound.
For the cosine potential $V_e=K_e\cos\theta$ the constant in front of $K_e$ in Theorem~\ref{thm:tension} is
$2\sin(\pi/N)\max_{x\in\mathcal R}a(x)$; it equals the constant $2c_1(N)$ of part~(iii) for $N=2,3,4$ (with the values $2$, $\frac32$, $1$), while
$2c_1(N)$ is strictly smaller for $N=5$ ($1$ against $\sqrt5/2$) and for $N=6$ ($\frac56$ against $1$).

On some graphs, however, the one-ended bound is the smaller one. For $N=5$, take a chain of two edges, from a pin of $U$ to an unpinned vertex $u\in U$ and from $u$ to a pin of $D$, with the cosine
potential at $K=1/10$ on both edges; the cut is the second edge. Here $u$ is weakly magnetised while its neighbour is a pin. The left side is $0.003441$, the one-ended bound with the
magnetisation of $u$ gives $0.011125$, and the first sum in \eqref{shp:eq-sharp} is $0.026012$. The geometric mean pays for the strongly magnetised end; the one-ended
bound may use the weaker one. Moreover, Theorem~\ref{thm:tension} covers all monotone potentials and all $N$.
\steps{S20, S21, S53, S56, S57, S59}
\end{remark}

\subsection{The cosine potential for general \texorpdfstring{$N$}{N}}\label{shp:sec-genN}

For general $N$ and the cosine potential the second moment $Q_x$ contains many harmonics. The point of the next lemma is that all harmonics other than the
first enter with a coefficient of the good sign, so that they can be dropped. The sign is a consequence of the
convexity of $1/\sin$, $\cot$ and $\tan$.

\begin{lemma}[Only the first harmonic matters]\label{shp:lem-fourier}
Let $N\ge2$, let $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for all $e$, and let $Q_x$ be as in Proposition~\ref{shp:prop-second}. Then
$Q_x\le c_1(N)\,\langle\cos\theta_x\rangle_{00}$ for every vertex $x$, with $c_1(N)$ as in Theorem~\ref{thm:sharp}\textup{(iii)}.
\steps{S58}
\end{lemma}

The proof has three parts: a Fourier expansion of the odd function $-\sin t\,|\sin t|$, sampled at the odd multiples of $\pi/N$; the evaluation of the coefficients by
elementary sums $S_n$, which reduces the sign of a coefficient to a convexity inequality; and the positivity of $\langle\cos n\theta_x\rangle_{00}$.

\begin{proof}
\emph{Expansion.} Let $h:=\pi/N$ and $F(t):=-\sin t\,|\sin t|$, an odd function of period $2\pi$. With $\theta_k=2\pi k/N$, the sign of $k$ is $+1$ where $\sin(\theta_k-h)<0$ and $-1$ where
$\sin(\theta_k-h)>0$; so $a(k)^2s(k)=F(\theta_k-h)$. By the symmetry $k\mapsto-k$ of the state,
$\langle\sin n\theta_x\rangle_{00}=0$ for all $n$, and the Fourier expansion on $\Z_N$ gives
\[
Q_x=\sum_{n\in\Z_N}b_n\langle\cos n\theta_x\rangle_{00},\qquad b_n:=\frac1N\sum_{k\in\Z_N}F(\theta_k-h)\cos n\theta_k .
\]
Modulo $2\pi$, the numbers $t=\theta_k-h$ are the odd multiples of $h$. They form a set $\mathcal O$ that is symmetric under $t\mapsto-t$. We insert
$\cos n(t+h)=\cos nt\cos nh-\sin nt\sin nh$ and use that $F$ is odd. The point $t=\pi$, which is in $\mathcal O$ for odd $N$, contributes $0$. Hence
\[
b_n=\frac{2\sin nh}N\sum_{t\in\mathcal O,\,0<t<\pi}\sin^2t\,\sin nt .
\]
So $b_0=0$, $b_{N-n}=b_n$, and $Q_x=\sum_{1\le n\le N/2}c_n\langle\cos n\theta_x\rangle_{00}$ with $c_n:=2b_n$ for $n<N/2$ and $c_{N/2}:=b_{N/2}$. For $n=1$ this is
the number $c_1(N)$ of the theorem; for $N=2$ the only point is $t=\pi/2$, and $b_1=1$.

\emph{The sign of the higher coefficients.} We show $c_n\le0$ for $2\le n\le N/2$, which concerns $N\ge4$ only. Let $S_n$ be the sum of $\sin nt$ over
$t\in\mathcal O$, $0<t<\pi$. Since $4\sin^2t\sin nt=2\sin nt-\sin(n+2)t-\sin(n-2)t$,
\[
b_n=\frac{\sin nh}{2N}\bigl[2S_n-S_{n+2}-S_{n-2}\bigr],\qquad\sin nh>0,
\]
and we have to show
\begin{equation}\label{shp:eq-convex}
2S_n\ \le\ S_{n-2}+S_{n+2}.
\end{equation}
If $N$ and $n$ are both even, the points of $\mathcal O$ in $(0,\pi)$ are symmetric under $t\mapsto\pi-t$, and $\sin l(\pi-t)=-\sin lt$ for even $l$; so $S_l=0$ for every even
$l$, and $b_n=0$. In the other cases let $L$ be the number of points $(2j-1)h$, $1\le j\le L$, of $\mathcal O$ in $(0,\pi)$; that is, $L=N/2$ for even $N$ and $L=(N-1)/2$ for odd $N$. From
$2\sin nh\,\sin n(2j-1)h=\cos2n(j-1)h-\cos2njh$ we get
\[
S_n=\frac{1-\cos2nLh}{2\sin nh}=\frac{\sin^2nLh}{\sin nh}\qquad(0<n<N).
\]
If $N$ is even and $n$ is odd, then $n\ge3$, so $N\ge6$, $n-2\ge1$ and $n+2\le N-1$. Here $Lh=\pi/2$ and $S_l=1/\sin lh$ for odd $l$ with $0<l<N$, and
$1/\sin$ is convex on $(0,\pi)$: its second derivative is $(1+\cos^2t)/\sin^3t>0$. If $N$ is odd, then $N\ge5$ and $n+2\le(N+3)/2\le N-1$. Here $Lh=\pi/2-h/2$, which gives
\[
S_l=\tfrac12\cot\tfrac{lh}2\quad(l\text{ odd}),\qquad S_l=\tfrac12\tan\tfrac{lh}2\quad(l\text{ even, also }l=0);
\]
For odd $n$ we have $n\ge3$, so $n-2\ge1$, and $\cot$ is convex on $(0,\pi/2)$ (its second derivative is $2\cos t/\sin^3t>0$); for even $n$, $\tan$ is convex on $[0,\pi/2)$ (its second derivative is $2\sin t/\cos^3t\ge0$); the arguments $lh/2$ with $l=n-2,n,n+2$ lie there. In both cases $S_l$ is, at the equally spaced points
$l=n-2,n,n+2$, the restriction of a convex function. This is \eqref{shp:eq-convex}.

\emph{Positivity.} Expand the exponential of $\sum K_e\cos(\theta_x-\theta_y)$, $K_e\ge0$. Products of functions of the form $\cos(\sum_xm(x)\theta_x)$ with integers $m(x)$ are combinations of such functions with
coefficients $\ge0$, and the sum of such a function over the unpinned spins, with the pins at angle $0$, is a power of $N$ or $0$. So
$\langle\cos n\theta_x\rangle_{00}\ge0$ for all $n$, and all terms with $n\ge2$ in $Q_x$ are $\le0$.
\steps{S58}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(iii)}]
The magnetisations $\langle\cos\theta_x\rangle_{00}$ are $\ge0$, by Theorem~\ref{thm:tension} and its proof. So
Proposition~\ref{shp:prop-second} in the cosine case and Lemma~\ref{shp:lem-fourier} give \eqref{shp:eq-ZN}. The values of $2c_1(N)$ are $2$ for $N=2$;
$\frac83\sin^460^\circ=\frac32$ for $N=3$, with the single point $t=60^\circ$; $2\sin45^\circ\cdot2\sin^345^\circ=1$ for $N=4$, with $t=45^\circ,135^\circ$;
\[
\frac85\bigl(\sin^436^\circ+\sin36^\circ\sin^372^\circ\bigr)=\frac85\Bigl[\frac{p^2}4+\frac{\sqrt5}4\cdot\frac r2\Bigr]
=\frac85\cdot\frac{(15-5\sqrt5)+(5+5\sqrt5)}{32}=1
\]
for $N=5$, with $t=36^\circ,108^\circ$, where $\sin^236^\circ=p/2$, $\sin^272^\circ=r/2$ and $\sin36^\circ\sin72^\circ=\sqrt5/4$; and
$\frac86\cdot\frac12\bigl(\frac18+1+\frac18\bigr)=\frac56$ for $N=6$, with $t=30^\circ,90^\circ,150^\circ$. For one edge between two pins the left side is $K(1-\cos(2\pi/N))$ and both magnetisations are $1$. For
$N=2,3,4$ the number $1-\cos(2\pi/N)$ is $2,\frac32,1$, which is $2c_1(N)$; so there is equality, and the constant cannot be lowered.
\steps{S20, S59}
\end{proof}

\subsection{The cosine potential: the constant \texorpdfstring{$1-\cos(2\pi/N)$}{1 - cos(2 pi/N)}}\label{shp:sec-cos}

For a single edge between two pins and the cosine potential the tension is $K(1-\cos(2\pi/N))$. So no bound of the form considered here can hold for all graphs with a constant smaller than
$1-\cos(2\pi/N)$. The constant $2c_1(N)$ of Theorem~\ref{thm:sharp}(iii) is equal to this number for $N=3,4$ and larger for $N\ge5$. To see this let $\mathcal O$ be the set of the $N$ odd multiples of $\pi/N$ modulo $2\pi$. As
$\sin^3t$ is summed in $2c_1(N)$ over half of the points where the sine does not vanish,
\begin{equation}\label{shp:eq-c1low}
2c_1(N)=\frac4N\sin\frac\pi N\sum_{t\in\mathcal O}|\sin t|^3\ \ge\ \frac4N\sin^2\frac\pi N\sum_{t\in\mathcal O}\sin^2t=2\sin^2\frac\pi N=1-\cos\frac{2\pi}N\qquad(N\ge3),
\end{equation}
because $|\sin t|\ge\sin(\pi/N)$ at every point of $\mathcal O$ with $\sin t\ne0$, and $\sum_{t\in\mathcal O}\sin^2t=N/2$ for $N\ge3$. For $N\ge5$ the inequality is strict, since $\sin(3\pi/N)>\sin(\pi/N)$.

In this subsection we show the bound with the constant $1-\cos(2\pi/N)$ in the following cases. For even $N$ it holds on every graph, and with the
\emph{product} of the two magnetisations, not only with their geometric mean (Theorem~\ref{shp:thm-even}). For $N=3$ and $N=4$ it holds on every graph with the smaller of the two magnetisations
(Proposition~\ref{shp:prop-min}). For every $N\ge3$ it holds for the cut edges that have a pinned end (Theorem~\ref{shp:thm-ends}), and for $N=2$ on every graph by Proposition~\ref{prop:isingtension}. For $N=5$ it holds if all cut edges have one end in common
(Theorem~\ref{shp:thm-common}). For odd $N\ge5$ and a general cut we do not show it (Remark~\ref{shp:rem-notshown}).

For $N=2$ the bound with the product is that of Bricmont, Lebowitz and Pfister \cite[Theorem~2(ii)]{BLP80}, there for $\Z^d$ and in infinite volume, and for $N=4$ all these bounds follow from it, on finite graphs from Proposition~\ref{prop:isingtension} (Remark~\ref{shp:rem-even}). The bounds for even $N\ge6$ and for $N=3$, for cut edges with a pinned end if $N\ne4$, and for
five states and a common end, and Lemma~\ref{shp:lem-edge} for one pair of vertices, we have not found in the works cited here or in the search described in the production record (see Appendix~\ref{sec:searches}). Throughout, the setting is that of Theorem~\ref{thm:tension}, the potentials are
$V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$, and
\[
m_x:=\langle\cos\theta_x\rangle_{00},\qquad 0\le m_x\le1,
\]
so that $m_x=1$ at a pin. The inequality $m_x\ge0$ is part of Theorem~\ref{thm:tension}.
\steps{S-CE, S-CP}

\subsubsection*{Even $N$: the product of the magnetisations}

\begin{theorem}[Even $N$, cosine potential]\label{shp:thm-even}
Let $N\ge2$ be even and $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for every edge $e$. Then, in the setting of Theorem~\ref{thm:tension},
\begin{equation}\label{shp:eq-even}
\log Z_{00}-\log Z_{01}\ \le\ \Bigl(1-\cos\frac{2\pi}N\Bigr)\sum_{e=(u,v)\ \mathrm{cut}}K_e\,\langle\cos\theta_u\rangle_{00}\,\langle\cos\theta_v\rangle_{00} .
\end{equation}
For one edge between a pin of $U$ and a pin of $D$ there is equality, so the constant cannot be lowered.
\steps{S-CE}
\end{theorem}

For $N=2$ this is Proposition~\ref{prop:isingtension}, the finite-graph form of the bound of Bricmont, Lebowitz and Pfister~\cite{BLP80}. For even $N\ge4$ it improves Theorem~\ref{thm:sharp}(iii) on every graph:
$m_um_v\le\sqrt{m_um_v}$, and the constant is the same for $N=4$ and smaller for $N\ge6$, for instance $\frac12$ against $\frac56$ for $N=6$. As $m_um_v\le\min(m_u,m_v)$, it also improves
Theorem~\ref{thm:tension} for the cosine potential and even $N$, since the constant there is $2\sin(\pi/N)\max_{x\in\mathcal R}a(x)\ge2\sin^2(\pi/N)=1-\cos(2\pi/N)$. We keep Theorem~\ref{thm:sharp}(iii), because it holds for every $N$, and its proof is used
below for odd $N$.

The proof does not use the embedded Ising model. Like the proof of Proposition~\ref{prop:isingtension} it integrates over the cut couplings, the device of~\cite[Theorem~2]{BLP80}; what is needed is an inequality for the change of the pair
correlation $\langle\cos(\theta_u-\theta_v)\rangle$ of one cut edge when the pins of $D$ are turned (Lemma~\ref{shp:lem-edge}). For it we use two inequalities for two independent copies of the system.
Table~\ref{shp:tab-even} lists the stages. The ingredients are known and are
credited at the lemmas. In particular part (b) of Lemma~\ref{shp:lem-cone} is contained in \cite[Proposition~5]{KPV76} with the remarks that close Section~2 there, and Monroe~\cite{Mon75} includes the discrete rotators with an even number of states. Part (a) of that lemma, with two different fields, and Lemma~\ref{shp:lem-rot}
are in print as well, for the plane rotator and, by the closing remarks of~\cite{MMSP78}, for discrete rotators. What we add is Lemma~\ref{shp:lem-edge}, for one pair of vertices, which combines the ingredients, and the theorem for even $N\ge6$. For
$N\ge4$ no printed theorem is used. The hypothesis that $N$ is even enters in one place only, Lemma~\ref{shp:lem-cone}: there the set of the $N$ points on the circle has to be invariant under
the reflection $\theta\mapsto\pi-\theta$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}L{5.6cm}L{9.6cm}@{}}
\toprule
stage & purpose\\
\midrule
fields in place of pins & all spins become free, and turning the pins of $D$ becomes turning a field\\
rotated fields (Lemma~\ref{shp:lem-rot}) & no choice of the directions of the fields gives a longer mean spin than equal directions; every $N$\\
two copies (Lemma~\ref{shp:lem-cone}) & compares the correlations of the two components of the spins in two fields; even $N$\\
one cut edge (Lemma~\ref{shp:lem-edge}) & the change of the pair correlation is at most $(1-\cos(2\pi/N))\,m_um_v$\\
integration & over the cut couplings\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{shp:thm-even}.}\label{shp:tab-even}
\end{table}

\emph{Fields in place of pins.} Put $\delta:=2\pi/N$ and $\eta:=\delta/2=\pi/N$, and let $L:=\{2\pi k/N:k\in\Z_N\}$, a set of angles modulo $2\pi$. Let $M$ be the vertex set of a finite multigraph without loops, with couplings $K_e\ge0$; let
$h_x\ge0$ be numbers and $\alpha_x$ real angles, $x\in M$. The \emph{field model} is the probability on $L^M$ proportional to
\begin{equation}\label{shp:eq-field}
\exp\Bigl(\sum_{e=(x,y)}K_e\cos(\theta_x-\theta_y)+\sum_{x\in M}h_x\cos(\theta_x-\alpha_x)\Bigr).
\end{equation}
We write $\langle\cdot\rangle_\alpha$ for its expectation and $\langle\cdot\rangle_0$ for the case that all $\alpha_x$ are $0$. There are no pins in this model.

\begin{lemma}[Rotated fields; after Ginibre and Messager, Miracle-Sole and Pfister]\label{shp:lem-rot}
Let $N\ge2$. In the field model $\langle\cos\theta_x\rangle_0\ge0$ for every $x\in M$, and this number is non-decreasing in every $K_e\ge0$ and in every $h_y\ge0$. For all real angles $\alpha=(\alpha_y)$,
\[
\bigl|\langle e^{i\theta_x}\rangle_\alpha\bigr|\ \le\ \langle\cos\theta_x\rangle_0 .
\]
\steps{S-CE}
\end{lemma}

The first statement is a case of the inequalities of Ginibre \cite[Propositions~2 and~3, Example~4]{Gin70}, who treats products of finite cyclic groups. The second is, for the plane rotator, contained in the particular case of
Proposition~1 of \cite{MMSP78} that is printed after its proof there; for $\Z_N$ it follows from this, as is remarked in \cite[p.~28]{MMSP78}, if an interaction $K\cos N\theta_y$ is added at every vertex and $K\to\infty$. We write out one proof for both; for $\Z_N$ it uses the sum over two parity classes of~\cite[Example~4]{Gin70}.

\begin{proof}
Let $\gamma$ be real with $\langle e^{i\theta_x}\rangle_\alpha=|\langle e^{i\theta_x}\rangle_\alpha|\,e^{i\gamma}$. Then $|\langle e^{i\theta_x}\rangle_\alpha|=\langle\cos(\theta_x-\gamma)\rangle_\alpha$, and we have to show
$\langle\cos\theta_x\rangle_0-\langle\cos(\theta_x-\gamma)\rangle_\alpha\ge0$. Let $\theta$ have the law $\langle\cdot\rangle_0$ and $\theta'$, independent of $\theta$, the law $\langle\cdot\rangle_\alpha$. Write $\theta_y=s_y+t_y$ and
$\theta'_y=s_y-t_y$ at every vertex $y$. Then
\begin{align*}
\cos(\theta_y-\theta_z)+\cos(\theta'_y-\theta'_z)&=2\cos(s_y-s_z)\cos(t_y-t_z),\\
\cos\theta_y+\cos(\theta'_y-\alpha_y)&=2\cos(s_y-\tfrac{\alpha_y}2)\cos(t_y+\tfrac{\alpha_y}2),\\
\cos\theta_x-\cos(\theta'_x-\gamma)&=-2\sin(s_x-\tfrac\gamma2)\sin(t_x+\tfrac\gamma2).
\end{align*}
For the sum over $\theta_y,\theta'_y\in L$ consider the pairs $s_y=\pi m/N$, $t_y=\pi n/N$ with $m,n\in\Z/2N\Z$ and $m\equiv n$ modulo $2$. The map $(m,n)\mapsto(\frac{m+n}2,\frac{m-n}2)$ is well defined from these pairs to $\Z_N\times\Z_N$. It is onto,
since $(k,l)$ is the image of $(k+l,k-l)$, and every point has exactly two preimages, which differ by $(N,N)$. So the sum over $\theta,\theta'$ is $2^{-|M|}$ times a sum over parities $\varepsilon\in\{0,1\}^M$ and, for given $\varepsilon$, over $s$ and $t$ which
run \emph{independently} through the set $\Sigma_\varepsilon$ of all $(\pi m_y/N)_{y\in M}$ with $m_y\in\Z/2N\Z$, $m_y\equiv\varepsilon_y$ modulo $2$.

Multiply the two weights \eqref{shp:eq-field}. By the identities the exponent is a combination, with coefficients $2K_e$ and $2h_y$, of products of a cosine in $s$ and a cosine in $t$. Expand the exponential. Up to the two positive partition functions,
$\langle\cos\theta_x\rangle_0-\langle\cos(\theta_x-\gamma)\rangle_\alpha$ is then a sum, with coefficients $\ge0$, of terms
$-2\sum_\varepsilon I_\varepsilon I'_\varepsilon$ with
\begin{align*}
I_\varepsilon&:=\sum_{s\in\Sigma_\varepsilon}\sin(s_x-\tfrac\gamma2)\prod_{e=(y,z)}\cos^{n_e}(s_y-s_z)\prod_y\cos^{n_y}(s_y-\tfrac{\alpha_y}2),\\
I'_\varepsilon&:=\sum_{t\in\Sigma_\varepsilon}\sin(t_x+\tfrac\gamma2)\prod_{e=(y,z)}\cos^{n_e}(t_y-t_z)\prod_y\cos^{n_y}(t_y+\tfrac{\alpha_y}2)
\end{align*}
and integers $n_e,n_y\ge0$. The substitution $t\mapsto-t$ maps $\Sigma_\varepsilon$ to itself and shows that $I'_\varepsilon=-I_\varepsilon$. So each term is $2\sum_\varepsilon I_\varepsilon^2\ge0$. This is the last statement of the lemma. With $\alpha=0$ it
gives $\langle\cos\theta_x\rangle_0\ge|\langle e^{i\theta_x}\rangle_0|\ge0$.

For the monotonicity let $\theta,\theta'$ both have the law $\langle\cdot\rangle_0$. The derivative of $\langle\cos\theta_x\rangle_0$ in $K_e$, $e=(y,z)$, is the covariance of $\cos\theta_x$ and $\cos(\theta_y-\theta_z)$, which is half of the expectation of
\[
\bigl[\cos\theta_x-\cos\theta'_x\bigr]\bigl[\cos(\theta_y-\theta_z)-\cos(\theta'_y-\theta'_z)\bigr]=4\,\bigl[\sin s_x\sin(s_y-s_z)\bigr]\bigl[\sin t_x\sin(t_y-t_z)\bigr].
\]
Expand as before, now with all $\alpha_y=0$. The factor that depends on $s$ and the one that depends on $t$ are the same function, so every term is again a sum of squares with a coefficient $\ge0$. For the derivative in $h_y$ the second bracket on the left is
$\cos\theta_y-\cos\theta'_y=-2\sin s_y\sin t_y$, and the argument is the same.
\steps{S-CE}
\end{proof}

The second lemma compares two systems whose fields are different in both components. In it a spin is a point $(X,Y)$ of the unit circle.

\begin{lemma}[Two copies, two components; after Messager, Miracle-Sole and Pfister]\label{shp:lem-cone}
Let $\Lambda$ be a finite non-empty subset of the unit circle in $\R^2$ that is invariant under $(X,Y)\mapsto(-X,Y)$ and under $(X,Y)\mapsto(X,-Y)$. Let $M$ and $K_e\ge0$ be as above, and let $f_i,g_i,f'_i,g'_i$, $i\in M$, be real. Let
$\langle\cdot\rangle$ be the expectation of the spins $(X_i,Y_i)\in\Lambda$, $i\in M$, with probability proportional to
\[
\exp\Bigl(\sum_{e=(i,j)}K_e(X_iX_j+Y_iY_j)+\sum_i(f_iX_i+g_iY_i)\Bigr),
\]
and $\langle\cdot\rangle'$ the one with $f',g'$ in place of $f,g$.

\textup{(a)} If $f_i\ge|f'_i|$ and $g'_i\ge|g_i|$ for all $i$, then $\langle X_iX_j\rangle\ge\langle X_iX_j\rangle'$ and $\langle Y_iY_j\rangle\le\langle Y_iY_j\rangle'$ for all $i,j\in M$.

\textup{(b)} If $f_i\ge0$ and $g_i\ge0$ for all $i$, then $\langle X_iY_j\rangle\le\langle X_i\rangle\langle Y_j\rangle$ for all $i,j\in M$.
\steps{S-CE}
\end{lemma}

For the plane rotator, where $\Lambda$ is the whole circle and the sums are integrals, the proof below is that of Lemma~1 of Messager, Miracle-Sole and Pfister \cite{MMSP78}, and (a) is a case of their Proposition~2. They remark at the end of their Section~4 \cite[p.~28]{MMSP78} that their results hold also for discrete rotators, and that Proposition~2 holds for
more general distributions of a spin that are symmetric with respect to the two axes and carried by a curve on which $Y^2$ does not increase when $X^2$ increases. The set of the $N$ multiples of $2\pi/N$ has this symmetry for even $N$ only. So part (a) for $\Z_N$ with even $N$ is not new either; we write out the proof for a finite set $\Lambda$ with the two symmetries. Part (b) is also printed for
more general spins. It is a case of the second inequality in Proposition~5 of Kunz, Pfister and Vuillermot \cite{KPV76}, which by the remarks at the end of their Section~2 holds for every distribution of a single spin on the circle that has the two symmetries, hence for every $\Lambda$ allowed here.
Monroe \cite[eq.~(23)]{Mon75} has it for two-body couplings; besides the plane rotator he names the discrete rotators with an even number of states \cite[p.~1809]{Mon75}.
For the clock model with an even number $q\ge4$ of states Berlier, De Coninck, Dunlop and Menu \cite[pp.~183--184]{BDDM90} use two copies with different boundary angles in the same way: they expand in the four variables of the proof below and refer for the signs of the coefficients, for even $q$, to the proof for continuous rotators.
They compare the tensions between different pairs of phases; there is no bound by a magnetisation in their paper.

\begin{proof}
Assume $f_i\ge|f'_i|$ and $g'_i\ge|g_i|$ for all $i$. Take the two systems independent, the second with spins $(X'_i,Y'_i)$, and put
\[
A_i:=X_i+X'_i,\qquad B_i:=X_i-X'_i,\qquad C_i:=Y'_i+Y_i,\qquad E_i:=Y'_i-Y_i .
\]
We claim that the joint expectation of every monomial in these variables is $\ge0$. The exponent of the joint weight is
\[
\tfrac12\sum_{e=(i,j)}K_e(A_iA_j+B_iB_j+C_iC_j+E_iE_j)+\tfrac12\sum_i\bigl[(f_i+f'_i)A_i+(f_i-f'_i)B_i+(g'_i+g_i)C_i+(g'_i-g_i)E_i\bigr],
\]
a polynomial with coefficients $\ge0$. Expand the exponential. The expectation of a monomial becomes, up to the positive normalisation, a sum with coefficients $\ge0$ of products over the vertices of numbers
\[
S(n_1,n_2,n_3,n_4):=\sum_{(X,Y)\in\Lambda}\ \sum_{(X',Y')\in\Lambda}A^{n_1}B^{n_2}C^{n_3}E^{n_4},\qquad n_1,\dots,n_4\ge0 .
\]
The replacement of $(X,X')$ by $(-X,-X')$ multiplies the summand by $(-1)^{n_1+n_2}$, that of $(Y,Y')$ by $(-Y,-Y')$ multiplies it by $(-1)^{n_3+n_4}$, and the exchange of the two spins multiplies it by $(-1)^{n_2+n_4}$. All three are bijections of
$\Lambda\times\Lambda$. So $S=0$ unless $n_1,n_2,n_3,n_4$ have the same parity. If all are even, the summand is $\ge0$. If all are odd, it is a product of even powers with
\[
ABCE=(X^2-X'^2)(Y'^2-Y^2)=(X^2-X'^2)^2\ \ge\ 0,
\]
since $Y^2=1-X^2$ and $Y'^2=1-X'^2$. This shows the claim.

(a) We have $X_iX_j-X'_iX'_j=\frac12(A_iB_j+B_iA_j)$ and $Y'_iY'_j-Y_iY_j=\frac12(C_iE_j+E_iC_j)$, and the claim applies to each term.

(b) Take $f'=f$ and $g'=g$; the hypothesis of the claim is then $f_i\ge0$, $g_i\ge0$. The two systems have the same law, so
$0\le\langle B_iE_j\rangle=\langle(X_i-X'_i)(Y'_j-Y_j)\rangle=2\langle X_i\rangle\langle Y_j\rangle-2\langle X_iY_j\rangle$.
\steps{S-CE}
\end{proof}

For even $N$ the lemma may be used with the points $(\cos\theta,\sin\theta)$, $\theta\in L$, and also with those for $\theta\in L-\eta$, the odd multiples of $\pi/N$: as $\pi\in L$, both sets are invariant under $\theta\mapsto-\theta$ and
$\theta\mapsto\pi-\theta$. For odd $N$ neither set is invariant under the second map, and the numbers $S$ can then be negative. For example, for $N=3$ one has $S(1,0,0,2)=-\frac92$ for the points with $\theta\in L$, and $S(0,1,1,1)=-\frac92$ for those with $\theta\in L-\eta$.

Now let $M$ be the disjoint union of $U$ and $D$. In the field model let $\langle\cdot\rangle_{00}$ be the state with all field angles $0$, and $\langle\cdot\rangle_{01}$ the one with the field angle $0$ at the vertices of $U$ and $\delta$ at those of $D$. In
the next lemma and its proof $m_x$ is the magnetisation $\langle\cos\theta_x\rangle_{00}$ of the field model.

\begin{lemma}[One pair of vertices]\label{shp:lem-edge}
Let $N\ge4$ be even. In the field model with fields $h_x\ge0$, for all vertices $u\ne v$,
\[
\langle\cos(\theta_u-\theta_v)\rangle_{00}-\langle\cos(\theta_u-\theta_v)\rangle_{01}\ \le\ (1-\cos\delta)\,m_u\,m_v .
\]
\steps{S-CE}
\end{lemma}

The idea of the proof is to measure the angles from the direction $\eta$ in the middle between the two field directions $0$ and $\delta$. The correlation of the components along this direction can only grow when the fields are turned apart. The loss
in the correlation of the components perpendicular to it is controlled by two comparisons, in which the axis is one of the field directions; and what remains is a correlation of the two components, to which part (b) of Lemma~\ref{shp:lem-cone} applies.

\begin{proof}
Put $\phi_x:=\theta_x-\eta$ and $\varsigma:=\sin^2\eta$, so that $\cos^2\eta=1-\varsigma$, $1-\cos\delta=2\varsigma$ and $\cos\delta=1-2\varsigma\ge0$, as $N\ge4$. Let
\begin{align*}
a_1&:=\langle\cos\phi_u\cos\phi_v\rangle_{01},& b_1&:=\langle\sin\phi_u\sin\phi_v\rangle_{01},& a_0&:=\langle\cos\phi_u\cos\phi_v\rangle_{00},\\
c_0&:=\langle\cos\theta_u\cos\theta_v\rangle_{00},& s_0&:=\langle\sin\theta_u\sin\theta_v\rangle_{00}.
\end{align*}
The left side of the lemma is $\Delta:=c_0+s_0-a_1-b_1$. The state $\langle\cdot\rangle_{00}$ is invariant under $\theta\mapsto-\theta$ at all vertices, so $\langle\cos\theta_u\sin\theta_v\rangle_{00}=\langle\sin\theta_u\cos\theta_v\rangle_{00}=0$. With
$\cos\phi=\cos\eta\cos\theta+\sin\eta\sin\theta$ we get
\begin{equation}\label{shp:eq-e0}
a_0=(1-\varsigma)\,c_0+\varsigma\,s_0 .
\end{equation}

\emph{First comparison: $a_1\ge a_0$.} Use the coordinates $(X,Y)=(\cos\phi,-\sin\phi)$, $\phi\in L-\eta$. From
\[
\cos\theta=\cos\eta\,X+\sin\eta\,Y,\qquad\cos(\theta-\delta)=\cos(\phi-\eta)=\cos\eta\,X-\sin\eta\,Y
\]
we see that the state $00$ has the fields $(h_x\cos\eta,\,h_x\sin\eta)$ at all vertices, and the state $01$ has the same fields in $U$ and $(h_x\cos\eta,\,-h_x\sin\eta)$ in $D$. Take $01$ as the first system and $00$ as the second, primed one in
Lemma~\ref{shp:lem-cone}(a). Its hypothesis holds: the first components are equal and $\ge0$, and the second component $h_x\sin\eta\ge0$ of the primed system is the absolute value of the one of the first system. The conclusion for $X_uX_v$ is $a_1\ge a_0$.

\emph{Second comparison: $(1-\varsigma)b_1+\varsigma a_1\ge s_0$.} Now use $(X,Y)=(\cos\theta,\sin\theta)$, $\theta\in L$. The state $00$ has the fields $(h_x,0)$. The state $01$ has the fields $(h_x,0)$ in $U$ and $(h_x\cos\delta,h_x\sin\delta)$ in $D$.
Lemma~\ref{shp:lem-cone}(a) with $00$ as the first and $01$ as the primed system gives $\langle\sin\theta_u\sin\theta_v\rangle_{01}\ge s_0$, since $h_x\ge h_x|\cos\delta|$ and $h_x\sin\delta\ge0$. Next put $\tilde\theta_x:=\delta-\theta_x\in L$. In these variables the couplings
are unchanged, and the state $01$ has the fields $(h_x\cos\delta,h_x\sin\delta)$ in $U$ and $(h_x,0)$ in $D$. The same comparison gives $\langle\sin(\theta_u-\delta)\sin(\theta_v-\delta)\rangle_{01}\ge s_0$. As $\theta=\phi+\eta$ and $\theta-\delta=\phi-\eta$, the mean of the
two left sides is
\[
\tfrac12\bigl\langle\sin(\phi_u+\eta)\sin(\phi_v+\eta)+\sin(\phi_u-\eta)\sin(\phi_v-\eta)\bigr\rangle_{01}=\cos^2\eta\;b_1+\sin^2\eta\;a_1 .
\]

\emph{The remaining term: $a_1-b_1\le m_um_v$.} Here $a_1-b_1=\langle\cos(\phi_u+\phi_v)\rangle_{01}$. Put $w_x:=\langle e^{i\phi_x}\rangle_{01}$, so $\langle e^{i\theta_x}\rangle_{01}=e^{i\eta}w_x$. In the coordinates $(\cos\theta,\sin\theta)$ the state $01$ has
fields with both components $\ge0$, because $\cos\delta\ge0$ and $\sin\delta>0$. Lemma~\ref{shp:lem-cone}(b), used for $(u,v)$ and for $(v,u)$, gives
\[
\langle\sin(\theta_u+\theta_v)\rangle_{01}\ \le\ \langle\sin\theta_u\rangle_{01}\langle\cos\theta_v\rangle_{01}+\langle\cos\theta_u\rangle_{01}\langle\sin\theta_v\rangle_{01}=\operatorname{Im}\bigl(e^{i\delta}w_uw_v\bigr).
\]
In the variables $\tilde\theta$ both components of the fields are $\ge0$ as well, and $\langle e^{i\tilde\theta_x}\rangle_{01}=e^{i\delta}\,\overline{e^{i\eta}w_x}=e^{i\eta}\,\overline{w_x}$. So
$\langle\sin(\tilde\theta_u+\tilde\theta_v)\rangle_{01}\le\operatorname{Im}(e^{i\delta}\,\overline{w_uw_v})$. Since $\theta_u+\theta_v=\delta+(\phi_u+\phi_v)$ and $\tilde\theta_u+\tilde\theta_v=\delta-(\phi_u+\phi_v)$, the sum of the two inequalities is
\[
2\sin\delta\,\langle\cos(\phi_u+\phi_v)\rangle_{01}\ \le\ 2\sin\delta\,\operatorname{Re}(w_uw_v).
\]
We divide by $2\sin\delta>0$ and use $|w_x|=|\langle e^{i\theta_x}\rangle_{01}|\le m_x$, which is Lemma~\ref{shp:lem-rot}. This gives $a_1-b_1\le|w_u||w_v|\le m_um_v$.

\emph{Conclusion.} With \eqref{shp:eq-e0} one has the identity
\begin{equation}\label{shp:eq-e4}
\Delta=2\varsigma\,(a_1-b_1)-\frac1{1-\varsigma}\Bigl[(1-2\varsigma)\bigl((1-\varsigma)b_1+\varsigma a_1-s_0\bigr)+(a_1-a_0)\Bigr].
\end{equation}
To check it, insert \eqref{shp:eq-e0} and compare coefficients on the right. That of $a_1$ is $\bigl[2\varsigma(1-\varsigma)-(1-2\varsigma)\varsigma-1\bigr]/(1-\varsigma)=(\varsigma-1)/(1-\varsigma)=-1$; that of $b_1$ is $-2\varsigma-(1-2\varsigma)=-1$; that of
$c_0$ is $(1-\varsigma)/(1-\varsigma)=1$; and that of $s_0$ is $\bigl[(1-2\varsigma)+\varsigma\bigr]/(1-\varsigma)=1$. By the two comparisons and $1-2\varsigma\ge0$ the square bracket in \eqref{shp:eq-e4} is $\ge0$. Hence
$\Delta\le2\varsigma(a_1-b_1)\le2\varsigma\,m_um_v=(1-\cos\delta)\,m_um_v$.
\steps{S-CE}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{shp:thm-even}]
Constants in the potentials change both partition functions by the same factor, so let $V_e=K_e\cos\theta$. For $N=2$ put $\sigma_x:=\cos\theta_x=\pm1$. Then $\cos(\theta_x-\theta_y)=\sigma_x\sigma_y$, the value $1\in\Z_2$ of a pin is $\sigma=-1$, and \eqref{shp:eq-even} is
Proposition~\ref{prop:isingtension} with $J_e=K_e$, since $1-\cos\pi=2$.

Let $N\ge4$. For $h>0$ consider the field model on the vertex set $U\cup D$ with the same edges and couplings, in which the pins have become free vertices, with $h_x=h$ at the vertices of $P_U\cup P_D$ and $h_x=0$ at all others. Let $Z^h_{0\xi}$ be the sum of the
weights \eqref{shp:eq-field} with the field angle $0$ in $U$ and $\xi\delta$ in $D$, $\xi\in\{0,1\}$, and $m^h_x$ the magnetisation in the state with all field angles $0$. As $h\to\infty$, $\exp(-h|P_U\cup P_D|)$ times the weight of a configuration tends to its weight in the
model with pins if all vertices of $P_U\cup P_D$ have the angle of their field, which is an angle in $L$, and to $0$ otherwise. All sums are finite. So
\begin{equation}\label{shp:eq-hlimit}
\log Z^h_{00}-\log Z^h_{01}\to\log Z_{00}-\log Z_{01},\qquad m^h_x\to\langle\cos\theta_x\rangle_{00}\qquad(h\to\infty).
\end{equation}

Fix $h$, and multiply the couplings of the cut edges, and only these, by $\lambda\in[0,1]$. Let $\Delta(\lambda)$ be the resulting value of $\log Z^h_{00}-\log Z^h_{01}$ and $m_x(\lambda)$ that of $m^h_x$. For $\lambda=0$ both partition functions are products of a
factor for $U$ and one for $D$. The factor for $U$ is the same in both, and the substitution $\theta_x\mapsto\theta_x+\delta$ at all vertices of $D$ shows that the factors for $D$ are equal. So $\Delta(0)=0$. By Lemma~\ref{shp:lem-edge}
\[
\frac{d\Delta}{d\lambda}=\sum_{e=(u,v)\ \mathrm{cut}}K_e\bigl[\langle\cos(\theta_u-\theta_v)\rangle_{00,\lambda}-\langle\cos(\theta_u-\theta_v)\rangle_{01,\lambda}\bigr]\ \le\ (1-\cos\delta)\sum_{e=(u,v)\ \mathrm{cut}}K_e\,m_u(\lambda)\,m_v(\lambda),
\]
and $0\le m_x(\lambda)\le m_x(1)=m^h_x$ by Lemma~\ref{shp:lem-rot}. Integrate from $0$ to $1$ and let $h\to\infty$. With \eqref{shp:eq-hlimit} this is \eqref{shp:eq-even}.

For one edge between two pins the left side is $K(1-\cos\delta)$ and both magnetisations are $1$.
\steps{S-CE}
\end{proof}

\begin{remark}[Larger twists; four states]\label{shp:rem-even}
The proof for $N\ge4$ uses of $\delta$ only that it is a multiple of $2\pi/N$ with $\sin\delta>0$ and $\cos\delta\ge0$; if $\delta=2\pi j/N$ with $j$ even, then $L-\delta/2=L$. So \eqref{shp:eq-even} also holds, with $1-\cos(2\pi j/N)$ in place of the constant, if the
pins of $D$ are turned by $j$ units and $0<2\pi j/N\le\pi/2$. For $N=4$ the theorem can be read off from the Ising model: with signs $\sigma,\tau$ and $\cos\theta=(\sigma+\tau)/2$, $\sin\theta=(\sigma-\tau)/2$ the four-state model is a pair of independent Ising
models with couplings $K_e/2$, the change of the pins of $D$ flips the pins of $D$ in one of them, and \eqref{shp:eq-even} is Proposition~\ref{prop:isingtension} for this one.
\steps{S-CE}
\end{remark}

\subsubsection*{Three and four states, and cut edges with a pinned end}

We return to the embedded Ising model of Section~\ref{shp:sec-transfer} and ask where the constant is lost in the proof of Theorem~\ref{thm:sharp}(iii). It is lost when the second moment of $X_x$, the mean over the orbits of $X_x(o)^2$, is bounded by $c_1(N)\,\langle\cos\theta_x\rangle_{00}$: at a pin the
second moment is $\sin^2(\pi/N)$ and the magnetisation is $1$, but $c_1(N)>\sin^2(\pi/N)$ for $N\ge5$ by \eqref{shp:eq-c1low}. Second moments can be avoided in two cases.

\begin{proposition}[Three and four states: the smaller magnetisation]\label{shp:prop-min}
Let $N\in\{3,4\}$ and $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for every edge $e$. Then, in the setting of Theorem~\ref{thm:tension},
\[
\log Z_{00}-\log Z_{01}\ \le\ \Bigl(1-\cos\frac{2\pi}N\Bigr)\sum_{e=(u,v)\ \mathrm{cut}}K_e\,\min\bigl(\langle\cos\theta_u\rangle_{00},\langle\cos\theta_v\rangle_{00}\bigr).
\]
\steps{S-CP}
\end{proposition}

\begin{theorem}[Cut edges with a pinned end]\label{shp:thm-ends}
Let $N\ge3$ and $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for every edge $e$. Then, in the setting of Theorem~\ref{thm:tension} and with $m_x=\langle\cos\theta_x\rangle_{00}$,
\begin{equation}\label{shp:eq-ends}
\log Z_{00}-\log Z_{01}\ \le\ \Bigl(1-\cos\frac{2\pi}N\Bigr)\sum_{e=(u,v)\in E_{\mathrm p}}K_e\,m_u\,m_v\ +\ 2c_1(N)\sum_{e=(u,v)\in E_{\mathrm f}}K_e\sqrt{m_u\,m_v}\,,
\end{equation}
where $E_{\mathrm p}$ is the set of the cut edges with at least one pinned end, $E_{\mathrm f}$ that of the other cut edges, and $c_1(N)$ is the number of Theorem~\ref{thm:sharp}\textup{(iii)}. In particular, if every cut edge has a pinned end, for instance if all vertices
of $D$ are pinned, then the bound \eqref{shp:eq-even} holds for every $N\ge3$. The first constant cannot be lowered.
\steps{S-CP}
\end{theorem}

In a term of the first sum one of the two factors $m_u,m_v$ is $1$. The two constants are
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
$N$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\midrule
$1-\cos(2\pi/N)$ & $\frac32$ & $1$ & $0.6909830\ldots$ & $\frac12$ & $0.3765101\ldots$ & $0.2928932\ldots$\\
$2c_1(N)$ & $\frac32$ & $1$ & $1$ & $\frac56$ & $0.7369762\ldots$ & $0.6464466\ldots$\\
\bottomrule
\end{tabular}
\end{center}
Proposition~\ref{shp:prop-min} improves Theorem~\ref{thm:sharp}(iii) for $N=3,4$, with the same constant, because the smaller of two numbers is at most their geometric mean. It also improves Theorem~\ref{thm:tension} for these $N$ and the cosine potential, where the constant
is the same, but the end has to be chosen on the same side, $U$ or $D$, for all cut edges. For $N=4$ the bound of Theorem~\ref{shp:thm-even}, with the product, is stronger still. For $N=3$ we show the form with the minimum only, and not the one with the product, unless every cut
edge has a pinned end. Theorem~\ref{shp:thm-ends} improves Theorem~\ref{thm:sharp}(iii) for odd $N\ge5$ on the graphs with cut edges that have a pinned end; for even $N$ it is contained in Theorem~\ref{shp:thm-even}, and for $N=3$ in Proposition~\ref{shp:prop-min}.

\begin{proof}[Proof of Proposition~\ref{shp:prop-min} and Theorem~\ref{shp:thm-ends}]
Let $X_x(o):=a(o_x)\,m^{\mathrm I}_x(o)$, as in the proof of Proposition~\ref{shp:prop-second}. We write $\E_{00}$ for the mean over the orbit configurations $o$ with the weights $\PP_{00}(o)$. By \eqref{shp:eq-jensen}, by Lemma~\ref{shp:lem-cond} and by the cosine case of Lemma~\ref{shp:lem-coupl},
\begin{equation}\label{shp:eq-XX}
\log Z_{00}-\log Z_{01}\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}K_e\,\E_{00}[X_uX_v].
\end{equation}
Given $o$, the signs have in the state $\langle\cdot\rangle_{00}$ the law of the Ising model with all pins $+$. So the sum rule, Lemma~\ref{lem:embedded}(c), says that
\begin{equation}\label{shp:eq-sumrule}
\E_{00}[X_x]=\langle a(k_x)s_x\rangle_{00}=\sin\frac\pi N\;m_x\qquad\text{for every vertex }x .
\end{equation}
Moreover $0\le X_x\le a(o_x)$, and at a pin $X_x=a(0)=\sin(\pi/N)$ for every $o$.

\emph{Three and four states.} For $N=3$ we have $\mathcal R=\{0\}$, and for $N=4$ we have $\mathcal R=\{0,-1\}$ with $a(0)=\sin45^\circ=\sin135^\circ=a(-1)$. In both cases $a\le\sin(\pi/N)$ on $\Z_N$. So $X_x\le\sin(\pi/N)$ and
$X_uX_v\le\sin(\pi/N)\min(X_u,X_v)$, hence, by \eqref{shp:eq-sumrule},
\[
\E_{00}[X_uX_v]\ \le\ \sin\frac\pi N\,\min\bigl(\E_{00}[X_u],\E_{00}[X_v]\bigr)=\sin^2\frac\pi N\,\min(m_u,m_v).
\]
With $2\sin^2(\pi/N)=1-\cos(2\pi/N)$ and \eqref{shp:eq-XX} this is the proposition.

\emph{A pinned end.} If $v$ is a pin, then $X_v=\sin(\pi/N)$ and $m_v=1$, so $2\E_{00}[X_uX_v]=2\sin^2(\pi/N)\,m_u=(1-\cos(2\pi/N))\,m_um_v$ by \eqref{shp:eq-sumrule}; in the same way if $u$ is a pin.

\emph{The other edges.} As in the proof of Proposition~\ref{shp:prop-second}, the Cauchy--Schwarz inequality and $X_x^2\le a(o_x)^2m_x^{\mathrm I}(o)$ give $\E_{00}[X_uX_v]\le\sqrt{Q_uQ_v}$, and $Q_x\le c_1(N)\,m_x$ by Lemma~\ref{shp:lem-fourier}. So
$2\E_{00}[X_uX_v]\le2c_1(N)\sqrt{m_um_v}$. Insert these bounds in \eqref{shp:eq-XX}. For one edge between two pins there is equality, so the first constant cannot be lowered.
\steps{S-CP}
\end{proof}

\subsubsection*{Five states: cut edges with one end in common}

For $N=5$ the factor $a$ takes the two values $\sin36^\circ<\sin72^\circ$ on $\mathcal R$, and the argument for three and four states fails. If all cut edges end at the same vertex $v$ of $D$, the influence of $U$ on the rest of the system goes through the single spin $k_v$, and one can compare
the values $k_v=0,1,2$ one after the other. For the step from $1$ to $2$ a second reflection is needed.

\begin{theorem}[Five states, cut edges with a common end]\label{shp:thm-common}
Let $N=5$ and $V_e=K_e\cos\theta+\mathrm{const}$ with $K_e\ge0$ for every edge $e$, and suppose, in the setting of Theorem~\ref{thm:tension}, that all cut edges have the same end $v$ in $D$, and that $v$ is not pinned. Then
\begin{equation}\label{shp:eq-common}
\log Z_{00}-\log Z_{01}\ \le\ (1-\cos72^\circ)\Bigl(\sum_{e\ \mathrm{cut}}K_e\Bigr)\langle\cos\theta_v\rangle_{00}.
\end{equation}
The same holds with $u$ in place of $v$ if all cut edges have the same end $u$ in $U$, and $u$ is not pinned.
\steps{S-CP}
\end{theorem}

If $v$ is a pin, all cut edges have a pinned end, and Theorem~\ref{shp:thm-ends} applies. For such graphs the theorem improves the bound \eqref{ten:eq-tension5} of Proposition~\ref{prop:const5}(a) for the cosine potential, used with the magnetisation of $v$: the constant $\sqrt5/2$ is
multiplied by $2(1-\cos72^\circ)/\sqrt5=1/\varphi=0.6180\ldots$. A comparison with the first bound of Theorem~\ref{thm:sharp}(i) can go either way. Let there be a single cut edge $(u,v)$, with a small coupling $\epsilon>0$; the two bounds are then
$\epsilon\sqrt{q_uq_v}$ and $(1-\cos72^\circ)\,\epsilon\,m_v$. First let $u$ be a pin and let $v$ have no other edge; the pins of $D$ are isolated vertices. Then $q_u=1-\cos72^\circ$, and $m_v$ and $q_v$ are both $\epsilon/2+O(\epsilon^2)$, so \eqref{shp:eq-common} is the smaller bound if $\epsilon$ is small.
Secondly let $u$ be unpinned with no other edge, the pins of $U$ being isolated, and let $v$ be joined to a pin of $D$ by an edge with a fixed positive coupling. As $\epsilon\to0$, $q_u$ tends to $0$ and $m_v$ to a positive number, so the bound of Theorem~\ref{thm:sharp}(i) is the smaller one if $\epsilon$ is small.

For the proof we need the reflections $k\mapsto A-k$ of $\Z_N$ for other $A$ than $1$. The next lemma is what Lemma~\ref{lem:embedded} and Proposition~\ref{prop:isingtension} give for them in the case of the cosine potential; the values of the pins need not be $0$ and $1$.

\begin{lemma}[Other reflections, cosine potential]\label{shp:lem-refl}
Let $N\ge2$ and $A\in\{0,1,\dots,N-1\}$, and put
\[
S(k):=\sin\Bigl(\frac{\pi A}N-\frac{2\pi k}N\Bigr),\qquad k\in\Z_N .
\]
Let a finite multigraph without loops have the vertex set $U\cup D$ \textup{(}disjoint\textup{)} and the couplings $K_e\ge0$, and let the spins of the vertices in $P_U\subset U$ and $P_D\subset D$ be fixed to values $l_x$ with $S(l_x)\ge0$. Let $Z^+$ be the partition function with the weight
$\exp(\sum_{e=(x,y)}K_e\cos(\theta_x-\theta_y))$ and $\PP^+$, $\E^+$ the corresponding probability and expectation; let $Z^-$ be the partition function with $l_x$ replaced by $A-l_x$ at the vertices of $P_D$.

\textup{(i)} There are functions $X_x$, $x\in U\cup D$, of the configuration with $0\le X_x\le|S(k_x)|$ and
\[
\log Z^+-\log Z^-\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}K_e\,\E^+[X_uX_v].
\]
\textup{(ii)} If $S(k)>0$, then $\PP^+(k_x=k)\ge\PP^+(k_x=A-k)$ for every vertex $x$.
\steps{S-CP}
\end{lemma}

\begin{proof}
Put $C(k):=\cos(\frac{2\pi k}N-\frac{\pi A}N)$ and $\rho(k):=A-k$. Then $S(\rho(k))=-S(k)$, $C(\rho(k))=C(k)$, and
\[
\cos(\theta_x-\theta_y)=C(k_x)\,C(k_y)+S(k_x)\,S(k_y).
\]
Let $\omega=(\omega_x)$ be the configuration of the orbits $\omega_x=\{k_x,A-k_x\}$. The numbers $C(k_x)$ and $r_x:=|S(k_x)|$ depend on $\omega_x$ only. Call $x$ active if $r_x>0$. At an active vertex the two elements of $\omega_x$ are distinguished by the sign $s_x=\pm1$ of $S(k_x)$. If $r_x=0$, then
$2k_x=A$ in $\Z_N$, the orbit has one element, and $k_x$ is determined by $\omega_x$. (For even $N$ there can be two such points; they are different orbits.) Pins have fixed orbits; an active pin has the sign $+1$ in $Z^+$, and in $Z^-$ it has the sign $+1$ in $P_U$ and $-1$ in $P_D$. So, given $\omega$, a
configuration is a choice of signs at the active vertices that are not pinned, and the weight is
\[
W(\omega)\,\exp\Bigl(\sum_{e=(x,y)}K_er_xr_y\,s_xs_y\Bigr),\qquad W(\omega)=\exp\Bigl(\sum_{e=(x,y)}K_eC(k_x)C(k_y)\Bigr)>0 ,
\]
where the sum with the signs runs over the edges with two active ends. The factor $W(\omega)$ is the same for $Z^+$ and $Z^-$. Hence $Z^\pm=\sum_\omega W(\omega)Z^{\mathrm I}_\omega(+,\pm)$ with the partition functions of the Ising model of Proposition~\ref{prop:isingtension} on the
active vertices, with the couplings $K_er_xr_y\ge0$. Let $m^{\mathrm I}_x(\omega)$ be the mean of $s_x$ in this model with all pins $+1$ if $x$ is active, and $0$ otherwise. By Lemma~\ref{lem:duplicate}(b) $0\le m^{\mathrm I}_x(\omega)\le1$. Under $\PP^+$ the orbits have the law $\PP^+(\omega)=W(\omega)Z^{\mathrm I}_\omega(+,+)/Z^+$,
and given $\omega$ the signs have the law of this Ising model with all pins $+1$.

(i) We have $Z^-/Z^+=\sum_\omega\PP^+(\omega)\,Z^{\mathrm I}_\omega(+,-)/Z^{\mathrm I}_\omega(+,+)$. Jensen's inequality for the convex function $-\log$ and Proposition~\ref{prop:isingtension} give
\begin{align*}
\log Z^+-\log Z^-&\le\sum_\omega\PP^+(\omega)\bigl[\log Z^{\mathrm I}_\omega(+,+)-\log Z^{\mathrm I}_\omega(+,-)\bigr]\\
&\le2\sum_{e=(u,v)\ \mathrm{cut}}K_e\sum_\omega\PP^+(\omega)\,r_u\,m^{\mathrm I}_u(\omega)\,r_v\,m^{\mathrm I}_v(\omega).
\end{align*}
Put $X_x:=r_x\,m^{\mathrm I}_x(\omega)$.

(ii) If $S(k)>0$, then on $\{\omega_x=\{k,A-k\}\}$ the vertex $x$ is active, with $s_x=1$ for $k_x=k$ and $s_x=-1$ for $k_x=A-k$. So
$\PP^+(k_x=k)-\PP^+(k_x=A-k)=\sum_{\omega:\,\omega_x=\{k,A-k\}}\PP^+(\omega)\,m^{\mathrm I}_x(\omega)\ge0$.
\steps{S-CP}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{shp:thm-common}]
Constants in the potentials do not matter, so let $V_e=K_e\cos\theta$. Put $K:=\sum_{e\ \mathrm{cut}}K_e$ and $\gamma_k:=\cos(72^\circ k)$. For $k\in\Z_5$ let $f(k)$ be the partition function of the edges inside $U$ and the cut edges, with the pins of $U$ at $0$ and $k_v=k$, and let $g(k)$ be the partition function of
the edges inside $D$, with the pins of $D$ at $0$ and $k_v=k$; the sums are over the spins that are not pinned, except $k_v$. Both functions are positive and even. Put $F:=\log f$ and $\pi_k:=\langle1\{k_v=k\}\rangle_{00}$; both are even in $k$.

\emph{Reduction to the values of $k_v$.} We have $Z_{00}=\sum_kf(k)g(k)$ and $\pi_k=f(k)g(k)/Z_{00}$. If the pins of $D$ are at $1$, we shift all spins of $D$ by one unit and get $Z_{01}=\sum_kf(k+1)g(k)$. Jensen's inequality gives
$\log(Z_{01}/Z_{00})\ge\sum_k\pi_k(F(k+1)-F(k))$. We sort the terms with $F(-k)=F(k)$ and $\pi_{-k}=\pi_k$; the term with $k=2$ vanishes, since $F(3)=F(2)$. So
\begin{equation}\label{shp:eq-c51}
\log Z_{00}-\log Z_{01}\ \le\ \sum_{k\in\Z_5}\pi_k\bigl(F(k)-F(k+1)\bigr)=(\pi_0-\pi_1)\bigl(F(0)-F(1)\bigr)+(\pi_1-\pi_2)\bigl(F(1)-F(2)\bigr).
\end{equation}

\emph{The weights are non-negative: $\pi_0\ge\pi_1\ge\pi_2$.} Use Lemma~\ref{shp:lem-refl}(ii) for the whole graph with all pins at $0$. For $A=1$ we have $S(0)=\sin36^\circ>0$, so the pins are admissible, and $\pi_0\ge\pi_1$. For $A=3$ we have $S(0)=\sin108^\circ>0$, so the pins are admissible, and
$S(1)=\sin36^\circ>0$; so $\pi_1\ge\pi_2$.

\emph{The step from $0$ to $1$: $F(0)-F(1)\le K(1-\gamma_1)$.} Consider the graph of the vertices $U\cup\{v\}$ with the edges inside $U$ and the cut edges, with $v$ as the only vertex on the side of $D$ and as a pin. Its partition functions $Z_{00}$ and $Z_{01}$ are $f(0)$ and $f(1)$. Every cut edge has a
pinned end, and Theorem~\ref{shp:thm-ends} with magnetisations $\le1$ gives the bound.

\emph{The step from $1$ to $2$: $F(1)-F(2)\le K(\gamma_1-\gamma_2)$.} Take the same graph, the pins of $U$ at $0$ and $v$ at $1$, and $A=3$. The values of $S$ at the pins are $\sin108^\circ$ and $\sin36^\circ$, both positive, and the reflection takes the value $1$ of $v$ to $2$. So $Z^+=f(1)$ and $Z^-=f(2)$ in
Lemma~\ref{shp:lem-refl}(i). For $k=0,1,2,3,4$ the number $|S(k)|$ is $\sin72^\circ,\sin36^\circ,\sin36^\circ,\sin72^\circ,0$. Hence $X_v\le\sin36^\circ$, $X_u\le\sin72^\circ$, and
\[
F(1)-F(2)\ \le\ 2K\sin36^\circ\sin72^\circ=K(\cos36^\circ+\cos72^\circ)=K(\gamma_1-\gamma_2).
\]

\emph{Conclusion.} Insert the two bounds in \eqref{shp:eq-c51}, whose weights are $\ge0$. The sum by parts used there, read backwards with the even function $\gamma$ in place of $F$, gives
\begin{align*}
\log Z_{00}-\log Z_{01}&\le K\bigl[(\pi_0-\pi_1)(\gamma_0-\gamma_1)+(\pi_1-\pi_2)(\gamma_1-\gamma_2)\bigr]\\
&=K\sum_{k\in\Z_5}\pi_k(\gamma_k-\gamma_{k+1})=K\langle\cos\theta_v-\cos(\theta_v+72^\circ)\rangle_{00}.
\end{align*}
As $\langle\sin\theta_v\rangle_{00}=0$, the last expectation is $(1-\cos72^\circ)\langle\cos\theta_v\rangle_{00}$. This is \eqref{shp:eq-common}.

If the cut edges have a common end $u$ in $U$, exchange the names of $U$ and $D$. The state $\langle\cdot\rangle_{00}$ and $Z_{00}$ do not change, and $Z_{01}$ does not change either, by the substitution $k\mapsto1-k$ at all vertices.
\steps{S-CP}
\end{proof}

\begin{remark}[Why five states]\label{shp:rem-whyfive}
For $N\ge6$ this proof does not work, because the step bounds $F(k)-F(k+1)\le K(\cos\frac{2\pi k}N-\cos\frac{2\pi(k+1)}N)$, with $K$ the sum of the cut couplings, are not all true. Let $U$ consist of a pin and one vertex $u$, joined to the pin and to $v$ by edges with the same coupling $\lambda$; so $K=\lambda$. As
$\lambda\to\infty$, $F(j)/\lambda$ tends to $M_j:=\max_{k\in\Z_N}(\cos\theta_k+\cos(\theta_k-\theta_j))$, and for $0\le j\le N/2$ this is $2\cos\frac{\pi j}N$ if $j$ is even and $2\cos\frac{\pi j}N\cos\frac\pi N$ if $j$ is odd. Let $k:=\lfloor N/2\rfloor-1$ and $x:=\pi/(2N)$. For even $N$ we have $M_{k+1}=0$ and
$M_k\ge2\sin2x\cos2x$, which is larger than $\cos\frac{2\pi k}N-\cos\frac{2\pi(k+1)}N=2\sin^22x$, since $2x<\pi/4$. For odd $N$ the difference of the cosines is $2\sin2x\sin4x$, while $M_k-M_{k+1}$ is $2\sin2x\cos x$ if $k$ is even and $2\sin2x\cos3x$ if $k$ is odd. The first is larger than
$2\sin2x\sin4x$ if $5x<\pi/2$, that is, for $N\ge7$, and the second if $7x<\pi/2$, that is, for $N\ge9$; and for $N=7$ the number $k=2$ is even. So for every $N\ge6$ one of the step bounds fails if $\lambda$ is large. This concerns the proof and not the inequality \eqref{shp:eq-common}.
\steps{S-CP}
\end{remark}

\begin{remark}[What is not shown]\label{shp:rem-notshown}
For odd $N\ge5$ and a general cut we do not show a bound with the constant $1-\cos(2\pi/N)$, neither with the product nor with the geometric mean, the smaller one, or one given end of the magnetisations. For odd $N$ Lemma~\ref{shp:lem-cone} is not available, and the proofs of Proposition~\ref{shp:prop-min}
and Theorem~\ref{shp:thm-common} use $N\le4$ and, besides $N=5$, the single common end. In the application of Section~\ref{shp:sec-dual} the cut has many edges with different unpinned ends on both sides. So for $N=5$ the constants of the theorems on decay rates, Theorems~\ref{thm:decayorder}
and~\ref{thm:sharpdecay}, and of the bounds at the self-dual points do not profit from the bounds of this subsection. (The small improvement in Corollary~\ref{shp:cor-degfour} has another source, the number of edges at the ends of the cut edges.)

A numerical search on small graphs found no violation of the bound with the constant $1-\cos(2\pi/N)$ and the geometric mean, the magnetisation of either end, or the smaller one. It covered 21 families of graphs and 201 combinations of a family, a number of states $N$ between $2$ and $12$, the kind of the potential
and a number of unpinned vertices; in 37 of them the potential was the cosine and $N=5$, with at most $10$ unpinned vertices and only a few starting points for the largest graphs. The couplings were optimised in floating-point arithmetic, and the 676 candidates in which the
ratio of the two sides came within $10^{-9}$ of $1$ or exceeded it were evaluated again in ball arithmetic; no ratio above $1$ was found. The bound with the product was not part of this search. It was tested for $N=5$ in ball arithmetic on $181159$ random instances with at most three unpinned vertices, also without a violation.
These are searches on small graphs and not evidence of a proof, and nothing in this paper uses them.
\steps{S-CP}
\end{remark}

\section{The sharper bound at the dual point}\label{shp:sec-dual}

We now put the geometric-mean bound in the place of the one-ended bound in the argument that led to Theorem~\ref{thm:decayorder}. The result is the inequality of
that theorem with a constant smaller by the factor $2/\sqrt5$, and with a further negative term from the second harmonic. The mechanism is unchanged:
boundary duality turns the decay of the free two-point function into a tension of the dual model, and the tension is bounded by the magnetisations along a cut. 
This combination is that of~\cite{BLP80} for the Ising model, with an analogue in~\cite{LMR86} for the Potts model; see the opening of Section~\ref{dua:sec-decayorder}. What is
new here compared with Theorem~\ref{thm:decayorder} is that the bound contains the magnetisations of \emph{both} ends of every cut edge. So the cut has to be placed in such a way that both of its sides
lie deep inside the dual box, and this is the only point that needs care. The sharper constant does not change the alternative of
Theorem~\ref{thm:dichotomy}, which rests on the one-ended bound alone.

The notation is that of Definition~\ref{def:quantities}. Of the $0$-state we now need, besides the magnetisations $\bar m_R$ and $m_0$, the second harmonic
$M_2=\langle\cos2\theta_0\rangle^0$, which is non-negative by Proposition~\ref{prop:ginibre}(f). The dual weight $w^*$ of a weight $w$ is that of Definition~\ref{dua:def-dual}.

In the next theorem $R_0$ is the half-width of the boxes placed around the two ends of a cut edge; the geometry of Theorem~\ref{thm:decayorder} is used with $R=R_0+1$ (Lemma~\ref{shp:lem-deep}).

\begin{theorem}[Decay forces order, sharper form]\label{thm:sharpdecay}
Let $N=5$, and let $w$ be a weight in $\mathcal C$ whose dual weight $w^*$ is in $\mathcal C$, with parameters $(K_1^*,K_2^*)$. Let $G(n)$ and $\mu(w)$ belong to $w$, and let
$\bar m_R^*$, $m_0(w^*)$ and $M_2^*$ be the numbers $\bar m_R$, $m_0$ and $M_2$ for $w^*$. Then for all $n\ge1$ and $R_0\ge0$
\begin{equation}\label{shp:eq-finite}
-\log G(n)\ \le\ (K_1^*+\varphi^2K_2^*)\Bigl[(n+2)\bigl(\bar m_{R_0}^*-\cos72^\circ\,M_2^*\bigr)+2(1-\cos72^\circ)(R_0+1)\Bigr].
\end{equation}
Consequently
\begin{equation}\label{shp:eq-rate}
\mu(w)\ \le\ (K_1^*+\varphi^2K_2^*)\bigl(m_0(w^*)-\cos72^\circ\,M_2^*\bigr)\ \le\ (K_1^*+\varphi^2K_2^*)\,m_0(w^*).
\end{equation}
\steps{S62, S63}
\end{theorem}

The constant in front of $m_0(w^*)$ is $2/\sqrt5=0.8944\ldots$ times that of Theorem~\ref{thm:decayorder}. It is not optimal: since the ends of the cut edges are not pinned and have only four edges each (Lemma~\ref{shp:lem-deep}), it can be lowered slightly (Corollary~\ref{shp:cor-degfour}; at $T_{\mathrm{sd}}$ by less than one per cent, which changes no conclusion).

\subsection{Where the cut runs}

We recall the geometry of Lemma~\ref{dua:lem-cut}. For $n\ge1$ and $R\ge0$ the primal box $B$ has the vertices $\{-R,\dots,n+R\}\times\{0,\dots,2R+1\}$, and the two sites whose correlation is
studied are $(0,0)$ and $(n,0)$ on its bottom side. The dual spins sit on the unit squares of $B$, named by their lower left corners; the set of squares is
\[
Q=\{-R,\dots,n+R-1\}\times\{0,\dots,2R\}.
\]
The outer face is divided into two further dual vertices: the sector $\mathbf a$, below the bottom side between the two sites, and the sector $\mathbf b$, the rest. The set $U$ consists of $\mathbf a$ and the block of the squares
$(i,j)$ with $0\le i\le n-1$ and $0\le j\le R$; all other squares and $\mathbf b$ form $D$. The cut consists of $n$ edges through the top of the block and $R+1$ edges through each of its two
vertical sides; see Figure~\ref{fig:shp-deepcut}. In the state with $\mathbf a$ and $\mathbf b$ at $0$ the squares carry the $0$-state of the set $Q$ for the weight $w^*$.
\begin{figure}[ht]
\centering
\includegraphics{fig_shp-deepcut.pdf}
\caption{The cut for $n$ and $R=R_0+1$ (drawn: $n=10$, $R=3$, $R_0=2$). The set $U$ is the sector $\mathbf a$ together with the shaded
block of squares; all other squares and the sector $\mathbf b$ form $D$. The thick contour crosses the edges of the cut, one for each
unit of its length. For the $n+2$ deep cut edges (black) the box of half-width $R_0$ around either end lies inside $Q$; the $2(R_0+1)$
shallow edges near the bottom (grey) are bounded trivially. Two deep edges are shown as dual edges, one through the top of the block
and the highest one through its left side: the end in $U$ (circle) with its box (dashed), and the end in $D$ (square) with its box
(dotted).}
\label{fig:shp-deepcut}
\end{figure}

For the one-ended bound it was enough that the ends in $U$ are deep. The ends in $D$ need not be: if $R=0$, all of them are the pinned vertex $\mathbf b$. One extra layer of squares removes this.

\begin{lemma}[Both ends of the cut edges are deep]\label{shp:lem-deep}
Let $n\ge1$, $R_0\ge0$, and take the geometry above with $R:=R_0+1$. Then every one of the $n+2R+2$ cut edges joins two squares of $Q$; no cut edge ends at $\mathbf a$ or
$\mathbf b$. For the $n$ edges through the top of the block and the highest edge through each vertical side, both ends $f$ satisfy $f+L_{R_0}\subset Q$. The remaining cut
edges are $2(R_0+1)$ in number.
\steps{S61}
\end{lemma}

\begin{proof}
The ends in $U$ are squares, because $\mathbf a$ has neighbours only in the block; those of the $n+2$ edges in question are of the form $(i,R)$ with $0\le i\le n-1$, and already $(i,R)+L_R\subset Q$. The ends in $D$ are
$(i,R+1)$ with $0\le i\le n-1$ above the block, and $(-1,j)$ and $(n,j)$ with $0\le j\le R$ at its sides. As $R\ge1$, we have $R+1\le2R$, $-1\ge-R$ and
$n\le n+R-1$, so all these are in $Q$. For $(i,R+1)$ the translated box $(i,R+1)+L_{R_0}$ has first coordinates between $i-R_0\ge-R$ and $i+R_0\le n+R-1$, and second coordinates between $2$ and
$2R$. For $(-1,R)$ the first coordinates run from $-1-R_0=-R$ to $-1+R_0\le n+R-1$ and the second from $1$ to $R+R_0\le2R$. For $(n,R)$ the first run from
$n-R_0\ge-R$ to $n+R_0=n+R-1$, and the second as before. So all these boxes are in $Q$. The remaining edges are $R$ on each side, together $2R=2(R_0+1)$.
\steps{S31, S61}
\end{proof}

\subsection{Proof of the sharper bound}

The proof repeats the links of the proof of Theorem~\ref{thm:decayorder}: free box, duality, tension bound, magnetisation at a deep square. Two points are different. The number $q_f$ contains the second harmonic with a negative
coefficient, so a \emph{lower} bound for that harmonic is needed, and the $0$-state gives it: finite-volume expectations with zero
boundary condition lie above their infinite-volume limits. And the shallow edges are bounded by $q_f\le1-\cos72^\circ$ instead of $1$.

\begin{proof}[Proof of Theorem~\ref{thm:sharpdecay}]
Put $\kappa^*:=K_1^*+\varphi^2K_2^*$ and $R:=R_0+1$. A translate of the box $B$ is a finite subset of $\Z^2$, so $G(n)$ is at least the expectation of
$\cos(\theta_{(0,0)}-\theta_{(n,0)})$ in the free state on $B$ (Proposition~\ref{prop:ginibre}(e),~(f)). By boundary duality, Proposition~\ref{prop:duality}, this expectation is
$Z_{01}/Z_{00}$ for the graph of the squares, $\mathbf a$ and $\mathbf b$, with the potential $\log w^*$ on every edge and the pins $P_U=\{\mathbf a\}$, $P_D=\{\mathbf b\}$. Since $w^*$ is in
$\mathcal C$, Theorem~\ref{thm:sharp}(i) applies and gives
\[
-\log G(n)\ \le\ \log Z_{00}-\log Z_{01}\ \le\ \kappa^*\sum_{e=(u,v)\ \mathrm{cut}}\sqrt{q_uq_v}.
\]
By Lemma~\ref{shp:lem-deep} both ends of every cut edge are squares, and for a square $f$
\[
q_f=\langle\cos\theta_f\rangle^0_Q-\cos72^\circ\,\langle\cos2\theta_f\rangle^0_Q ,
\]
the expectations being those of the $0$-state of $Q$ for $w^*$. In the $0$-state the expectations of $\cos\theta_f$ and $\cos2\theta_f$ do not increase when the finite set is enlarged (Proposition~\ref{prop:ginibre}(e)). So
$\langle\cos\theta_f\rangle_Q^0\le \bar m_{R_0}^*$ if $f+L_{R_0}\subset Q$, and $\langle\cos2\theta_f\rangle^0_Q\ge M_2^*$ for every square $f$, since the infinite-volume value is the infimum over all
finite sets and does not depend on $f$. Hence $0\le q_f\le \bar m_{R_0}^*-\cos72^\circ M_2^*$ at both ends of the $n+2$ deep edges. For the other $2(R_0+1)$ edges
$\sqrt{q_uq_v}\le1-\cos72^\circ$ by Lemma~\ref{shp:lem-q5}. The sum of these bounds is \eqref{shp:eq-finite}.

For \eqref{shp:eq-rate} fix $R_0$, divide \eqref{shp:eq-finite} by $n$ and let $n\to\infty$; this gives $\mu(w)\le\kappa^*(\bar m_{R_0}^*-\cos72^\circ M_2^*)$. The left side does not depend on
$R_0$. Let $R_0\to\infty$. The last inequality holds because $M_2^*\ge0$ and $\cos72^\circ>0$.
\steps{S62, S63}
\end{proof}

\subsection{The self-dual points}

At a self-dual weight the two sides of \eqref{shp:eq-rate} belong to the same model. For the cosine model this happens at one coupling, the solution $K_{\mathrm{sd}}$ of
\eqref{dua:eq-Ksd}.

\begin{corollary}[The sharper constant at the self-dual points]\label{shp:cor-selfdual}
\textup{(i)} For every self-dual weight in $\mathcal C$, with parameters $(K_1,K_2)$,
\[
\mu\ \le\ (K_1+\varphi^2K_2)\,(m_0-\cos72^\circ\,M_2)\ \le\ (K_1+\varphi^2K_2)\,m_0 .
\]
\textup{(ii)} For the five-state cosine model at $T_{\mathrm{sd}}$,
\[
\mu\ \le\ K_{\mathrm{sd}}\,(m_0-\cos72^\circ\,M_2)\ \le\ K_{\mathrm{sd}}\,m_0\ \le\ 1.0763181\,m_0 .
\]
The constants $K_1+\varphi^2K_2$ and $K_{\mathrm{sd}}$ in front of $m_0$ are $2/\sqrt5$ times those of Theorems~\ref{thm:segment} and~\ref{thm:dichotomy}.
\steps{S64}
\end{corollary}

\begin{proof}
Part (i) is \eqref{shp:eq-rate} with $w^*=w$. In part (ii) the weight has the parameters $(K_{\mathrm{sd}},0)$, which are in $\mathcal C$, and is self-dual. The left side of \eqref{dua:eq-Ksd} is strictly decreasing in $K$, as $p,r>0$, and $K_{\mathrm{sd}}$ is its only point with the value $1/\varphi$. At
$K=1.0763181$ it equals $0.61803397209\ldots$, which is less than $1/\varphi=0.61803398874\ldots$ (certified in interval (ball) arithmetic). So
$K_{\mathrm{sd}}<1.0763181$, and $m_0\ge0$. The last statement is $\frac{\sqrt5}2\cdot\frac2{\sqrt5}=1$.
\steps{S28, S64}
\end{proof}

\subsection{A refinement when the cut edges end at vertices with four edges}\label{shp:sec-degfour}

The constant $1$ in front of $\kappa_e\sqrt{q_uq_v}$ in Theorem~\ref{thm:sharp}(i) cannot be lowered on all graphs, because of a single edge between two pins. In the application to the square lattice no cut edge ends at a
pin, and every end of a cut edge is an end of only four edges. We now use this to lower the constant slightly. The proof of Theorem~\ref{thm:sharp} bounds the square of a conditional mean sign by the mean sign itself, $m^2\le m$. This is an
equality only if $m=0$ or $m=1$, and the sign at an unpinned vertex with four edges of bounded strength is not fixed: given the other signs, its mean is the hyperbolic tangent of a bounded number. The gain is small, less than one per cent at $T_{\mathrm{sd}}$, and it does not change the
alternative of Theorem~\ref{thm:dichotomy}.

For $\kappa>0$ and $s>0$ put
\begin{equation}\label{shp:eq-Fkappa}
F_\kappa(s):=\int_0^1\tanh\bigl((3+\lambda)\,\kappa\,s\sin72^\circ\bigr)\,d\lambda
=\frac{\log\cosh(4\kappa s\sin72^\circ)-\log\cosh(3\kappa s\sin72^\circ)}{\kappa s\sin72^\circ},
\end{equation}
and, with $p,r$ of \eqref{ten:eq-pr},
\begin{equation}\label{shp:eq-ABkappa}
A_\kappa:=\frac{2p^2}5\,F_\kappa(\sin36^\circ)+\frac r{\sqrt5}\,F_\kappa(\sin72^\circ),\qquad
B_\kappa:=\frac12\,F_\kappa(\sin36^\circ)-\frac r{\sqrt5}\,F_\kappa(\sin72^\circ).
\end{equation}
The hyperbolic tangent is strictly increasing and less than $1$, so $0<F_\kappa(\sin36^\circ)<F_\kappa(\sin72^\circ)<1$, and $F_\kappa(s)$ increases with $\kappa$. We have $\frac{2p^2}5=\frac{3-\sqrt5}4$ and $\frac r{\sqrt5}=\frac{1+\sqrt5}4$. The sum of these two numbers is $1$, and
the second one is larger than $\frac12$. Hence
\begin{equation}\label{shp:eq-ABsign}
0<A_\kappa<1,\qquad B_\kappa<0 .
\end{equation}
If both values of $F_\kappa$ are replaced by $1$, then $A_\kappa$ becomes $1$ and $B_\kappa$ becomes $\frac12-\frac{1+\sqrt5}4=-\cos72^\circ$, the coefficients in the definition of $q_x$.

\begin{proposition}[A refinement when the cut edges end at unpinned vertices with at most four edges]\label{shp:prop-degfour}
In the setting of Theorem~\ref{thm:sharp}\textup{(i)} suppose that every vertex $x$ that is an end of a cut edge is not a pin and is an end of at most four edges, parallel edges counted separately. Let $\kappa>0$ be such that
$\kappa_e\le\kappa$ for every edge $e$, and put
\[
q'_x:=A_\kappa\,\langle\cos\theta_x\rangle_{00}+B_\kappa\,\langle\cos2\theta_x\rangle_{00} .
\]
Then $0\le q'_x\le F_\kappa(\sin72^\circ)\,q_x$ for every vertex $x$, and
\begin{equation}\label{shp:eq-degfour}
\log Z_{00}-\log Z_{01}\ \le\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\sqrt{q'_uq'_v}\ \le\ \frac12\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\,(q'_u+q'_v).
\end{equation}
\end{proposition}

The proof is that of Theorem~\ref{thm:sharp}(i) with two changes. The integral over the factor $\lambda$ in front of the cut couplings is kept until the end, and the estimate $m^2\le m$ for the mean of a sign is replaced by $m^2\le m\tanh(\cdot)$, which uses the hypotheses on the ends of the cut edges. The factor $\lambda$ multiplies the couplings of the conditional Ising models only. The orbits always have the law $\PP_{00}$ that belongs to the
full couplings.

\begin{proof}
\emph{The tension with the integral kept.} Fix an orbit configuration $o$ and consider the Ising model of Lemma~\ref{shp:lem-cond} with all pins $+$, with the couplings $J_e(o)$ of the cut edges multiplied by $\lambda\in[0,1]$. Let $m_x^{\mathrm I}(o,\lambda)$ be the mean of $s_x$
in this model, and $m_x^{\mathrm I}(o,\lambda):=0$ if $o_x=\{k_*\}$. So $m_x^{\mathrm I}(o,1)=m_x^{\mathrm I}(o)$. Put $X_x(o,\lambda):=a(o_x)\,m_x^{\mathrm I}(o,\lambda)\ge0$. In the proof of Proposition~\ref{prop:isingtension} we integrate
the bound on the derivative without replacing $m_x(\lambda)$ by $m_x(1)$. With Lemma~\ref{shp:lem-coupl} this gives
\[
\log Z^{\mathrm I}_o(+,+)-\log Z^{\mathrm I}_o(+,-)\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\int_0^1X_u(o,\lambda)\,X_v(o,\lambda)\,d\lambda .
\]
We insert this in \eqref{shp:eq-jensen} and apply the Cauchy--Schwarz inequality to the sum over $o$ and the integral over $\lambda$ together. With
\[
Q'_x:=\sum_o\PP_{00}(o)\int_0^1X_x(o,\lambda)^2\,d\lambda
\]
the result is
\begin{equation}\label{shp:eq-Qprime}
\log Z_{00}-\log Z_{01}\ \le\ 2\sum_{e=(u,v)\ \mathrm{cut}}\kappa_e\sqrt{Q'_uQ'_v} .
\end{equation}

\emph{The mean of one sign.} Let $x$ be an end of a cut edge and let $o_x\ne\{k_*\}$. We show
\begin{equation}\label{shp:eq-tanh}
0\ \le\ m_x^{\mathrm I}(o,\lambda)\ \le\ m_x^{\mathrm I}(o),\qquad m_x^{\mathrm I}(o,\lambda)\ \le\ \tanh\bigl((3+\lambda)\,\kappa\,a(o_x)\sin72^\circ\bigr).
\end{equation}
The first two inequalities hold because the magnetisations are $\ge0$ and non-decreasing in the couplings (Lemma~\ref{lem:duplicate}(b)). For the third, note that $x$ is not a pin, and condition on the signs of all other vertices. Then $s_x=\pm1$ has a probability proportional to
$e^{\pm h}$, where $h$ is the sum, over the edges $e$ from $x$ to an active vertex $y$, of $J_e(o)s_y$, with the additional factor $\lambda$ if $e$ is a cut edge. So the conditional mean of $s_x$ is $\tanh h$. By Lemma~\ref{shp:lem-coupl}, $\kappa_e\le\kappa$ and $a\le\sin72^\circ$, each $J_e(o)$ is at
most $\kappa\,a(o_x)\sin72^\circ$. There are at most four edges at $x$, and at least one of them is a cut edge. Hence $h\le(3+\lambda)\,\kappa\,a(o_x)\sin72^\circ$ for all values of the other signs, and the mean of $\tanh h$ has the bound in \eqref{shp:eq-tanh}.

\emph{The second moment.} By \eqref{shp:eq-tanh}, for such $x$ and $o$,
\[
\int_0^1m_x^{\mathrm I}(o,\lambda)^2\,d\lambda\ \le\ m_x^{\mathrm I}(o)\int_0^1\tanh\bigl((3+\lambda)\,\kappa\,a(o_x)\sin72^\circ\bigr)\,d\lambda=F_\kappa\bigl(a(o_x)\bigr)\,m_x^{\mathrm I}(o).
\]
Given $o$, the signs in the state $\langle\cdot\rangle_{00}$ have the law of the Ising model with $\lambda=1$. So for every end $x$ of a cut edge
\begin{equation}\label{shp:eq-Qprimebound}
2Q'_x\ \le\ \bigl\langle2a(k_x)^2F_\kappa(a(k_x))\,s_x\bigr\rangle_{00},
\end{equation}
where the function on the right side is read as $0$ at $k_*$, where $s=0$.

\emph{Evaluation.} We show that the right side of \eqref{shp:eq-Qprimebound} is $q'_x$, for every vertex $x$. Let $\pi_j$ be the probability of $k_x=j$ in the state $\langle\cdot\rangle_{00}$. This state is invariant under $k\mapsto-k$, so $\pi_{-j}=\pi_j$. As in the proof of
Lemma~\ref{shp:lem-q5}, $2a^2s$ has the values $p$ and $-p$ at $k=0$ and $k=1$, and $r$ and $-r$ at $k=-1$ and $k=2$. So the right side of \eqref{shp:eq-Qprimebound} is
\[
p\,F_\kappa(\sin36^\circ)\,(\pi_0-\pi_1)+r\,F_\kappa(\sin72^\circ)\,(\pi_1-\pi_2).
\]
Write $m=\langle\cos\theta_x\rangle_{00}$ and $M=\langle\cos2\theta_x\rangle_{00}$. Fourier inversion on $\Z_5$ gives $\pi_j=\frac15\bigl(1+2m\cos\frac{2\pi j}5+2M\cos\frac{4\pi j}5\bigr)$, hence
\[
\pi_0-\pi_1=\tfrac25\,(p\,m+r\,M),\qquad\pi_1-\pi_2=\tfrac25\,(\cos72^\circ-\cos144^\circ)(m-M)=\tfrac1{\sqrt5}\,(m-M).
\]
As $pr=\frac54$, inserting these two formulas gives $A_\kappa m+B_\kappa M=q'_x$. With \eqref{shp:eq-Qprime} and \eqref{shp:eq-Qprimebound} this proves the first inequality in \eqref{shp:eq-degfour}. The second one is $2\sqrt{\alpha\beta}\le\alpha+\beta$ for $\alpha,\beta\ge0$.

\emph{The bounds on $q'_x$.} Given $o$, the mean of $2a^2F_\kappa(a)s_x$ is $2a(o_x)^2F_\kappa(a(o_x))\,m_x^{\mathrm I}(o)$. It is $\ge0$ and at most $F_\kappa(\sin72^\circ)$ times $2a(o_x)^2m_x^{\mathrm I}(o)$, whose mean over the orbits is $2Q_x=q_x$ by Lemma~\ref{shp:lem-q5}.
\end{proof}

The hypothesis that the ends of the cut edges are not pins cannot be omitted. For a single edge between two pins and the cosine potential with coupling $K$ the left side of \eqref{shp:eq-degfour} is $Kp$, while with $\kappa=K$ both sums are equal to $Kp\,F_K(\sin36^\circ)<Kp$. So the
proposition does not contradict Theorem~\ref{thm:sharp}(ii).

On the square lattice the hypotheses hold for the cut of Lemma~\ref{shp:lem-deep}, and we obtain a third bound on the decay rate.

\begin{corollary}[The refined constant on the square lattice]\label{shp:cor-degfour}
\textup{(i)} In the setting of Theorem~\ref{thm:sharpdecay} put $\kappa^*:=K_1^*+\varphi^2K_2^*$. For all $n\ge1$ and $R_0\ge0$
\[
-\log G(n)\ \le\ \kappa^*\Bigl[(n+2)\bigl(A_{\kappa^*}\,\bar m_{R_0}^*+B_{\kappa^*}\,M_2^*\bigr)+2(1-\cos72^\circ)(R_0+1)\Bigr],
\]
and consequently
\[
\mu(w)\ \le\ \kappa^*\bigl(A_{\kappa^*}\,m_0(w^*)+B_{\kappa^*}\,M_2^*\bigr)\ \le\ \kappa^*A_{\kappa^*}\,m_0(w^*).
\]
The middle expression is at most $F_{\kappa^*}(\sin72^\circ)$ times the first bound in \eqref{shp:eq-rate}, and $F_{\kappa^*}(\sin72^\circ)<1$.

\noindent\textup{(ii)} For the five-state cosine model at $T_{\mathrm{sd}}$
\[
\mu\ \le\ K_{\mathrm{sd}}\,\bigl(A\,m_0+B\,M_2\bigr)\ \le\ K_{\mathrm{sd}}\,A\,m_0\ \le\ 1.067739\,m_0 ,
\]
with $A=A_{K_{\mathrm{sd}}}=0.992028\ldots$ and $B=B_{K_{\mathrm{sd}}}=-0.322410\ldots$
\end{corollary}

\begin{proof}
(i) The proof is that of Theorem~\ref{thm:sharpdecay}, with Proposition~\ref{shp:prop-degfour} in the place of Theorem~\ref{thm:sharp}(i) and $\kappa=\kappa^*$. We check the hypotheses. By Lemma~\ref{shp:lem-deep} both ends of every cut edge are squares of $Q$, so they are not pins. The graph of
the squares, $\mathbf a$ and $\mathbf b$ has one edge for every edge of the box $B$, and this edge joins the two sides of it. So a square is an end of exactly four edges, one for each of its sides; two of them can be parallel edges to $\mathbf b$, and they are counted separately.

For a square $f$ we have $q'_f=A_{\kappa^*}\langle\cos\theta_f\rangle^0_Q+B_{\kappa^*}\langle\cos2\theta_f\rangle^0_Q$. If $f+L_{R_0}\subset Q$, the first expectation is at most $\bar m_{R_0}^*$, and the second one is at least $M_2^*$ for every $f$. Since $A_{\kappa^*}>0$ and $B_{\kappa^*}<0$, this gives
$0\le q'_f\le A_{\kappa^*}\bar m_{R_0}^*+B_{\kappa^*}M_2^*$ at both ends of the $n+2$ edges singled out in Lemma~\ref{shp:lem-deep}. At the other $2(R_0+1)$ edges $\sqrt{q'_uq'_v}\le\sqrt{q_uq_v}\le1-\cos72^\circ$. This proves the first bound. Divide by $n$, let $n\to\infty$ and then $R_0\to\infty$. The last inequality
holds because $B_{\kappa^*}<0$ and $M_2^*\ge0$. For the comparison with \eqref{shp:eq-rate} take the limit of the inequality $q'_x\le F_{\kappa^*}(\sin72^\circ)\,q_x$ for the $0$-states of the boxes $L_R$, with $x=0$ and an isolated vertex as the second pin. (The bounds on $q'_x$ in Proposition~\ref{shp:prop-degfour} do not use
the hypothesis on the cut.)

(ii) By Lemma~\ref{dua:lem-Ksd} the weight at $K_{\mathrm{sd}}$ is self-dual. So $w^*=w$, and $\kappa^*=K_{\mathrm{sd}}$ because $K_2=0$. The function $\kappa\mapsto\kappa A_\kappa$ is increasing, because $F_\kappa(s)$ increases with $\kappa$. By Corollary~\ref{shp:cor-selfdual} $K_{\mathrm{sd}}<1.0763181$, and at $\kappa=1.0763181$ the value of $\kappa A_\kappa$ is
$1.0677384\ldots<1.067739$. This number and the decimals of $A$ and $B$ are certified in interval (ball) arithmetic.
\end{proof}

At $T_{\mathrm{sd}}$ the constant in front of $m_0$ is thus $1.067739$ in place of $1.0763181$, the bound that the general inequality of Theorem~\ref{thm:sharp} gives. We do not claim that the new constant is optimal. The bound $a\le\sin72^\circ$ for all neighbours, for instance, takes
no account of how often a neighbour lies in the orbits with smaller $a$.
\space%

\subsection{The dual of the cosine weight}\label{shp:sec-dualcosine}

Theorems~\ref{thm:decayorder} and~\ref{thm:sharpdecay} need the dual weight to be in $\mathcal C$ as well. For the cosine model we now show that this holds exactly at the temperatures
$T\ge T_{\mathrm{sd}}$. One of the two conditions, $K_2^*\le K_1^*$, holds at every temperature, by the next lemma. The other one, $K_2^*\ge0$, is the subject of Proposition~\ref{shp:prop-dualclass}.

\begin{lemma}[The order of the dual couplings]\label{shp:lem-dualorder}
Let $w$ be an even positive weight on $\Z_5$ with $w(0)=1$ and values $x_1=w(1)$, $x_2=w(2)$, whose Fourier coefficients $\widehat w(j)=\sum_kw(k)\cos(2\pi jk/5)$ are positive, and let
$(K_1^*,K_2^*)$ be the parameters of $\log w^*$. Then $\widehat w(1)-\widehat w(2)=\sqrt5\,(x_1-x_2)$, and $K_1^*>K_2^*$ if and only if $x_1>x_2$. For the cosine weight
$\exp(K(\cos\theta-1))$ one has $K_1^*>K_2^*$ for every $K>0$; so for every $K>0$ its dual is in $\mathcal C$ if and only if $K_2^*\ge0$.
\steps{S60}
\end{lemma}

\begin{proof}
We have $\widehat w(1)=1+2x_1\cos72^\circ+2x_2\cos144^\circ$ and $\widehat w(2)=1+2x_1\cos144^\circ+2x_2\cos72^\circ$. The difference is
$2(\cos72^\circ-\cos144^\circ)(x_1-x_2)=\sqrt5\,(x_1-x_2)$. The potential $K_1^*\cos\theta+K_2^*\cos2\theta$ takes at $k=1$ and $k=2$ values whose difference is
$(K_1^*-K_2^*)(\cos72^\circ-\cos144^\circ)$, so $K_1^*-K_2^*$ has the sign of $\log w^*(1)-\log w^*(2)$, which is the sign of $\widehat w(1)-\widehat w(2)$. For the cosine weight with
$K>0$ the Fourier coefficients are positive, since the weight is in $\mathcal C$, and $x_1=e^{-Kp}>e^{-Kr}=x_2$ as $p<r$. If $K_2^*\ge0$, then $0\le K_2^*<K_1^*$, which is membership in $\mathcal C$; the converse is clear.
\steps{S60}
\end{proof}

\begin{proposition}[The dual of the cosine weight]\label{shp:prop-dualclass}
For $K>0$ let $w_K$ be the weight $e^{K(\cos\theta-1)}$ on $\Z_5$, and let $(K_1^*(K),K_2^*(K))$ be the parameters of its dual weight $w_K^*$.
\begin{itemize}
\item[(i)] $K_2^*(K)>0$ for $0<K<K_{\mathrm{sd}}$, $K_2^*(K_{\mathrm{sd}})=0$, and $K_2^*(K)<0$ for $K>K_{\mathrm{sd}}$.
\item[(ii)] $K_1^*(K)>K_2^*(K)$ for every $K>0$. Hence $w_K^*\in\mathcal C$ if and only if $0<K\le K_{\mathrm{sd}}$.
\item[(iii)] $K_1^*$ is strictly decreasing on $(0,\infty)$. Hence $K_1^*(K)>K_{\mathrm{sd}}$ for $0<K<K_{\mathrm{sd}}$.
\end{itemize}
\steps{S-DC}
\end{proposition}

The idea is that the values of $w_K^*$ satisfy a simple system of differential equations in $K$. From it we get a linear equation for a function $g$ that has the sign of $K_2^*$. The equation shows that $g$, up to a
positive factor, first increases and then decreases. As $g$ is positive for small $K$, it has at most one zero, and self-duality puts a zero at $K_{\mathrm{sd}}$.

We first collect the functions that are used; the notation of this paragraph is that of the two lemmas and of the proof of the proposition.

\emph{The functions.} Put $f_j(K):=\sum_{k\in\Z_5}e^{K\cos(2\pi k/5)}\cos(2\pi jk/5)$ and $y_j:=f_j/f_0$. The factor $e^{-K}$ cancels in $w_K^*$, so $y_j=w_K^*(j)$ for $j=1,2$. Expanding
$e^{K\cos t}=\sum_n\frac{(K/2)^n}{n!}(e^{it}+e^{-it})^n$ we get
\[
f_j(K)=5\sum_{n\ge0}\frac{(K/2)^n}{n!}\,N_n(j),
\]
where $N_n(j)\ge0$ is the number of $n$-tuples of signs with sum $j$ modulo $5$. Since $N_0(0)=N_1(1)=N_2(2)=1$, all $f_j$ are positive for $K>0$. Since $N_1(0)=N_0(1)=N_0(2)=N_1(2)=0$, we have as $K\to0$
\begin{equation}\label{shp:eq-dcsmall}
y_1=\frac K2\,(1+O(K)),\qquad y_2=\frac{K^2}8\,(1+O(K)).
\end{equation}

\emph{The sign of $K_2^*$.} Let $g:=\log y_2-\varphi^2\log y_1$. By~\eqref{ten:eq-K1K2} with $a_i=-\log y_i$, and by $r=\varphi^2p$,
\[
K_2^*=\frac{p\,(\varphi^2a_1-a_2)}{r^2-p^2}=\frac{p}{r^2-p^2}\,g=\frac2{5\varphi}\,g .
\]
So $K_2^*$ has the sign of $g$. By~\eqref{shp:eq-dcsmall} $g=(2-\varphi^2)\log K+O(1)$, and $\varphi^2>2$, so $g(K)\to+\infty$ as $K\to0$.

\emph{Differential equations.} By $\cos t\cos jt=\frac12(\cos(j-1)t+\cos(j+1)t)$ and $f_3=f_2$ we have $f_0'=f_1$, $f_1'=\frac12(f_0+f_2)$ and $f_2'=\frac12(f_1+f_2)$. Hence
\begin{equation}\label{shp:eq-dcode}
y_1'=\frac{1+y_2}2-y_1^2,\qquad y_2'=\frac{y_1+y_2}2-y_1y_2 .
\end{equation}
Let $\nu_K$ be the probability on $\Z_5$ proportional to $e^{K\cos(2\pi k/5)}$ and $c(k):=\cos(2\pi k/5)$. Then $y_1$ is the mean of $c$ under $\nu_K$, and $y_1'$ is its variance, since the mean of $c^2$ is $\frac12(1+y_2)$. The variance
is positive, because $\nu_K$ charges every point and $c$ is not constant. Moreover $y_1\to0$ as $K\to0$ by~\eqref{shp:eq-dcsmall}, and $y_1\to1$ as $K\to\infty$, since $\nu_K$ then concentrates at $k=0$, the only
maximum of $c$. So $y_1$ increases strictly from $0$ to $1$ on $(0,\infty)$.

\begin{lemma}[A linear equation for $g$]\label{shp:lem-dclinear}
Let
\[
\Phi(y):=1-\varphi^2y^{\varphi-1}+y^\varphi+2\varphi\,y^{\varphi+1}-\varphi^2y^{2\varphi}.
\]
There is a continuous function $b$ on $(0,\infty)$ with
\begin{equation}\label{shp:eq-dclinear}
2g'=y_1^{-\varphi}\,\Phi(y_1)-2b\,g .
\end{equation}
\steps{S-DC}
\end{lemma}

\begin{proof} From~\eqref{shp:eq-dcode} and $\varphi^2-1=\varphi$,
\[
2g'=\frac{2y_2'}{y_2}-\frac{2\varphi^2y_1'}{y_1}=1+\frac{y_1}{y_2}+2\varphi y_1-\frac{\varphi^2(1+y_2)}{y_1} .
\]
Write $y=y_1$. By the definition of $g$ we have $y_2=y^{\varphi^2}e^g$, so $y_1/y_2=y^{-\varphi}e^{-g}$ and $y_2/y_1=y^{\varphi}e^g$. Therefore
\[
2g'=y^{-\varphi}\,\Phi(y)-2b\,g,
\]
with
\[
2b:=y^{-\varphi}\,\frac{1-e^{-g}}g+\varphi^2y^\varphi\,\frac{e^g-1}g ,
\]
where both quotients are $1$ if $g=0$. They are continuous functions of $g$, so $b$ is a continuous function of $K$.
This is \eqref{shp:eq-dclinear}.
\steps{S-DC}
\end{proof}

\begin{lemma}[The sign of $\Phi$]\label{shp:lem-dcsign}
There is $y_c\in(0,1)$ with $\Phi>0$ on $(0,y_c)$ and $\Phi<0$ on $(y_c,1)$.
\steps{S-DC}
\end{lemma}

\begin{proof} We use Descartes' rule for sums of exponentials with real exponents, \cite[Theorem~3.1]{Jam06}; Jameson attributes this extension of the rule to Laguerre. It says: \emph{if $F(t)=\sum_ic_ie^{l_it}$ with $l_1<l_2<\dots$ and
non-zero $c_i$, and the sequence $(c_i)$ changes sign $v$ times, then $F$ has at most $v$ real zeros, counted with multiplicity.} We repeat the short proof. For $v=0$ all terms have the same sign and $F$ has no zero. For $v\ge1$ let $c_i$ and $c_{i+1}$ have opposite signs and take $l$ with $l_i<l<l_{i+1}$.
The function $(e^{-lt}F)'=\sum_j(l_j-l)c_je^{(l_j-l)t}$ has $v-1$ sign changes, hence by induction at most $v-1$ zeros, and by Rolle's theorem $F$ has at most one zero more.

Now put $y=e^t$ and $F(t):=\Phi(e^t)$. The exponents $0<\varphi-1<\varphi<\varphi+1<2\varphi$ have the coefficients $1,-\varphi^2,1,2\varphi,-\varphi^2$, with three sign changes. With $\varphi^2=\varphi+1$ one finds
\begin{align*}
F(0)&=2+2\varphi-2\varphi^2=0,\\
F'(0)&=-\varphi^2(\varphi-1)+\varphi+2\varphi(\varphi+1)-2\varphi^3=-\varphi+\varphi+2\varphi^3-2\varphi^3=0,\\
F''(0)&=-\varphi^2(\varphi-1)^2+\varphi^2+2\varphi(\varphi+1)^2-4\varphi^4=-1+\varphi^2+2\varphi^5-4\varphi^4=-(\varphi+2)<0,
\end{align*}
where $\varphi^4=3\varphi+2$ and $\varphi^5=5\varphi+3$. So $t=0$ is a double zero, $F<0$ just to the left of it, and there is at most one further zero, which is then simple. As $F(t)\to1$ for $t\to-\infty$, there is a zero $t_c<0$; it is the only
one on $(-\infty,0)$, and $F$ is positive to the left of it and negative between $t_c$ and $0$. This is the statement, with $y_c=e^{t_c}$.
\steps{S-DC}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{shp:prop-dualclass}]
\emph{Proof of} (i). Let $I(K):=\exp\bigl(\int_{K_{\mathrm{sd}}}^Kb\bigr)>0$ and $z:=I\,g$. By Lemma~\ref{shp:lem-dclinear} $z'=\frac12I\,y_1^{-\varphi}\,\Phi(y_1)$. As $y_1$ increases strictly from $0$ to $1$, there is, with $y_c$ as in Lemma~\ref{shp:lem-dcsign}, exactly one $K_c$ with
$y_1(K_c)=y_c$; so $z$ is strictly increasing on $(0,K_c]$ and strictly decreasing on $[K_c,\infty)$. Near $K=0$ we have $z>0$, hence $z>0$ on $(0,K_c]$. On $(K_c,\infty)$ $z$ has at most one zero, and is positive before it and negative
after it. At $K_{\mathrm{sd}}$ the weight is self-dual (Lemma~\ref{dua:lem-Ksd}), so $y_1=e^{-K_{\mathrm{sd}}p}$, $y_2=e^{-K_{\mathrm{sd}}r}$ and $g=-K_{\mathrm{sd}}(r-\varphi^2p)=0$. So $K_{\mathrm{sd}}$ is the zero, $g>0$ on
$(0,K_{\mathrm{sd}})$ and $g<0$ on $(K_{\mathrm{sd}},\infty)$.

\emph{Proof of} (ii). The first statement is in Lemma~\ref{shp:lem-dualorder}. So for $0<K\le K_{\mathrm{sd}}$ we have $0\le K_2^*<K_1^*$, which is membership in $\mathcal C$. For $K>K_{\mathrm{sd}}$ the condition $K_2^*\ge0$ fails.

\emph{Proof of} (iii). First, $y_2<y_1^2$ for all $K>0$. Indeed, let $\ell:=\log y_2-2\log y_1$. By~\eqref{shp:eq-dcsmall} $\ell\to-\log2<0$ as $K\to0$. At a point with $\ell=0$, that is $y_2=y_1^2$, \eqref{shp:eq-dcode} gives
$\ell'=\frac12(1-1/y_1)<0$, whereas $\ell'\ge0$ at a first zero. So $\ell$ has no zero. Next, $K_1^*=p\,(\varphi^2a_2-a_1)/(r^2-p^2)$ with $a_i=-\log y_i$, so $(K_1^*)'$ has the sign of $-(\varphi^2y_2'/y_2-y_1'/y_1)$. By~\eqref{shp:eq-dcode}
\[
2y_1y_2\Bigl(\varphi^2\frac{y_2'}{y_2}-\frac{y_1'}{y_1}\Bigr)=\varphi^2y_1^2+\varphi^2y_1y_2-2\varphi\,y_1^2y_2-y_2-y_2^2 .
\]
Since $y_2<y_1^2$ and $y_2^2<y_1^2y_2$, the right side is larger than $\varphi y_1^2+\varphi^2y_1y_2-(2\varphi+1)y_1^2y_2$. As $0<y_1,y_2<1$, this is larger than $(\varphi+\varphi^2-2\varphi-1)\,y_1^2y_2=0$. So $(K_1^*)'<0$. Finally
$K_1^*(K_{\mathrm{sd}})=K_{\mathrm{sd}}$, because $w_{K_{\mathrm{sd}}}$ is self-dual.
\steps{S-DC}
\end{proof}

So both theorems apply to the cosine model at every $T\ge T_{\mathrm{sd}}$. The magnetisation in the bounds belongs to the model with the dual weight. Except at $T_{\mathrm{sd}}$ this is \emph{not} a cosine model: its second
coupling $K_2^*$ is positive. Dividing $-\log w_K^*(1)=pK_1^*+rK_2^*$ by $p$ we get the constant
\begin{equation}\label{shp:eq-kstar}
\kappa^*(K):=K_1^*(K)+\varphi^2K_2^*(K)=\frac1p\,\log\frac{\widehat w_K(0)}{\widehat w_K(1)} .
\end{equation}

\begin{corollary}[The cosine model at and above $T_{\mathrm{sd}}$, and its dual weight]\label{shp:cor-above}
Let $T\ge T_{\mathrm{sd}}$ and $K=1/T$. Let $\mu(K)$ be the decay rate of the free two-point function of the five-state cosine model at temperature $T$, and let $m_0(w_K^*)$ and $M_2^*$ be the numbers $m_0$ and $M_2$ of the model with
the dual weight $w_K^*$, whose parameters are $(K_1^*(K),K_2^*(K))$. Then
\[
\mu(K)\ \le\ \frac{\sqrt5}2\,\kappa^*(K)\,m_0(w_K^*)\qquad\text{and}\qquad \mu(K)\ \le\ \kappa^*(K)\,\bigl(m_0(w_K^*)-\cos72^\circ M_2^*\bigr)\ \le\ \kappa^*(K)\,m_0(w_K^*) .
\]
So if the free two-point function of the cosine model decays exponentially at $T$, then $m_0(w_K^*)>0$, that is, the model with the weight $w_K^*$ is ordered. The finite-distance bounds
\eqref{dua:eq-finite} and \eqref{shp:eq-finite} hold as well, with $w=w_K$ and $w^*=w_K^*$.
\steps{S-DC, S33, S63}
\end{corollary}

\begin{proof}
The parameters $(K,0)$ of $w_K$ are in $\mathcal C$, and $w_K^*\in\mathcal C$ by Proposition~\ref{shp:prop-dualclass}(ii). Apply Theorems~\ref{thm:decayorder} and~\ref{thm:sharpdecay}.
\steps{S-DC}
\end{proof}

For $T>T_{\mathrm{sd}}$ the corollary does not compare the cosine model with itself at another temperature, and it says nothing about the order of the cosine model. For $K<K_{\mathrm{sd}}$ the corollary gives $m_0(w_K^*)>0$ whenever the free two-point function of the cosine model at $T=1/K$ decays exponentially. For small $K$ it does, by a criterion of Dobrushin and
Shlosman. The law of one spin given its four neighbours tends to the uniform law as $K\to0$, uniformly in the values of the neighbours; so for all sufficiently small $K$ the condition $C_V$ of \cite[Theorem~2.1]{DS85} holds with $V$ a single site. Then there is only one infinite-volume
state, and the covariance of two functions of one spin each decays exponentially in the distance \cite[Theorem~3.2]{DS85}. The free state is this state, and the means of $\cos\theta_x$ and $\sin\theta_x$ vanish in it, so that $G(n)$ decays exponentially.
(The condition for a single site is Dobrushin's; for uses of it before their work \cite{DS85} refer, among others, to Gross, who shows under a condition of this kind, for compact spin spaces and many-body potentials at high temperature,
that the state is unique and that its truncated pair correlations decay exponentially if the potential has finite range \cite[Theorems~1 and~3]{Gro79}.) We show nothing more about $m_0(w_K^*)$ at $K<K_{\mathrm{sd}}$. The roles can be exchanged: since
$(w_K^*)^*=w_K$ by~\eqref{dua:eq-inversion}, for $T\ge T_{\mathrm{sd}}$ the decay rate for the weight $w_K^*$ is at most $\frac{\sqrt5}2K\,m_0$ and at most $K(m_0-\cos72^\circ M_2)$, with $m_0$ and $M_2$ of the cosine model at $T$.

The next statement is conditional. Its hypothesis is not shown for any temperature.

\begin{corollary}[What one zero of the magnetisation of a dual weight would give]\label{shp:cor-twosided}
Suppose that $m_0(w_{K_b}^*)=0$ for one $K_b\in(0,K_{\mathrm{sd}})$. Put $T_b:=1/K_b$ and $T_a:=1/K_1^*(K_b)$, so that $T_a<T_{\mathrm{sd}}<T_b$. Then the five-state cosine model has $m_0(T)=0$ and $G_T(n)\to0$ at every $T\ge T_a$, and its free two-point function
does not decay exponentially at any $T\le T_b$. So on the whole interval $[T_a,T_b]$ there is neither order nor exponential decay: $m_0(T)=0$, $G_T(n)\to0$ and $-\log G_T(n)=o(n)$. The last two statements hold in all directions, uniformly, in the sense of Corollary~\ref{cor:onezero}.
\steps{S-DC}
\end{corollary}

\begin{proof}
By Proposition~\ref{shp:prop-dualclass}(iii) $K_1^*(K_b)>K_{\mathrm{sd}}$, so $T_a<T_{\mathrm{sd}}$. By parts (i) and (ii) of the same proposition $0<K_2^*(K_b)<K_1^*(K_b)$, so the parameters $(K_1^*(K_b),0)$ and $(K_1^*(K_b),K_2^*(K_b))$ are both in $\mathcal C$. By monotonicity in the second coupling, Proposition~\ref{prop:ginibre}(f), the
magnetisation of the cosine model at $T_a$ lies between $0$ and $m_0(w_{K_b}^*)=0$. By Proposition~\ref{prop:ginibre}(g) it vanishes at every $T\ge T_a$, and then $0<G_T(n)\le\langle\cos(\theta_0-\theta_{ne_1})\rangle^0\to m_0(T)^2=0$ by parts (h), (f) and (j) of that proposition. By Corollary~\ref{shp:cor-above} $\mu(K_b)=0$, and since $\mu$ is non-increasing in the coupling (Proposition~\ref{prop:ginibre}(i)),
$\mu=0$ at every $T\le T_b$, that is, $-\log G_T(n)=o(n)$. The extension to all directions is Proposition~\ref{prop:directions}(b) and~(d).
\steps{S-DC}
\end{proof}

We do not know whether this hypothesis holds for any coupling. It fails for all sufficiently small $K_b$: there the free two-point function of the cosine model decays exponentially \cite[Theorem~3.2]{DS85}, as explained after Corollary~\ref{shp:cor-above}, and that corollary gives $m_0(w_{K_b}^*)>0$. So it can hold only at couplings at which the free two-point function of the cosine model does not decay exponentially.

The hypothesis of Corollary~\ref{shp:cor-twosided} implies that of Corollary~\ref{cor:onezero}, namely $m_0(T_a)=0$ at a temperature $T_a<T_{\mathrm{sd}}$. What it adds is the part $(T_{\mathrm{sd}},T_b]$ of the interval, above $T_{\mathrm{sd}}$.
\space%
\section{Relation to the literature}\label{sec:literature}

This section has three parts: the works nearest to the results, with what they prove and for which models; the nearest printed statements
in more detail; and the printed inputs of the proof.

\subsection{Works on the same questions}

Table~\ref{tab:lit} lists them. The first group concerns bounds of a tension, the second the self-dual line and the
phase diagram of the five-state models, the third alternatives at self-dual points of other planar models.

{\small
\begin{longtable}{@{}L{0.21\textwidth}L{0.29\textwidth}L{0.17\textwidth}L{0.24\textwidth}@{}}
\caption{Works nearest to this paper.}\label{tab:lit}\\
\toprule
work & what it shows & models & relation to this paper\\ \midrule
\endfirsthead
\toprule
work & what it shows & models & relation to this paper\\ \midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}l}{\emph{Tension, magnetisation and duality}}\\[2pt]
Bricmont, Lebowitz, Pfister \cite{BLP80}, Thms.~2, 5 & surface tension $\tau\le2K\rho^2$ with $\rho$ the magnetisation; a linear bound $\tau\le2K\rho$ in a remark; in two dimensions $\tau$ is the mass gap at the dual
temperature & Ising, $\Z^d$ & Theorem~\ref{thm:tension} has the linear form, for $\Z_N$; Theorem~\ref{shp:thm-even} the quadratic form, for the cosine potential and even $N$; the route of Theorem~\ref{thm:decayorder} is theirs\\ \addlinespace[3pt]
Lebowitz, Pfister \cite{LP81} & $d\tau/dK\ge2\rho^2$, a lower bound on the derivative & Ising and even one-component spins & opposite direction\\ \addlinespace[3pt]
Bricmont, Fontaine, Lebowitz \cite{BFL82}, eq.~(6) & linear bound for the free energy of a step & Ising & linear form, other quantity\\ \addlinespace[3pt]
Bricmont, Lebowitz, Messager \cite{BLM83}, Prop.~2(a) & lower bound on the derivative of the tension by the square of the order parameter & Potts, $q=2^n$ & opposite direction\\ \addlinespace[3pt]
Berlier, De Coninck, Dunlop, Menu \cite{BDDM90}, Sect.~3 & $\tau_{p,p'}\ge\tau_{p,p''}+\tau_{p'',p'}$ for the tensions between the phases $p<p''<p'$, $p'-p\le q/2$, by two copies with different boundary angles & clock models, even $q\ge4$ & same use of two copies as in Lemma~\ref{shp:lem-cone}; no bound by a magnetisation\\ \addlinespace[3pt]
De Coninck, Messager, Miracle-Sole, Ruiz \cite{DMMR88}, Thms.~1--4 & comparison of the tensions between ordered phases and between an ordered phase and the free boundary condition; a correlation inequality (Thm.~3) & Potts, even $q$ in Thms.~1 and~4, extended to every $q$ by Schonmann \cite{Sch88};
Blume--Capel & Thm.~3 contains the upper bound of Lemma~\ref{shp:lem-product} for nearest-neighbour couplings on a box; no bound by a magnetisation\\ \addlinespace[3pt]
Dunlop, Laanait, Messager, Miracle-Sole, Ruiz \cite{DLMMR90}, Thms.~1--3, Remark~1 & correlation inequalities for two sets of boundary states; comparisons of tensions such as $\tau_{a,b}\ge\tau_{a,\mathrm f}+\tau_{\mathrm f,b}$ for ordered states $a\ne b$ and the free condition $\mathrm f$ & Potts, every $q\ge2$, and hierarchical products of Potts interactions, couplings $\ge0$ & another proof of the Potts inequalities of \cite{DMMR88}, for every $q$; lower bounds on a tension by other tensions, none by a magnetisation; the four-state cosine model with $K>0$ is not in the two-factor class\\ \addlinespace[3pt]
Laanait, Messager, Ruiz \cite{LMR86}, eq.~(2.18), Sect.~V.5 & mass gap bounded by tensions of the dual model; exponential decay excludes order at higher temperature & Potts, $\Z^2$ & analogue of the duality step and of Proposition~\ref{prop:nocoex}; no bound by a
magnetisation\\ \addlinespace[3pt]
Watson \cite{Wat68}, Sect.~4; Zia \cite{Zia78}; Wu \cite{Wu97}; Laanait \cite{Laa87}, Thm.~1(a) & tension equal to the inverse correlation length of the dual model (derivations in \cite{Wat68,Zia78}) & Ising (both); Potts, planar graphs; Potts, $\Z^2$ & equality where Proposition~\ref{prop:duality} is used for one inequality; no bound by a magnetisation\\ \addlinespace[3pt]
Pfister \cite{Pfi82}, Cor.~4.3 & agreement of all translation-invariant equilibrium states on the correlations $\cos(m\cdot\theta)$ generated by the interaction, exactly where the pressure is differentiable & ferromagnetic abelian lattice systems & contains Proposition~\ref{prop:nocoex} in substance, and in eqs.~(4.23), (4.24) and, for $m_0$, in Prop.~4.1(c) the one-sided continuity of Lemma~\ref{dua:lem-onesided}\\ \addlinespace[3pt]
Messager, Miracle-Sole, Pfister \cite{MMSP78}, Props.~1, 2, Lemma~1, Sect.~4; Monroe \cite{Mon75}, eq.~(23); Kunz, Pfister, Vuillermot \cite{KPV76}, Prop.~5 & correlation inequalities for the components of the spins, for one or two boundary conditions or fields & plane rotator; \cite{MMSP78}, in a remark: also discrete rotators, and for Prop.~2 also other distributions symmetric in both axes with $Y^2$ a non-increasing function of $X^2$; \cite{Mon75}: also discrete rotators with an even number of states; \cite{KPV76}: also other distributions with two reflection symmetries & used, with proof, for $\Z_N$ with
$N$ even in Lemma~\ref{shp:lem-cone}, whose part (a) is in \cite{MMSP78} and part (b) in \cite{KPV76}; and a case of Prop.~1 of \cite{MMSP78}, for every $N$, in Lemma~\ref{shp:lem-rot}; no tension there\\[4pt]
\addlinespace[4pt]
\multicolumn{4}{@{}l}{\emph{The self-dual line and the phase diagram for five states}}\\[2pt]
Wu, Wang \cite{WuWang76}, eq.~(13) & duality transformation of the weights & $\Z_N$ models & used, with proof, in Section~\ref{dua:sec-duality}\\ \addlinespace[3pt]
Nishimori \cite{Nis79}, eq.~(2.2); \cite{Nis79b}, Sect.~2.2.3 & the equation for $K_{\mathrm{sd}}$ (both) and the line $x_1+x_2=1/\varphi$ of self-dual models (the second); transition point under the assumption that it is unique & five-state models, cosine model & source of the self-dual point\\ \addlinespace[3pt]
Wu \cite{Wu79} & the line $x_1+x_2=1/\varphi$; heuristic phase diagram with two transitions of the cosine model & five-state models & source of the line; the idea of transitions on both sides of it\\ \addlinespace[3pt]
Domany, Mukamel, Schwimmer \cite{DMS80} & the line, eq.~(10); phase diagram from general considerations and simulations & five-state models & expected picture along the segment\\ \addlinespace[3pt]
Fateev, Zamolodchikov \cite{FZ82}, eq.~(11) & self-dual solutions of the star--triangle relations & $\Z_N$ models & a point of the segment\\ \addlinespace[3pt]
Chen et al.\ \cite{Che17}, eq.~(14) & self-dual equation and its numerical solution & cosine model, $q=5$ & same number $K_{\mathrm{sd}}$\\ \addlinespace[3pt]
Ortiz, Cobanera, Nussinov \cite{OCN12} & a second transition if the first is not at the self-dual point; criticality between the transitions, under assumptions & clock models, $p\ge5$ & the alternative in physical terms\\[4pt]
\addlinespace[4pt]
\multicolumn{4}{@{}l}{\emph{Alternatives at and between dual points}}\\[2pt]
Borgs, Chayes \cite{BC96}, eqs.~(1.11)--(1.13) & an alternative for the correlation lengths at dual points & random-cluster models with $q\ge1$, $\Z^2$ & rigorous alternative between dual points; other models and quantities\\ \addlinespace[3pt]
Duminil-Copin, Sidoravicius, Tassion \cite{DST17}, Thms.~1--3 & equivalent conditions at the self-dual point, among them the absence of exponential decay; continuity of the transition for $1\le q\le4$ & random-cluster and Potts, $\Z^2$ & the alternative is decided there;
for the cosine model it is not\\ \addlinespace[3pt]
Duminil-Copin et al.\ \cite{DGHMT}, Thms.~1.1, 1.2 & discontinuous transition, with exponential decay along the diagonal in the free state & Potts and random-cluster, $q>4$ & gives case (a) at the Potts end of the segment, with a comparison of the axis and the diagonal (Section~\ref{dua:sec-cosine})\\ \addlinespace[3pt]
Glazman, Peled \cite{GP23}; Aoun, Dober, Glazman \cite{ADG24}, Thms.~1, 3 & two transitions on the two sides of the self-dual curve for $J<U$, one transition on it for $J\ge U$ & Ashkin--Teller, six-vertex & the kind of result that is missing for five states\\
\end{longtable}}

\subsection{The nearest printed statements}\label{sec:printed}

\emph{The tension bound.} For the Ising model with nearest-neighbour coupling $K$ on $\Z^d$, Theorem~2 of Bricmont, Lebowitz and Pfister~\cite{BLP80} contains the bound
$\tau\le2K\rho^2$, and a remark after it derives $\tau\le2K\rho$ from the FKG inequality. Our Theorem~\ref{thm:tension} is of the second kind, on
finite graphs and for all $\Z_N$ models with monotone potentials. For $N=2$ it is not stronger than what is printed: Theorem~2(ii) of~\cite{BLP80} is sharper. Theorem~\ref{shp:thm-even} is of the first kind, for the cosine potential and even $N$, on finite graphs; its proof follows that of~\cite{BLP80} in the integration over the cut couplings and replaces the Ising inequality by Lemma~\ref{shp:lem-edge}. The correlation inequalities from which this lemma is derived are in print, also for the discrete rotators needed here \cite{Gin70,MMSP78,Mon75,KPV76}; the lemma itself, and the theorem for even $N\ge6$, we have not found in the works cited here or in the search described in the production record (see Appendix~\ref{sec:searches}). The same is true of Proposition~\ref{shp:prop-min} for $N=3$, of Theorem~\ref{shp:thm-ends} for $N\ne4$ and of Theorem~\ref{shp:thm-common}; for $N=4$ the statements follow from the Ising bound. What the search in the works citing \cite{BLP80,Pfi82,DMMR88} gave on upper bounds of a tension by a magnetisation is said in Section~\ref{sec:results}. Of the older works that were read, \cite[pp.~113--115]{Pfi82AT} and~\cite{DLMMR90} contain no bound of a tension by a magnetisation.

\emph{Decay and order at dual points.} For the two-dimensional Ising model, Theorem~5 of~\cite{BLP80} identifies the surface tension with the mass gap at the dual temperature; with
their Theorem~2(ii) this bounds the mass gap by the square of the dual magnetisation. For the Potts model with $q$ states, including $q=5$, a bound of the mass gap by tensions of the dual model is
eq.~(2.18) of~\cite{LMR86}; that the surface tension between two ordered phases is equal to the mass gap at the dual temperature is Theorem~1(a) of
Laanait~\cite{Laa87}, and Wu~\cite{Wu97} derives such an equality from an identity for boundary spins on planar graphs, as Zia~\cite{Zia78} did for the Ising model; for that model the equality is already in Watson~\cite[Section~4]{Wat68}. These equalities contain no magnetisation. Theorems~\ref{thm:decayorder} and~\ref{thm:sharpdecay} combine the two steps for the five-state models of the class $\mathcal C$ whose dual weight is also in $\mathcal C$.

\emph{The alternative.} For two-dimensional random-cluster models with $q\ge1$, Borgs and Chayes~\cite{BC96} prove the following (their (1.11) and (1.12)). If there is no
percolation in the free state at the dual inverse temperature $\beta^*$, then the smaller of the two correlation lengths of the wired state at $\beta$ is half the correlation length of the free state at $\beta^*$. If there is
percolation in the free state at $\beta^*$, then at $\beta$ three lengths are equal: the correlation length of the free state and the two correlation lengths of the wired state. By their (1.13) the percolation probability of the wired state at
$\beta$ and that of the free state at $\beta^*$ are not both positive. At the self-dual point the alternative between exponential decay and its absence is part of Theorem~3
of~\cite{DST17}, and it is decided for every $q\ge1$ by~\cite{DST17} and~\cite{DGHMT}. For the five-state cosine model Theorem~\ref{thm:dichotomy} does not
decide the alternative.

\emph{All directions.} The product inequality of Proposition~\ref{prop:directions}(a) is in print for the plane rotator \cite[Lemma~19]{EL21}, \cite[proof of Lemma~6.1]{OAI26XY}, and in that case it is also a limit of inequalities of \cite{KPV76,Dun76}. By the remarks after Proposition~4 of~\cite{KPV76} the same limit gives it for the cosine clock models with an even number of states. For five states, and for potentials with a second harmonic, we have not found it in the works cited here. The sources of the other parts are named in Section~\ref{ten:sec-directions}.

\emph{One-sided derivatives and the first-order transition.} The one-sided continuity in Lemma~\ref{dua:lem-onesided} is that of Pfister~\cite[eqs.~(4.23), (4.24) and, for $m_0$, Proposition~4.1(c)]{Pfi82}, for ferromagnetic abelian lattice systems, and the formula for the jump has its counterpart for the random-cluster model in~\cite[eq.~(4.77)]{Gri06}. For the Potts model at its self-dual point
the equivalence of exponential decay in the free state with a jump of the derivative of the pressure follows from \cite[Theorem~3]{DST17} together with \cite[Theorem~(4.63)]{Gri06}. Corollary~\ref{cor:firstorder} has one of the two directions, for the self-dual weights in $\mathcal C$; for clock models we have not found it in the works cited here. The same is true of Proposition~\ref{prop:onebond}, except at the Potts end, where part~(ii) reduces to the known mean of the two energies at the transition \cite[eq.~(6)]{Pot52}, \cite[eq.~(6.57)]{Gri06}.

\emph{The self-dual point.} Nishimori~\cite[Section~2.2.3]{Nis79b} prints the fixed points of the duality transformation for five states, the line $x_1+x_2=(\sqrt5-1)/2$, and concludes that the five-state cosine model (``discrete vector model'') is critical at the
solution $K_c$ of $e^{(-1+\cos2\pi/5)K_c}+e^{(-1+\cos4\pi/5)K_c}=(\sqrt5-1)/2$. In that work a transition point is identified with a fixed point of the duality transformation, which
is justified there under the assumption of a unique singularity. The number $K_c$ is our $K_{\mathrm{sd}}$. The equation, in an equivalent form, and the value $1.0763$ are in~\cite[eq.~(2.2)]{Nis79}; there the identification with the transition point is derived from the
uniqueness of the transition and its continuous dependence on the interaction, for all five-state models with two couplings.

\subsection{The printed inputs of the proof}

The proof quotes one printed theorem, the FKG inequality for strictly positive measures on $\{0,1\}^E$ with the lattice condition \cite[Proposition~1]{FKG71}, \cite[Theorem~(2.19)]{Gri06}. It is used
twice in the theorems: for the random clusters of the embedded Ising model, and for a random set of vertices in the duplicate-variable argument. The remark on the Potts end of the segment in
Section~\ref{dua:sec-cosine}, on which no theorem depends, quotes \cite[Theorem~1.1(3)]{DGHMT}. The two remarks on small $K$ in Section~\ref{shp:sec-dualcosine}, on which no theorem depends either, quote \cite[Theorems~2.1 and~3.2]{DS85}. The bounds of Section~\ref{shp:sec-cos} use the theorem only through Lemma~\ref{lem:duplicate} and Proposition~\ref{prop:isingtension}, and Theorem~\ref{shp:thm-even} for $N\ge4$ does not use it. All other statements
with a source in the literature are proved here in the form in which they are used, among them Lemmas~\ref{shp:lem-rot} and~\ref{shp:lem-cone}. In addition the proof uses textbook facts: the inequalities of Jensen and of
Cauchy and Schwarz, the theorem of Perron and Frobenius, the spectral theorem for symmetric matrices, Fourier inversion on $\Z_N$, Fekete's lemma on subadditive sequences, dominated convergence, and the fact that a monotone function has at most
countably many discontinuities. Table~\ref{tab:dep} shows what each result rests on.

\begin{table}[!htbp]\centering\small
\begin{tabular}{@{}L{0.21\textwidth}L{0.42\textwidth}L{0.28\textwidth}@{}}
\toprule
result & uses from this paper & printed input\\ \midrule
Theorem~\ref{thm:tension} & Lemma~\ref{lem:embedded} & FKG inequality\\
Theorem~\ref{thm:decayorder} & Theorem~\ref{thm:tension}, Lemma~\ref{dua:lem-cut}, Propositions~\ref{prop:const5}, \ref{prop:duality}, \ref{prop:ginibre} & FKG inequality, through Theorem~\ref{thm:tension}\\
Proposition~\ref{prop:directions} & Proposition~\ref{prop:ginibre}, Lemmas~\ref{ten:lem-pinned}, \ref{ten:lem-potentials}, \ref{shp:lem-gks} & none (parts known for the plane rotator \cite{KPV76,Dun76,MMS77,EL21,OAI26XY})\\
Proposition~\ref{prop:nocoex} & Proposition~\ref{prop:ginibre}, Lemmas~\ref{dua:lem-regular}, \ref{dua:lem-twopoint} & none (known in substance from \cite{Pfi82})\\
Theorem~\ref{thm:dichotomy} & Theorem~\ref{thm:decayorder}, Lemmas~\ref{dua:lem-Ksd}, \ref{dua:lem-alternative}, Proposition~\ref{prop:ginibre}, Corollary~\ref{cor:firstorder} & FKG inequality, through Theorem~\ref{thm:tension}\\
Lemma~\ref{dua:lem-onesided} & Lemmas~\ref{dua:lem-pressure}, \ref{dua:lem-regular}, Proposition~\ref{prop:ginibre} & none (known in part from \cite{Pfi82}, and for the random-cluster model from \cite{Gri06})\\
Corollary~\ref{cor:firstorder} & Theorem~\ref{thm:decayorder}, Lemmas~\ref{dua:lem-alternative}, \ref{dua:lem-pressure}, \ref{dua:lem-onesided}, Propositions~\ref{prop:ginibre}, \ref{prop:nocoex} & FKG inequality, through Theorem~\ref{thm:tension}\\
Proposition~\ref{prop:onebond} & Lemmas~\ref{dua:lem-flows}, \ref{dua:lem-gradients}, \ref{dua:lem-selfdual}, \ref{dua:lem-onesided}, \ref{ten:lem-potentials}, Propositions~\ref{prop:duality}, \ref{prop:ginibre} & none\\
Corollary~\ref{cor:onebond} & Proposition~\ref{prop:onebond}, Corollary~\ref{cor:firstorder} & FKG inequality, through Theorem~\ref{thm:tension} (only for the statement on $\mu$)\\
Theorem~\ref{thm:nodecay}, Corollary~\ref{cor:onezero} & Theorems~\ref{thm:decayorder}, \ref{thm:dichotomy}, Lemmas~\ref{dua:lem-Ksd}, \ref{dua:lem-alternative}, \ref{dua:lem-beyond}, Propositions~\ref{prop:ginibre}, \ref{prop:directions}, \ref{prop:nocoex} & FKG inequality, through Theorem~\ref{thm:tension}\\
Theorem~\ref{thm:segment} & Theorem~\ref{thm:decayorder}, Lemmas~\ref{dua:lem-selfdual}, \ref{dua:lem-alternative}, \ref{dua:lem-beyond}, Propositions~\ref{dua:prop-segment}, \ref{prop:ginibre}, \ref{prop:directions}, \ref{prop:nocoex}, Corollary~\ref{cor:firstorder} & FKG inequality, through Theorem~\ref{thm:tension}\\
Theorem~\ref{thm:sharp} & Theorem~\ref{thm:tension}, Lemmas~\ref{lem:embedded}, \ref{lem:duplicate}, \ref{shp:lem-cond}, \ref{shp:lem-coupl}, \ref{shp:lem-q5}, \ref{shp:lem-fourier}, Propositions~\ref{prop:isingtension}, \ref{shp:prop-second}, \ref{prop:ginibre} & FKG inequality\\
Theorem~\ref{shp:thm-even} & Lemmas~\ref{shp:lem-rot}, \ref{shp:lem-cone}, \ref{shp:lem-edge}; for $N=2$ Proposition~\ref{prop:isingtension} & none for $N\ge4$; for $N=2$ FKG inequality\\
Proposition~\ref{shp:prop-min}, Theorem~\ref{shp:thm-ends} & Theorem~\ref{thm:tension}, Lemmas~\ref{lem:embedded}, \ref{shp:lem-cond}, \ref{shp:lem-coupl}, \ref{shp:lem-fourier}, Proposition~\ref{shp:prop-second} & FKG inequality, through Proposition~\ref{prop:isingtension}\\
Theorem~\ref{shp:thm-common} & Theorem~\ref{shp:thm-ends}, Lemmas~\ref{shp:lem-refl}, \ref{lem:duplicate}, Proposition~\ref{prop:isingtension} & FKG inequality, through Proposition~\ref{prop:isingtension}\\
Theorem~\ref{thm:sharpdecay}, Corollary~\ref{shp:cor-selfdual} & Theorem~\ref{thm:sharp}, Lemmas~\ref{shp:lem-q5}, \ref{shp:lem-deep}, \ref{dua:lem-Ksd}, Propositions~\ref{prop:duality}, \ref{prop:ginibre} & FKG inequality, through Theorem~\ref{thm:sharp}\\
Proposition~\ref{shp:prop-degfour}, Corollary~\ref{shp:cor-degfour} & Theorem~\ref{thm:sharpdecay}, Lemmas~\ref{lem:embedded}, \ref{lem:duplicate}, \ref{shp:lem-cond}, \ref{shp:lem-coupl}, \ref{shp:lem-q5}, \ref{shp:lem-deep}, \ref{dua:lem-Ksd}, Propositions~\ref{prop:isingtension}, \ref{prop:duality}, \ref{prop:ginibre}, Corollary~\ref{shp:cor-selfdual} & FKG inequality, through Proposition~\ref{prop:isingtension}\\
Proposition~\ref{shp:prop-dualclass}, Corollaries~\ref{shp:cor-above}, \ref{shp:cor-twosided} & Theorems~\ref{thm:decayorder}, \ref{thm:sharpdecay}, Lemmas~\ref{ten:lem-potentials}, \ref{dua:lem-Ksd}, \ref{shp:lem-dualorder}, \ref{shp:lem-dclinear}, \ref{shp:lem-dcsign}, Propositions~\ref{prop:ginibre}, \ref{prop:directions} & none for the proposition; for the corollaries FKG inequality, through Theorems~\ref{thm:tension}, \ref{thm:sharp}\\
\bottomrule
\end{tabular}
\caption{What each result rests on, one level down: what a lemma or proposition itself uses is in its proof. The decimal bounds $1.2034$, $1.0763181$ and $1.067739$ are evaluations of elementary functions in ball arithmetic~\cite{Joh17}; no statement needs a
computer search.}\label{tab:dep}
\end{table}
\space%
\clearpage
\section{Summary and open problems}\label{sec:conclusion}

At the self-dual temperature $T_{\mathrm{sd}}=0.929093\ldots$ of the five-state cosine clock model on $\Z^2$ the decay rate of the free two-point function is at most
$1.0763181$ times the magnetisation (Corollary~\ref{shp:cor-selfdual}), and a refinement, which uses that the ends of the cut edges are not pinned and have only four edges each, lowers this constant to $1.067739$ (Corollary~\ref{shp:cor-degfour}), a gain of less than one per cent that changes no conclusion. So exponential decay at $T_{\mathrm{sd}}$ implies order at $T_{\mathrm{sd}}$, and whichever side of the resulting alternative holds, there is no exponential decay at any lower
temperature, in any direction. Exponential decay at $T_{\mathrm{sd}}$ would also make the transition there one of first order, with a jump of the energy (Corollary~\ref{cor:firstorder}). The same alternative holds on the self-dual segment from the Potts model to the cosine model, with $\mu\le(K_1+\varphi^2K_2)\,m_0$, where $K_1$ and $K_2$ are the couplings of $\cos\theta$ and $\cos2\theta$ (Corollary~\ref{shp:cor-selfdual}); the number
$1.0763181$ is this constant at the cosine end, rounded up, and $1.067739$ is its refinement there. The proof bounds the free energy of a twist by the
magnetisation, for all $\Z_N$ models with a monotone potential, and for five states carries this through planar duality.

What this leaves open is the following.
\begin{itemize}
\item \emph{The intermediate phase.} The paper does not show an intermediate phase for $q=5$, and it does not decide which of the two alternatives holds; the
second, absence of exponential decay at $T_{\mathrm{sd}}$, is the expected one. For an interval below $T_{\mathrm{sd}}$ one statement is missing: that the magnetisation vanishes
at one temperature $T_a<T_{\mathrm{sd}}$. If it does, then on the whole closed interval $[T_a,T_{\mathrm{sd}}]$ the model is not ordered, and its free two-point function tends to $0$ more slowly than any
exponential (Corollary~\ref{cor:onezero}). No rate comes with this, and we have no proof that such a $T_a$ exists. To exclude exponential decay at $T_{\mathrm{sd}}$ itself it would be enough to show that the pressure is differentiable there (Corollary~\ref{cor:firstorder}). This is a statement on one bond in the free state, $\mathcal E=0$ in the notation of~\eqref{dua:eq-eta} (Corollary~\ref{cor:onebond}); we do not show it.
\item \emph{The converse of the first-order statement.} We do not know whether a jump of the derivative of the pressure at a self-dual point of $\mathcal C$ implies exponential decay of the free two-point function there, as it does for the Potts model (Section~\ref{dua:sec-ray}). By Corollary~\ref{cor:onebond} there is such a jump if and only if the one-bond expectation $\mathcal E$ of~\eqref{dua:eq-eta} in the free state, which is never positive, is not $0$; so the question is whether $\mathcal E<0$ implies exponential decay.
\item \emph{The rest of the self-dual line.} On the line beyond the cosine point the second
coupling is negative and Ginibre's inequalities~\cite{Gin70} are not available. At the end of the line, where $x_2=0$ and $x_1=1/\varphi$, the model is the restricted solid-on-solid model, whose invariance at this point under the duality of the five-state model
was noted by den Nijs~\cite{dN85}. The integer-valued height function of that model is delocalised at this point, with a variance that grows at least logarithmically~\cite[Theorem~1.1]{HosG}. This is a statement about the heights, and we draw from it no conclusion on the two-point function of the five-state spins.
\item \emph{More states.} For $q\ge6$ we have the tension bound of Theorem~\ref{thm:tension}, for every monotone potential, and for the cosine potential and even $q$ the quadratic bound of Theorem~\ref{shp:thm-even}, but no statement about decay rates. Moreover a one-parameter family of weights need not contain a self-dual one, as Nishimori notes for the cosine models with $q\ge6$~\cite[Section~4]{Nis79}, \cite[Section~2.2.4]{Nis79b}.
\item \emph{A quadratic bound.} For the Ising model the tension is bounded by the square of the magnetisation~\cite{BLP80}, and for the cosine potential and even $N$ Theorem~\ref{shp:thm-even} has the product of the magnetisations at the two ends of a cut edge. We do not know whether there is a quadratic bound for the
five-state cosine model. With it the inequality at $T_{\mathrm{sd}}$ would be stronger when $m_0$ is small, but it would not decide the alternative.
\item \emph{The sharp constant for five states.} For $N=5$ and the cosine potential we show the tension bound with the constant $1-\cos72^\circ$ only if every cut edge has a pinned end or if all cut edges have a common end (Theorems~\ref{shp:thm-ends} and~\ref{shp:thm-common}). If
it held on every graph with the geometric mean of the magnetisations, the constant $K_{\mathrm{sd}}$ in front of $m_0$ in Corollary~\ref{shp:cor-selfdual}(ii) could be replaced by $(1-\cos72^\circ)K_{\mathrm{sd}}$. We have neither a proof nor a counterexample (Remark~\ref{shp:rem-notshown}).
\item \emph{Rates.} At $T\le1/2.0582154=0.4858\ldots$ one has $G(n)\ge1/(8n)$ for every $n\ge1$, for the $q$-state cosine model with any $q\ge2$: the bound for the plane rotator is that of van Engelenburg and Lis~\cite{EL21}, with this explicit range in~\cite[Corollary~14.16(c)]{HosCvx}, and the free two-point function of the clock model is at least that of the rotator at the same coupling, by Ginibre's inequalities~\cite{Gin70} (\cite[Proposition~E.4(f)]{Hos26}; for $T\le1/3.2175354$ and even $n$ the bound is \cite[Theorem~3.19(b)]{Hos26}). For
$1/2.0582154<T<T_{\mathrm{sd}}$, and unless there is order, we have no lower bound on $G(n)$ better than $e^{-o(n)}$. The absence of exponential decay holds in all directions (Theorem~\ref{thm:nodecay}). When $\mu>0$, the decay rate $\nu(z)$ lies between $\mu\|z\|_\infty$ and $\mu\|z\|_1$ (Proposition~\ref{prop:directions}(c)), but it is not determined.
\end{itemize}
\space%
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proof presented in this paper, its verification and the text were produced by AI systems
(Anthropic Claude models) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The proof was checked by AI systems: by systems of the model family that produced it, though not every part had a second reader, and the structured proof from which most of the paper was
written, Sections~\ref{shp:sec-cos} and~\ref{shp:sec-dualcosine}, the proof that the decay rate exists and the proofs added in versions 2 and 3 also by a model of another family (OpenAI's \texttt{gpt-6.2-sol}). Three results added in version 2 and Proposition~\ref{prop:onebond}, added in version 3, were proposed in two referee reports by another AI system (OpenAI's \texttt{gpt-6.3-astra}). The author has not independently
verified every step of the proof. Appendix~\ref{sec:howchecked} says in outline how the work was produced and checked; the production record in the supplement gives the details and the list of what was not done.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the independent check described in Appendix~\ref{sec:howchecked} was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%

\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

The work was initiated and directed by the author, who set its goal, a proof of the intermediate phase of the clock model for small $q$, first of all for $q=5$, and
decided its strategy and scope. The present results fall short of that goal. The proof and its verification were produced by AI systems (Anthropic Claude models: Claude Fable 5.2 as
the directing agent, with Claude Opus, Sonnet and Haiku sub-agents). The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proof. The author takes responsibility for this work and for its presentation.

The paper and the \emph{structured proof} behind it were checked by fresh AI agents, partly on copies with planted errors, and partly by a model of another family (OpenAI's
\texttt{gpt-6.2-sol}), by tests in ball arithmetic~\cite{Joh17}, comparisons with the sources and literature searches; ``refereed'' and ``reader'' always mean AI systems, not journal peer review.
Versions 2 and 3 add results proposed in two outside AI referee reports (OpenAI's \texttt{gpt-6.3-astra}; versions 1 and 2 were the texts sent to that referee and were not posted): Corollary~\ref{cor:firstorder}, Proposition~\ref{prop:directions}, Section~\ref{shp:sec-degfour} and Proposition~\ref{prop:onebond}.
The additions were read by blind AI readers on copies with planted errors, and their proofs by \texttt{gpt-6.2-sol}; the corrections that followed had one further AI reading, and the last few none.

Not every part had a second reader, the additions are not in the structured proof, and quoted results are used as stated.
\phantomsection\label{sec:searches}The literature searches have limits (none was made on the web for the additions), and some older works could not be obtained.
The production record in the supplement, doi:10.5281/zenodo.25760625, has the details and the full list of what was not done.
\space%
\section{Proof of the correlation inequalities}\label{ten:app-ginibre}

This appendix proves Propositions~\ref{prop:ginibre} and~\ref{prop:directions}. The one idea is the duplication of the system described after the proposition. It is used once, in
Lemma~\ref{ten:lem-doubled}, and yields the four inequalities for finite systems; the rest of the proof of Proposition~\ref{prop:ginibre} is an exercise in adding and removing interactions, except for (i),
the monotonicity and the log-convexity of $G(n)$ in $n$, where a transfer matrix with positive eigenvalues is used, and for (j), which is a case of Proposition~\ref{prop:directions}(e). Proposition~\ref{prop:directions} needs in addition the signs of the sines (Lemma~\ref{ten:lem-pinned}), and it uses the transfer matrix again.
The method of duplicated variables is that of Ginibre~\cite{Gin70}. The stages are these.

\begin{center}
\begin{tabular}{lll}
\toprule
stage & statement & purpose\\
\midrule
doubled system & Lemma~\ref{ten:lem-doubled} & every term of the expansion is non-negative\\
finite systems & (a)--(d) & the four inequalities\\
volume & (e), (f) & existence and symmetry of the two limits\\
comparison with a box & (g) & magnetisation at a site far from the boundary\\
path comparison & (h) & strict positivity of $G(n)$\\
transfer matrix & (i) & $G(n)$ does not increase with $n$; the decay rate exists\\
fixed spins & Lemma~\ref{ten:lem-pinned} & product inequality; all directions (Proposition~\ref{prop:directions})\\
two distant boxes & (j) & the $0$-state at large distance\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The doubled system and the four inequalities}\label{ten:sec-doubled}

\begin{lemma}[Positivity in the doubled system]\label{ten:lem-doubled}
Let $S$ be finite and let $F:\Z_5^S\to\R$ satisfy $F(-a)=F(a)$. For $(\theta,\theta')\in\Z_5^S\times\Z_5^S$ define $a,b\in\Z_5^S$ by
$\theta=a+b$, $\theta'=a-b$. Let $P(\theta,\theta')$ be a finite product of factors, each of the form $C_m(\theta)+C_m(\theta')$ or
$C_m(\theta)-C_m(\theta')$, where the charge $m$ may differ from factor to factor. Then
\[
\sum_{(\theta,\theta')}P(\theta,\theta')\,F(a)\,F(b)\ \ge\ 0 .
\]
\steps{S3}
\end{lemma}

\begin{proof}
Since $2$ is invertible in $\Z_5$, the map $(a,b)\mapsto(a+b,a-b)$ is a bijection of $\Z_5^S\times\Z_5^S$, with inverse
$a=(\theta+\theta')/2$, $b=(\theta-\theta')/2$; here angles are added as the elements of $\Z_5$ are, and $C_m,S_m$ are well defined on
$\Z_5^S$. By the addition formulas
\[
C_m(\theta)+C_m(\theta')=2\,C_m(a)C_m(b),\qquad C_m(\theta)-C_m(\theta')=-2\,S_m(a)S_m(b).
\]
Let $s$ factors carry the plus sign and $t$ the minus sign, and let $Q(a)$ be the product of $C_m(a)$ over the first and of $S_m(a)$ over the
second. Then $P=2^{s+t}(-1)^tQ(a)Q(b)$, and the sum in question is
\[
2^{s+t}(-1)^t\Bigl[\sum_{a\in\Z_5^S}F(a)Q(a)\Bigr]^2 .
\]
If $t$ is even, this is non-negative. If $t$ is odd, then $Q(-a)=-Q(a)$, while $F$ is even, so the sum in the bracket vanishes.
\steps{S3}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ginibre}, parts \textup{(a)}--\textup{(d)}]
Let $\theta$ and $\theta'$ be independent with the laws $\langle\cdot\rangle_J$ and $\langle\cdot\rangle_{J'}$. The unnormalised weight of $(\theta,\theta')$
is the exponential of
\[
\sum_i\Bigl[\tfrac{J_i+J'_i}{2}\bigl(C_{m_i}(\theta)+C_{m_i}(\theta')\bigr)+\tfrac{J_i-J'_i}{2}\bigl(C_{m_i}(\theta)-C_{m_i}(\theta')\bigr)\Bigr].
\]
All coefficients are non-negative; this is where $J_i\ge J'_i\ge0$ is used. So the exponential is an absolutely convergent series, with
non-negative coefficients, of products $P$ as in Lemma~\ref{ten:lem-doubled}, and this stays true after multiplication by further factors of the
two forms. By the lemma with $F=1$, $\E[P']\ge0$ for every product $P'$ of such factors. We now choose $P'$.

For (a) take $J=J'$ and $P'=C_m(\theta)+C_m(\theta')$, whose expectation is $2\langle C_m\rangle_J$. For (b) take $P'=C_m(\theta)-C_m(\theta')$. For
(c) take $J=J'$ and $P'=(C_m(\theta)-C_m(\theta'))(C_n(\theta)-C_n(\theta'))$, whose expectation is
$2(\langle C_mC_n\rangle_J-\langle C_m\rangle_J\langle C_n\rangle_J)$.

For (d) write, with $a,b$ as in the lemma,
\[
C_n(\theta)C_n(\theta')=\tfrac12\bigl[\cos(n\cdot(\theta+\theta'))+\cos(n\cdot(\theta-\theta'))\bigr]=\tfrac12\bigl[C_{2n}(a)+C_{2n}(b)\bigr].
\]
Hence $e^{\lambda C_n(\theta)C_n(\theta')}=F(a)F(b)$ with $F(a):=e^{\lambda C_{2n}(a)/2}$, and $F$ is even for either sign of $\lambda$. The lemma with
this $F$, applied term by term to the series multiplied by $C_m(\theta)-C_m(\theta')$, gives (d).
\steps{S4}
\end{proof}

\subsection{Volume dependence and the infinite-volume limits}\label{ten:sec-volume}

Enlarging the volume adds interactions to the free state; enlarging it for the $0$-state removes the constraint that the added spins are $0$. The first
increases, the second decreases the expectation of every $C_m$.

\begin{proof}[Proof of Proposition~\ref{prop:ginibre}, parts \textup{(e)} and \textup{(f)}]
All systems in (e) are ferromagnetic. For the first inequality consider on $S'$ the system that has only the bonds inside $S$. It has fewer
terms than the free state on $S'$, and in it the spins outside $S$ are independent of those in $S$, whose law is the free state on $S$; apply (b).

For the second inequality add to the $0$-state on $S'$ the terms $h\cos\theta_x$, $x\in S'\setminus S$, with $h>0$. By (b), $\langle C_m\rangle$ does
not decrease. Multiply the weight by $e^{-h|S'\setminus S|}$ and let $h\to\infty$: the weight of every configuration with some $\theta_x\ne0$,
$x\in S'\setminus S$, tends to $0$, while the weight of the others does not depend on $h$. So the limiting law of the spins in $S$ is the $0$-state
on $S$, and $\langle C_m\rangle^{0}_{S'}\le\langle C_m\rangle^{0}_S$. The third inequality is (b), since the $0$-state has the
terms of the free state and more. The last statement of (e), that these numbers do not decrease when $K_1$ or $K_2$ is increased, is (b)
by itself: the couplings of these systems are $K_1$ and $K_2$, so the increase gives no smaller coupling in the same list of terms.

For (f), the numbers $\langle C_m\rangle^{\mathrm f}_S$ increase with $S$ and are bounded by $1$, and every finite $S$ is contained in some $L_R$; so the limit
along $L_R$ exists and is the supremum over all finite $S$. In the same way $\langle C_m\rangle^{0}_S$ decreases with $S$ and is non-negative by (a), so its limit is the infimum.
By Fourier expansion on $\Z_5^{S_0}$ a function of the spins in a finite set $S_0$ is a finite linear combination of functions $C_m,S_m$ with $m$
supported in $S_0$, and the expectations of the $S_m$ vanish; so the expectations of all functions of finitely many spins converge. If $\tau$ is a
translation, a reflection or a quarter turn of $\Z^2$, the state on $\tau S$ is the image of the state on $S$, and the supremum or infimum over
all finite $S$ is the same as over all $\tau S$; this gives the invariance. The inequalities pass to the limit.
\steps{S5, S6}
\end{proof}

\subsection{Comparison with a box, and strict positivity}\label{ten:sec-positivity}

\begin{proof}[Proof of Proposition~\ref{prop:ginibre}, parts \textup{(g)} and \textup{(h)}]
By (e) and (f), $\bar m_R$ decreases to its infimum $m_0$. When $\beta$ increases, both couplings increase, and (f) gives the monotonicity of $G_\beta(n)$ and
$m_0(\beta)$. If $x+L_R\subset S$, then $\langle\cos\theta_x\rangle^{0}_S\le\langle\cos\theta_x\rangle^{0}_{x+L_R}=\bar m_R$ by (e) and translation of the finite
system. This is (g).

For (h) consider first one spin with the weight $\exp(K_1\cos\theta+K_2\cos2\theta)$. The ratio $\widehat w(j)/\widehat w(0)$ is the expectation of $\cos(j\theta)$ for
this spin. It is less than $1$, because $w>0$ and $\cos(j\theta)$ is not identically $1$. By (b) it is not smaller than its value at $K_2=0$, whose
numerator is
\[
\sum_{l\ge0}\frac{K_1^l}{l!}\sum_{k\in\Z_5}\cos^l\theta\,\cos(j\theta).
\]
Every inner sum is non-negative, because $\cos^l\theta\cos(j\theta)$ is a combination with non-negative coefficients of functions $\cos(i\theta)$, whose
sums over $\Z_5$ are $5$ or $0$. For $j=1$ the term $l=1$ is $\frac52K_1>0$; for $j=2$ the term $l=2$ is
$\frac{K_1^2}2\sum_k\frac{1+\cos2\theta}2\cos2\theta=\frac58K_1^2>0$. So $\widehat w(j)>0$.

Now let $x=z_0,z_1,\dots,z_n=y$ be a self-avoiding nearest-neighbour path. By (f), $\langle\cos(\theta_x-\theta_y)\rangle^{\mathrm f}$ is at least its value in the
free state on the set of sites of the path, and by (b) this is at least the value in the system that keeps only the interaction along the
bonds of the path. There the differences $d_i:=\theta_{z_{i-1}}-\theta_{z_i}$ are independent, each with the law of the single spin above, so that
\[
\E\,e^{i(d_1+\dots+d_n)}=\Bigl(\frac{\widehat w(1)}{\widehat w(0)}\Bigr)^n>0 ,
\]
because $\E\sin d_i=0$. This gives the positivity for all $x,y$ and, along the straight path, the lower bound on $G(n)$. Finally $G(n)\le1$, because it
is the mean of a cosine, and the bounds on $-\frac1n\log G(n)$ follow.
\steps{S7, S8}
\end{proof}

\subsection{Monotonicity in the distance, and the existence of the decay rate}\label{ten:sec-monotone}

For models in $\mathcal C$ the matrix that adds one column to the lattice has only positive eigenvalues, because the numbers $\widehat w(j)$ are positive. On a
strip of fixed height and infinite length the same limiting vector stands at both ends, and the two spins enter as an operator and its adjoint; so the two-point function is a quadratic form in the normalised matrix, that is, a sum $\sum_ic_it_i^{\,n}$ with $c_i\ge0$ and $t_i\in(0,1]$ (the proof below writes this out). Such a sum is
non-increasing in $n$, and by the Cauchy--Schwarz inequality its logarithm is convex in $n$. Both properties pass to $G(n)$, which is the supremum over the heights.
Convexity gives the existence of the decay rate. This use of the transfer matrix is not new. For the nearest-neighbour Ising model, and for ferromagnetic models with more general one-component spins,
the representation of the two-point function along an axis as an integral of exponentials $e^{-a|n|}$ against a positive measure is Proposition~A.6, with eq.~(A.23), of
Aizenman and Duminil-Copin~\cite{ADC21} (their Proposition~5.3 states it below the critical inverse temperature), who call it quite well known; for kernels that satisfy a list of conditions verified for the cosine clock models in the free state it is \cite[Lemma~4.1(i) and Theorem~1.7]{HosRot}; the convexity follows from it in the same way.

Monotonicity of this kind is also obtained by reflection arguments for Ising and plane-rotator models
\cite[Corollary~2]{MMS77}, \cite{Sch77,Heg77}.

\begin{proof}[Proof of Proposition~\ref{prop:ginibre}, part \textup{(i)}]
Fix $H\ge0$ and consider the free state on the box $\{-L,\dots,n+L\}\times\{-H,\dots,H\}$, for $L\ge0$. The state of a column is $t\in\Z_5^{2H+1}$. Put
\[
g(t):=\prod_{-H\le y<H}w(t_y-t_{y+1})^{1/2},\quad W(t,t'):=\prod_{y=-H}^{H}w(t_y-t'_y),\quad \mathcal T(t,t'):=g(t)\,W(t,t')\,g(t').
\]
A configuration with the columns $t_0,\dots,t_M$, $M=2L+n$, has the weight
\[
g(t_0)\,\mathcal T(t_0,t_1)\cdots \mathcal T(t_{M-1},t_M)\,g(t_M).
\]
The matrix $W$ is the
$(2H+1)$-fold tensor power of the circulant matrix $(w(k-k'))$, whose eigenvalues are $\widehat w(j)$, $j=0,\dots,4$, with $\widehat w(j)=\widehat w(5-j)$. They are
positive by (h). So $W$ is symmetric and positive definite, and so is $\mathcal T=gWg$, where $g>0$ is read as a diagonal matrix. All entries of $\mathcal T$ are positive. Let $\Lambda$ be
its largest eigenvalue; by the Perron--Frobenius theorem it is simple, with a unit eigenvector $\Omega$ that has positive entries. Let $\mathcal U$ be the
diagonal matrix with the entries $e^{2\pi it(0)/5}$, where $t(0)$ is the entry of $t$ at height $y=0$. Then
\begin{equation}\label{ten:eq-transfer}
\bigl\langle e^{i(\theta_{(0,0)}-\theta_{(n,0)})}\bigr\rangle^{\mathrm f}_{L,H}=\frac{(g,\,\mathcal T^L\mathcal U\,\mathcal T^n\mathcal U^*\,\mathcal T^Lg)}{(g,\,\mathcal T^{2L+n}g)} .
\end{equation}
Since $(g,\Omega)>0$, $\Lambda^{-L}\mathcal T^Lg\to(\Omega,g)\,\Omega$ as $L\to\infty$, and the right side of \eqref{ten:eq-transfer} tends to
\[
\bigl(\mathcal U^*\Omega,(\mathcal T/\Lambda)^n\mathcal U^*\Omega\bigr)=\sum_i\Bigl(\frac{\lambda_i}{\Lambda}\Bigr)^n\bigl|(v_i,\mathcal U^*\Omega)\bigr|^2 ,
\]
where $(v_i)$ is an orthonormal basis of eigenvectors with the eigenvalues $\lambda_i\in(0,\Lambda]$. We write $G_H(n)$ for this number. Every term is non-increasing in $n$. The left side of
\eqref{ten:eq-transfer} equals $\langle\cos(\theta_{(0,0)}-\theta_{(n,0)})\rangle^{\mathrm f}_{L,H}$, since expectations of sines vanish. By (e) these values increase with
the box, and every finite set of sites is contained in one of the boxes; so by (f) $G(n)$ is the supremum over all boxes, that is, the supremum over $H$ of
the limits $L\to\infty$. A supremum of non-increasing functions of $n$ is non-increasing.
\steps{S9}

For the second inequality put $c_i:=|(v_i,\mathcal U^*\Omega)|^2\ge0$ and $t_i:=\lambda_i/\Lambda\in(0,1]$, which do not depend on $n$. So $G_H(n)=\sum_ic_it_i^{\,n}$ for
every $n\ge0$, and for $n\ge1$ the Cauchy--Schwarz inequality gives
\[
G_H(n)^2=\Bigl(\sum_i\sqrt{c_i}\,t_i^{(n-1)/2}\cdot\sqrt{c_i}\,t_i^{(n+1)/2}\Bigr)^2\ \le\ G_H(n-1)\,G_H(n+1).
\]
For fixed $n$ the number $G_H(n)$ is non-decreasing in $H$, by (e), so $G(n)=\lim_{H\to\infty}G_H(n)$. Letting $H\to\infty$ in the three factors we get
$G(n)^2\le G(n-1)\,G(n+1)$.

Now let $a_n:=-\log G(n)$. These numbers are finite and non-negative by (h), and $a_0=0$. The inequality just proved says that the
increments $a_n-a_{n-1}$ are non-increasing in $n\ge1$. The number $a_n/n$ is the mean of the first $n$ increments, so it is non-increasing in $n$ as well. Being
non-negative, it converges, to its infimum. This limit is $\mu$, and $a_n\ge\mu n$, that is $G(n)\le e^{-\mu n}$. Finally, by (g) $-\frac1n\log G_\beta(n)$ is
non-increasing in $\beta$ for every $n$, and so is the limit $\mu(\beta)$.
\steps{S65}
\end{proof}

\subsection{The \texorpdfstring{$0$}{0}-state at large distance}\label{ten:sec-distance}

The lower bound for the $0$-state in Proposition~\ref{prop:directions}(e) and the product inequality in part (a) of that proposition rest on one lemma about a system in which some spins are fixed to $0$. The cosine of a difference is the sum of a product of cosines and a product of sines. The first is
bounded below by Ginibre's inequality~\cite{Gin70}, and the second is non-negative: once the unsigned sizes of all angles are given, the signs of the sines form an Ising model without a field, and it is ferromagnetic because the
potential is monotone. This is the device of Section~\ref{ten:sec-embedding}, with the reflection $k\mapsto-k$ in place of $k\mapsto1-k$. For plane rotators in a field the second inequality of the lemma is the last one of \cite[Proposition~5]{KPV76}, see also \cite[Section~4]{Dun76}; the proof in~\cite{KPV76} splits the spin into the signs and the sizes of both components, for which the distribution of a spin has to be symmetric under both reflections of the axes, and the five-point circle is not.

\begin{lemma}[Two spins in a system with fixed spins]\label{ten:lem-pinned}
Let $S$ be a finite set, and let $\langle\cdot\rangle$ be a probability on $\Z_5^S$ whose weight is a finite product of factors $e^{V(\theta_x-\theta_z)}$, with $x\ne z$ in $S$, and factors
$e^{V(\theta_x)}$, with $x\in S$; the function $V=K_1\cos\theta+K_2\cos2\theta$, $(K_1,K_2)\in\mathcal C$, may differ from factor to factor. Then for all $x,z\in S$
\[
\langle\sin\theta_x\sin\theta_z\rangle\ge0\qquad\text{and}\qquad\langle\cos(\theta_x-\theta_z)\rangle\ \ge\ \langle\cos\theta_x\rangle\,\langle\cos\theta_z\rangle .
\]
\end{lemma}

\begin{proof}
Every element of $\Z_5$ is $0$ or $sr$ with a unique $r\in\{1,2\}$ and a unique sign $s=\pm1$. Condition on the class $\{k_x,-k_x\}$ of every spin, that is, on $r_x\in\{0,1,2\}$, where $r_x=0$ stands for $k_x=0$. Call $x$ active if $r_x\ne0$; the remaining randomness is the signs
$s_x$ of the active sites. The factors $e^{V(\theta_x)}$ do not depend on the signs, because $V$ is even, and for the same reason a factor $e^{V(\theta_x-\theta_z)}$ does not depend on them if $x$ or $z$ is not active. If both are active, then
$V(\theta_x-\theta_z)$ is $V(r_x-r_z)$ for equal signs and $V(r_x+r_z)$ for different ones (we write $V(k)$ for the value at $\theta=2\pi k/5$). So it is $A+Js_xs_z$, where $A$ and
\[
J=\tfrac12\bigl[V(r_x-r_z)-V(r_x+r_z)\bigr]
\]
depend on the classes only. As $V(3)=V(2)$ and $V(4)=V(1)$, the bracket is $V(0)-V(2)$ if $r_x=r_z=1$, $V(1)-V(2)$ if $\{r_x,r_z\}=\{1,2\}$, and $V(0)-V(1)$ if $r_x=r_z=2$. All three are non-negative, because $V$ is
monotone (Lemma~\ref{ten:lem-potentials}). So, given the classes, the signs of the active sites form an Ising model with couplings $\ge0$ and without fields, and the conditional mean of $s_xs_z$ is non-negative for active $x,z$ (Lemma~\ref{shp:lem-gks}(i); for $x=z$ it is
$1$). For an active site $\sin\theta_x=s_x\sin(2\pi r_x/5)$ with $\sin(2\pi r_x/5)>0$, and for the other sites $\sin\theta_x=0$. So the conditional mean of $\sin\theta_x\sin\theta_z$ is non-negative, and the first inequality follows.

The law $\langle\cdot\rangle$ is a ferromagnetic system in the sense of Section~\ref{ten:sec-states}, and $\cos\theta_x$, $\cos\theta_z$ are functions $C_m$. So $\langle\cos\theta_x\cos\theta_z\rangle\ge\langle\cos\theta_x\rangle\langle\cos\theta_z\rangle$ by
Proposition~\ref{prop:ginibre}(c). Add the first inequality and use $\cos(\theta_x-\theta_z)=\cos\theta_x\cos\theta_z+\sin\theta_x\sin\theta_z$.
\end{proof}

The upper bound in the next proof comes from the $0$-state on two distant boxes, in which the two spins are independent.

\begin{proof}[Proof of Proposition~\ref{prop:directions}, part \textup{(e)}, and of Proposition~\ref{prop:ginibre}, part \textup{(j)}]
The $0$-state on a finite set $S$ of sites is of the kind considered in Lemma~\ref{ten:lem-pinned}. So for $0,z\in S$
\[
\langle\cos(\theta_0-\theta_z)\rangle^{0}_S\ \ge\ \langle\cos\theta_0\rangle^{0}_S\,\langle\cos\theta_z\rangle^{0}_S\ \ge\ m_0^2 ,
\]
where the last step is Proposition~\ref{prop:ginibre}(f) with translation invariance. Let $S=L_R$ and $R\to\infty$. For the limit let $\|z\|_\infty\ge2R+2$ and $S:=L_R\cup(z+L_R)$. No bond joins the two boxes, so they are independent in the $0$-state on $S$, and since expectations of sines vanish,
$\langle\cos(\theta_0-\theta_z)\rangle^{0}\le\langle\cos(\theta_0-\theta_z)\rangle^{0}_S=\bar m_R^2$ by (f). Let $\|z\|_\infty\to\infty$ and then $R\to\infty$. This is (e), and (j) is the case $z=ne_1$.
\steps{S10}
\end{proof}

\subsection{All directions}\label{ten:app-directions}

The product inequality follows from Lemma~\ref{ten:lem-pinned}. Fixing the spin at the site $y$ \emph{between} the other two is what makes the
lemma applicable. The upper bound in part (b) of the proposition comes from the transfer matrix of Section~\ref{ten:sec-monotone}, with the two spins at different heights.

\begin{proof}[Proof of Proposition~\ref{prop:directions}, parts \textup{(a)}--\textup{(d)}]
(a) If $y=x$ or $y=z$, there is equality. Let $y\ne x,z$. The free state on $S$ is invariant under the addition of a constant to all spins. So the differences $\theta_u-\theta_y$, $u\in S\setminus\{y\}$, have the law of the spins
$\theta_u$ under the condition $\theta_y=0$. This conditional law is of the kind considered in Lemma~\ref{ten:lem-pinned}, on the set $S\setminus\{y\}$: a bond $\{u,y\}$ gives a factor $e^{V(\theta_u)}$. The
second inequality of the lemma is the assertion. For the infinite lattice take $S=L_R$ and the sites $0$, $z$ and $z+z'$, let $R\to\infty$ and use translation invariance.

(b) By Proposition~\ref{prop:ginibre}(f), $G(z)$ does not change under the reflections and the quarter turn of $\Z^2$. So we may assume $z=(n,b)$ with $n\ge b\ge0$. The lower bound is (a) for $ne_1$ and $be_2$, since $G(be_2)=G(b)$. For the upper bound we use the notation of
the proof of Proposition~\ref{prop:ginibre}(i), with $H\ge b$. Let $\mathcal U_b$ be the diagonal matrix with the entries $e^{2\pi it(b)/5}$, where $t(b)$ is the entry of $t$ at height $b$; so $\mathcal U_0=\mathcal U$. As in
\eqref{ten:eq-transfer}, with $\mathcal U_b^*$ in place of the second operator $\mathcal U^*$, we get for the free states on the boxes $\{-L,\dots,n+L\}\times\{-H,\dots,H\}$
\[
\lim_{L\to\infty}\langle\cos(\theta_{(0,0)}-\theta_{(n,b)})\rangle^{\mathrm f}_{L,H}=\bigl(\mathcal U_0^*\Omega,(\mathcal T/\Lambda)^n\,\mathcal U_b^*\Omega\bigr).
\]
The matrix $(\mathcal T/\Lambda)^n$ is symmetric and positive definite, because $\mathcal T$ is and $\Lambda>0$; for $\mathcal T$ this is shown in the proof of Proposition~\ref{prop:ginibre}(i), where it follows from $\widehat w(j)>0$. (For $n=0$ the matrix is the identity.) By the Cauchy--Schwarz inequality for the inner product that it defines, the right side is at most
\[
\bigl(\mathcal U_0^*\Omega,(\mathcal T/\Lambda)^n\,\mathcal U_0^*\Omega\bigr)^{1/2}\,\bigl(\mathcal U_b^*\Omega,(\mathcal T/\Lambda)^n\,\mathcal U_b^*\Omega\bigr)^{1/2}.
\]
The two factors are the square roots of the limits, as $L\to\infty$, of $\langle\cos(\theta_{(0,0)}-\theta_{(n,0)})\rangle^{\mathrm f}_{L,H}$ and of $\langle\cos(\theta_{(0,b)}-\theta_{(n,b)})\rangle^{\mathrm f}_{L,H}$. Both limits are at
most $G(n)$, since the free state on a finite set is below the infinite-volume one, which is translation invariant (Proposition~\ref{prop:ginibre}(e), (f)). So the limit on the left is at most $G(n)$ for every $H\ge b$. Its supremum over $H$ is
$G(z)$, hence $G(z)\le G(n)=G(\|z\|_\infty)$.

(c) By Proposition~\ref{prop:ginibre}(h), $G(z)>0$ for all $z$, so $-\log G(z)$ is finite, and it is non-negative. By (a) the sequence $-\log G(nz)$, $n\ge1$, is subadditive. So $-\frac1n\log G(nz)$ converges to its infimum (Fekete's lemma); this is the
existence of $\nu(z)$ and, with $n=1$, the bound $G(z)\le e^{-\nu(z)}$. Let $a_n:=-\log G(n)$ for $n\ge0$, so that $a_0=0$ and $a_n/n\to\mu$. By (b)
\[
a_{n\|z\|_\infty}\ \le\ -\log G(nz)\ \le\ a_{n|z_1|}+a_{n|z_2|} .
\]
Divide by $n$ and let $n\to\infty$. The last statement follows in the same way from $G(n(z+z'))\ge G(nz)\,G(nz')$.

(d) The first statement is (b) with $G(n)\le e^{-\mu n}$. For the second let $n=\|z\|_\infty\ge1$. By Proposition~\ref{prop:ginibre}(i), $a_n$ is non-decreasing in $n$, so (b) gives
\[
0\ \le\ -\frac1n\log G(z)\ \le\ \frac{a_{|z_1|}+a_{|z_2|}}n\ \le\ \frac{2a_n}n .
\]
The right side depends on $\|z\|_\infty$ only and tends to $2\mu=0$.
\end{proof}
\space%
\section{The conditional Ising model and its random-cluster representation}\label{ten:app-tension}

This appendix proves part (e) of Lemma~\ref{lem:embedded}, the bound on the tension of the Ising model that remains when the orbits are fixed. The one idea is that in the
random-cluster representation the change of the boundary sign on $P_D$ is not a change of the measure but the exclusion of an event, the existence of an open path between the two sets of
pins. Such a path must cross the cut. The point to take care of is that the pins of each set are not required to be joined to each other, and that several cut edges can be used by the same path; both are
handled by looking at the \emph{first} cut edge on the path. The representation is that of Fortuin and Kasteleyn
\cite{FK72} and of Swendsen and Wang
\cite{SW87}, in the form of Edwards and Sokal~\cite{ES88}; see also Section~1.4 of
Grimmett~\cite{Gri06}. We include the proof because our boundary condition, with pins in two sets, is not the usual one.

Fix an orbit configuration $o$. Let $E_o$ be the set of the edges with $J_e(o)>0$; by the definition \eqref{ten:eq-Jo} both ends of such an edge are active. For $e\in E_o$ put
\[
p_e:=1-e^{-2J_e(o)}\in(0,1);
\]
$p_e<1$ because the potentials are finite. For $\omega\in\{0,1\}^{E_o}$ call $e$ \emph{open} if $\omega_e=1$. The connected components of the graph of active vertices and open edges are called
\emph{clusters}, and $k_0(\omega)$ denotes the number of clusters that contain no pin. Let $P_o$ be the probability on $\{0,1\}^{E_o}$ with
\begin{equation}\label{ten:eq-rc}
P_o(\omega)\ \propto\ 2^{k_0(\omega)}\prod_{e\in E_o}p_e^{\omega_e}(1-p_e)^{1-\omega_e}.
\end{equation}

\begin{lemma}[Random-cluster form]\label{ten:lem-rc}
\begin{itemize}
\item[(i)] $\displaystyle\frac{Z^{\mathrm I}_o(+,-)}{Z^{\mathrm I}_o(+,+)}=P_o(\text{no open path joins }P_U\text{ to }P_D)$.
\item[(ii)] For every active vertex $x$, $m^{\mathrm I}_x(o)=P_o(x\text{ is joined to a pin by an open path})$; for a pin this is $1$. In particular $0\le m^{\mathrm I}_x(o)\le1$ for every vertex $x$.
\end{itemize}
\steps{S16}
\end{lemma}

\begin{proof}
Edges with $J_e(o)=0$ contribute the factor $1$. For signs $s,s'$ we have $e^{Jss'}=e^J[(1-p)+p\,\mathbf 1(s=s')]$ with $p=1-e^{-2J}$. Expand the product over $E_o$. For fixed $\omega$ the sum over the signs counts
the sign configurations that are constant on every cluster and agree with the prescribed signs at the pins. If all pins are $+$, there are $2^{k_0(\omega)}$ of them for every $\omega$. If the pins in $P_U$ are $+$ and
those in $P_D$ are $-$, there are $2^{k_0(\omega)}$ if no cluster contains pins of both sets, and none otherwise. The factor $\prod_ee^{J_e(o)}$ is common to both, so the ratio is (i). For (ii), given $\omega$,
the sign of $x$ is $+$ if its cluster contains a pin, and otherwise takes both values equally often. For vertices that are not active $m^{\mathrm I}_x(o)=0$ by definition.
\steps{S16}
\end{proof}

The next lemma contains the two properties of $P_o$ that are used. The first is the hypothesis of the FKG inequality. The second says that the probability that an edge is open, given all other edges, is at most $p_e$; the
factor $2^{k_0}$ can only reduce it, because an additional open edge cannot increase the number of clusters. 
For the random-cluster measure without pins and with the same value of $p$ on all edges, (i) is part of Theorem~(3.8) of~\cite{Gri06}; here
$p_e$ depends on the edge and there are pins, and the proof below covers this case.

\begin{lemma}[Lattice condition and conditional probabilities]\label{ten:lem-lattice}
\begin{itemize}
\item[(i)] The probability $P_o(\omega)$ is positive for every $\omega\in\{0,1\}^{E_o}$. Moreover, if $\vee$ and $\wedge$ denote the coordinatewise maximum and minimum, then for all $\omega,\omega'$
\[
P_o(\omega\vee\omega')\,P_o(\omega\wedge\omega')\ \ge\ P_o(\omega)\,P_o(\omega').
\]
\item[(ii)] For every $e\in E_o$ and every configuration of the other edges, the conditional probability that $e$ is open is at most $p_e$.
\end{itemize}
\steps{S17}
\end{lemma}

\begin{proof}
For $e=(x,y)$ and a configuration $h$ of the other edges let $d_e(h)$ be the value of $k_0$ with $e$ open minus the value with $e$ closed. Opening $e$ joins the clusters of $x$ and $y$. If they are the same cluster, or are different and
both contain a pin, $k_0$ does not change. If they are different and at least one of them contains no pin, $k_0$ decreases by exactly $1$. So $d_e(h)\in\{0,-1\}$, and $d_e(h)=0$ exactly if $x$ and $y$ are joined
by edges open in $h$ in the graph in which all pins are identified to one vertex. This property is preserved when edges are opened; so $d_e(h)$ is non-decreasing in $h$.

(i) Positivity holds because $0<p_e<1$. The product in \eqref{ten:eq-rc} gives equality in the lattice condition, so it remains to show $k_0(\omega\vee\omega')+k_0(\omega\wedge\omega')\ge k_0(\omega)+k_0(\omega')$. Let $e_1,\dots,e_l$ be the edges
that are open in $\omega'$ and closed in $\omega$. Opening them one after the other leads from $\omega\wedge\omega'$ to $\omega'$, and from $\omega$ to $\omega\vee\omega'$. At each stage the second configuration contains the first, so every
increment of $k_0$ in the second sequence is at least the corresponding one in the first. Summing, $k_0(\omega\vee\omega')-k_0(\omega)\ge k_0(\omega')-k_0(\omega\wedge\omega')$.

(ii) With $d=d_e(h)$ the conditional probability is $p_e2^d/(p_e2^d+1-p_e)$. This is $p_e$ for $d=0$ and $p_e/(2-p_e)\le p_e$ for $d=-1$.
\steps{S17}
\end{proof}

We use the FKG inequality in the following printed form.

\begin{theorem}[FKG inequality; Fortuin, Kasteleyn and Ginibre {\cite[Proposition~1]{FKG71}}, Grimmett {\cite[Theorem~(2.19)]{Gri06}}]\label{ten:thm-fkg}
Let $E$ be finite and let $P$ be a strictly positive probability measure on $\{0,1\}^E$ with $P(\omega\vee\omega')P(\omega\wedge\omega')\ge P(\omega)P(\omega')$ for all $\omega,\omega'$. Then $\E(XY)\ge\E(X)\,\E(Y)$ for all
non-decreasing functions $X,Y$. Consequently $P(B_1\cap\dots\cap B_l)\ge\prod_iP(B_i)$ for non-increasing events $B_1,\dots,B_l$.
\steps{S18}
\end{theorem}

The consequence follows by applying the inequality to $X=-\mathbf 1_B$, $Y=-\mathbf 1_{B'}$, which gives $P(B\cap B')\ge P(B)P(B')$ for non-increasing $B,B'$, and by induction on $l$, since the intersection of non-increasing events is
non-increasing.
\steps{S18}

\begin{proof}[Proof of Lemma~\ref{lem:embedded}, part \textup{(e)}]
The bounds $0\le m^{\mathrm I}_x(o)\le1$ are in Lemma~\ref{ten:lem-rc}. Cut edges with $J_e(o)=0$ contribute $0$ to the right side and are not in $E_o$. Consider an open path from a pin in $P_U$ to a pin in $P_D$. It starts in $U$ and ends in
$D$; let $e=(u,v)$ be the first cut edge that it traverses. Up to $e$ the path stays in $U$, so it traverses $e$ from $u$ to $v$, the edge $e$ is open, and $u$ is joined to $P_U$ by open edges with both ends in $U$. Call this
last event $B_u$, and put $A_e:=\{e\text{ is open}\}\cap B_u$. The event that an open path joins $P_U$ to $P_D$ is therefore contained in the union of the $A_e$ over the cut edges $e\in E_o$. The complements of
the $A_e$ are non-increasing events. By Lemma~\ref{ten:lem-rc}(i), Lemma~\ref{ten:lem-lattice}(i) and Theorem~\ref{ten:thm-fkg},
\begin{equation}\label{ten:eq-product}
\frac{Z^{\mathrm I}_o(+,-)}{Z^{\mathrm I}_o(+,+)}\ \ge\ P_o(\text{no }A_e\text{ occurs})\ \ge\ \prod_e\bigl(1-P_o(A_e)\bigr).
\end{equation}
The event $B_u$ is determined by edges inside $U$, and $e$ is not one of them. So Lemma~\ref{ten:lem-lattice}(ii) gives $P_o(A_e)\le p_eP_o(B_u)$, and $P_o(B_u)\le m^{\mathrm I}_u(o)$ by Lemma~\ref{ten:lem-rc}(ii). Since $p_e<1$ and
$0\le m^{\mathrm I}_u(o)\le1$, the number $1-p_em^{\mathrm I}_u(o)$ is positive. The function $m\mapsto-\log(1-p_em)$ is convex on $[0,1]$ and vanishes at $0$, so it lies below its chord:
\[
-\log(1-p_em)\ \le\ m\,\bigl(-\log(1-p_e)\bigr)=2J_e(o)\,m\qquad(0\le m\le1).
\]
Taking $-\log$ of \eqref{ten:eq-product} proves the first bound.

For the version with $v$ take the last cut edge $e=(u,v)$ that the path traverses. After it the path stays in $D$, so its end $v\in D$ is joined to $P_D$ by open edges inside $D$; the rest of the argument is the same.
\steps{S19}
\end{proof}
\space%
\section{Proofs for boundary duality and for the pressure}\label{dua:app}

This appendix contains the proofs of three lemmas whose statements are in the main text: the expansion in flows and the
description of flows as gradients, on which boundary duality rests, and the formula for the pressure, which is the first stage of the
proof that there is no coexistence on an interval. None of them is deep. The one place that needs attention is the bottom side of the box in the
second proof, where the two sectors of the outer face meet.

\subsection{Expansion in flows}\label{dua:app-flows}

The Boltzmann factor of each edge is written as a Fourier sum over a variable $k_e$. The sum over each spin then forces the
variables $k_e$ at its vertex to balance.

\begin{proof}[Proof of Lemma~\ref{dua:lem-flows}]
Write the spins as $n_z\in\Z_5$ and put $\omega:=e^{2\pi i/5}$. By \eqref{dua:eq-inversion},
\[
w(n_{\mathrm{head}}-n_{\mathrm{tail}})=\frac15\sum_{k_e\in\Z_5}\widehat w(k_e)\,\omega^{k_e(n_{\mathrm{head}}-n_{\mathrm{tail}})}
\]
for every edge $e$. Multiply over the edges and by $\omega^{n_x-n_y}$, and sum over all spins. The exponent of $\omega$ is
\[
\sum_{z\in V(B)}n_z\bigl[-\operatorname{out}_k(z)+\mathbf 1(z=x)-\mathbf 1(z=y)\bigr].
\]
The sum over $n_z$ is $5$ if the bracket vanishes in $\Z_5$, and $0$ otherwise. So the sum over the spins equals
\[
5^{|V(B)|-|E(B)|}\sum_{k\in F(x,y)}\ \prod_e\widehat w(k_e).
\]
Without the factor $\omega^{n_x-n_y}$ the same computation gives this expression with $F(0)$ in place of $F(x,y)$. In the quotient the powers
of $5$ cancel, and so do the factors $\widehat w(0)$, one for each edge, when $\widehat w$ is replaced by $w^*$. This is
\eqref{dua:eq-flows}. All values of $w^*$ are positive and $F(0)$ contains $k=0$, which gives the last statement.
\steps{S24}
\end{proof}

\subsection{Flows on the box are gradients}\label{dua:app-gradients}

There are three things to show: that a gradient has the prescribed outflows, that the map is injective, and that it is onto. The first is a
local computation at each vertex, in which the four squares around the vertex enter with cancelling signs; at boundary vertices we
supply the missing squares by the value of the sector that lies there. The last follows from the first two by counting.

\begin{proof}[Proof of Lemma~\ref{dua:lem-gradients}]
\emph{Outflow.} Let $z$ be a vertex of $B$ and call $\mathrm{NE},\mathrm{NW},\mathrm{SW},\mathrm{SE}$ the values of $\psi$ on the squares in
the four quarters at $z$. The edge leaving $z$ to the right has $\mathrm{NE}$ on its left and $\mathrm{SE}$ on its right; the edge leaving
upwards has $\mathrm{NW}$ and $\mathrm{NE}$; the edge arriving from the left has $\mathrm{NW}$ and $\mathrm{SW}$; the edge arriving from below
has $\mathrm{SW}$ and $\mathrm{SE}$. If $z$ is not on the boundary of $B$, then for $k=\nabla\psi$
\begin{equation}\label{dua:eq-four}
\operatorname{out}_k(z)=(\mathrm{NE}-\mathrm{SE})+(\mathrm{NW}-\mathrm{NE})-(\mathrm{NW}-\mathrm{SW})-(\mathrm{SW}-\mathrm{SE})=0 .
\end{equation}

Now let $z$ be on the boundary. We give every missing quarter the value $\psi(\mathbf b)$, with these exceptions: for $z=(i,0)$ the quarter
$\mathrm{SE}$ has the value $\psi(\mathbf a)$ if $0\le i\le n-1$, and the quarter $\mathrm{SW}$ has the value $\psi(\mathbf a)$ if
$1\le i\le n$. With this convention the four rules for the sides remain true for the edges that exist; indeed the side below the bottom
edge from $(i,0)$ to $(i+1,0)$ is the quarter $\mathrm{SE}$ at $(i,0)$ and the quarter $\mathrm{SW}$ at $(i+1,0)$. We compare
$\operatorname{out}_k(z)$ with the full sum \eqref{dua:eq-four}, which is $0$ for any four values. A missing edge at the left side of $B$
would contribute $\mathrm{NW}-\mathrm{SW}$ up to sign, one at the right side $\mathrm{NE}-\mathrm{SE}$, one at the top
$\mathrm{NW}-\mathrm{NE}$. All these are $0$, both values being $\psi(\mathbf b)$. This holds at the lower corners too: at $z=(-R,0)$ the
quarter $\mathrm{SW}$ has the value $\psi(\mathbf b)$ because $-R\le0$ is not in $\{1,\dots,n\}$, and at $z=(n+R,0)$ the quarter $\mathrm{SE}$
has the value $\psi(\mathbf b)$ because $n+R\ge n$ is not in $\{0,\dots,n-1\}$. The missing edge below a vertex of the bottom side would
contribute $-(\mathrm{SW}-\mathrm{SE})$. Therefore $\operatorname{out}_k(z)=0$ if $z$ is not on the bottom side, and
\[
\operatorname{out}_k(z)=\mathrm{SW}-\mathrm{SE}\qquad\text{for }z=(i,0).
\]
This is $0$ for $i<0$, for $1\le i\le n-1$ and for $i>n$; it is $\psi(\mathbf b)-\psi(\mathbf a)$ for $i=0$ and
$\psi(\mathbf a)-\psi(\mathbf b)$ for $i=n$. For $\psi(\mathbf b)=0$, $\psi(\mathbf a)=-1$ this gives $\operatorname{out}_k(x)=1$ and
$\operatorname{out}_k(y)=-1$, and for $\psi(\mathbf a)=\psi(\mathbf b)=0$ all outflows vanish. So $\nabla$ maps into the stated sets.

\emph{Injectivity.} Suppose $\nabla\psi=\nabla\psi'$, where $\psi,\psi'$ belong to the same one of the two sets. Then $\psi-\psi'$ takes
equal values on the two sides of every edge. From any square one reaches $\mathbf b$ by crossing the top edges of the squares above it in
the same column. As $\psi-\psi'$ vanishes at $\mathbf b$, it vanishes on all of $Q$.

\emph{Surjectivity.} Both sets of functions $\psi$ have $5^{|Q|}$ elements. We show that $F(x,y)$ and $F(0)$ have the same number. Since $B$
is connected, the linear map $k\mapsto\operatorname{out}_k$ from $\Z_5^{E(B)}$ to the functions on $V(B)$ of sum $0$ is onto: along a path
from $z$ to $z'$ there is a flow with outflow $1$ at $z$ and $-1$ at $z'$, and such differences span the functions of sum $0$. Here we
use that $\Z_5$ is a field. So every fibre has $5^{|E(B)|-|V(B)|+1}$ elements. With $l:=n+2R$ columns and $H$ rows of squares,
$|V(B)|=(l+1)(H+1)$ and $|E(B)|=l(H+1)+H(l+1)$, hence $|E(B)|-|V(B)|+1=lH=|Q|$. An injective map between finite sets of equal size is
onto.
\steps{S25}
\end{proof}

\subsection{The pressure and the bond energies}\label{dua:app-pressure}

We differentiate the logarithm of the partition function in $\beta$. In either state the derivative per site converges to the bond energy of
the infinite-volume state, because all but a vanishing fraction of the bonds are far from the boundary. The two pressures agree, because the
boundary terms are of the order of the perimeter.

\begin{proof}[Proof of Lemma~\ref{dua:lem-pressure}]
\emph{The free state.} The derivative of $\log Z^{\mathrm f}_R(\beta)$ is the sum of $\langle h_b\rangle^{\mathrm f}_{L_R}$ over the bonds $b$ inside
$L_R$, of which there are $2R(2R+1)$ in each direction. As $K_1,K_2\ge0$ and expectations of cosines in the free state increase with the box
(Proposition~\ref{prop:ginibre}(e), (f)), $\langle h_b\rangle^{\mathrm f}_{L_R}\le\langle h_b\rangle^{\mathrm f}$. In the other direction let $R_0\ge1$. If
$b=x+b_i$ and $x+L_{R_0}\subset L_R$, then $\langle h_b\rangle^{\mathrm f}_{L_R}\ge\langle h_{b_i}\rangle^{\mathrm f}_{L_{R_0}}$, and for
fixed $R_0$ the fraction of bonds for which this holds tends to $1$ as $R\to\infty$. So the limits inferior and superior of
$|L_R|^{-1}\frac{d}{d\beta}\log Z^{\mathrm f}_R$ lie between $\sum_i\langle h_{b_i}\rangle^{\mathrm f}_{L_{R_0}}$ and $e^{\mathrm f}(\beta)$. Letting
$R_0\to\infty$ we obtain convergence to $e^{\mathrm f}(\beta)$ for each $\beta>0$. The derivatives divided by $|L_R|$ are bounded by $2(K_1+K_2)$, and
$|L_R|^{-1}\log Z^{\mathrm f}_R(0)=\log5$. Integrating, and using dominated convergence, we find
\[
|L_R|^{-1}\log Z^{\mathrm f}_R(\beta)\ \longrightarrow\ \log5+\int_0^\beta e^{\mathrm f}(s)\,ds .
\]

\emph{The $0$-state.} Now the derivative of $\log Z^0_R(\beta)$ is the sum of $\langle h_b\rangle^0_{L_R}$ over the bonds with at least one end
in $L_R$, where outside spins are $0$. There are $4(2R+1)$ bonds more than before, a fraction that tends to $0$. In the $0$-state the
expectations decrease with the box, so $\langle h_b\rangle^0_{L_R}\ge\langle h_b\rangle^0$ for the bonds inside $L_R$, and
$\langle h_b\rangle^0_{L_R}\le\langle h_{b_i}\rangle^0_{L_{R_0}}$ if $b=x+b_i$ and $x+L_{R_0}\subset L_R$. The same argument, with the
bound $4(K_1+K_2)$ for the derivatives divided by $|L_R|$, gives the limit $\log5+\int_0^\beta e^0(s)\,ds$.

\emph{The two limits agree.} The exponents of the two weights differ by the $4(2R+1)$ boundary terms, each of absolute value at most
$\beta(K_1+K_2)$. Hence $|\log Z^0_R-\log Z^{\mathrm f}_R|\le4(2R+1)\beta(K_1+K_2)$, and division by $|L_R|=(2R+1)^2$ gives $0$ in the limit.

\emph{Convexity.} The second derivative of $\log Z^{\mathrm f}_R$ in $\beta$ is a variance, so $\log Z^{\mathrm f}_R$ is convex; limits of convex functions are
convex.
\steps{S34}
\end{proof}
\space%
\section{The duplicate-variable inequality with unequal fields}\label{shp:app-dup}

This appendix contains the proof of Lemma~\ref{lem:duplicate} and the check that Proposition~\ref{prop:isingtension} may be applied to the Ising model embedded in the clock model. The argument is that of
Lebowitz \cite[Section~2]{Leb74}, who states it for two copies with the same field; we write it out for two different fields because that is the form we use. The idea is to pass from
two independent spins $\sigma_i,\sigma'_i$ to their half sum and half difference. At each site exactly one of these two variables vanishes and the other one is
a sign. So a configuration of the pair is the same as a random set $\mathcal A$ of sites together with an Ising configuration on $\mathcal A$ and another one on its complement. A large set
$\mathcal A$ favours the half differences and disfavours the half sums, and a correlation inequality for the random set then shows that the two kinds of variables are negatively correlated. The point that needs a
proof is that the law of $\mathcal A$ satisfies the lattice condition of the FKG inequality. Table~\ref{shp:tab-dup} shows the stages.

\begin{table}[ht]
\centering
\begin{tabular}{@{}L{5.6cm}L{9.6cm}@{}}
\toprule
stage & purpose\\
\midrule
positivity (Lemma~\ref{shp:lem-gks}) & correlations are non-negative and grow with couplings, fields and the set of sites\\
decomposition (Lemma~\ref{shp:lem-decomp}) & the pair of copies as a random set with two independent Ising systems\\
log-supermodularity (Lemma~\ref{shp:lem-super}) & the lattice condition for the law of the random set\\
product inequality (Lemma~\ref{shp:lem-product}) & half sums and half differences are negatively correlated\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Lemma~\ref{lem:duplicate}.}\label{shp:tab-dup}
\end{table}

Ising systems are those defined before Lemma~\ref{lem:duplicate}; $M$ may be empty, and then the partition function is $1$. For $B\subset M$ we write $\sigma_B:=\prod_{i\in B}\sigma_i$, with $\sigma_\emptyset:=1$. The
\emph{restriction} of an Ising system to $M'\subset M$ keeps the $J_{ij}$ and $h_i$ with indices in $M'$.

The first lemma collects the inequalities of Griffiths, Kelly and Sherman
\cite{Gri67a,Gri67,KS68}, see also Ginibre
\cite{Gin69,Gin70}; a proof of the second inequality with two independent copies is that of
Proposition~3 of \cite{Gin70}. We include a proof.

\begin{lemma}[Positivity for Ising systems; Griffiths, Kelly and Sherman]\label{shp:lem-gks}
Let all $J_{ij}\ge0$ and all $h_i\ge0$. For all $B,B'\subset M$:
\textup{(i)} $\langle\sigma_B\rangle\ge0$ and $\langle\sigma_B\sigma_{B'}\rangle\ge\langle\sigma_B\rangle\langle\sigma_{B'}\rangle$;
\textup{(ii)} $\langle\sigma_B\rangle$ is non-decreasing in every $J_{ij}$ and in every $h_i$, within the values $\ge0$;
\textup{(iii)} if $B\subset M'\subset M$, then $\langle\sigma_B\rangle$ in the restriction to $M'$ is at most $\langle\sigma_B\rangle$ in $M$.
\steps{S45}
\end{lemma}

\begin{proof}
Write the exponent as $\sum_Ac_A\sigma_A$, where $A$ runs over the sets of one or two elements and $c_A\ge0$.

(i) Expand the exponential. The sum over all $\sigma$ of a product of factors $\sigma_i$ is $2^{|M|}$ if every $\sigma_i$ occurs an even number of times, and $0$ otherwise. So
\begin{equation}\label{shp:eq-plus}
\sum_\sigma\sigma_B\exp\Bigl(\sum_Ac_A\sigma_A\Bigr)\ \ge\ 0\qquad\text{for all }c_A\ge0 .
\end{equation}
In particular $\langle\sigma_B\rangle\ge0$. For the second inequality take an independent copy $\sigma'$ and put $y_i:=\sigma_i\sigma'_i$. The map $(\sigma,\sigma')\mapsto(\sigma,y)$ is a bijection and
$\sigma'_A=\sigma_Ay_A$. So, with the partition function $Z$,
\[
\langle\sigma_B\sigma_{B'}\rangle-\langle\sigma_B\rangle\langle\sigma_{B'}\rangle
=Z^{-2}\sum_y(1-y_{B'})\sum_\sigma\sigma_B\sigma_{B'}\exp\Bigl(\sum_Ac_A(1+y_A)\sigma_A\Bigr).
\]
The product $\sigma_B\sigma_{B'}$ is again of the form $\sigma_{B''}$, and $c_A(1+y_A)\ge0$, so the inner sum is $\ge0$ by \eqref{shp:eq-plus}; and $1-y_{B'}\ge0$.

(ii) The derivative of $\langle\sigma_B\rangle$ with respect to $c_A$ is $\langle\sigma_B\sigma_A\rangle-\langle\sigma_B\rangle\langle\sigma_A\rangle\ge0$.

(iii) If all $J_{ij}$ and $h_i$ with an index outside $M'$ are set to $0$, the spins in $M'$ are independent of the others and have the law of the restriction. Apply (ii).
\steps{S45}
\end{proof}

Now let $M$ be finite, $J_{ij}\ge0$, and let $h,h'$ be two real fields on $M$ with $h_i\ge|h'_i|$ for every $i$, as in \eqref{shp:eq-F}. Let $\sigma,\sigma'$ be independent, $\sigma$ with the law of the Ising
system $(J,h)$ and $\sigma'$ with that of $(J,h')$; in this appendix $\langle\cdot\rangle$ also denotes the expectation of the pair. Put
\[
\tau_i:=\tfrac12(\sigma_i+\sigma'_i),\qquad\eta_i:=\tfrac12(\sigma_i-\sigma'_i),\qquad h^\tau:=h+h'\ge0,\qquad h^\eta:=h-h'\ge0 .
\]
The condition on the fields is used exactly here: it makes both new fields non-negative. For $A\subset M$ let $A^c:=M\setminus A$, let $Z_\eta(A)$ and $Z_\tau(A)$ be the partition
functions of the restrictions to $A$ of the Ising systems $(2J,h^\eta)$ and $(2J,h^\tau)$, and let $\langle\cdot\rangle_{\eta,A}$, $\langle\cdot\rangle_{\tau,A}$ be their expectations.

\begin{lemma}[Decomposition by a random set]\label{shp:lem-decomp}
The numbers
\[
P(A):=\frac{Z_\eta(A)\,Z_\tau(A^c)}{\sum_{B\subset M}Z_\eta(B)\,Z_\tau(B^c)},\qquad A\subset M,
\]
form a strictly positive probability on the subsets of $M$. For $C,D\subset M$, with $\eta_C$ and $\tau_D$ the products over $C$ and $D$,
\[
\langle\eta_C\tau_D\rangle=\sum_AP(A)f(A)g(A),\qquad\langle\eta_C\rangle=\sum_AP(A)f(A),\qquad\langle\tau_D\rangle=\sum_AP(A)g(A),
\]
where $f(A):=\langle\sigma_C\rangle_{\eta,A}$ if $C\subset A$ and $f(A):=0$ otherwise, and $g(A):=\langle\sigma_D\rangle_{\tau,A^c}$ if $D\subset A^c$ and $g(A):=0$ otherwise.
\steps{S46}
\end{lemma}

\begin{proof}
From $\sigma=\tau+\eta$ and $\sigma'=\tau-\eta$ we get $\sigma_i\sigma_j+\sigma'_i\sigma'_j=2(\tau_i\tau_j+\eta_i\eta_j)$ and
$h_i\sigma_i+h'_i\sigma'_i=h^\tau_i\tau_i+h^\eta_i\eta_i$. So the joint weight of $(\sigma,\sigma')$ is
\[
\exp\Bigl(\sum_{i<j}2J_{ij}(\tau_i\tau_j+\eta_i\eta_j)+\sum_i(h_i^\tau\tau_i+h_i^\eta\eta_i)\Bigr).
\]
Let $\mathcal A:=\{i:\sigma_i\ne\sigma'_i\}$. On $\mathcal A$ we have $\eta_i=\sigma_i=\pm1$ and $\tau_i=0$; off $\mathcal A$ we have $\tau_i=\sigma_i=\pm1$ and $\eta_i=0$. So $(\sigma,\sigma')$
corresponds one to one to a triple: a subset $\mathcal A$, a sign configuration on $\mathcal A$ and one on $\mathcal A^c$. The terms with one index in $\mathcal A$ and the other in $\mathcal A^c$ vanish, and the weight is
the product of the weight of $(2J,h^\eta)$ on $\mathcal A$ and that of $(2J,h^\tau)$ on $\mathcal A^c$. Hence $\mathcal A$ has the law $P$, and given $\mathcal A$ the two sign configurations are independent with the two Ising
laws. As $\eta_C=0$ unless $C\subset\mathcal A$, and $\tau_D=0$ unless $D\subset\mathcal A^c$, the first formula follows; the other two are the cases $D=\emptyset$ and $C=\emptyset$.
\steps{S46}
\end{proof}

The lattice condition for $P$ rests on a property of the partition functions as functions of the set of sites. It is the Lemma with display (2.15) of \cite{Leb74}, stated there for general
ferromagnetic interactions. For nearest-neighbour interactions on a box, De Coninck, Messager, Miracle-Sole and Ruiz obtain it from the
inequalities of Ginibre \cite[proof of Theorem~2]{DMMR88}. We include a proof for pair interactions and fields.

\begin{lemma}[Partition functions are log-supermodular; Lebowitz]\label{shp:lem-super}
Let $J_{ij}\ge0$ and $h_i\ge0$ on $M$, and let $Z(A)$ be the partition function of the restriction to $A$. Then $Z(A)\,Z(B)\le Z(A\cup B)\,Z(A\cap B)$ for all $A,B\subset M$.
\steps{S47}
\end{lemma}

\begin{proof}
We compare what is gained by joining the sites of $B\setminus A$ to a smaller and to a larger set. Put $M_1:=A\cap B$, $M_2:=A\setminus B$, $M_3:=B\setminus A$. For $S=M_1$ and for $S=M_1\cup M_2$, and for $\lambda\in[0,1]$, let
$Z_\lambda(S\cup M_3)$ be the partition function on $S\cup M_3$ with the couplings between $S$ and $M_3$ multiplied by $\lambda$, and
$\varrho_\lambda(S):=\log Z_\lambda(S\cup M_3)-\log Z(S)$. For $\lambda=0$ the two parts are independent, so $\varrho_0(S)=\log Z(M_3)$ for both choices of $S$. Next
\[
\frac{d\varrho_\lambda(S)}{d\lambda}=\sum_{i\in S,\ k\in M_3}J_{ik}\,\langle\sigma_i\sigma_k\rangle_{S\cup M_3,\lambda}.
\]
For $S=M_1\cup M_2$ the sum contains the terms with $i\in M_1$ and more. All terms are $\ge0$ by Lemma~\ref{shp:lem-gks}(i), and the terms with $i\in M_1$ are not smaller than those for $S=M_1$ by
Lemma~\ref{shp:lem-gks}(iii), since the system on $M_1\cup M_3$ is a restriction of the one on $M_1\cup M_2\cup M_3$. So $\varrho_1(M_1\cup M_2)\ge\varrho_1(M_1)$, that is
$\log Z(A\cup B)-\log Z(A)\ge\log Z(B)-\log Z(A\cap B)$.
\steps{S47}
\end{proof}

Now the correlation inequality for the random set can be used. For equal fields the next lemma is the inequality (2.5a) of \cite{Leb74}.
For nearest-neighbour couplings on a box and for $h_i\ge|h'_i|$, its upper bound is contained in the inequality (2.4b) of Theorem~3 of
\cite{DMMR88}: take there $\theta_i\in\{0,\pi\}$, couplings $2J_{ij}\cos(\theta_i-\theta_j)$, and the fields $h^\eta$ and $h^\tau$ on the two
parts. The proof there applies the FKG inequality to the random set, as here.

\begin{lemma}[Half sums and half differences; after Lebowitz]\label{shp:lem-product}
In the setting of Lemma~\ref{shp:lem-decomp}, for all $C,D\subset M$,
\[
0\ \le\ \langle\eta_C\,\tau_D\rangle\ \le\ \langle\eta_C\rangle\,\langle\tau_D\rangle .
\]
Moreover, with $m_i:=\langle\sigma_i\rangle$ and $m'_i:=\langle\sigma'_i\rangle$, $m_i\ge|m'_i|$ for every $i\in M$.
\steps{S48}
\end{lemma}

\begin{proof}
By Lemma~\ref{shp:lem-gks}(i) $f,g\ge0$, so all three expectations are $\ge0$. For $C=\{i\}$ and $D=\{i\}$ this gives $\frac12(m_i-m_i')=\langle\eta_i\rangle\ge0$ and
$\frac12(m_i+m'_i)=\langle\tau_i\rangle\ge0$, that is $m_i\ge|m'_i|$.

The function $f$ is non-decreasing in $A$: let $A\subset A'$; if $C\not\subset A$, then $f(A)=0\le f(A')$, and if $C\subset A$, then $f(A)\le f(A')$ by
Lemma~\ref{shp:lem-gks}(iii). In the same way $g$ is non-increasing in $A$, because $A\subset A'$ means $A'^c\subset A^c$.

The law $P$ satisfies $P(A)P(B)\le P(A\cup B)P(A\cap B)$. To see this apply Lemma~\ref{shp:lem-super} to $Z_\eta$ with the sets $A,B$, and to $Z_\tau$ with the sets
$A^c,B^c$, whose union is $(A\cap B)^c$ and whose intersection is $(A\cup B)^c$, and multiply.

Identify a subset of $M$ with its indicator in $\{0,1\}^M$; union and intersection become the coordinatewise maximum and minimum. $P$ is strictly positive. So the FKG inequality
(\cite[Theorem~(2.19)]{Gri06}; originally \cite[Proposition~1]{FKG71}) applies to $P$ and the non-decreasing functions $f$ and $-g$, and gives
\[
\sum_AP(A)f(A)g(A)\ \le\ \Bigl(\sum_AP(A)f(A)\Bigr)\Bigl(\sum_AP(A)g(A)\Bigr).
\]
With Lemma~\ref{shp:lem-decomp} this is the claim.
\steps{S18, S48}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:duplicate}]
\emph{Part (a).} The inequality $m_i\ge|m'_i|$ is in Lemma~\ref{shp:lem-product}. For $i\ne j$
\[
\sigma_i\sigma_j-\sigma'_i\sigma'_j=(\tau_i+\eta_i)(\tau_j+\eta_j)-(\tau_i-\eta_i)(\tau_j-\eta_j)=2(\eta_i\tau_j+\eta_j\tau_i).
\]
By Lemma~\ref{shp:lem-product} the expectation is at most
\[
2\langle\eta_i\rangle\langle\tau_j\rangle+2\langle\eta_j\rangle\langle\tau_i\rangle
=\tfrac12\bigl[(m_i-m'_i)(m_j+m'_j)+(m_j-m'_j)(m_i+m'_i)\bigr]=m_im_j-m'_im'_j ,
\]
and $-m'_im'_j\le|m'_i||m'_j|\le m_im_j$.

\emph{Part (b).} We translate pins into fields. Parallel edges between two vertices of $M$ add up to one coupling. An edge between a pin of value $v$ and $x\in M$ contributes $J_ev\sigma_x$, a field $J_ev$ at $x$. An edge between
two pins contributes a constant factor, which does not change the expectations. For $x\in M$ let $u_x,d_x\ge0$ be the sums of $J_e$ over the edges from $x$ to $\Pi_U$ and to $\Pi_D$. On $M$ the two states are Ising systems with the same
couplings $\ge0$ and with the fields $h_x=u_x+d_x$ in the state $++$ and $h'_x=u_x-d_x$ in the state $+-$. As $u_x+d_x\ge|u_x-d_x|$, condition \eqref{shp:eq-F} holds, and for $x,y\in M$ the
claim is part (a); $m_x\le1$ because $\sigma_x=\pm1$.

For pins $|m'_x|\le m_x=1$ is clear. If $x\in\Pi_U$, then $m_x=m'_x=1$, and the left side of the inequality is $m_y-m'_y=m_xm_y-m'_xm'_y$, whether $y$ is a pin or not. If $x\in\Pi_D$, then $m_x=1$ and $m'_x=-1$, and the left side is
$m_y+m'_y=m_xm_y-m'_xm'_y$. The second inequality follows from $|m'|\le m$ as in part (a).

Finally, for $x\in M$ the state $++$ is an Ising system whose couplings and fields are $\ge0$ and non-decreasing in each $J_e$, so $m_x$ is non-decreasing by Lemma~\ref{shp:lem-gks}(ii); for a pin $m_x=1$.
\steps{S49, S50}
\end{proof}

It remains to check that the embedded Ising model satisfies the hypotheses of Proposition~\ref{prop:isingtension}. The notation is that of Section~\ref{shp:sec-transfer}.

\begin{proof}[Proof of Lemma~\ref{shp:lem-cond}]
Apply Proposition~\ref{prop:isingtension} to the vertices whose orbit is not $\{k_*\}$, with the edges between them, the couplings $J_e(o)$, $\Pi_U=P_U$ and $\Pi_D=P_D$. The couplings are $\ge0$
because every $V_e$ is monotone (Lemma~\ref{lem:embedded}). The pins are among the vertices kept, since their orbit $\{0,1\}$ is not $\{k_*\}$, and in the two partition functions they have the signs $+$ on $P_U$ and $\pm$ on $P_D$, as in
Lemma~\ref{lem:duplicate}(b). There is no field on the unpinned vertices: given $o$ the weight is $\exp(\sum_eJ_e(o)s_xs_y)$ up to a factor that does not depend on the signs. The sets $P_U\subset U$ and $P_D\subset D$ and the absence of loops are part of the setting. The
magnetisation in the state with all pins $+$ is $m_x^{\mathrm I}(o)$, by definition. The edges left out have an end of orbit $\{k_*\}$; for them $J_e(o)=0$, so they contribute $0$ to the right side and the
factor $1$ to both partition functions.
\steps{S52}
\end{proof}
\space%

\begin{thebibliography}{99}
\bibitem{AGML73} D.~B.~Abraham, G.~Gallavotti, A.~Martin-L\"of, \emph{Surface tension in the two-dimensional Ising model}, Physica \textbf{65} (1973), 73--88.
\bibitem{Aiz94} M.~Aizenman, \emph{On the slow decay of $O(2)$ correlations in the absence of topological excitations: remark on the Patrascioiu--Seiler model}, J.\ Stat.\ Phys.\ \textbf{77} (1994), 351--359.
\bibitem{ADC21} M.~Aizenman, H.~Duminil-Copin, \emph{Marginal triviality of the scaling limits of critical 4D Ising and $\phi^4_4$ models}, Ann.\ of Math.\ (2) \textbf{194} (2021), 163--235; numbering of arXiv:1912.07973v4.
\bibitem{AS80} M.~Aizenman, B.~Simon, \emph{A comparison of plane rotor and Ising models}, Phys.\ Lett.\ A \textbf{76} (1980), 281--282.
\bibitem{AK80} F.~C.~Alcaraz, R.~K\"oberle, \emph{Duality and the phases of $Z(N)$ spin systems}, J.\ Phys.\ A \textbf{13} (1980), L153--L160.
\bibitem{AK81} F.~C.~Alcaraz, R.~K\"oberle, \emph{The phases of two-dimensional spin and four-dimensional gauge systems with $Z(N)$ symmetry}, J.\ Phys.\ A \textbf{14} (1981), 1169--1192.
\bibitem{ADG24} Y.~Aoun, M.~Dober, A.~Glazman, \emph{Phase diagram of the Ashkin--Teller model}, Commun.\ Math.\ Phys.\ \textbf{405} (2024), 37; arXiv:2301.10609.
\bibitem{BHMK13} S.~K.~Baek, H.~M\"akel\"a, P.~Minnhagen, B.~J.~Kim, \emph{Residual discrete symmetry of the five-state clock model}, Phys.\ Rev.\ E \textbf{88} (2013), 012125; arXiv:1307.5512.
\bibitem{BM10} S.~K.~Baek, P.~Minnhagen, \emph{Non-Kosterlitz--Thouless transitions for the $q$-state clock models}, Phys.\ Rev.\ E \textbf{82} (2010), 031102.
\bibitem{BDC12} V.~Beffara, H.~Duminil-Copin, \emph{The self-dual point of the two-dimensional random-cluster model is critical for $q\ge1$}, Probab.\ Theory Relat.\ Fields \textbf{153} (2012), 511--542.
\bibitem{BDDM90} K.~Berlier, J.~De Coninck, F.~Dunlop, F.~Menu, \emph{Multilayer wetting in clock models}, J.\ Stat.\ Phys.\ \textbf{61} (1990), 179--186.
\bibitem{BC96} C.~Borgs, J.~T.~Chayes, \emph{The covariance matrix of the Potts model: a random cluster analysis}, J.\ Stat.\ Phys.\ \textbf{82} (1996), 1235--1297; arXiv:adap-org/9411001.
\bibitem{Bor11} O.~Borisenko, G.~Cortese, R.~Fiore, M.~Gravina, A.~Papa, \emph{Numerical study of the phase transitions in the two-dimensional $Z(5)$ vector model}, Phys.\ Rev.\ E \textbf{83} (2011), 041120; arXiv:1011.5806.
\bibitem{BFL82} J.~Bricmont, J.-R.~Fontaine, J.~L.~Lebowitz, \emph{Surface tension, percolation, and roughening}, J.\ Stat.\ Phys.\ \textbf{29} (1982), 193--203.
\bibitem{BKL83} J.~Bricmont, K.~Kuroda, J.~L.~Lebowitz, \emph{Surface tension and phase coexistence for general lattice systems}, J.\ Stat.\ Phys.\ \textbf{33} (1983), 59--75.
\bibitem{BL87} J.~Bricmont, J.~L.~Lebowitz, \emph{Wetting in Potts and Blume--Capel models}, J.\ Stat.\ Phys.\ \textbf{46} (1987), 1015--1029.
\bibitem{BLM83} J.~Bricmont, J.~L.~Lebowitz, A.~Messager, \emph{First-order phase transitions in Potts and Ising systems}, Phys.\ Lett.\ A \textbf{95} (1983), 169--172.
\bibitem{BLP80} J.~Bricmont, J.~L.~Lebowitz, C.~E.~Pfister, \emph{On the surface tension of lattice systems}, Ann.\ N.Y.\ Acad.\ Sci.\ \textbf{337} (1980), 214--223.
\bibitem{BT89} R.~C.~Brower, P.~Tamayo, \emph{Embedded dynamics for $\phi^4$ theory}, Phys.\ Rev.\ Lett.\ \textbf{62} (1989), 1087--1090.
\bibitem{CC98} M.~Campbell, L.~Chayes, \emph{The isotropic $O(3)$ model and the Wolff representation}, J.\ Phys.\ A \textbf{31} (1998), L255--L259.
\bibitem{Car80} J.~L.~Cardy, \emph{General discrete planar models in two dimensions: duality properties and phase diagrams}, J.\ Phys.\ A \textbf{13} (1980), 1507--1515.
\bibitem{Cha14} C.~Chatelain, \emph{DMRG study of the Berezinskii--Kosterlitz--Thouless transitions of the 2D five-state clock model}, J.\ Stat.\ Mech.\ (2014), P11022; arXiv:1407.5955.
\bibitem{Cha98} L.~Chayes, \emph{Discontinuity of the spin-wave stiffness in the two-dimensional $XY$ model}, Commun.\ Math.\ Phys.\ \textbf{197} (1998), 623--640.
\bibitem{CM98} L.~Chayes, J.~Machta, \emph{Graphical representations and cluster algorithms II}, Physica A \textbf{254} (1998), 477--516.
\bibitem{Che17} J.~Chen, H.-J.~Liao, H.-D.~Xie, X.-J.~Han, R.-Z.~Huang, S.~Cheng, Z.-C.~Wei, Z.-Y.~Xie, T.~Xiang, \emph{Phase transition of the $q$-state clock model: duality and tensor renormalization}, Chin.\ Phys.\ Lett.\ \textbf{34} (2017), 050503; arXiv:1706.03455.
\bibitem{CXY18} Y.~Chen, Z.~Y.~Xie, J.~F.~Yu, \emph{Phase transitions of the five-state clock model on the square lattice}, Chin.\ Phys.\ B \textbf{27} (2018), 080503; arXiv:1804.05532.
\bibitem{DMMR88} J.~De Coninck, A.~Messager, S.~Miracle-Sole, J.~Ruiz, \emph{A study of perfect wetting for Potts and Blume--Capel models with correlation inequalities}, J.\ Stat.\ Phys.\ \textbf{52} (1988), 45--60.
\bibitem{dN85} M.~den Nijs, \emph{Corrections to scaling and self-duality in the restricted solid-on-solid model}, J.\ Phys.\ A \textbf{18} (1985), L549--L556.
\bibitem{DS85} R.~L.~Dobrushin, S.~B.~Shlosman, \emph{Constructive criterion for the uniqueness of Gibbs field}, in: J.~Fritz et al.\ (eds.), Statistical Physics and Dynamical Systems, Progress in Physics \textbf{10}, Birkh\"auser, 1985, 347--370.
\bibitem{DMS80} E.~Domany, D.~Mukamel, A.~Schwimmer, \emph{Phase diagram of the $Z(5)$ model on a square lattice}, J.\ Phys.\ A \textbf{13} (1980), L311--L320.
\bibitem{DF22} J.~Dub\'edat, H.~Falconet, \emph{Random clusters in the Villain and XY models}, arXiv:2210.03620.
\bibitem{DGHMT} H.~Duminil-Copin, M.~Gagnebin, M.~Harel, I.~Manolescu, V.~Tassion, \emph{Discontinuity of the phase transition for the planar random-cluster and Potts models with $q>4$}, Ann.\ Sci.\ \'Ec.\ Norm.\ Sup\'er.\ (4) \textbf{54} (2021), 1363--1413.
\bibitem{DST17} H.~Duminil-Copin, V.~Sidoravicius, V.~Tassion, \emph{Continuity of the phase transition for planar random-cluster and Potts models with $1\le q\le4$}, Commun.\ Math.\ Phys.\ \textbf{349} (2017), 47--107; arXiv:1505.04159.
\bibitem{Dun76} F.~Dunlop, \emph{Correlation inequalities for multicomponent rotators}, Commun.\ Math.\ Phys.\ \textbf{49} (1976), 247--256.
\bibitem{DLMMR90} F.~Dunlop, L.~Laanait, A.~Messager, S.~Miracle-Sole, J.~Ruiz, \emph{Multilayer wetting in partially symmetric $q$-state models}, J.\ Stat.\ Phys.\ \textbf{59} (1990), 1383--1396.
\bibitem{DN75} F.~Dunlop, C.~M.~Newman, \emph{Multicomponent field theories and classical rotators}, Commun.\ Math.\ Phys.\ \textbf{44} (1975), 223--235.
\bibitem{DL26} T.~Durand, P.~Lammers, \emph{The BKT transition and surface tension differentiability}, arXiv:2605.28473.
\bibitem{ES88} R.~G.~Edwards, A.~D.~Sokal, \emph{Generalization of the Fortuin--Kasteleyn--Swendsen--Wang representation and Monte Carlo algorithm}, Phys.\ Rev.\ D \textbf{38} (1988), 2009--2012.
\bibitem{EPS79} S.~Elitzur, R.~B.~Pearson, J.~Shigemitsu, \emph{Phase structure of discrete Abelian spin and gauge systems}, Phys.\ Rev.\ D \textbf{19} (1979), 3698--3714.
\bibitem{EL21} D.~van Engelenburg, M.~Lis, \emph{An elementary proof of phase transition in the planar XY model}, arXiv:2110.09465v2 (2021); the published version, Commun.\ Math.\ Phys.\ \textbf{399} (2023), 85--104, does not contain the lemma cited here.
\bibitem{FZ82} V.~A.~Fateev, A.~B.~Zamolodchikov, \emph{Self-dual solutions of the star-triangle relations in $Z_N$-models}, Phys.\ Lett.\ A \textbf{92} (1982), 37--39.
\bibitem{FG79} J.~R.~Fontaine, Ch.~Gruber, \emph{Surface tension and phase transition for lattice systems}, Commun.\ Math.\ Phys.\ \textbf{70} (1979), 243--269.
\bibitem{FK72} C.~M.~Fortuin, P.~W.~Kasteleyn, \emph{On the random-cluster model. I. Introduction and relation to other models}, Physica \textbf{57} (1972), 536--564.
\bibitem{FKG71} C.~M.~Fortuin, P.~W.~Kasteleyn, J.~Ginibre, \emph{Correlation inequalities on some partially ordered sets}, Commun.\ Math.\ Phys.\ \textbf{22} (1971), 89--103.
\bibitem{FP83} J.~Fr\"ohlich, C.-E.~Pfister, \emph{Spin waves, vortices, and the structure of equilibrium states in the classical $XY$ model}, Commun.\ Math.\ Phys.\ \textbf{89} (1983), 303--327.
\bibitem{FS81} J.~Fr\"ohlich, T.~Spencer, \emph{The Kosterlitz--Thouless transition in two-dimensional abelian spin systems and the Coulomb gas}, Commun.\ Math.\ Phys.\ \textbf{81} (1981), 527--602.
\bibitem{GML72} G.~Gallavotti, A.~Martin-L\"of, \emph{Surface tension in the Ising model}, Commun.\ Math.\ Phys.\ \textbf{25} (1972), 87--126.
\bibitem{Gin69} J.~Ginibre, \emph{Simple proof and generalization of Griffiths' second inequality}, Phys.\ Rev.\ Lett.\ \textbf{23} (1969), 828--830.
\bibitem{Gin70} J.~Ginibre, \emph{General formulation of Griffiths' inequalities}, Commun.\ Math.\ Phys.\ \textbf{16} (1970), 310--328.
\bibitem{GP23} A.~Glazman, R.~Peled, \emph{On the transition between the disordered and antiferroelectric phases of the 6-vertex model}, Electron.\ J.\ Probab.\ \textbf{28} (2023), paper no.~92, 1--53; arXiv:1909.03436.
\bibitem{Gri67a} R.~B.~Griffiths, \emph{Correlations in Ising ferromagnets. I}, J.\ Math.\ Phys.\ \textbf{8} (1967), 478--483.
\bibitem{Gri67} R.~B.~Griffiths, \emph{Correlations in Ising ferromagnets. II. External magnetic fields}, J.\ Math.\ Phys.\ \textbf{8} (1967), 484--489.
\bibitem{Gri06} G.~Grimmett, \emph{The Random-Cluster Model}, Springer, 2006.
\bibitem{GBK78} J.~Groeneveld, R.~J.~Boel, P.~W.~Kasteleyn, \emph{Correlation-function identities for general planar Ising systems}, Physica A \textbf{93} (1978), 138--154.
\bibitem{Gro79} L.~Gross, \emph{Decay of correlations in classical lattice models at high temperature}, Commun.\ Math.\ Phys.\ \textbf{68} (1979), 9--27.
\bibitem{GHM77} C.~Gruber, A.~Hintermann, D.~Merlini, \emph{Group Analysis of Classical Lattice Systems}, Lecture Notes in Physics \textbf{60}, Springer, 1977.
\bibitem{Heg77} G.~C.~Hegerfeldt, \emph{Correlation inequalities for Ising ferromagnets with symmetries}, Commun.\ Math.\ Phys.\ \textbf{57} (1977), 259--266.
\bibitem{Hos26} L.~Hostetler, \emph{An explicit intermediate massless phase of the $q$-state cosine clock model on $\mathbb Z^2$ for every $q\ge17$}, hexagon:2612.03540; Zenodo, doi:10.5281/zenodo.25335964 (2026).
\bibitem{HosCvx} L.~Hostetler, \emph{Delocalisation of integer-valued height functions with convex potentials on the triangular and square lattices}, hexagon:2612.11319; Zenodo, doi:10.5281/zenodo.25759940 (2026).
\bibitem{HosG} L.~Hostetler, \emph{Delocalisation of integer-valued Lipschitz functions on the square lattice at the golden weight}, hexagon:2612.06238; Zenodo, doi:10.5281/zenodo.25545261 (2026).
\bibitem{HosRot} L.~Hostetler, \emph{Rotation invariance of planar two-point functions from reflection positivity: scaling limits, and from the axis to the plane}, hexagon:2612.06251; Zenodo, doi:10.5281/zenodo.25546626 (2026).
\bibitem{Jac97} J.~L.~Jacobsen, \emph{Comment on ``Duality relations for Potts correlation functions''}, Phys.\ Lett.\ A \textbf{233} (1997), 489; arXiv:cond-mat/9705120.
\bibitem{Jam06} G.~J.~O.~Jameson, \emph{Counting zeros of generalized polynomials: Descartes' rule of signs and Laguerre's extensions}, Math.\ Gazette \textbf{90} (2006), no.~518, 223--234.
\bibitem{Joh17} F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans.\ Comput.\ \textbf{66} (2017), 1281--1292.
\bibitem{JKKN77} J.~V.~Jos\'e, L.~P.~Kadanoff, S.~Kirkpatrick, D.~R.~Nelson, \emph{Renormalization, vortices, and symmetry-breaking perturbations in the two-dimensional planar model}, Phys.\ Rev.\ B \textbf{16} (1977), 1217--1241.
\bibitem{KC71} L.~P.~Kadanoff, H.~Ceva, \emph{Determination of an operator algebra for the two-dimensional Ising model}, Phys.\ Rev.\ B \textbf{3} (1971), 3918--3939.
\bibitem{KS68} D.~G.~Kelly, S.~Sherman, \emph{General Griffiths' inequalities on correlations in Ising ferromagnets}, J.\ Math.\ Phys.\ \textbf{9} (1968), 466--484.
\bibitem{KMS54} T.~Kihara, Y.~Midzuno, T.~Shizume, \emph{Statistics of two-dimensional lattices with many components}, J.\ Phys.\ Soc.\ Japan \textbf{9} (1954), 681--687.
\bibitem{KW41} H.~A.~Kramers, G.~H.~Wannier, \emph{Statistics of the two-dimensional ferromagnet. Part I}, Phys.\ Rev.\ \textbf{60} (1941), 252--262.
\bibitem{Kum13} Y.~Kumano, K.~Hukushima, Y.~Tomita, M.~Oshikawa, \emph{Response to a twist in systems with $Z_p$ symmetry: the two-dimensional $p$-state clock model}, Phys.\ Rev.\ B \textbf{88} (2013), 104427; arXiv:1301.6166.
\bibitem{KPV76} H.~Kunz, C.~E.~Pfister, P.~A.~Vuillermot, \emph{Inequalities for some classical spin vector models}, J.\ Phys.\ A \textbf{9} (1976), 1673--1683.
\bibitem{Laa87} L.~Laanait, \emph{Discontinuity of surface tensions in the $q$-state Potts model}, Phys.\ Lett.\ A \textbf{124} (1987), 480--484.
\bibitem{LMR86} L.~Laanait, A.~Messager, J.~Ruiz, \emph{Phases coexistence and surface tensions for the Potts model}, Commun.\ Math.\ Phys.\ \textbf{105} (1986), 527--545.
\bibitem{Lam23} P.~Lammers, \emph{Bijecting the BKT transition}, arXiv:2301.06905v3 (2026).
\bibitem{LPW06} C.~M.~Lapilli, P.~Pfeifer, C.~Wexler, \emph{Universality away from critical points in two-dimensional phase transitions}, Phys.\ Rev.\ Lett.\ \textbf{96} (2006), 140603.
\bibitem{Leb74} J.~L.~Lebowitz, \emph{GHS and other inequalities}, Commun.\ Math.\ Phys.\ \textbf{35} (1974), 87--92.
\bibitem{Leb77} J.~L.~Lebowitz, \emph{Coexistence of phases in Ising ferromagnets}, J.\ Stat.\ Phys.\ \textbf{16} (1977), 463--476.
\bibitem{LP81} J.~L.~Lebowitz, C.~E.~Pfister, \emph{Surface tension and phase coexistence}, Phys.\ Rev.\ Lett.\ \textbf{46} (1981), 1031--1033.
\bibitem{LYXTL20} Z.-Q.~Li, L.-P.~Yang, Z.~Y.~Xie, H.-H.~Tu, H.-J.~Liao, T.~Xiang, \emph{Critical properties of the two-dimensional $q$-state clock model}, Phys.\ Rev.\ E \textbf{101} (2020), 060105(R); arXiv:1912.11416.
\bibitem{LW97} W.~T.~Lu, F.~Y.~Wu, \emph{On the duality relation for correlation functions of the Potts model}, J.\ Phys.\ A \textbf{31} (1998), 2823--2836; arXiv:cond-mat/9712045.
\bibitem{MMS77} A.~Messager, S.~Miracle-Sole, \emph{Correlation functions and boundary conditions in the Ising ferromagnet}, J.\ Stat.\ Phys.\ \textbf{17} (1977), 245--262.
\bibitem{MMSP78} A.~Messager, S.~Miracle-Sole, C.~Pfister, \emph{Correlation inequalities and uniqueness of the equilibrium state for the plane rotator ferromagnetic model}, Commun.\ Math.\ Phys.\ \textbf{58} (1978), 19--29.
\bibitem{Mon75} J.~L.~Monroe, \emph{Correlation inequalities for two-dimensional vector spin systems}, J.\ Math.\ Phys.\ \textbf{16} (1975), 1809--1812.
\bibitem{Nis79} H.~Nishimori, \emph{Transition point of the five-state discrete vector model}, Physica A \textbf{97} (1979), 589--596.
\bibitem{Nis79b} H.~Nishimori, \emph{Study of many-state classical spin systems by the renormalization group, duality and Monte Carlo simulation}, Bussei Kenkyu \textbf{32} (1979), 315--353.
\bibitem{OAI26XY} OpenAI, \emph{Essential singularity of the correlation length in the planar XY model}, preprint, 5 October 2026, file \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Essential-Singularity-of-the-Correlation-Length-in-the-Planar-XY-Model-October-5-2026/paper.pdf}{\texttt{preprints/\allowbreak Essential-\allowbreak Singularity-\allowbreak of-\allowbreak the-\allowbreak Correlation-\allowbreak Length-\allowbreak in-\allowbreak the-\allowbreak Planar-\allowbreak XY-\allowbreak Model-\allowbreak October-\allowbreak 5-\allowbreak 2026/\allowbreak paper.pdf}} of the repository \url{https://github.com/openai/math}, revision \texttt{0a7d702ba75d}.
\bibitem{OCN12} G.~Ortiz, E.~Cobanera, Z.~Nussinov, \emph{Dualities and the phase diagram of the $p$-clock model}, Nucl.\ Phys.\ B \textbf{854} (2012), 780--814; arXiv:1108.2276.
\bibitem{Pat90} A.~Patrascioiu, \emph{Employing the Ising representation to implement nonlocal Monte Carlo updating in $O(N)$ models}, Nuovo Cimento B \textbf{105} (1990), no.~1, 91--95.
\bibitem{PS92} A.~Patrascioiu, E.~Seiler, \emph{Phase structure of two-dimensional spin models and percolation}, J.\ Stat.\ Phys.\ \textbf{69} (1992), 573--595.
\bibitem{PS93} A.~Patrascioiu, E.~Seiler, \emph{Erratum: Phase structure of two-dimensional spin models and percolation}, J.\ Stat.\ Phys.\ \textbf{72} (1993), 1407.
\bibitem{Per75} J.~K.~Percus, \emph{Correlation inequalities for Ising spin lattices}, Commun.\ Math.\ Phys.\ \textbf{40} (1975), 283--308.
\bibitem{Pfi82AT} C.-E.~Pfister, \emph{Phase transitions in the Ashkin--Teller model}, J.\ Stat.\ Phys.\ \textbf{29} (1982), 113--116.
\bibitem{Pfi82} C.-E.~Pfister, \emph{Translation invariant equilibrium states of ferromagnetic abelian lattice systems}, Commun.\ Math.\ Phys.\ \textbf{86} (1982), 375--390.
\bibitem{Pot52} R.~B.~Potts, \emph{Some generalized order-disorder transformations}, Proc.\ Cambridge Philos.\ Soc.\ \textbf{48} (1952), 106--109.
\bibitem{Sch77} R.~Schrader, \emph{New correlation inequalities for the Ising model and $P(\phi)$ theories}, Phys.\ Rev.\ B \textbf{15} (1977), 2798--2803.
\bibitem{Sch88} R.~H.~Schonmann, \emph{On two correlation inequalities for Potts models}, J.\ Stat.\ Phys.\ \textbf{52} (1988), 61--67.
\bibitem{Sim80} B.~Simon, \emph{Correlation inequalities and the decay of correlations in ferromagnets}, Commun.\ Math.\ Phys.\ \textbf{77} (1980), 111--126.
\bibitem{SMKO19} T.~Surungan, S.~Masuda, Y.~Komura, Y.~Okabe, \emph{Berezinskii--Kosterlitz--Thouless transition on regular and Villain types of $q$-state clock models}, J.\ Phys.\ A \textbf{52} (2019), 275002; arXiv:1901.03936.
\bibitem{SW87} R.~H.~Swendsen, J.-S.~Wang, \emph{Nonuniversal critical dynamics in Monte Carlo simulations}, Phys.\ Rev.\ Lett.\ \textbf{58} (1987), 86--88.
\bibitem{Wat68} P.~G.~Watson, \emph{Impurities and defects in Ising lattices}, J.\ Phys.\ C \textbf{1} (1968), 575--581.
\bibitem{Weg71} F.~J.~Wegner, \emph{Duality in generalized Ising models and phase transitions without local order parameters}, J.\ Math.\ Phys.\ \textbf{12} (1971), 2259--2272.
\bibitem{Weg73} F.~J.~Wegner, \emph{A transformation including the weak-graph theorem and the duality transformation}, Physica \textbf{68} (1973), 570--578.
\bibitem{Wolff89} U.~Wolff, \emph{Collective Monte Carlo updating for spin systems}, Phys.\ Rev.\ Lett.\ \textbf{62} (1989), 361--364.
\bibitem{Wu79} F.~Y.~Wu, \emph{Phase diagram of a five-state spin system}, J.\ Phys.\ C \textbf{12} (1979), L317--L320.
\bibitem{Wu82} F.~Y.~Wu, \emph{The Potts model}, Rev.\ Mod.\ Phys.\ \textbf{54} (1982), 235--268.
\bibitem{Wu97} F.~Y.~Wu, \emph{Duality relations for Potts correlation functions}, Phys.\ Lett.\ A \textbf{228} (1997), 43--47; arXiv:cond-mat/9702075.
\bibitem{WuWang76} F.~Y.~Wu, Y.~K.~Wang, \emph{Duality transformation in a many-component spin model}, J.\ Math.\ Phys.\ \textbf{17} (1976), 439--440.
\bibitem{Zia78} R.~K.~P.~Zia, \emph{Duality of interfacial energies and correlation functions}, Phys.\ Lett.\ A \textbf{64} (1978), 345--347.
\end{thebibliography}
\end{document}